\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,needspace,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\definecolor{glowblue}{HTML}{24576C}
\definecolor{glowgold}{HTML}{BE771E}
\definecolor{sea}{HTML}{14847F}
\definecolor{violetink}{HTML}{674588}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    pdftitle={Hadamard magnetism II: Finite phase masks and Walsh correlations},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}
\newtheorem*{theoremF}{Theorem F}
\newtheorem*{theoremG}{Theorem G}
\newtheorem*{theoremH}{Theorem H}

\newtheorem*{theoremI}{Theorem I}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\begin{document}
\predisplaypenalty=10000
\postdisplaypenalty=10000

\begin{center}
{\LARGE Hadamard magnetism\\
II: Finite phase masks and Walsh correlations\par}
\bigskip
{\large T. Banica and S. Pineda Montoya\par}
\end{center}

\setlength{\skip\footins}{18pt plus 2pt minus 1pt}
\insert\footins{\hsize=\textwidth\footnotesize
\kern 3pt
\noindent\textit{2020 Mathematics Subject Classification.} Primary 42C15. Secondary 94A12, 15B34, 81P50, 82B20.\par
\par}

\begin{abstract}
We consider a magnet observed through a complex Hadamard matrix. Before measuring the intensities we can change the phase at each site. Can we arrange for every detector to give the correlation on a prescribed set of bonds? For a perfect matching of identical pairs, unit response is equivalent to a sign symmetry of the columns, or to a real fixed line of the quotient transfer. We compute the full region of average response and transfer overlap in the limit over all orders. We characterize Walsh matrices by the pairings they measure and give sharp bounds for isolating a correlation under block deformations. With $b$ direct Walsh readings the best order of the worst inverse norm grows from $b^{1/2}$ for one loss to $b^{3/2}$ for $2$ losses on the full model. A switch on $16$ sites allows $6$ fixed sign masks to recover $4$ correlations from any $4$ settings, with one arbitrary known detector per setting, at generic phases. The same masks fail throughout the original family. For arbitrary Hadamard tables we give finite phase schedules. With $Q\ge3$ equally spaced phases the sharp universal fraction of scalar losses is $(1-1/Q)(1-2/Q)$.
\end{abstract}

\begingroup
\color{linkred}\hypersetup{linkcolor=linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\linespread{1.01}\selectfont
\setlength{\parskip}{0.85pt plus 2.5pt}
\setlength{\abovedisplayskip}{8.5pt plus 7pt minus 4pt}
\setlength{\belowdisplayskip}{8.5pt plus 7pt minus 4pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Suppose that only one detector will work. We have to set the phases before we know which detector it will be. Can we still measure the correlation of $2$ spins from the one reading that comes through?

Take a magnet made of $2$ identical, independent pairs of Ising spins $S_i=\pm1$, with no applied field. On cooling, the spins in a pair tend to align for a ferromagnetic bond and to oppose each other for an antiferromagnetic bond. In the first case the sum of the spins fluctuates more than their difference. In the second case the roles are reversed. Both fluctuations tell us the strength of the correlation.

More precisely, let $\theta$ be the correlation within either pair, the bonds being $12$ and $34$. The mean square of $(S_1+S_2+S_3+S_4)/2$ is $1+\theta$. Reversing the signs on sites $2,4$ gives $1-\theta$. In fact there are $4$ orthogonal sign patterns giving one or the other answer. The surviving detector need only tell us which sign to use.

This is a variation on the crossed wires of \cite{Rotators,Designs,Ising}. There a matrix couples $2$ layers of spins. If the spin vector on one layer is $S$, the normalized matrix applied to $S$ gives the fields on the other layer. We can freeze the first layer for the duration of a measurement, change its phases and record the squared field at one crossing wire. Averaging over spin configurations gives an intensity. The masks act on the measured signal, so we use the same spin distribution at every setting.

In \cite{HM1}, $3$ inequivalent arrays of order $20$ had the same specific heat. Even every pair of spins within one layer was uncorrelated in zero field, and it took products of $4$ spins to distinguish the arrays on that layer. Here we ask a different experimental question. Given a magnet which does have pair correlations, how do we arrange the wires to measure them? The Hadamard matrix now belongs to the measuring apparatus.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!32,line width=2.2pt] (0,1) to (0.76,1);
\draw[black!32,line width=2.2pt] (1.52,1) to (2.28,1);
\draw[glowblue,->,>=stealth,line width=1.5pt] (0,0.54) to (0,1.46);
\filldraw[glowblue] (0,1) circle (0.065);
\draw[glowblue,->,>=stealth,line width=1.5pt] (0.76,0.54) to (0.76,1.46);
\filldraw[glowblue] (0.76,1) circle (0.065);
\draw[glowblue,->,>=stealth,line width=1.5pt] (1.52,0.54) to (1.52,1.46);
\filldraw[glowblue] (1.52,1) circle (0.065);
\draw[glowblue,->,>=stealth,line width=1.5pt] (2.28,0.54) to (2.28,1.46);
\filldraw[glowblue] (2.28,1) circle (0.065);
\node[] at (1.14,0.11) {$1+\theta$};
\draw[black!32,line width=2.2pt] (3.65,1) to (4.41,1);
\draw[black!32,line width=2.2pt] (5.17,1) to (5.93,1);
\draw[glowblue,->,>=stealth,line width=1.5pt] (3.65,0.54) to (3.65,1.46);
\filldraw[glowblue] (3.65,1) circle (0.065);
\draw[glowblue,->,>=stealth,line width=1.5pt] (4.41,0.54) to (4.41,1.46);
\filldraw[glowblue] (4.41,1) circle (0.065);
\draw[glowgold,->,>=stealth,line width=1.5pt] (5.17,1.46) to (5.17,0.54);
\filldraw[glowgold] (5.17,1) circle (0.065);
\draw[glowgold,->,>=stealth,line width=1.5pt] (5.93,1.46) to (5.93,0.54);
\filldraw[glowgold] (5.93,1) circle (0.065);
\node[] at (4.79,0.11) {$1+\theta$};
\draw[black!32,line width=2.2pt] (7.3,1) to (8.06,1);
\draw[black!32,line width=2.2pt] (8.82,1) to (9.58,1);
\draw[glowblue,->,>=stealth,line width=1.5pt] (7.3,0.54) to (7.3,1.46);
\filldraw[glowblue] (7.3,1) circle (0.065);
\draw[glowgold,->,>=stealth,line width=1.5pt] (8.06,1.46) to (8.06,0.54);
\filldraw[glowgold] (8.06,1) circle (0.065);
\draw[glowblue,->,>=stealth,line width=1.5pt] (8.82,0.54) to (8.82,1.46);
\filldraw[glowblue] (8.82,1) circle (0.065);
\draw[glowgold,->,>=stealth,line width=1.5pt] (9.58,1.46) to (9.58,0.54);
\filldraw[glowgold] (9.58,1) circle (0.065);
\node[] at (8.44,0.11) {$1-\theta$};
\draw[black!32,line width=2.2pt] (10.95,1) to (11.71,1);
\draw[black!32,line width=2.2pt] (12.47,1) to (13.23,1);
\draw[glowblue,->,>=stealth,line width=1.5pt] (10.95,0.54) to (10.95,1.46);
\filldraw[glowblue] (10.95,1) circle (0.065);
\draw[glowgold,->,>=stealth,line width=1.5pt] (11.71,1.46) to (11.71,0.54);
\filldraw[glowgold] (11.71,1) circle (0.065);
\draw[glowgold,->,>=stealth,line width=1.5pt] (12.47,1.46) to (12.47,0.54);
\filldraw[glowgold] (12.47,1) circle (0.065);
\draw[glowblue,->,>=stealth,line width=1.5pt] (13.23,0.54) to (13.23,1.46);
\filldraw[glowblue] (13.23,1) circle (0.065);
\node[] at (12.09,0.11) {$1-\theta$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 1.}} $4$ detector patterns on identical spin pairs. The arrows give the signs in the measured sum. The numbers are mean squares with the sum divided by $2$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Let $H$ have entries of modulus one and satisfy $HH^*=NI$. A phase mask $z$ on the $N$ sites gives a unitary matrix $U_z$ and, for a spin moment $C$ of known trace, the readings
$$U_z=N^{-1/2}H\operatorname{diag}(z),\qquad y_s(z)=(U_z C U_z^*)_{ss}-\frac{Tr\,C}{N}$$
with $s$ the detector label. We choose the mask before learning which detector survives. We call a perfect matching readable when some mask gives the common correlation on its pairs up to a known sign at every detector, with all other off-diagonal entries zero.

Unit response by itself need not separate different kinds of bonds. In the example of $4$ spins, suppose the pairs $13,24$ have correlation $\phi$ and $14,23$ have correlation $\psi$. At the all-positive detector the reading becomes $\theta+\phi+\psi$. Putting the second pair of spins $3,4$ a quarter turn out of phase with $1,2$ removes the cross terms and restores $\theta$. Every real sign pattern constant up to the same relative sign on both pairs gives $\pm\theta$ under this mask.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!32] (0,1.52) circle (0.49);
\draw[black!19] (-0.4704,1.52) to (0.4704,1.52);
\draw[black!19] (0,1.0496) to (0,1.9904);
\draw[glowblue,line width=1.02pt,->,>=stealth] (0,1.52) to (0.4704,1.52);
\filldraw[fill=white,draw=black!32] (1.35,1.52) circle (0.49);
\draw[black!19] (0.8796,1.52) to (1.8204,1.52);
\draw[black!19] (1.35,1.0496) to (1.35,1.9904);
\draw[glowblue,line width=1.02pt,->,>=stealth] (1.35,1.52) to (1.8204,1.52);
\filldraw[fill=white,draw=black!32] (2.7,1.52) circle (0.49);
\draw[black!19] (2.2296,1.52) to (3.1704,1.52);
\draw[black!19] (2.7,1.0496) to (2.7,1.9904);
\draw[glowgold,line width=1.02pt,->,>=stealth] (2.7,1.52) to (3.1704,1.52);
\filldraw[fill=white,draw=black!32] (4.05,1.52) circle (0.49);
\draw[black!19] (3.5796,1.52) to (4.5204,1.52);
\draw[black!19] (4.05,1.0496) to (4.05,1.9904);
\draw[glowgold,line width=1.02pt,->,>=stealth] (4.05,1.52) to (4.5204,1.52);
\node[] at (2.03,0.47) {$\theta+\phi+\psi$};
\filldraw[fill=white,draw=black!32] (7.42,1.52) circle (0.49);
\draw[black!19] (6.9496,1.52) to (7.8904,1.52);
\draw[black!19] (7.42,1.0496) to (7.42,1.9904);
\draw[glowblue,line width=1.02pt,->,>=stealth] (7.42,1.52) to (7.8904,1.52);
\filldraw[fill=white,draw=black!32] (8.77,1.52) circle (0.49);
\draw[black!19] (8.2996,1.52) to (9.2404,1.52);
\draw[black!19] (8.77,1.0496) to (8.77,1.9904);
\draw[glowblue,line width=1.02pt,->,>=stealth] (8.77,1.52) to (9.2404,1.52);
\filldraw[fill=white,draw=black!32] (10.12,1.52) circle (0.49);
\draw[black!19] (9.6496,1.52) to (10.5904,1.52);
\draw[black!19] (10.12,1.0496) to (10.12,1.9904);
\draw[glowgold,line width=1.02pt,->,>=stealth] (10.12,1.52) to (10.12,1.9904);
\filldraw[fill=white,draw=black!32] (11.47,1.52) circle (0.49);
\draw[black!19] (10.9996,1.52) to (11.9404,1.52);
\draw[black!19] (11.47,1.0496) to (11.47,1.9904);
\draw[glowgold,line width=1.02pt,->,>=stealth] (11.47,1.52) to (11.47,1.9904);
\node[] at (9.45,0.47) {$\theta$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 2.}} Relative phases on sites $1,2,3,4$ for the all-positive detector. Rotating the last $2$ contributions suppresses both unwanted correlations.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The link with the spin sums of Jones in \cite{spin,HM1} can be seen by fixing one reference site $x$. Compare its coupling to detector $s$ with that of a second site $y$. The relative phases give $N$ unit vectors as $y$ varies,
$$q_{yx}(s)=H_{sy}\overline{H_{sx}}/\sqrt N,\qquad Q_{yx}=q_{yx}q_{yx}^*$$
forming an orthonormal basis by column orthogonality. Reading the intensities of a detector moment $A$ in this basis, reconstructing its diagonal and averaging over reference sites gives the quotient transfer
$$\mathcal T_H(A)=\frac1N\sum_{x,y}Tr(AQ_{yx})Q_{yx}$$
The phases common to a whole column disappear from its projection. Divide each column by its first entry and let $\Lambda$ be the group of vectors which permute these columns by pointwise multiplication. Write $\Gamma$ for its sign subgroup.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremA}[The group of readable matchings]
The readable matchings are exactly the permutations given by $\Gamma-\{1\}$. The rank-one fixed projections of the quotient transfer are $pp^*/N$ with $p\in\Lambda$. The real ones correspond to $\Gamma$. For every subgroup $D\subset\Lambda$ the matrix has, after reordering, the form
$$H_{\chi i,ty}=\chi(t)H_\chi(i,y),\qquad t\in D,\quad\chi\in\widehat D$$
with arbitrary Hadamard blocks of size $N/|D|$. There are at most $N-1$ readable matchings, with equality precisely for Walsh matrices up to equivalence.
\end{theoremA}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The common eigenvectors of the quotient construction occur in the Nomura algebra \cite{JMN}. For real matrices $\Gamma$ has an interpretation in terms of the kernel of a Hadamard code \cite{PRV,PRV2}. The block description gives a short explanation of the gap between Walsh matrices and other real examples, which have at most $N/4-1$ readable matchings. There is also a quantitative question. Prescribe a sign $p_s$ at each detector with $\sum_s p_s=0$. Let $a$ be the maximum, over matchings and masks, of the average response to a unit correlation multiplied at detector $s$ by $p_s$. For $E=pp^*/N$ let $t=Tr(E\mathcal T_H(E))$ measure the overlap with its image under the quotient transfer.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremB}[The range of the response]
As the order, the Hadamard matrix and the balanced sign vector vary, the closure of the possible pairs $(a,t)$ is
$$0\le a\le1,\qquad a^4\le t\le a$$
even if we use only real Hadamard matrices of order a power of $2$. At finite order equality on either boundary requires $a=t=1$.
\end{theoremB}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The inequality $t\le a$ uses a perfect matching with prescribed edge probabilities. In fact, for every self-adjoint unitary with zero diagonal, the squared moduli of its entries are the edge probabilities of a random perfect matching. The odd set conditions of Edmonds \cite{Edmonds} follow from the eigenvalues of odd principal compressions.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (7.15,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,1.385) to (7.15,1.385);
\node[anchor=east] at (-0.025,1.385) {$0.5$};
\draw[black!17] (0,2.77) to (7.15,2.77);
\node[anchor=east] at (-0.025,2.77) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (1.7875,0) to (1.7875,-0.065);
\node[anchor=north] at (1.7875,-0.07) {$0.25$};
\draw[black!55] (3.575,0) to (3.575,-0.065);
\node[anchor=north] at (3.575,-0.07) {$0.5$};
\draw[black!55] (5.3625,0) to (5.3625,-0.065);
\node[anchor=north] at (5.3625,-0.07) {$0.75$};
\draw[black!55] (7.15,0) to (7.15,-0.065);
\node[anchor=north] at (7.15,-0.07) {$1$};
\draw[black!55] (0,0) to (7.15,0);
\draw[black!55] (0,0) to (0,2.77);
\node[anchor=west] at (7.17,0) {$a$};
\fill[glowblue!13] (0,0) to (0.0715,0) to (0.143,0) to (0.2145,0) to (0.286,0) to (0.3575,0) to (0.429,0) to (0.5005,0.0001) to (0.572,0.0001) to (0.6435,0.0002) to (0.715,0.0003) to (0.7865,0.0004) to (0.858,0.0006) to (0.9295,0.0008) to (1.001,0.0011) to (1.0725,0.0014) to (1.144,0.0018) to (1.2155,0.0023) to (1.287,0.0029) to (1.3585,0.0036) to (1.43,0.0044) to (1.5015,0.0054) to (1.573,0.0065) to (1.6445,0.0078) to (1.716,0.0092) to (1.7875,0.0108) to (1.859,0.0127) to (1.9305,0.0147) to (2.002,0.017) to (2.0735,0.0196) to (2.145,0.0224) to (2.2165,0.0256) to (2.288,0.029) to (2.3595,0.0329) to (2.431,0.037) to (2.5025,0.0416) to (2.574,0.0465) to (2.6455,0.0519) to (2.717,0.0578) to (2.7885,0.0641) to (2.86,0.0709) to (2.9315,0.0783) to (3.003,0.0862) to (3.0745,0.0947) to (3.146,0.1038) to (3.2175,0.1136) to (3.289,0.124) to (3.3605,0.1352) to (3.432,0.147) to (3.5035,0.1597) to (3.575,0.1731) to (3.6465,0.1874) to (3.718,0.2025) to (3.7895,0.2186) to (3.861,0.2355) to (3.9325,0.2535) to (4.004,0.2724) to (4.0755,0.2924) to (4.147,0.3135) to (4.2185,0.3357) to (4.29,0.359) to (4.3615,0.3835) to (4.433,0.4093) to (4.5045,0.4364) to (4.576,0.4647) to (4.6475,0.4945) to (4.719,0.5256) to (4.7905,0.5582) to (4.862,0.5923) to (4.9335,0.6279) to (5.005,0.6651) to (5.0765,0.7039) to (5.148,0.7444) to (5.2195,0.7866) to (5.291,0.8306) to (5.3625,0.8764) to (5.434,0.9241) to (5.5055,0.9737) to (5.577,1.0253) to (5.6485,1.0789) to (5.72,1.1346) to (5.7915,1.1924) to (5.863,1.2524) to (5.9345,1.3146) to (6.006,1.3791) to (6.0775,1.446) to (6.149,1.5152) to (6.2205,1.5869) to (6.292,1.6612) to (6.3635,1.738) to (6.435,1.8174) to (6.5065,1.8995) to (6.578,1.9844) to (6.6495,2.0721) to (6.721,2.1627) to (6.7925,2.2562) to (6.864,2.3527) to (6.9355,2.4523) to (7.007,2.555) to (7.0785,2.6609) to (7.15,2.77) to (0,0);
\draw[glowblue,thick] plot coordinates {(0,0) (0.0715,0) (0.143,0) (0.2145,0) (0.286,0) (0.3575,0) (0.429,0) (0.5005,0.0001) (0.572,0.0001) (0.6435,0.0002) (0.715,0.0003) (0.7865,0.0004) (0.858,0.0006) (0.9295,0.0008) (1.001,0.0011) (1.0725,0.0014) (1.144,0.0018) (1.2155,0.0023) (1.287,0.0029) (1.3585,0.0036) (1.43,0.0044) (1.5015,0.0054) (1.573,0.0065) (1.6445,0.0078) (1.716,0.0092) (1.7875,0.0108) (1.859,0.0127) (1.9305,0.0147) (2.002,0.017) (2.0735,0.0196) (2.145,0.0224) (2.2165,0.0256) (2.288,0.029) (2.3595,0.0329) (2.431,0.037) (2.5025,0.0416) (2.574,0.0465) (2.6455,0.0519) (2.717,0.0578) (2.7885,0.0641) (2.86,0.0709) (2.9315,0.0783) (3.003,0.0862) (3.0745,0.0947) (3.146,0.1038) (3.2175,0.1136) (3.289,0.124) (3.3605,0.1352) (3.432,0.147) (3.5035,0.1597) (3.575,0.1731) (3.6465,0.1874) (3.718,0.2025) (3.7895,0.2186) (3.861,0.2355) (3.9325,0.2535) (4.004,0.2724) (4.0755,0.2924) (4.147,0.3135) (4.2185,0.3357) (4.29,0.359) (4.3615,0.3835) (4.433,0.4093) (4.5045,0.4364) (4.576,0.4647) (4.6475,0.4945) (4.719,0.5256) (4.7905,0.5582) (4.862,0.5923) (4.9335,0.6279) (5.005,0.6651) (5.0765,0.7039) (5.148,0.7444) (5.2195,0.7866) (5.291,0.8306) (5.3625,0.8764) (5.434,0.9241) (5.5055,0.9737) (5.577,1.0253) (5.6485,1.0789) (5.72,1.1346) (5.7915,1.1924) (5.863,1.2524) (5.9345,1.3146) (6.006,1.3791) (6.0775,1.446) (6.149,1.5152) (6.2205,1.5869) (6.292,1.6612) (6.3635,1.738) (6.435,1.8174) (6.5065,1.8995) (6.578,1.9844) (6.6495,2.0721) (6.721,2.1627) (6.7925,2.2562) (6.864,2.3527) (6.9355,2.4523) (7.007,2.555) (7.0785,2.6609) (7.15,2.77)};
\draw[glowgold,thick] (0,0) to (7.15,2.77);
\filldraw[glowblue] (7.15,2.77) circle (0.062);
\node[] at (-0.42,3) {$t$};
\draw[glowgold,thick] (8.35,1.96) to (9.2,1.96);
\node[anchor=west] at (9.48,1.96) {$t=a$};
\draw[glowblue,thick] (8.35,1.15) to (9.2,1.15);
\node[anchor=west] at (9.48,1.15) {$t=a^4$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 3.}} Signed response $a$ and overlap $t$. The shading gives the closure. Only the point $(1,1)$ on the boundary is attained by a finite table.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

On a regular array one usually knows which sites should be paired. Label the $N=2^r$ sites by the binary group $G=\mathbb F_2^r$, with addition bit by bit modulo $2$. Assume that the correlation $C_{xy}=c(x+y)$ depends only on the displacement. A nonzero displacement, or lag, $d$ pairs $x$ with $x+d$. For the Walsh matrix the row at $s$ has entries $(-1)^{s\cdot x}$, so its values on each such pair are equal or opposite, with sign $(-1)^{s\cdot d}$ independent of the pair. Does observing this response force Walsh couplings in the apparatus?

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,thick] (0,2.33) to (0.7637,2.0137);
\draw[glowblue,thick] (1.08,1.25) to (0.7637,0.4863);
\draw[glowblue,thick] (0,0.17) to (-0.7637,0.4863);
\draw[glowblue,thick] (-1.08,1.25) to (-0.7637,2.0137);
\filldraw[fill=white,draw=glowblue,line width=.9pt] (0,2.33) circle (0.092);
\node[] at (0,2.61) {$0$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (0.7637,2.0137) circle (0.092);
\node[] at (0.9617,2.2117) {$1$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (1.08,1.25) circle (0.092);
\node[] at (1.36,1.25) {$2$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (0.7637,0.4863) circle (0.092);
\node[] at (0.9617,0.2883) {$3$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (0,0.17) circle (0.092);
\node[] at (0,-0.11) {$4$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (-0.7637,0.4863) circle (0.092);
\node[] at (-0.9617,0.2883) {$5$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (-1.08,1.25) circle (0.092);
\node[] at (-1.36,1.25) {$6$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (-0.7637,2.0137) circle (0.092);
\node[] at (-0.9617,2.2117) {$7$};
\node[] at (0,3.06) {$d=1$};
\draw[glowgold,thick] (3.64,2.33) to (4.72,1.25);
\draw[glowgold,thick] (4.4037,2.0137) to (4.4037,0.4863);
\draw[glowgold,thick] (3.64,0.17) to (2.56,1.25);
\draw[glowgold,thick] (2.8763,0.4863) to (2.8763,2.0137);
\filldraw[fill=white,draw=glowblue,line width=.9pt] (3.64,2.33) circle (0.092);
\node[] at (3.64,2.61) {$0$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (4.4037,2.0137) circle (0.092);
\node[] at (4.6017,2.2117) {$1$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (4.72,1.25) circle (0.092);
\node[] at (5,1.25) {$2$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (4.4037,0.4863) circle (0.092);
\node[] at (4.6017,0.2883) {$3$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (3.64,0.17) circle (0.092);
\node[] at (3.64,-0.11) {$4$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (2.8763,0.4863) circle (0.092);
\node[] at (2.6783,0.2883) {$5$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (2.56,1.25) circle (0.092);
\node[] at (2.28,1.25) {$6$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (2.8763,2.0137) circle (0.092);
\node[] at (2.6783,2.2117) {$7$};
\node[] at (3.64,3.06) {$d=2$};
\draw[sea,thick] (7.28,2.33) to (7.28,0.17);
\draw[sea,thick] (8.0437,2.0137) to (6.5163,0.4863);
\draw[sea,thick] (8.36,1.25) to (6.2,1.25);
\draw[sea,thick] (8.0437,0.4863) to (6.5163,2.0137);
\filldraw[fill=white,draw=glowblue,line width=.9pt] (7.28,2.33) circle (0.092);
\node[] at (7.28,2.61) {$0$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (8.0437,2.0137) circle (0.092);
\node[] at (8.2417,2.2117) {$1$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (8.36,1.25) circle (0.092);
\node[] at (8.64,1.25) {$2$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (8.0437,0.4863) circle (0.092);
\node[] at (8.2417,0.2883) {$3$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (7.28,0.17) circle (0.092);
\node[] at (7.28,-0.11) {$4$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (6.5163,0.4863) circle (0.092);
\node[] at (6.3183,0.2883) {$5$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (6.2,1.25) circle (0.092);
\node[] at (5.92,1.25) {$6$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (6.5163,2.0137) circle (0.092);
\node[] at (6.3183,2.2117) {$7$};
\node[] at (7.28,3.06) {$d=4$};
\draw[violetink,thick] (10.92,2.33) to (10.1563,2.0137);
\draw[violetink,thick] (11.6837,2.0137) to (9.84,1.25);
\draw[violetink,thick] (12,1.25) to (10.1563,0.4863);
\draw[violetink,thick] (11.6837,0.4863) to (10.92,0.17);
\filldraw[fill=white,draw=glowblue,line width=.9pt] (10.92,2.33) circle (0.092);
\node[] at (10.92,2.61) {$0$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (11.6837,2.0137) circle (0.092);
\node[] at (11.8817,2.2117) {$1$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (12,1.25) circle (0.092);
\node[] at (12.28,1.25) {$2$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (11.6837,0.4863) circle (0.092);
\node[] at (11.8817,0.2883) {$3$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (10.92,0.17) circle (0.092);
\node[] at (10.92,-0.11) {$4$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (10.1563,0.4863) circle (0.092);
\node[] at (9.9583,0.2883) {$5$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (9.84,1.25) circle (0.092);
\node[] at (9.56,1.25) {$6$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (10.1563,2.0137) circle (0.092);
\node[] at (9.9583,2.2117) {$7$};
\node[] at (10.92,3.06) {$d=7$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 4.}} $4$ possible sets of equivalent bonds. The sites are numbered from $0$ to $7$ in binary order, so the partner of site $1$ at displacement $7$ is site $6$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremC}[Walsh rigidity]
Unit response at every detector on a generating set of translations, allowing a different mask for each translation, forces the rows after dephasing to be Walsh characters up to order and phases. If all translations give absolute responses at least $1-\varepsilon$ with $4\varepsilon<1-1/\sqrt2$, the rows can be matched with distinct characters up to phases within root mean square distance $\sqrt{8\varepsilon}$.
\end{theoremC}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

An individual lag is isolated if it is read with unit response and every other unknown lag has coefficient zero. On the Walsh table this is possible on every line, with masks determined by bent functions on the quotient. To see the effect of deformation, take a subspace $D$ of readable translations of dimension $d$ and fix a splitting $G=D\oplus W$. In the block form of Theorem A the inner matrices can vary independently.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremD}[Isolation under deformations]
For a subspace $V\subset D$ of dimension $v\ge1$ one can reproduce each masked Walsh measurement on $V$ with a single mask while suppressing all lags outside $V$, uniformly over the blocks, if and only if
$$v\le 2d-r$$
with the same mask for all choices of blocks. At equality the masks giving unit response on every nonzero lag of $V$ and zero outside it are described by a bijection from $W$ onto the dual of $D/V$, one character of $V$ and arbitrary phases on $W$.

If convex averages at one common detector are allowed, the minimum number of masks for this transfer is $M=\max(1,2^{r+v-2d})$. In particular one can isolate $V$ at unit gain by averaging $M$ readings even beyond the single mask threshold.
\end{theoremD}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{$v$ at $r=6$} & \textcolor{glowblue}{$1$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$}\\
\hline
$d=4$ & $1$ & $1$ & $2$ & $4$\\
\hline
$d=5$ & $1$ & $1$ & $1$ & $1$\\
\hline
$d=6$ & $1$ & $1$ & $1$ & $1$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 1.}} Minimum number of masks at one common detector on $64$ sites. The desired signal contains $2^v-1$ lags.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

We can choose one list which minimizes the mean squared response outside $V$ for every nonempty subset of surviving masks. For a Walsh block with independent uniform column phases this minimum, normalized by $|V|$, is $(1/k-2^{2d-r-v})_+$ for $k$ surviving masks with unit response on $V$. At the minimum size, when $M>1$, the list itself is built from Hadamard matrices of order $M$. Changing detectors between readings can destroy this cancellation.

Below the threshold for isolating a single line, even knowing the blocks need not help. We give matrices with fourth-root entries where no mask works, and others with the same readable translations where every one of these lags can be isolated. The distinction between a matching and its isolation is also visible in the commuting families of \cite{HB}. For $i,a,j,d$ in a binary space of size $m$ and symmetric phases $q_{ij}$ consider
$$H(q)_{ia,jd}=(-1)^{(a+d)\cdot(i+j)}q_{ij}$$
and take $2$ distinct coordinate vectors $s,t$. The switch replaces the phases in blocks $(0,s),(0,t)$ by the same phase, $q_{0s}$ when $a\cdot(s+t)=0$ and $q_{0t}$ otherwise. Make the transposed changes in blocks $(s,0),(t,0)$. Denote the resulting matrix by $H'(q)$. A cyclic level $Q$ restricts each mask entry to a $Q$th root of unity.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremE}[The switch]
For the ordinary and switched commuting families on $m^2$ sites, $m$ a power of $2$ at least $4$, the generic orders of $\Lambda$ and $\Gamma$ coincide. They are $m$ in the ordinary family and $m/2$ in the switched family. For almost all choices of phases in either displayed family, no mask of any cyclic level reads even one class of a partition of the nonzero lags directly with unit gain at every detector.
\end{theoremE}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

A cyclic alphabet is specified relative to the displayed matrix, since dephasing it can require additional phases. A direct reading of a class gives its common value up to a known sign independently of all the other classes.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,0) rectangle (2.51,0.48);
\node[white] at (1.26,0.24) {$q_{0s}$};
\fill[glowblue] (0,0.52) rectangle (2.51,1);
\node[white] at (1.26,0.76) {$q_{0s}$};
\fill[glowblue] (0,1.04) rectangle (2.51,1.52);
\node[white] at (1.26,1.28) {$q_{0s}$};
\fill[glowblue] (0,1.56) rectangle (2.51,2.04);
\node[white] at (1.26,1.8) {$q_{0s}$};
\fill[glowgold] (2.59,0) rectangle (5.1,0.48);
\node[white] at (3.85,0.24) {$q_{0t}$};
\fill[glowgold] (2.59,0.52) rectangle (5.1,1);
\node[white] at (3.85,0.76) {$q_{0t}$};
\fill[glowgold] (2.59,1.04) rectangle (5.1,1.52);
\node[white] at (3.85,1.28) {$q_{0t}$};
\fill[glowgold] (2.59,1.56) rectangle (5.1,2.04);
\node[white] at (3.85,1.8) {$q_{0t}$};
\node[] at (2.55,2.45) {Ordinary};
\fill[glowblue] (7,0) rectangle (9.51,0.48);
\node[white] at (8.26,0.24) {$q_{0s}$};
\fill[glowgold] (7,0.52) rectangle (9.51,1);
\node[white] at (8.26,0.76) {$q_{0t}$};
\fill[glowgold] (7,1.04) rectangle (9.51,1.52);
\node[white] at (8.26,1.28) {$q_{0t}$};
\fill[glowblue] (7,1.56) rectangle (9.51,2.04);
\node[white] at (8.26,1.8) {$q_{0s}$};
\fill[glowblue] (9.59,0) rectangle (12.1,0.48);
\node[white] at (10.85,0.24) {$q_{0s}$};
\fill[glowgold] (9.59,0.52) rectangle (12.1,1);
\node[white] at (10.85,0.76) {$q_{0t}$};
\fill[glowgold] (9.59,1.04) rectangle (12.1,1.52);
\node[white] at (10.85,1.28) {$q_{0t}$};
\fill[glowblue] (9.59,1.56) rectangle (12.1,2.04);
\node[white] at (10.85,1.8) {$q_{0s}$};
\node[] at (9.55,2.45) {Switched};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 5.}} The phases on blocks $(0,s),(0,t)$ at $m=4$. The transposed blocks undergo the same change. The number of readable pairings falls from $3$ to $1$ at generic phases.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Return to $N=2^r$ sites and measure with the Walsh table. Suppose we have $b$ direct readings and allow $k$ further settings to compensate for losses. Denote by $K$ the largest Euclidean inverse norm for any $b$ retained settings and one arbitrary known detector in each, with value infinity in case of singularity.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremF}[The price of losses]
Partition the nonzero lags into $b$ classes, each carrying an independent correlation. There are $b$ direct fourth-root masks. For any fixed $k$ one can add $k$ masks with both $K$ and the common cyclic level bounded by polynomials in $N$. For $b\ge3$ and $k\ge2$ every choice of extra masks satisfies
$$K\ge\frac{\sqrt b}{2\sin(\pi/(2b))}\ge \frac{b^{3/2}}{\pi}$$
and for $b=N-1$ the optimal order is $b^{1/2}$ for one loss and $b^{3/2}$ for $2$ losses. The latter order is attained with cyclic level $128N$. For $b=N-1$ and $k\ge2$ arbitrary detector labels force
$$\liminf_{N\to\infty}K/b^{3/2}\ge 2/\pi$$
while for $3$ losses on this full model we obtain $K=O(b^{5/2})$ with cyclic level $32768N^2$.
\end{theoremF}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{Losses} & \textcolor{glowblue}{Control of $K$} & \textcolor{glowblue}{Dependence on $b$}\\
\hline
$1$ & Optimal order & $\sqrt b$\\
\hline
$2$ & Optimal order & $b^{3/2}$\\
\hline
$3$ & Quadratic construction & $O(b^{5/2})$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 2.}} Error amplification for the full Walsh experiment. The direct readings are retained in the design. The number of losses specifies the extra settings.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The first lower bound is asymptotically sharp for unrestricted real extra readings with $k=2$. Their column directions cover a projective circle. The detector signs can bring any given pair into one quadrant. The factor $2/\pi$ is sharp if we keep the Walsh signs but allow arbitrary entries in $[-1,1]$ before applying these signs. On the full Walsh model the constant mask and a product mask with autocorrelation $e^{-d/N}$ at lag $d$ attain the order for $2$ losses. For $3$ losses a short arc of a parabola keeps the interpolation stable under all reflections of its points in the coordinate axes. The exponent $5/2$ is optimal within this quadratic construction. For general $k$ we use independent random phases. If only invertibility is required, the explicit geometric masks $z_j(x)=\omega^{jx}$ suffice for $1\le j\le k$ with $\omega$ a primitive root of order a power of $2$ greater than $2(N-1)k(k+1)$.

How much of the cost for $3$ losses comes from the masks? For $3$ freely chosen real rows the corresponding geometric problem is to place points in a square so that no narrow strip contains $3$ of them. The estimate in the preprint contributed by Speciel \cite{Spe} implies that even these rows cost more than any constant times $b^{3/2}$ for large $b$. The construction of Bhowmick and Gottwald \cite{BG} gives the upper bound $O(b^{491/206})$ for real rows. Whether one can improve on $5/2$ for masks remains open.

For $m=4$, label the sites by $4j'+d'$, where $j',d'=0,1,2,3$ enumerate $j,d$ in the respective orders $(0,3,1,2)$ and $(0,1,3,2)$. Consider the $4$ classes
$$\{1,3\},\quad \{2\},\quad \{4,5,6,7\},\quad \{8,\ldots,15\}$$
on the $16$ sites. With Walsh measurements and $4$ direct unit readings the least cyclic levels for one and $2$ extra masks are $4$ and $8$, respectively. At level $4$ for one loss the least possible $K$ is $3+\sqrt5$. For $2$ losses we have a level $8$ design with $26.303<K<26.304$.

Now use $H'(q)$ itself for the measurement and allow all $4$ readings to enter the inversion. Consider the sign masks and the circle of matrix phases given by
$$\begin{aligned}
\mathcal S&=(\texttt{3305},\texttt{2105},\texttt{2115},\texttt{2501},\texttt{0101},\texttt{1153})\\
\mathbf q&=(z,-1,1,1,1,z,z,-z,-z,z),\qquad |z|=1
\end{aligned}$$
where the hexadecimal words use bit $1$ for a minus sign, starting with the most significant bit at site $0$. The phases are the upper triangle in lexicographic order.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,2.45) rectangle (0.7141,2.9229);
\fill[glowblue] (0.74,2.45) rectangle (1.4541,2.9229);
\fill[glowgold] (1.48,2.45) rectangle (2.1941,2.9229);
\fill[glowgold] (2.22,2.45) rectangle (2.9341,2.9229);
\fill[glowblue] (2.96,2.45) rectangle (3.6741,2.9229);
\fill[glowblue] (3.7,2.45) rectangle (4.4141,2.9229);
\fill[glowgold] (4.44,2.45) rectangle (5.1541,2.9229);
\fill[glowgold] (5.18,2.45) rectangle (5.8941,2.9229);
\fill[glowblue] (5.92,2.45) rectangle (6.6341,2.9229);
\fill[glowblue] (6.66,2.45) rectangle (7.3741,2.9229);
\fill[glowblue] (7.4,2.45) rectangle (8.1141,2.9229);
\fill[glowblue] (8.14,2.45) rectangle (8.8541,2.9229);
\fill[glowblue] (8.88,2.45) rectangle (9.5941,2.9229);
\fill[glowgold] (9.62,2.45) rectangle (10.3341,2.9229);
\fill[glowblue] (10.36,2.45) rectangle (11.0741,2.9229);
\fill[glowgold] (11.1,2.45) rectangle (11.8141,2.9229);
\fill[glowblue] (0,1.96) rectangle (0.7141,2.4329);
\fill[glowblue] (0.74,1.96) rectangle (1.4541,2.4329);
\fill[glowgold] (1.48,1.96) rectangle (2.1941,2.4329);
\fill[glowblue] (2.22,1.96) rectangle (2.9341,2.4329);
\fill[glowblue] (2.96,1.96) rectangle (3.6741,2.4329);
\fill[glowblue] (3.7,1.96) rectangle (4.4141,2.4329);
\fill[glowblue] (4.44,1.96) rectangle (5.1541,2.4329);
\fill[glowgold] (5.18,1.96) rectangle (5.8941,2.4329);
\fill[glowblue] (5.92,1.96) rectangle (6.6341,2.4329);
\fill[glowblue] (6.66,1.96) rectangle (7.3741,2.4329);
\fill[glowblue] (7.4,1.96) rectangle (8.1141,2.4329);
\fill[glowblue] (8.14,1.96) rectangle (8.8541,2.4329);
\fill[glowblue] (8.88,1.96) rectangle (9.5941,2.4329);
\fill[glowgold] (9.62,1.96) rectangle (10.3341,2.4329);
\fill[glowblue] (10.36,1.96) rectangle (11.0741,2.4329);
\fill[glowgold] (11.1,1.96) rectangle (11.8141,2.4329);
\fill[glowblue] (0,1.47) rectangle (0.7141,1.9428);
\fill[glowblue] (0.74,1.47) rectangle (1.4541,1.9428);
\fill[glowgold] (1.48,1.47) rectangle (2.1941,1.9428);
\fill[glowblue] (2.22,1.47) rectangle (2.9341,1.9428);
\fill[glowblue] (2.96,1.47) rectangle (3.6741,1.9428);
\fill[glowblue] (3.7,1.47) rectangle (4.4141,1.9428);
\fill[glowblue] (4.44,1.47) rectangle (5.1541,1.9428);
\fill[glowgold] (5.18,1.47) rectangle (5.8941,1.9428);
\fill[glowblue] (5.92,1.47) rectangle (6.6341,1.9428);
\fill[glowblue] (6.66,1.47) rectangle (7.3741,1.9428);
\fill[glowblue] (7.4,1.47) rectangle (8.1141,1.9428);
\fill[glowgold] (8.14,1.47) rectangle (8.8541,1.9428);
\fill[glowblue] (8.88,1.47) rectangle (9.5941,1.9428);
\fill[glowgold] (9.62,1.47) rectangle (10.3341,1.9428);
\fill[glowblue] (10.36,1.47) rectangle (11.0741,1.9428);
\fill[glowgold] (11.1,1.47) rectangle (11.8141,1.9428);
\fill[glowblue] (0,0.98) rectangle (0.7141,1.4528);
\fill[glowblue] (0.74,0.98) rectangle (1.4541,1.4528);
\fill[glowgold] (1.48,0.98) rectangle (2.1941,1.4528);
\fill[glowblue] (2.22,0.98) rectangle (2.9341,1.4528);
\fill[glowblue] (2.96,0.98) rectangle (3.6741,1.4528);
\fill[glowgold] (3.7,0.98) rectangle (4.4141,1.4528);
\fill[glowblue] (4.44,0.98) rectangle (5.1541,1.4528);
\fill[glowgold] (5.18,0.98) rectangle (5.8941,1.4528);
\fill[glowblue] (5.92,0.98) rectangle (6.6341,1.4528);
\fill[glowblue] (6.66,0.98) rectangle (7.3741,1.4528);
\fill[glowblue] (7.4,0.98) rectangle (8.1141,1.4528);
\fill[glowblue] (8.14,0.98) rectangle (8.8541,1.4528);
\fill[glowblue] (8.88,0.98) rectangle (9.5941,1.4528);
\fill[glowblue] (9.62,0.98) rectangle (10.3341,1.4528);
\fill[glowblue] (10.36,0.98) rectangle (11.0741,1.4528);
\fill[glowgold] (11.1,0.98) rectangle (11.8141,1.4528);
\fill[glowblue] (0,0.49) rectangle (0.7141,0.9628);
\fill[glowblue] (0.74,0.49) rectangle (1.4541,0.9628);
\fill[glowblue] (1.48,0.49) rectangle (2.1941,0.9628);
\fill[glowblue] (2.22,0.49) rectangle (2.9341,0.9628);
\fill[glowblue] (2.96,0.49) rectangle (3.6741,0.9628);
\fill[glowblue] (3.7,0.49) rectangle (4.4141,0.9628);
\fill[glowblue] (4.44,0.49) rectangle (5.1541,0.9628);
\fill[glowgold] (5.18,0.49) rectangle (5.8941,0.9628);
\fill[glowblue] (5.92,0.49) rectangle (6.6341,0.9628);
\fill[glowblue] (6.66,0.49) rectangle (7.3741,0.9628);
\fill[glowblue] (7.4,0.49) rectangle (8.1141,0.9628);
\fill[glowblue] (8.14,0.49) rectangle (8.8541,0.9628);
\fill[glowblue] (8.88,0.49) rectangle (9.5941,0.9628);
\fill[glowblue] (9.62,0.49) rectangle (10.3341,0.9628);
\fill[glowblue] (10.36,0.49) rectangle (11.0741,0.9628);
\fill[glowgold] (11.1,0.49) rectangle (11.8141,0.9628);
\fill[glowblue] (0,0) rectangle (0.7141,0.4728);
\fill[glowblue] (0.74,0) rectangle (1.4541,0.4728);
\fill[glowblue] (1.48,0) rectangle (2.1941,0.4728);
\fill[glowgold] (2.22,0) rectangle (2.9341,0.4728);
\fill[glowblue] (2.96,0) rectangle (3.6741,0.4728);
\fill[glowblue] (3.7,0) rectangle (4.4141,0.4728);
\fill[glowblue] (4.44,0) rectangle (5.1541,0.4728);
\fill[glowgold] (5.18,0) rectangle (5.8941,0.4728);
\fill[glowblue] (5.92,0) rectangle (6.6341,0.4728);
\fill[glowgold] (6.66,0) rectangle (7.3741,0.4728);
\fill[glowblue] (7.4,0) rectangle (8.1141,0.4728);
\fill[glowgold] (8.14,0) rectangle (8.8541,0.4728);
\fill[glowblue] (8.88,0) rectangle (9.5941,0.4728);
\fill[glowblue] (9.62,0) rectangle (10.3341,0.4728);
\fill[glowgold] (10.36,0) rectangle (11.0741,0.4728);
\fill[glowgold] (11.1,0) rectangle (11.8141,0.4728);
\node[white] at (0.37,2.695) {$+$};
\node[white] at (1.11,2.695) {$+$};
\node[white] at (1.85,2.695) {$-$};
\node[white] at (2.59,2.695) {$-$};
\node[white] at (3.33,2.695) {$+$};
\node[white] at (4.07,2.695) {$+$};
\node[white] at (4.81,2.695) {$-$};
\node[white] at (5.55,2.695) {$-$};
\node[white] at (6.29,2.695) {$+$};
\node[white] at (7.03,2.695) {$+$};
\node[white] at (7.77,2.695) {$+$};
\node[white] at (8.51,2.695) {$+$};
\node[white] at (9.25,2.695) {$+$};
\node[white] at (9.99,2.695) {$-$};
\node[white] at (10.73,2.695) {$+$};
\node[white] at (11.47,2.695) {$-$};
\node[white] at (0.37,2.205) {$+$};
\node[white] at (1.11,2.205) {$+$};
\node[white] at (1.85,2.205) {$-$};
\node[white] at (2.59,2.205) {$+$};
\node[white] at (3.33,2.205) {$+$};
\node[white] at (4.07,2.205) {$+$};
\node[white] at (4.81,2.205) {$+$};
\node[white] at (5.55,2.205) {$-$};
\node[white] at (6.29,2.205) {$+$};
\node[white] at (7.03,2.205) {$+$};
\node[white] at (7.77,2.205) {$+$};
\node[white] at (8.51,2.205) {$+$};
\node[white] at (9.25,2.205) {$+$};
\node[white] at (9.99,2.205) {$-$};
\node[white] at (10.73,2.205) {$+$};
\node[white] at (11.47,2.205) {$-$};
\node[white] at (0.37,1.715) {$+$};
\node[white] at (1.11,1.715) {$+$};
\node[white] at (1.85,1.715) {$-$};
\node[white] at (2.59,1.715) {$+$};
\node[white] at (3.33,1.715) {$+$};
\node[white] at (4.07,1.715) {$+$};
\node[white] at (4.81,1.715) {$+$};
\node[white] at (5.55,1.715) {$-$};
\node[white] at (6.29,1.715) {$+$};
\node[white] at (7.03,1.715) {$+$};
\node[white] at (7.77,1.715) {$+$};
\node[white] at (8.51,1.715) {$-$};
\node[white] at (9.25,1.715) {$+$};
\node[white] at (9.99,1.715) {$-$};
\node[white] at (10.73,1.715) {$+$};
\node[white] at (11.47,1.715) {$-$};
\node[white] at (0.37,1.225) {$+$};
\node[white] at (1.11,1.225) {$+$};
\node[white] at (1.85,1.225) {$-$};
\node[white] at (2.59,1.225) {$+$};
\node[white] at (3.33,1.225) {$+$};
\node[white] at (4.07,1.225) {$-$};
\node[white] at (4.81,1.225) {$+$};
\node[white] at (5.55,1.225) {$-$};
\node[white] at (6.29,1.225) {$+$};
\node[white] at (7.03,1.225) {$+$};
\node[white] at (7.77,1.225) {$+$};
\node[white] at (8.51,1.225) {$+$};
\node[white] at (9.25,1.225) {$+$};
\node[white] at (9.99,1.225) {$+$};
\node[white] at (10.73,1.225) {$+$};
\node[white] at (11.47,1.225) {$-$};
\node[white] at (0.37,0.735) {$+$};
\node[white] at (1.11,0.735) {$+$};
\node[white] at (1.85,0.735) {$+$};
\node[white] at (2.59,0.735) {$+$};
\node[white] at (3.33,0.735) {$+$};
\node[white] at (4.07,0.735) {$+$};
\node[white] at (4.81,0.735) {$+$};
\node[white] at (5.55,0.735) {$-$};
\node[white] at (6.29,0.735) {$+$};
\node[white] at (7.03,0.735) {$+$};
\node[white] at (7.77,0.735) {$+$};
\node[white] at (8.51,0.735) {$+$};
\node[white] at (9.25,0.735) {$+$};
\node[white] at (9.99,0.735) {$+$};
\node[white] at (10.73,0.735) {$+$};
\node[white] at (11.47,0.735) {$-$};
\node[white] at (0.37,0.245) {$+$};
\node[white] at (1.11,0.245) {$+$};
\node[white] at (1.85,0.245) {$+$};
\node[white] at (2.59,0.245) {$-$};
\node[white] at (3.33,0.245) {$+$};
\node[white] at (4.07,0.245) {$+$};
\node[white] at (4.81,0.245) {$+$};
\node[white] at (5.55,0.245) {$-$};
\node[white] at (6.29,0.245) {$+$};
\node[white] at (7.03,0.245) {$-$};
\node[white] at (7.77,0.245) {$+$};
\node[white] at (8.51,0.245) {$-$};
\node[white] at (9.25,0.245) {$+$};
\node[white] at (9.99,0.245) {$+$};
\node[white] at (10.73,0.245) {$-$};
\node[white] at (11.47,0.245) {$-$};
\node[anchor=east] at (-0.26,2.695) {$3305$};
\node[anchor=east] at (-0.26,2.205) {$2105$};
\node[anchor=east] at (-0.26,1.715) {$2115$};
\node[anchor=east] at (-0.26,1.225) {$2501$};
\node[anchor=east] at (-0.26,0.735) {$0101$};
\node[anchor=east] at (-0.26,0.245) {$1153$};
\node[] at (0.37,3.23) {$0$};
\node[] at (1.11,3.23) {$1$};
\node[] at (1.85,3.23) {$2$};
\node[] at (2.59,3.23) {$3$};
\node[] at (3.33,3.23) {$4$};
\node[] at (4.07,3.23) {$5$};
\node[] at (4.81,3.23) {$6$};
\node[] at (5.55,3.23) {$7$};
\node[] at (6.29,3.23) {$8$};
\node[] at (7.03,3.23) {$9$};
\node[] at (7.77,3.23) {$10$};
\node[] at (8.51,3.23) {$11$};
\node[] at (9.25,3.23) {$12$};
\node[] at (9.99,3.23) {$13$};
\node[] at (10.73,3.23) {$14$};
\node[] at (11.47,3.23) {$15$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 6.}} $6$ masks on $16$ sites. Each row gives the signs to apply before reading one detector. The hexadecimal label records the sites reversed in gold.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremG}[Sign measurements and conditioning]
For $\mathcal S$, recovery from any $4$ settings with arbitrary known detectors fails everywhere in the ordinary family and holds generically in the switched family. On the switched circle the exceptions comprise $283$ rational values of $\operatorname{Re}z$. For roots of unity the excluded orders are exactly $1,2,3,4,6$. On this circle
$$739.749<\min_{|z|=1}K<739.750$$
whereas one explicit choice of the $10$ phases outside the circle gives $721.271<K<721.272$ with the same masks.
\end{theoremG}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

Interchanging sites $1$ and $3$ in the masks gives another list which works generically in the ordinary family. Thus the obstruction concerns the positions of the signs relative to the sites.

For more general signals the questions concern linear independence of selected measurement rows \cite{ACM} and recovery of a covariance depending linearly on unknown parameters \cite{RLL}. Can we choose all mask entries from a finite alphabet before learning which detectors survive?

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremH}[Simultaneous measurements]
Fix $L$ normalized Hadamard matrices of order $n$ over a conjugation-stable number field and let $b\le L$. For any given $b$-dimensional real space of zero-diagonal self-adjoint matrices with basis entries in the field, one finite cyclic schedule recovers the unknown matrix from one intensity at a known detector in each of any $b$ settings. At the same time any $n$ distinct labeled amplitude rows are independent. For real underlying matrices and $n,L\ge2$ the latter condition requires at least $\max(n,L)$ distinct phases modulo signs in the cyclic group of available phases.
\end{theoremH}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

There is a different question if we count individual lost readings. Suppose the alphabet is fixed and we can repeat the experiment as often as needed. For the $3$ cube roots of unity the obstruction comes from the signed area of a triangle. Of the $27$ ordered triples, exactly $6$ have nonzero area.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!28] (0,1) circle (1.015);
\filldraw[glowblue] (1.015,1) circle (0.104);
\filldraw[black!42] (-0.5075,1.879) circle (0.061);
\filldraw[black!42] (-0.5075,0.121) circle (0.061);
\node[] at (0,-0.465) {$3$ choices};
\filldraw[fill=white,draw=black!28] (4.75,1) circle (1.015);
\filldraw[sea] (5.765,1) circle (0.104);
\filldraw[sea] (4.2425,1.879) circle (0.104);
\filldraw[black!42] (4.2425,0.121) circle (0.061);
\node[] at (4.75,-0.465) {$18$ choices};
\draw[sea,thick] plot coordinates {(5.765,1) (5.765,1) (4.2425,1.879) (5.765,1)};
\filldraw[fill=white,draw=black!28] (9.5,1) circle (1.015);
\filldraw[glowgold] (10.515,1) circle (0.104);
\filldraw[glowgold] (8.9925,1.879) circle (0.104);
\filldraw[glowgold] (8.9925,0.121) circle (0.104);
\node[] at (9.5,-0.465) {$6$ choices};
\draw[glowgold,thick] plot coordinates {(10.515,1) (8.9925,1.879) (8.9925,0.121) (10.515,1)};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 7.}} $3$ ordered phases chosen from the cube roots of unity. Only the $6$ triples on the right enclose nonzero area.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremI}[Scalar losses]
Fix $L$ arbitrary normalized Hadamard tables of order $n$ and a real space of zero-diagonal self-adjoint matrices of dimension $b$. For $Q\ge3$ put
$$p_Q=\frac{(Q-1)(Q-2)}{Q^2}$$
For any $0<\varepsilon<p_Q$ and $L\ge C_{Q,\varepsilon} b$, masks with $Q$th roots of unity can be chosen so that after losing any fraction at most $p_Q-\varepsilon$ of the $nL$ readings, the least gain from Frobenius to Euclidean norm is at least $c_{Q,\varepsilon}\sqrt{L/n}$. At fraction $p_Q$ there are examples for which recovery fails for every choice of such masks and every $L$.
\end{theoremI}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The settings are independent in the probabilistic construction. All readings at a setting share the same mask. A single mask may therefore contribute many lost readings, and we allow the choice of losses to depend on the entire list of masks.
What if we want a gain independent of the number of phase levels? At a fixed detector let $X$ be the reading multiplied by $n$, with the input of Frobenius norm one. For a uniform random mask of level $Q\ge3$ we have
$$EX^2=1,\qquad EX^4\le9$$
and the constant $9$ is sharp even for fixed $Q$ as $n$ increases. Thus the signal cannot be concentrated on a few rare masks. With $L>128b\log(1+8n)$ we can keep a gain of at least $\sqrt{L/n}/32$ after losing any fraction up to $1/64$.

The paper is organized as follows. Sections 1-3 describe the measurements, the transfer and the block form. Sections 4-6 treat rigidity, isolation and the switch. Sections 7-8 give bounds for losses and finite Walsh calibrations. Sections 9-10 study sign masks and conditioning for the switched matrix. Section 11 treats number fields and finite alphabets and Section 12 describes the computational checks.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Spin correlations and matchings}\label{match}

Consider $N$ sites and a real spin observable $S_x$ at each site. A second moment $C_{xy}=E(S_xS_y)$ gives the intensity
$$E\left(\left|\sum_x u_xS_x\right|^2\right)=\sum_{x,y}u_x\bar u_y C_{xy}$$
for any complex coefficients $u_x$. The same identity holds for self-adjoint spin operators commuting at distinct sites with expectation in a state. We use uncentered moments. With centered observables one obtains the corresponding covariance problem.

One way to obtain this observable is to put a test spin on a wire coupled to the sites by $u_x$. The field at this wire is $h=\sum_x u_xS_x$. For real couplings the intensity is its mean square. For complex couplings it is the sum of the mean squares of the real and imaginary parts. In the language of crossed arrays, the instrument thus measures a moment of the distribution of fields produced by one layer \cite{HM1,Designs}. We use the second moment only. No Gibbs hypothesis on the input is needed.

For example, take $4$ sites and the $2$ bonds $12,34$. If $C_{12}=C_{34}=\theta$ and the remaining off-diagonal entries vanish, the rows of
$$H=\begin{pmatrix}1&1&1&1\\
1&1&-1&-1\\
1&-1&1&-1\\
1&-1&-1&1\end{pmatrix}$$
divided by $2$ give readings $\theta,\theta,-\theta,-\theta$ after subtraction of the mean diagonal. The essential point is that exchanging both pairs of columns multiplies each row by a sign.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,1.665) rectangle (1.0615,2.2006);
\fill[glowblue] (1.1,1.665) rectangle (2.1615,2.2006);
\fill[glowblue] (2.2,1.665) rectangle (3.2615,2.2006);
\fill[glowblue] (3.3,1.665) rectangle (4.3615,2.2006);
\fill[glowblue] (0,1.11) rectangle (1.0615,1.6456);
\fill[glowblue] (1.1,1.11) rectangle (2.1615,1.6456);
\fill[glowgold] (2.2,1.11) rectangle (3.2615,1.6456);
\fill[glowgold] (3.3,1.11) rectangle (4.3615,1.6456);
\fill[glowblue] (0,0.555) rectangle (1.0615,1.0906);
\fill[glowgold] (1.1,0.555) rectangle (2.1615,1.0906);
\fill[glowblue] (2.2,0.555) rectangle (3.2615,1.0906);
\fill[glowgold] (3.3,0.555) rectangle (4.3615,1.0906);
\fill[glowblue] (0,0) rectangle (1.0615,0.5356);
\fill[glowgold] (1.1,0) rectangle (2.1615,0.5356);
\fill[glowgold] (2.2,0) rectangle (3.2615,0.5356);
\fill[glowblue] (3.3,0) rectangle (4.3615,0.5356);
\node[] at (2.2,2.54) {Spin weights};
\node[white] at (0.55,1.9425) {$+$};
\node[white] at (1.65,1.9425) {$+$};
\node[white] at (2.75,1.9425) {$+$};
\node[white] at (3.85,1.9425) {$+$};
\node[white] at (0.55,1.3875) {$+$};
\node[white] at (1.65,1.3875) {$+$};
\node[white] at (2.75,1.3875) {$-$};
\node[white] at (3.85,1.3875) {$-$};
\node[white] at (0.55,0.8325) {$+$};
\node[white] at (1.65,0.8325) {$-$};
\node[white] at (2.75,0.8325) {$+$};
\node[white] at (3.85,0.8325) {$-$};
\node[white] at (0.55,0.2775) {$+$};
\node[white] at (1.65,0.2775) {$-$};
\node[white] at (2.75,0.2775) {$-$};
\node[white] at (3.85,0.2775) {$+$};
\node[] at (5.77,1.9425) {$+\theta$};
\node[] at (5.77,1.3875) {$+\theta$};
\node[] at (5.77,0.8325) {$-\theta$};
\node[] at (5.77,0.2775) {$-\theta$};
\node[] at (5.77,2.54) {Reading};
\fill[glowblue] (8.43,0.935) rectangle (9.5397,1.8373);
\fill[glowblue] (9.58,0.935) rectangle (10.6898,1.8373);
\fill[glowblue] (8.43,0) rectangle (9.5397,0.9023);
\fill[glowblue] (9.58,0) rectangle (10.6898,0.9023);
\node[] at (9.58,2.19) {$\theta=1$};
\node[white] at (9.005,1.4025) {$+$};
\node[white] at (10.155,1.4025) {$+$};
\node[white] at (9.005,0.4675) {$+$};
\node[white] at (10.155,0.4675) {$+$};
\fill[glowblue] (11.33,0.935) rectangle (12.4398,1.8373);
\fill[glowgold] (12.48,0.935) rectangle (13.5898,1.8373);
\fill[glowgold] (11.33,0) rectangle (12.4398,0.9023);
\fill[glowblue] (12.48,0) rectangle (13.5898,0.9023);
\node[] at (12.48,2.19) {$\theta=-1$};
\node[white] at (11.905,1.4025) {$+$};
\node[white] at (13.055,1.4025) {$-$};
\node[white] at (11.905,0.4675) {$-$};
\node[white] at (13.055,0.4675) {$+$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 8.}} Detector signs and readings. The panels on the right give the moment matrix of one bond at perfect alignment and perfect opposition.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
A complex Hadamard matrix of order $N$ is a matrix $H\in M_N(\mathbb T)$ with $HH^*=NI$. A mask $z\in\mathbb T^N$ gives a setting and readings
$$U_z=N^{-1/2}H\operatorname{diag}(z),\qquad y_s(z)=(U_z C U_z^*)_{ss}-\frac{Tr\,C}{N}$$
where $s$ is the detector label and the trace is known. A mask has cyclic level $Q$ if $z_x^Q=1$ for every $x$.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The subtracted term is the full contribution of the diagonal, by flatness. The readings sum to zero. A setting is chosen before the surviving label is known. Its intensity is an expectation and can require many repetitions. For fixed $H$ the relative products $U_zU_w^*$ commute, since they are diagonal in the basis of columns of $H$.

Let $\pi$ be a permutation of the sites and write $P_\pi e_x=e_{\pi x}$. A perfect matching is an involution without fixed points. Its permutation matrix is real symmetric with zero diagonal. We first consider the response to this matrix alone. For instance, for $C=cI+\theta P_\pi$ with $c>0$ the interval $|\theta|<c$ gives positive definite moments.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
For a perfect matching $\pi$ put
$$b_s(\pi,z)=\frac1N\sum_x H_{s,\pi x}\overline{H_{sx}}z_{\pi x}\bar z_x$$
so $y_s(z)=\theta b_s(\pi,z)$ on the single matching model. We call $\pi$ readable if some mask has $|b_s(\pi,z)|=1$ at every detector.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

The terms in a matched pair are conjugate, so the coefficient belongs to $[-1,1]$. In a model with several unknown correlations, a direct reading of one of them also requires all the others to have zero coefficients.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.28,0);
\node[anchor=east] at (-0.025,0) {$-1$};
\draw[black!17] (0,1.2) to (8.28,1.2);
\node[anchor=east] at (-0.025,1.2) {$0$};
\draw[black!17] (0,2.4) to (8.28,2.4);
\node[anchor=east] at (-0.025,2.4) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.07,0) to (2.07,-0.065);
\node[anchor=north] at (2.07,-0.07) {$0.5$};
\draw[black!55] (4.14,0) to (4.14,-0.065);
\node[anchor=north] at (4.14,-0.07) {$1$};
\draw[black!55] (6.21,0) to (6.21,-0.065);
\node[anchor=north] at (6.21,-0.07) {$1.5$};
\draw[black!55] (8.28,0) to (8.28,-0.065);
\node[anchor=north] at (8.28,-0.07) {$2$};
\draw[black!55] (0,0) to (8.28,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (8.3,0) {$\varphi/\pi$};
\draw[black!55] (0,1.2) to (8.28,1.2);
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.4) (0.0828,2.3976) (0.1656,2.3905) (0.2484,2.3787) (0.3312,2.3623) (0.414,2.3413) (0.4968,2.3157) (0.5796,2.2858) (0.6624,2.2516) (0.7452,2.2132) (0.828,2.1708) (0.9108,2.1246) (0.9936,2.0748) (1.0764,2.0215) (1.1592,1.9649) (1.242,1.9053) (1.3248,1.843) (1.4076,1.7781) (1.4904,1.7109) (1.5732,1.6417) (1.656,1.5708) (1.7388,1.4984) (1.8216,1.4249) (1.9044,1.3504) (1.9872,1.2753) (2.07,1.2) (2.1528,1.1247) (2.2356,1.0496) (2.3184,0.9751) (2.4012,0.9016) (2.484,0.8292) (2.5668,0.7583) (2.6496,0.6891) (2.7324,0.6219) (2.8152,0.557) (2.898,0.4947) (2.9808,0.4351) (3.0636,0.3785) (3.1464,0.3252) (3.2292,0.2754) (3.312,0.2292) (3.3948,0.1868) (3.4776,0.1484) (3.5604,0.1142) (3.6432,0.0843) (3.726,0.0587) (3.8088,0.0377) (3.8916,0.0213) (3.9744,0.0095) (4.0572,0.0024) (4.14,0) (4.2228,0.0024) (4.3056,0.0095) (4.3884,0.0213) (4.4712,0.0377) (4.554,0.0587) (4.6368,0.0843) (4.7196,0.1142) (4.8024,0.1484) (4.8852,0.1868) (4.968,0.2292) (5.0508,0.2754) (5.1336,0.3252) (5.2164,0.3785) (5.2992,0.4351) (5.382,0.4947) (5.4648,0.557) (5.5476,0.6219) (5.6304,0.6891) (5.7132,0.7583) (5.796,0.8292) (5.8788,0.9016) (5.9616,0.9751) (6.0444,1.0496) (6.1272,1.1247) (6.21,1.2) (6.2928,1.2753) (6.3756,1.3504) (6.4584,1.4249) (6.5412,1.4984) (6.624,1.5708) (6.7068,1.6417) (6.7896,1.7109) (6.8724,1.7781) (6.9552,1.843) (7.038,1.9053) (7.1208,1.9649) (7.2036,2.0215) (7.2864,2.0748) (7.3692,2.1246) (7.452,2.1708) (7.5348,2.2132) (7.6176,2.2516) (7.7004,2.2858) (7.7832,2.3157) (7.866,2.3413) (7.9488,2.3623) (8.0316,2.3787) (8.1144,2.3905) (8.1972,2.3976) (8.28,2.4)};
\draw[glowblue,line width=1.1pt] (8.93,1.32) to (9.6,1.32);
\node[anchor=west] at (9.73,1.32) {$b_s=\cos\varphi$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 9.}} Response at one detector when every pair has the same relative phase $\varphi$. A quarter turn erases the signal and a half turn reverses it.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Fix one row, denoted by $0$. Divide each column by its entry in row $0$ so that $H_{0x}=1$. We call this dephasing the row. The original matrix with mask $z$ gives the dephased matrix with mask $(H_{0x}z_x)_x$. This preserves the freedom to use arbitrary phases. A prescribed finite alphabet depends on the phase convention, which we specify when needed.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{definition}
For a Hadamard matrix with row $0$ dephased let
$$\Lambda(H)=\{p\in\mathbb T^N:\operatorname{diag}(p)H=HP_\pi\text{ for some permutation }\pi\}$$
be the group of column multipliers. Put $\Gamma(H)=\Lambda(H)\cap\{1,-1\}^N$ for its sign subgroup.
\end{definition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

Here $p_0=1$, and the permutation is unique since the columns are distinct. We use the pointwise product on both groups. For the matrix of order $4$ above the multiplier for $12,34$ is $(1,1,-1,-1)^t$.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Bonds} & \textcolor{glowblue}{Sign on detector $1$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$}\\
\hline
$12,34$ & $+$ & $+$ & $-$ & $-$\\
\hline
$13,24$ & $+$ & $-$ & $+$ & $-$\\
\hline
$14,23$ & $+$ & $-$ & $-$ & $+$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 3.}} The $3$ nonconstant sign multipliers in the displayed order of the rows. Multiplying any $2$ distinct rows of the table gives the third.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Readable matchings]\label{group}
The column multipliers act freely on the columns. Their group is finite abelian of order dividing $N$. The readable matchings correspond bijectively to
$$\Gamma(H)-\{1\}$$
by the action of the multipliers. Each of them is readable with the constant mask in the dephased matrix. The permutation action up to relabeling is invariant under Hadamard equivalence.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Composition gives the group law. A multiplier fixing one column is $1$ because all entries are nonzero. Thus each orbit has the order of the group. In particular any nonidentity sign multiplier acts as a perfect matching and has response $p_s$ at detector $s$ with the constant mask.

Conversely, an average of unimodular numbers has modulus one only if all terms are equal. Hence for a readable matching there are signs $\eta_s$ such that
$$H_{s,\pi x}z_{\pi x}=\eta_s H_{sx}z_x$$
for every $s,x$. Row $0$ gives $z_{\pi x}=\eta_0 z_x$. Division gives $H_{s,\pi x}=p_sH_{sx}$ with $p_s=\eta_s\eta_0$. This recovers the multiplier.

A column permutation changes only the site labels. Column phases disappear upon dephasing and row phases cancel from the quotient of $2$ columns. A change of reference row to $t$ replaces $p$ by $p/p_t$, which keeps precisely the same permutation and preserves the sign subgroup. Row permutations merely relabel detectors.
\end{proof}

Thus one can count the matchings without enumerating permutations. Fix a column $x$, form the $N$ vectors $(H_{sy}\overline{H_{sx}})_s$ as $y$ varies, and test which sign vectors among them preserve the column set. The test for $y=x$ gives the identity.

The use of matchings also has a direct spin realization. On each matched pair take the classical Ising energy $-J S_x S_{\pi x}$, counting the pair once, with $S_x=\pm1$ and no field. At inverse temperature $\beta>0$ different pairs are independent and each spin has mean zero. The $4$ configurations of a pair give
$$C=I+\tanh(\beta J)P_\pi$$
so one surviving detector with known sign $p_s$ gives $J=\beta^{-1}\operatorname{arctanh}(p_s y_s)$ for the dephased constant setting.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8,0);
\node[anchor=east] at (-0.025,0) {$-1$};
\draw[black!17] (0,1.2) to (8,1.2);
\node[anchor=east] at (-0.025,1.2) {$0$};
\draw[black!17] (0,2.4) to (8,2.4);
\node[anchor=east] at (-0.025,2.4) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$-3$};
\draw[black!55] (1.3333,0) to (1.3333,-0.065);
\node[anchor=north] at (1.3333,-0.07) {$-2$};
\draw[black!55] (2.6667,0) to (2.6667,-0.065);
\node[anchor=north] at (2.6667,-0.07) {$-1$};
\draw[black!55] (4,0) to (4,-0.065);
\node[anchor=north] at (4,-0.07) {$0$};
\draw[black!55] (5.3333,0) to (5.3333,-0.065);
\node[anchor=north] at (5.3333,-0.07) {$1$};
\draw[black!55] (6.6667,0) to (6.6667,-0.065);
\node[anchor=north] at (6.6667,-0.07) {$2$};
\draw[black!55] (8,0) to (8,-0.065);
\node[anchor=north] at (8,-0.07) {$3$};
\draw[black!55] (0,0) to (8,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (8.02,0) {$\beta J$};
\draw[black!55] (0,1.2) to (8,1.2);
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0.0059) (0.08,0.0067) (0.16,0.0075) (0.24,0.0085) (0.32,0.0096) (0.4,0.0108) (0.48,0.0122) (0.56,0.0137) (0.64,0.0154) (0.72,0.0174) (0.8,0.0196) (0.88,0.0221) (0.96,0.0248) (1.04,0.028) (1.12,0.0315) (1.2,0.0355) (1.28,0.0399) (1.36,0.0449) (1.44,0.0505) (1.52,0.0568) (1.6,0.0638) (1.68,0.0717) (1.76,0.0806) (1.84,0.0905) (1.92,0.1015) (2,0.1138) (2.08,0.1276) (2.16,0.1429) (2.24,0.1599) (2.32,0.1787) (2.4,0.1996) (2.48,0.2227) (2.56,0.2482) (2.64,0.2762) (2.72,0.3069) (2.8,0.3404) (2.88,0.377) (2.96,0.4168) (3.04,0.4597) (3.12,0.506) (3.2,0.5555) (3.28,0.6084) (3.36,0.6645) (3.44,0.7237) (3.52,0.7857) (3.6,0.8504) (3.68,0.9174) (3.76,0.9863) (3.84,1.0567) (3.92,1.1281) (4,1.2) (4.08,1.2719) (4.16,1.3433) (4.24,1.4137) (4.32,1.4826) (4.4,1.5496) (4.48,1.6143) (4.56,1.6763) (4.64,1.7355) (4.72,1.7916) (4.8,1.8445) (4.88,1.894) (4.96,1.9403) (5.04,1.9832) (5.12,2.023) (5.2,2.0596) (5.28,2.0931) (5.36,2.1238) (5.44,2.1518) (5.52,2.1773) (5.6,2.2004) (5.68,2.2213) (5.76,2.2401) (5.84,2.2571) (5.92,2.2724) (6,2.2862) (6.08,2.2985) (6.16,2.3095) (6.24,2.3194) (6.32,2.3283) (6.4,2.3362) (6.48,2.3432) (6.56,2.3495) (6.64,2.3551) (6.72,2.3601) (6.8,2.3645) (6.88,2.3685) (6.96,2.372) (7.04,2.3752) (7.12,2.3779) (7.2,2.3804) (7.28,2.3826) (7.36,2.3846) (7.44,2.3863) (7.52,2.3878) (7.6,2.3892) (7.68,2.3904) (7.76,2.3915) (7.84,2.3925) (7.92,2.3933) (8,2.3941)};
\draw[glowblue,line width=1.1pt] (8.65,1.59) to (9.32,1.59);
\node[anchor=west] at (9.45,1.59) {$\theta=\tanh(\beta J)$};
\draw[glowgold,dashed,line width=1.1pt] plot coordinates {(0,1.2118) (0.08,1.2133) (0.16,1.215) (0.24,1.2169) (0.32,1.2191) (0.4,1.2215) (0.48,1.2242) (0.56,1.2272) (0.64,1.2307) (0.72,1.2345) (0.8,1.2389) (0.88,1.2437) (0.96,1.2492) (1.04,1.2553) (1.12,1.2622) (1.2,1.2699) (1.28,1.2785) (1.36,1.2881) (1.44,1.2989) (1.52,1.3109) (1.6,1.3243) (1.68,1.3392) (1.76,1.3557) (1.84,1.3741) (1.92,1.3944) (2,1.4168) (2.08,1.4416) (2.16,1.4687) (2.24,1.4984) (2.32,1.5308) (2.4,1.566) (2.48,1.6041) (2.56,1.645) (2.64,1.6888) (2.72,1.7353) (2.8,1.7843) (2.88,1.8356) (2.96,1.8888) (3.04,1.9433) (3.12,1.9986) (3.2,2.0539) (3.28,2.1084) (3.36,2.161) (3.44,2.2109) (3.52,2.257) (3.6,2.2982) (3.68,2.3335) (3.76,2.3619) (3.84,2.3829) (3.92,2.3957) (4,2.4) (4.08,2.3957) (4.16,2.3829) (4.24,2.3619) (4.32,2.3335) (4.4,2.2982) (4.48,2.257) (4.56,2.2109) (4.64,2.161) (4.72,2.1084) (4.8,2.0539) (4.88,1.9986) (4.96,1.9433) (5.04,1.8888) (5.12,1.8356) (5.2,1.7843) (5.28,1.7353) (5.36,1.6888) (5.44,1.645) (5.52,1.6041) (5.6,1.566) (5.68,1.5308) (5.76,1.4984) (5.84,1.4687) (5.92,1.4416) (6,1.4168) (6.08,1.3944) (6.16,1.3741) (6.24,1.3557) (6.32,1.3392) (6.4,1.3243) (6.48,1.3109) (6.56,1.2989) (6.64,1.2881) (6.72,1.2785) (6.8,1.2699) (6.88,1.2622) (6.96,1.2553) (7.04,1.2492) (7.12,1.2437) (7.2,1.2389) (7.28,1.2345) (7.36,1.2307) (7.44,1.2272) (7.52,1.2242) (7.6,1.2215) (7.68,1.2191) (7.76,1.2169) (7.84,1.215) (7.92,1.2133) (8,1.2118)};
\draw[glowgold,dashed,line width=1.1pt] (8.65,1.05) to (9.32,1.05);
\node[anchor=west] at (9.45,1.05) {$1-\theta^2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 10.}} A pair magnet. The dashed curve gives the slope against $\beta J$. A nearly saturated correlation is insensitive to changes in the exchange.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[A real response gap]\label{gap}
If $H$ is real and the perfect matching $\pi$ is not readable, then every complex mask satisfies
$$\min_s |b_s(\pi,z)|\le 1-\frac4N$$
and equality can occur for every Walsh order $N\ge8$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Take $m=N/2$ and let $e$ run over the matched pairs. For $e=\{x,y\}$ put $u_{se}=H_{sx}H_{sy}$ and $c_e=\operatorname{Re}(z_x\bar z_y)$. Then $m b_s=\sum_e u_{se}c_e$. The products of the entries of the rows of $u$ are equal, since after dephasing a nonconstant row of $H$ has $N/2$ negatives. Here $N$ is divisible by $4$, as follows by counting the $4$ sign patterns of $2$ nonconstant orthogonal rows. At order $2$ every matching is readable.

If all rows of $u$ agreed up to sign, dephasing would give a constant sign along each row and the matching would be readable. Choose $2$ rows different even up to sign and orient both so that the corresponding sums are positive or zero. Flipping a whole row preserves its product since $m$ is even. The oriented rows differ on at least $2$ pairs. Adding the sums gives at most $2(m-2)$, proving the bound.

For equality take $H_{sx}=(-1)^{s\cdot x}$ on a binary vector space, and the matching given by translation by a nonzero vector. Reconnect $2$ of its pairs by the other pairing of their endpoints, leaving the rest unchanged. This is no longer a translation. Walsh column products are the columns indexed by the sums of their indices, so the matching is not readable. Choose $c_e=0$ on the $2$ replaced pairs by a relative phase $\mathrm i$ and $c_e=1$ elsewhere. Every response has modulus $(m-2)/m$.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,thick] (0,2.56) to (0.8556,2.2056);
\draw[glowblue,thick] (1.21,1.35) to (0.8556,0.4944);
\draw[glowblue,thick] (0,0.14) to (-0.8556,0.4944);
\draw[glowblue,thick] (-1.21,1.35) to (-0.8556,2.2056);
\filldraw[fill=white,draw=glowblue,line width=.9pt] (0,2.56) circle (0.092);
\node[] at (0,2.84) {$0$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (0.8556,2.2056) circle (0.092);
\node[] at (1.0536,2.4036) {$1$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (1.21,1.35) circle (0.092);
\node[] at (1.49,1.35) {$2$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (0.8556,0.4944) circle (0.092);
\node[] at (1.0536,0.2964) {$3$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (0,0.14) circle (0.092);
\node[] at (0,-0.14) {$4$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (-0.8556,0.4944) circle (0.092);
\node[] at (-1.0536,0.2964) {$5$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (-1.21,1.35) circle (0.092);
\node[] at (-1.49,1.35) {$6$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (-0.8556,2.2056) circle (0.092);
\node[] at (-1.0536,2.4036) {$7$};
\node[] at (0,3.29) {Translation};
\draw[glowgold,thick] (5,2.56) to (6.21,1.35);
\draw[glowgold,thick] (5.8556,2.2056) to (5.8556,0.4944);
\draw[glowblue,thick] (5,0.14) to (4.1444,0.4944);
\draw[glowblue,thick] (3.79,1.35) to (4.1444,2.2056);
\filldraw[fill=white,draw=glowblue,line width=.9pt] (5,2.56) circle (0.092);
\node[] at (5,2.84) {$0$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (5.8556,2.2056) circle (0.092);
\node[] at (6.0536,2.4036) {$1$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (6.21,1.35) circle (0.092);
\node[] at (6.49,1.35) {$2$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (5.8556,0.4944) circle (0.092);
\node[] at (6.0536,0.2964) {$3$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (5,0.14) circle (0.092);
\node[] at (5,-0.14) {$4$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (4.1444,0.4944) circle (0.092);
\node[] at (3.9464,0.2964) {$5$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (3.79,1.35) circle (0.092);
\node[] at (3.51,1.35) {$6$};
\filldraw[fill=white,draw=glowblue,line width=.9pt] (4.1444,2.2056) circle (0.092);
\node[] at (3.9464,2.4036) {$7$};
\node[] at (5,3.29) {Reconnected};
\filldraw[fill=white,draw=black!32] (8.9,1.35) circle (0.67);
\draw[black!19] (8.2568,1.35) to (9.5432,1.35);
\draw[black!19] (8.9,0.7068) to (8.9,1.9932);
\draw[glowblue,line width=1.02pt,->,>=stealth] (8.9,1.35) to (9.5432,1.35);
\node[] at (8.9,0.22) {$1$};
\filldraw[fill=white,draw=black!32] (10.73,1.35) circle (0.67);
\draw[black!19] (10.0868,1.35) to (11.3732,1.35);
\draw[black!19] (10.73,0.7068) to (10.73,1.9932);
\draw[glowgold,line width=1.02pt,->,>=stealth] (10.73,1.35) to (10.73,1.9932);
\node[] at (10.73,0.22) {$\mathrm i$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 11.}} The sharp gap at $N=8$. A phase difference of $\pi/2$ cancels the $2$ gold bonds. The other $2$ contribute a gain of $1/2$ in absolute value at every detector.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\section{Rank one and the quotient transfer}

Consider the quotients of columns of $H$. For a fixed column $x$ the $N$ vectors
$$q_{yx}(s)=\frac{H_{sy}\overline{H_{sx}}}{\sqrt N}$$
form an orthonormal basis. Given a matrix $A$ on the detector space, retain its diagonal in this basis, then average the resulting matrices over $x$. This gives the pair transfer of \cite{spin,HM1} in the form
$$\mathcal T_H(A)=\frac1N\sum_{x,y}Tr(AQ_{yx})Q_{yx},\qquad Q_{yx}=q_{yx}q_{yx}^*$$
where $Q_{yx}$ is a projection of rank one. On the site space the analogous construction uses the transpose $H^t$. These $2$ constructions distinguish a detector direction from a permutation of the sites.

For example, a uniform detector signal has direction $\mathbf 1/\sqrt N=q_{xx}$ for every reference. It is invisible to every other vector in the same basis. A second common direction would give another signal that can be picked out exactly whatever the reference. If that direction consists of equal amplitudes with opposite signs on $2$ sets of detectors, it gives a signed test for bonding.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,1.87) rectangle (2.53,2.39);
\node[white] at (1.26,2.13) {$+\,+\,+\,+$};
\fill[glowgold] (0,1.31) rectangle (2.53,1.83);
\node[white] at (1.26,1.57) {$+\,-\,+\,-$};
\fill[sea] (0,0.75) rectangle (2.53,1.27);
\node[white] at (1.26,1.01) {$+\,+\,-\,-$};
\fill[violetink] (0,0.19) rectangle (2.53,0.71);
\node[white] at (1.26,0.45) {$+\,-\,-\,+$};
\node[] at (1.26,2.77) {$x=0$};
\fill[glowgold] (2.96,1.87) rectangle (5.49,2.39);
\node[white] at (4.22,2.13) {$+\,-\,+\,-$};
\fill[glowblue] (2.96,1.31) rectangle (5.49,1.83);
\node[white] at (4.22,1.57) {$+\,+\,+\,+$};
\fill[violetink] (2.96,0.75) rectangle (5.49,1.27);
\node[white] at (4.22,1.01) {$+\,-\,-\,+$};
\fill[sea] (2.96,0.19) rectangle (5.49,0.71);
\node[white] at (4.22,0.45) {$+\,+\,-\,-$};
\node[] at (4.22,2.77) {$x=1$};
\fill[sea] (5.92,1.87) rectangle (8.45,2.39);
\node[white] at (7.18,2.13) {$+\,+\,-\,-$};
\fill[violetink] (5.92,1.31) rectangle (8.45,1.83);
\node[white] at (7.18,1.57) {$+\,-\,-\,+$};
\fill[glowblue] (5.92,0.75) rectangle (8.45,1.27);
\node[white] at (7.18,1.01) {$+\,+\,+\,+$};
\fill[glowgold] (5.92,0.19) rectangle (8.45,0.71);
\node[white] at (7.18,0.45) {$+\,-\,+\,-$};
\node[] at (7.18,2.77) {$x=2$};
\fill[violetink] (8.88,1.87) rectangle (11.41,2.39);
\node[white] at (10.14,2.13) {$+\,-\,-\,+$};
\fill[sea] (8.88,1.31) rectangle (11.41,1.83);
\node[white] at (10.14,1.57) {$+\,+\,-\,-$};
\fill[glowgold] (8.88,0.75) rectangle (11.41,1.27);
\node[white] at (10.14,1.01) {$+\,-\,+\,-$};
\fill[glowblue] (8.88,0.19) rectangle (11.41,0.71);
\node[white] at (10.14,0.45) {$+\,+\,+\,+$};
\node[] at (10.14,2.77) {$x=3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 12.}} $4$ anchors $x$ of the Walsh matrix. Each column lists the $4$ quotient vectors in order of $y$, omitting the factor $1/2$. Every direction occurs at every anchor.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Rank-one fixed projections]\label{rankone}
For $p\in\Lambda(H)$ put $E_p=pp^*/N$. This correspondence identifies the column multipliers with the rank-one orthogonal projections fixed by $\mathcal T_H$. It identifies $\Gamma(H)$ with the real ones. Moreover
$$\mathcal T_{H^t}(P_\pi)=P_\pi\quad\Longleftrightarrow\quad HP_\pi=\operatorname{diag}(p)H\text{ for some }p\in\Lambda(H)$$
when $H$ has row $0$ dephased. In particular the readable matchings are exactly the symmetric permutation matrices different from $I$ in this fixed space.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For each $x$ let $D_x$ be the orthogonal projection in Frobenius norm onto the matrices diagonal in the basis $(q_{yx})_y$. Then
$$\frac1N\sum_x\|A-D_xA\|_F^2=\|A\|_F^2-Tr(A^*\mathcal T_H(A))$$
so the fixed space is the intersection of the diagonal algebras. A rank-one projection in the intersection must be a coordinate projection for every $x$. All vectors $q_{yx}$ have first entry $1/\sqrt N$, so representatives spanning the same line are equal. A common representative $p/\sqrt N$ therefore gives, for each $x$, a column $y$ with $H_{sy}=p_sH_{sx}$ for every $s$. These columns are distinct, giving a permutation. Conversely a multiplier gives the same projection in every basis. The first column of $E_p$ is $p/N$, proving the real assertion.

On transposing, the quotient vectors are the normalized row quotients. Taking the denominator to be row $0$ shows that every row, viewed as a column, must be an eigenvector of $P_\pi$. Equivalently $H_{s,\pi x}=p_sH_{sx}$ with unit scalars $p_s$. In the reverse direction each row quotient transforms by a scalar, so $P_\pi$ is diagonal in every such basis. A symmetric permutation different from $I$ acts freely by Theorem~\ref{group}, and is a matching.
\end{proof}

The algebra defined by the common quotient eigenvectors is the Nomura algebra in the theory of type II matrices of Jaeger, Matsumoto and Nomura \cite{JMN}, with the transpose chosen according to the indices. The above description gives a measurement interpretation of its permutation matrices. In particular one can count the readable matchings from the rank-one projections alone, without identifying all the higher rank summands.

For instance, on a Fourier table $H_{\chi x}=\chi(x)$ of a finite abelian group $G$ every column acts by translation. The multipliers form $G$, and the sign multipliers correspond to the solutions of $2x=0$. Hence $F_{\mathbb Z_4}$ and $F_{\mathbb Z_2^2}$ both give $4$ rank-one projections, but respectively $1$ and $3$ readable matchings.

It is worth keeping the $2$ spaces separate. A real line on the detector side prescribes the signs for interpreting the readings, while the corresponding permutation on the spin side says which bonds are being measured. Measuring intensities averages out the phases of the quotient vectors themselves.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Site group} & \textcolor{glowblue}{$|\Lambda|$} & \textcolor{glowblue}{$|\Gamma|$} & \textcolor{glowblue}{Readable matchings}\\
\hline
$\mathbb Z_4$ & $4$ & $2$ & $1$\\
\hline
$\mathbb Z_2^2$ & $4$ & $4$ & $3$\\
\hline
$\mathbb Z_8$ & $8$ & $2$ & $1$\\
\hline
$\mathbb Z_2\times\mathbb Z_4$ & $8$ & $4$ & $3$\\
\hline
$\mathbb Z_2^3$ & $8$ & $8$ & $7$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 4.}} Fourier tables of orders $4$ and $8$. The readable pairings count the nonzero elements killed by doubling.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Can the transition probabilities of a unitary matrix be realized by choosing a pairing of the sites at random? The following observation is independent of the Hadamard matrix.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[A random perfect matching]\label{randompairs}
Let $B=B^*=B^{-1}$ have zero diagonal. There is a probability distribution on perfect matchings $\pi$ of the indices such that
$$P(\pi x=y)=|B_{xy}|^2$$
for all $x,y$. Equivalently, the matrix of squared moduli is a convex combination of symmetric permutation matrices with zero diagonal.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The order is even, since the eigenvalues $1,-1$ have equal multiplicities by the trace condition. Give each unordered edge $\{x,y\}$ weight $w_{xy}=|B_{xy}|^2$. At each vertex we have $w_{xy}\ge0$ and $\sum_y w_{xy}=1$. They also satisfy the odd set inequalities. Indeed let $J$ have odd size $l$ and let $B_J$ be the principal compression. Its real eigenvalues $\lambda_i$ belong to $[-1,1]$ and sum to zero. The sum of the positive eigenvalues equals the absolute sum of the negative ones. At least one of these sums has at most $(l-1)/2$ terms. Hence
$$\sum_{x,y\in J}w_{xy}=Tr(B_J^2)=\sum_i\lambda_i^2\le\sum_i|\lambda_i|\le l-1$$
and weight at least one crosses every odd cut.

These are precisely the odd cut inequalities for the weights $w_{xy}\ge0$. By the perfect matching polytope theorem of Edmonds \cite{Edmonds} this gives the required distribution.
\end{proof}

We give a quantitative form of the relation with the transfer. Take a balanced sign vector $p$, meaning that $\sum_s p_s=0$, so $N$ is even. Define the defect and the best average signed response by
$$\begin{aligned}
d(p)&=1-Tr(E_p\mathcal T_H(E_p)),\\
a(p)&=\max_{\pi,z}\frac1N\sum_s p_s b_s(\pi,z)
\end{aligned}$$
where $\pi$ varies over all perfect matchings and $z$ over all masks. Here $E_p=pp^*/N$ is defined even for a vector which is not a multiplier.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Transfer defect and matching response]\label{defect}
For $B=H^*\operatorname{diag}(p)H/N$ we have
$$d(p)=1-\frac1N\sum_{x,y}|B_{xy}|^4,\qquad a(p)=\max_\pi\frac1N\sum_x |B_{x,\pi x}|$$
and the average response satisfies
$$1-d(p)\le a(p)\le(1-d(p))^{1/4}$$
with equality on either side exactly when $d(p)=0$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The squared overlap of $p/\sqrt N$ with $q_{yx}$ is $|B_{xy}|^2$. Expanding the transfer gives the first identity. In the average signed response each pair contributes twice the real part of $B_{x,\pi x}z_{\pi x}\bar z_x$, divided by $N$. The relative phases can be chosen independently on disjoint pairs, giving the second identity. The upper bound follows by the power mean inequality.

Balance and flatness give $B_{xx}=0$, while $B$ is a self-adjoint unitary since $p$ consists of signs. Choose the random matching of Theorem~\ref{randompairs}. After optimizing the mask on each matching, its expected response gives

$$a(p)\ge\frac1N\sum_{x,y}|B_{xy}|^3\ge\frac1N\sum_{x,y}|B_{xy}|^4=1-d(p)$$
as all entries have modulus at most one. This proves the lower bound.

Equality in the last comparison forces all moduli to be zero or one. Equality in the upper bound requires the maximizing matching to contain every nonzero entry, by comparison of the selected fourth powers with the full sum. Either condition makes $B$ a permutation matrix with phases, so $d(p)=0$. Conversely this value forces $a(p)=1$ by the bounds. By Theorem~\ref{rankone} this happens precisely when $p$ or $-p$ is a sign multiplier in the dephased convention.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!7] (0,2.38) rectangle (0.3619,2.7081);
\fill[black!7] (0.375,2.38) rectangle (0.7369,2.7081);
\fill[black!7] (0.75,2.38) rectangle (1.1119,2.7081);
\fill[black!7] (1.125,2.38) rectangle (1.4869,2.7081);
\fill[glowblue] (1.5,2.38) rectangle (1.8619,2.7081);
\fill[glowgold] (1.875,2.38) rectangle (2.2369,2.7081);
\fill[glowgold] (2.25,2.38) rectangle (2.6119,2.7081);
\fill[glowgold] (2.625,2.38) rectangle (2.9869,2.7081);
\fill[black!7] (0,2.04) rectangle (0.3619,2.3681);
\fill[black!7] (0.375,2.04) rectangle (0.7369,2.3681);
\fill[black!7] (0.75,2.04) rectangle (1.1119,2.3681);
\fill[black!7] (1.125,2.04) rectangle (1.4869,2.3681);
\fill[glowgold] (1.5,2.04) rectangle (1.8619,2.3681);
\fill[glowblue] (1.875,2.04) rectangle (2.2369,2.3681);
\fill[glowgold] (2.25,2.04) rectangle (2.6119,2.3681);
\fill[glowgold] (2.625,2.04) rectangle (2.9869,2.3681);
\fill[black!7] (0,1.7) rectangle (0.3619,2.0281);
\fill[black!7] (0.375,1.7) rectangle (0.7369,2.0281);
\fill[black!7] (0.75,1.7) rectangle (1.1119,2.0281);
\fill[black!7] (1.125,1.7) rectangle (1.4869,2.0281);
\fill[glowgold] (1.5,1.7) rectangle (1.8619,2.0281);
\fill[glowgold] (1.875,1.7) rectangle (2.2369,2.0281);
\fill[glowblue] (2.25,1.7) rectangle (2.6119,2.0281);
\fill[glowgold] (2.625,1.7) rectangle (2.9869,2.0281);
\fill[black!7] (0,1.36) rectangle (0.3619,1.6881);
\fill[black!7] (0.375,1.36) rectangle (0.7369,1.6881);
\fill[black!7] (0.75,1.36) rectangle (1.1119,1.6881);
\fill[black!7] (1.125,1.36) rectangle (1.4869,1.6881);
\fill[glowgold] (1.5,1.36) rectangle (1.8619,1.6881);
\fill[glowgold] (1.875,1.36) rectangle (2.2369,1.6881);
\fill[glowgold] (2.25,1.36) rectangle (2.6119,1.6881);
\fill[glowblue] (2.625,1.36) rectangle (2.9869,1.6881);
\fill[glowblue] (0,1.02) rectangle (0.3619,1.3481);
\fill[glowgold] (0.375,1.02) rectangle (0.7369,1.3481);
\fill[glowgold] (0.75,1.02) rectangle (1.1119,1.3481);
\fill[glowgold] (1.125,1.02) rectangle (1.4869,1.3481);
\fill[black!7] (1.5,1.02) rectangle (1.8619,1.3481);
\fill[black!7] (1.875,1.02) rectangle (2.2369,1.3481);
\fill[black!7] (2.25,1.02) rectangle (2.6119,1.3481);
\fill[black!7] (2.625,1.02) rectangle (2.9869,1.3481);
\fill[glowgold] (0,0.68) rectangle (0.3619,1.0081);
\fill[glowblue] (0.375,0.68) rectangle (0.7369,1.0081);
\fill[glowgold] (0.75,0.68) rectangle (1.1119,1.0081);
\fill[glowgold] (1.125,0.68) rectangle (1.4869,1.0081);
\fill[black!7] (1.5,0.68) rectangle (1.8619,1.0081);
\fill[black!7] (1.875,0.68) rectangle (2.2369,1.0081);
\fill[black!7] (2.25,0.68) rectangle (2.6119,1.0081);
\fill[black!7] (2.625,0.68) rectangle (2.9869,1.0081);
\fill[glowgold] (0,0.34) rectangle (0.3619,0.6681);
\fill[glowgold] (0.375,0.34) rectangle (0.7369,0.6681);
\fill[glowblue] (0.75,0.34) rectangle (1.1119,0.6681);
\fill[glowgold] (1.125,0.34) rectangle (1.4869,0.6681);
\fill[black!7] (1.5,0.34) rectangle (1.8619,0.6681);
\fill[black!7] (1.875,0.34) rectangle (2.2369,0.6681);
\fill[black!7] (2.25,0.34) rectangle (2.6119,0.6681);
\fill[black!7] (2.625,0.34) rectangle (2.9869,0.6681);
\fill[glowgold] (0,0) rectangle (0.3619,0.3281);
\fill[glowgold] (0.375,0) rectangle (0.7369,0.3281);
\fill[glowgold] (0.75,0) rectangle (1.1119,0.3281);
\fill[glowblue] (1.125,0) rectangle (1.4869,0.3281);
\fill[black!7] (1.5,0) rectangle (1.8619,0.3281);
\fill[black!7] (1.875,0) rectangle (2.2369,0.3281);
\fill[black!7] (2.25,0) rectangle (2.6119,0.3281);
\fill[black!7] (2.625,0) rectangle (2.9869,0.3281);
\node[] at (1.5,3.04) {$B$};
\fill[black!7] (5,2.38) rectangle (5.3619,2.7081);
\fill[black!7] (5.375,2.38) rectangle (5.7369,2.7081);
\fill[black!7] (5.75,2.38) rectangle (6.1119,2.7081);
\fill[black!7] (6.125,2.38) rectangle (6.4869,2.7081);
\fill[glowblue] (6.5,2.38) rectangle (6.8619,2.7081);
\fill[glowblue] (6.875,2.38) rectangle (7.2369,2.7081);
\fill[glowblue] (7.25,2.38) rectangle (7.6119,2.7081);
\fill[glowblue] (7.625,2.38) rectangle (7.9869,2.7081);
\fill[black!7] (5,2.04) rectangle (5.3619,2.3681);
\fill[black!7] (5.375,2.04) rectangle (5.7369,2.3681);
\fill[black!7] (5.75,2.04) rectangle (6.1119,2.3681);
\fill[black!7] (6.125,2.04) rectangle (6.4869,2.3681);
\fill[glowblue] (6.5,2.04) rectangle (6.8619,2.3681);
\fill[glowblue] (6.875,2.04) rectangle (7.2369,2.3681);
\fill[glowblue] (7.25,2.04) rectangle (7.6119,2.3681);
\fill[glowblue] (7.625,2.04) rectangle (7.9869,2.3681);
\fill[black!7] (5,1.7) rectangle (5.3619,2.0281);
\fill[black!7] (5.375,1.7) rectangle (5.7369,2.0281);
\fill[black!7] (5.75,1.7) rectangle (6.1119,2.0281);
\fill[black!7] (6.125,1.7) rectangle (6.4869,2.0281);
\fill[glowblue] (6.5,1.7) rectangle (6.8619,2.0281);
\fill[glowblue] (6.875,1.7) rectangle (7.2369,2.0281);
\fill[glowblue] (7.25,1.7) rectangle (7.6119,2.0281);
\fill[glowblue] (7.625,1.7) rectangle (7.9869,2.0281);
\fill[black!7] (5,1.36) rectangle (5.3619,1.6881);
\fill[black!7] (5.375,1.36) rectangle (5.7369,1.6881);
\fill[black!7] (5.75,1.36) rectangle (6.1119,1.6881);
\fill[black!7] (6.125,1.36) rectangle (6.4869,1.6881);
\fill[glowblue] (6.5,1.36) rectangle (6.8619,1.6881);
\fill[glowblue] (6.875,1.36) rectangle (7.2369,1.6881);
\fill[glowblue] (7.25,1.36) rectangle (7.6119,1.6881);
\fill[glowblue] (7.625,1.36) rectangle (7.9869,1.6881);
\fill[glowblue] (5,1.02) rectangle (5.3619,1.3481);
\fill[glowblue] (5.375,1.02) rectangle (5.7369,1.3481);
\fill[glowblue] (5.75,1.02) rectangle (6.1119,1.3481);
\fill[glowblue] (6.125,1.02) rectangle (6.4869,1.3481);
\fill[black!7] (6.5,1.02) rectangle (6.8619,1.3481);
\fill[black!7] (6.875,1.02) rectangle (7.2369,1.3481);
\fill[black!7] (7.25,1.02) rectangle (7.6119,1.3481);
\fill[black!7] (7.625,1.02) rectangle (7.9869,1.3481);
\fill[glowblue] (5,0.68) rectangle (5.3619,1.0081);
\fill[glowblue] (5.375,0.68) rectangle (5.7369,1.0081);
\fill[glowblue] (5.75,0.68) rectangle (6.1119,1.0081);
\fill[glowblue] (6.125,0.68) rectangle (6.4869,1.0081);
\fill[black!7] (6.5,0.68) rectangle (6.8619,1.0081);
\fill[black!7] (6.875,0.68) rectangle (7.2369,1.0081);
\fill[black!7] (7.25,0.68) rectangle (7.6119,1.0081);
\fill[black!7] (7.625,0.68) rectangle (7.9869,1.0081);
\fill[glowblue] (5,0.34) rectangle (5.3619,0.6681);
\fill[glowblue] (5.375,0.34) rectangle (5.7369,0.6681);
\fill[glowblue] (5.75,0.34) rectangle (6.1119,0.6681);
\fill[glowblue] (6.125,0.34) rectangle (6.4869,0.6681);
\fill[black!7] (6.5,0.34) rectangle (6.8619,0.6681);
\fill[black!7] (6.875,0.34) rectangle (7.2369,0.6681);
\fill[black!7] (7.25,0.34) rectangle (7.6119,0.6681);
\fill[black!7] (7.625,0.34) rectangle (7.9869,0.6681);
\fill[glowblue] (5,0) rectangle (5.3619,0.3281);
\fill[glowblue] (5.375,0) rectangle (5.7369,0.3281);
\fill[glowblue] (5.75,0) rectangle (6.1119,0.3281);
\fill[glowblue] (6.125,0) rectangle (6.4869,0.3281);
\fill[black!7] (6.5,0) rectangle (6.8619,0.3281);
\fill[black!7] (6.875,0) rectangle (7.2369,0.3281);
\fill[black!7] (7.25,0) rectangle (7.6119,0.3281);
\fill[black!7] (7.625,0) rectangle (7.9869,0.3281);
\node[] at (6.5,3.04) {$|B_{xy}|^2$};
\fill[glowblue] (3.26,1.97) rectangle (3.62,2.33);
\node[anchor=west] at (3.7,2.15) {$+1/2$};
\fill[glowgold] (3.26,1.42) rectangle (3.62,1.78);
\node[anchor=west] at (3.7,1.6) {$-1/2$};
\fill[black!7] (3.26,0.87) rectangle (3.62,1.23);
\node[anchor=west] at (3.7,1.05) {$0$};
\fill[glowblue] (8.26,1.97) rectangle (8.62,2.33);
\node[anchor=west] at (8.7,2.15) {$1/4$};
\fill[black!7] (8.26,1.42) rectangle (8.62,1.78);
\node[anchor=west] at (8.7,1.6) {$0$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 13.}} The Walsh table in binary order with $p=(-,+,+,+,+,-,-,-)$. Every row spreads over $4$ partners. Here $a=1/2$ and $1-d=1/4$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

One might expect a stronger bound since equality on either side requires a multiplier. In fact there is no improvement uniform in the order. The whole region between the bounds occurs in the closure.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[The range of the response]
Write $t(p)=1-d(p)=Tr(E_p\mathcal T_H(E_p))$. The closure of the pairs $(a(p),t(p))$ over all complex Hadamard matrices of even order and all balanced sign vectors is
$$\{(a,t):0\le a\le1,\quad a^4\le t\le a\}$$
and the same closure is obtained with real Hadamard matrices of order a power of $2$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Theorem~\ref{defect} gives inclusion in the indicated region. First take the Walsh matrix on $\mathbb F_2\times Y$ where $Y$ is a binary space of size $m$. Use a sign vector
$$p(b,y)=(-1)^b f(y),\qquad f:Y\to\{1,-1\}$$
which is balanced for any $f$. Write $\widehat f(j)=m^{-1}\sum_y f(y)\chi_j(y)$. The entries of $B$ are the normalized character coefficients of $p$ at the sums of the column labels. Only the shifts $(1,j)$ contribute, with coefficients $\widehat f(j)$. A largest coefficient in modulus can therefore be selected in every row by the same translation. This gives
$$a(p)=\max_j|\widehat f(j)|,\qquad t(p)=\sum_j|\widehat f(j)|^4$$
by the formulas for the matching and the transfer.

Fix $0\le c\le1$. We can choose $f$ so that $\widehat f(0)$ tends to $c$ and the remaining coefficients tend uniformly to zero as $m$ grows. Indeed take independent signs of mean $c$. For any $j$ the fourth moment of
$$\widehat f(j)-c\,1_{\{0\}}(j)=m^{-1}\sum_y(f(y)-c)\chi_j(y)$$
is at most $48/m^2$. In the fourth power only equal indices and pairs of equal indices survive in expectation, with at most $3m^2$ terms bounded by $16$ before division. Summing over $j$, some realization has sum of fourth powers of the deviations at most $48/m$. Thus $(a,t)$ tends to $(c,c^4)$.

We next show how to form convex combinations while keeping the matrix real and flat. Take $l$ a power of $2$ and let $U_y$, $1\le y\le l$, be real Hadamard matrices of a common order $n$ carrying balanced vectors. By permuting their rows we can use the same vector $p$ in all of them. With $W$ a Walsh matrix of order $l$ put
$$H_{ib,xy}=U_y(i,x)W(b,y),\qquad P_{ib}=p_i$$
for the larger matrix and sign vector. Summation over $b$ gives orthogonality between different $y$ and leaves the column scalar products within each $U_y$ multiplied by $l$. The same summation gives
$$\frac{H^t\operatorname{diag}(P)H}{nl}=\bigoplus_y\frac{U_y^t\operatorname{diag}(p)U_y}{n}$$
so the fourth power average is the arithmetic mean of the corresponding averages. The best matching response is also the arithmetic mean. A matching between different blocks contributes zero on those edges, and its internal pairs can be completed in each even block without decreasing the response. Conversely the union of the optimal internal matchings attains the mean.

Use the constructions for $c,0,1$ at the same orders $n=2m$. Approximate any proportions by multiples of $1/l$ and let $m,l$ tend to infinity. This realizes every convex combination of $(c,c^4),(0,0),(1,1)$ as a limit. In particular it realizes the entire segment from $(c,c^4)$ to $(c,c)$. Varying $c$ proves the assertion.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Values of $f$ on $4$ points} & \textcolor{glowblue}{$\widehat f$ in binary order} & \textcolor{glowblue}{$a$} & \textcolor{glowblue}{$t$}\\
\hline
$(+,+,+,+)$ & $(1,0,0,0)$ & $1$ & $1$\\
\hline
$(-,+,+,+)$ & $(1,-1,-1,-1)/2$ & $1/2$ & $1/4$\\
\hline
$(+,+,-,-)$ & $(0,0,1,0)$ & $1$ & $1$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 5.}} $3$ sign preparations in the binary construction. A single sign reversal spreads the response over the spectrum.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The estimate concerns the average over detectors. In contrast, the minimum in Proposition~\ref{gap} tests every detector. For a family of matrices the fixed space of the mean transfer is the intersection over the support, by the same squared norm identity and continuity. Its real rank-one projections are exactly the common sign lines. The corresponding site permutation may depend on the matrix if the label convention varies.

How much freedom do we have in choosing the rest of the apparatus once a collection of bond readings has been prescribed? The permutations move a site among a group of possible partners. The sites outside this group can belong to other copies of the same pattern.

\section{The block form of the matrix}

A subgroup $D$ of the column multipliers acts on the sites. The sum of its permutation matrices has entry $1$ precisely on pairs in the same orbit, by freeness. By Theorem~\ref{rankone} this sum lies in the algebra of the row quotients. Thus for $1<|D|<N$ the algebra contains a nontrivial equivalence relation, the condition called imprimitivity. Hosoya and Suzuki \cite{HS} proved that type II matrices with imprimitive Nomura algebra are generalized tensor products. In our case the action singles out a Fourier factor and specifies the multiplicity of each character. We use the form of the construction of Di\c{t}\u{a} \cite{Dita} with a Fourier factor and arbitrary inner matrices, as in \cite{cont}.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Recovering the blocks]\label{structure}
A subgroup $D\subset\Lambda(H)$ of order $l$ gives, after ordering the rows and columns, the form
$$H_{\chi i,ty}=\chi(t)H_\chi(i,y),\qquad \chi\in\widehat D,\quad t\in D$$
where the $H_\chi$ are complex Hadamard matrices of order $m=N/l$. Conversely this form gives the action of $D$ by translation in $t$. For $D\subset\Gamma(H)$ the first factor is a Walsh table.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Use additive notation on $D$. Choose one column from each orbit, indexed by $y$. Its translate by $t$ is obtained by multiplying each entry by the value at $t$ of a character, the coordinate function of this row on $D$. Let $n_\chi$ be the number of rows carrying $\chi$. Orthogonality of translates of any one column gives
$$\sum_{\chi\in\widehat D} n_\chi\chi(t)=N\,1_{\{0\}}(t)$$
and character inversion gives $n_\chi=m$. Number the rows of each type by $i$. Their entries at the representatives form $H_\chi$, and the scalar products of these rows are multiplied by $l$ in passing to $H$. This proves $H_\chi H_\chi^*=mI$.

Conversely rows of distinct types are orthogonal by the sum over $t$, and those of the same type by the Hadamard condition. Translation acts by the indicated characters. For a sign group every element has order dividing $2$, giving $D\simeq\mathbb F_2^d$ for some $d$.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[glowblue] (0,0.25) circle (0.091);
\filldraw[glowgold] (0,1.85) circle (0.091);
\draw[black!52] (0,0.34) to (0,1.76);
\filldraw[glowblue] (0.73,0.25) circle (0.091);
\filldraw[glowgold] (0.73,1.85) circle (0.091);
\draw[black!52] (0.73,0.34) to (0.73,1.76);
\filldraw[glowblue] (1.46,0.25) circle (0.091);
\filldraw[glowgold] (1.46,1.85) circle (0.091);
\draw[black!52] (1.46,0.34) to (1.46,1.76);
\filldraw[glowblue] (2.19,0.25) circle (0.091);
\filldraw[glowgold] (2.19,1.85) circle (0.091);
\draw[black!52] (2.19,0.34) to (2.19,1.76);
\node[] at (1.095,-0.26) {$t=0$};
\filldraw[glowblue] (3.55,0.25) circle (0.091);
\filldraw[glowgold] (3.55,1.85) circle (0.091);
\draw[black!52] (3.55,0.34) to (4.28,1.76);
\filldraw[glowblue] (4.28,0.25) circle (0.091);
\filldraw[glowgold] (4.28,1.85) circle (0.091);
\draw[black!52] (4.28,0.34) to (3.55,1.76);
\filldraw[glowblue] (5.01,0.25) circle (0.091);
\filldraw[glowgold] (5.01,1.85) circle (0.091);
\draw[black!52] (5.01,0.34) to (5.74,1.76);
\filldraw[glowblue] (5.74,0.25) circle (0.091);
\filldraw[glowgold] (5.74,1.85) circle (0.091);
\draw[black!52] (5.74,0.34) to (5.01,1.76);
\node[] at (4.645,-0.26) {$t=1$};
\filldraw[glowblue] (7.1,0.25) circle (0.091);
\filldraw[glowgold] (7.1,1.85) circle (0.091);
\draw[black!52] (7.1,0.34) to (8.56,1.76);
\filldraw[glowblue] (7.83,0.25) circle (0.091);
\filldraw[glowgold] (7.83,1.85) circle (0.091);
\draw[black!52] (7.83,0.34) to (9.29,1.76);
\filldraw[glowblue] (8.56,0.25) circle (0.091);
\filldraw[glowgold] (8.56,1.85) circle (0.091);
\draw[black!52] (8.56,0.34) to (7.1,1.76);
\filldraw[glowblue] (9.29,0.25) circle (0.091);
\filldraw[glowgold] (9.29,1.85) circle (0.091);
\draw[black!52] (9.29,0.34) to (7.83,1.76);
\node[] at (8.195,-0.26) {$t=2$};
\filldraw[glowblue] (10.65,0.25) circle (0.091);
\filldraw[glowgold] (10.65,1.85) circle (0.091);
\draw[black!52] (10.65,0.34) to (12.84,1.76);
\filldraw[glowblue] (11.38,0.25) circle (0.091);
\filldraw[glowgold] (11.38,1.85) circle (0.091);
\draw[black!52] (11.38,0.34) to (12.11,1.76);
\filldraw[glowblue] (12.11,0.25) circle (0.091);
\filldraw[glowgold] (12.11,1.85) circle (0.091);
\draw[black!52] (12.11,0.34) to (11.38,1.76);
\filldraw[glowblue] (12.84,0.25) circle (0.091);
\filldraw[glowgold] (12.84,1.85) circle (0.091);
\draw[black!52] (12.84,0.34) to (10.65,1.76);
\node[] at (11.745,-0.26) {$t=3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 14.}} A translation in $D=\mathbb F_2^2$ within one orbit. Read the site labels $0,1,2,3$ from left to right on both rows. Each character has the same multiplicity across the detector rows.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Maximality]\label{max}
There are at most $N$ fixed projections of rank one. Equality holds precisely for Fourier matrices of finite abelian groups, up to equivalence. There are at most $N-1$ readable matchings. Equality holds precisely for Walsh matrices up to equivalence.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Apply Theorem~\ref{structure} to $\Lambda(H)$ or to $\Gamma(H)$ when the order is $N$. The inner factors are phases, removable by row multiplication. Conversely the columns of a Fourier table act on one another by translation, and these multipliers are signs in the Walsh case.
\end{proof}

For real matrices the sign group can also be read from the binary Hadamard code. Replace $1,-1$ by $0,1$ in the columns and their negatives, and call the resulting set $C_H$. Its translation kernel consists of the words $u$ with $u+C_H=C_H$. Modulo the all-ones word, choose the representative with first bit $0$. It must preserve the columns with that bit, which are exactly the original columns. Thus
$$\Gamma(H)\simeq\{u:u+C_H=C_H\}/\langle\mathbf1\rangle$$
in additive notation. The rank and kernel of Hadamard codes were studied by Phelps, Rif\`a and Villanueva \cite{PRV,PRV2}. The full closure property for Sylvester matrices also appears in Mitrouli \cite{Mit}. We give the block argument for the gap in the real case since it explains the role of the phases.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Extra translations]\label{extras}
Suppose the matrix is in the form of Theorem~\ref{structure} for $D\subset\Gamma(H)$, with row $0$ dephased. Every element of $\Gamma(H)$ acts by a permutation $\tau$ of the form
$$\tau(t,y)=(t+g_y,\sigma y)$$
where $\sigma$ is a permutation of the orbit labels and $g_y\in D$. Such a map occurs precisely when
$$\chi(g_y)\frac{H_\chi(i,\sigma y)}{H_\chi(i,y)}$$
is a sign independent of $y$ for every $\chi,i$. The kernel of the action on the orbit labels is $D$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The permutation commutes with the translations, so its values on $(0,y)$ determine it in the stated form. Dividing the translated column by the original column gives the sign condition in both directions. If $\sigma$ is the identity, the characters separate the $g_y$, so they all coincide.
\end{proof}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[The real gap]\label{realgap}
Let $N=2^t s$ with $s$ odd. For a real Hadamard matrix of order $N$ which is not equivalent to Walsh we have
$$|\Gamma(H)|\le 2^{t-2}\le N/4$$
with equality throughout for a matrix of order $16$. In particular $N=4\ (8)$ and $N>4$ exclude all readable matchings.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Take $D=\Gamma(H)$ in Theorem~\ref{structure}. Its index $m$ is the order of a real Hadamard matrix. Index $1$ is excluded by Corollary~\ref{max}. At index $2$ the swap of the $2$ columns of every $H_\chi$ gives a further sign multiplier with $g_y=0$, a contradiction. Thus $4$ divides $m$. Since $D$ is an elementary abelian $2$-group its order divides $2^{t-2}$. At $t=2$ only the identity remains.

For equality take $D=\mathbb F_2^2$. Use $H_\chi=F_D$ for $3$ characters including the trivial one, and negate the column at $0$ in the remaining copy of $F_D$. The trivial character block requires $\sigma y=y+b$ by division of Walsh columns. The $2$ unchanged nontrivial blocks force $g_y$ constant, since their characters are independent. If $b\ne0$, the sign change in the last block contributes $-1$ on $\{0,b\}$ and $1$ on the complement, violating Proposition~\ref{extras}. Therefore $\Gamma(H)=D$.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 15.}} The example at order $16$. The bottom $4$ rows change at columns $0,4,8,12$. Exactly $3$ readable matchings remain in place of $15$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

In terms of the binary code, this is the bound $1+\dim_{\mathbb F_2}\Gamma(H)\le t-1$ on the kernel dimension. It agrees with the kernel results of Phelps, Rif\`a and Villanueva \cite{PRV,PRV2}. The orbit argument recovers the bound directly from the measurements.

The complex case already differs at order $4$. With $D=\mathbb Z_2$, $H_0=F_2$ and $H_1=F_2\operatorname{diag}(1,q)$, the swap condition fails for $q\ne\pm1$. Thus $|\Gamma|=2$ throughout the nonreal part of this family. For the full group $\Lambda$ the swap would require a single ratio $q$ up to sign to agree with $q^{-1}$ up to sign. This is possible exactly for $q^4=1$. At $q=\pm\mathrm i$ the multiplier lifting the swap has order $4$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Tensor products]
For any $2$ complex Hadamard matrices the column groups satisfy
$$\Lambda(H\otimes J)=\Lambda(H)\times\Lambda(J),\qquad \Gamma(H\otimes J)=\Gamma(H)\times\Gamma(J)$$
where a pair $(p,q)$ is identified with $p\otimes q$ and the reference rows are dephased.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Every multiplier is the quotient of the image of a fixed column by that column. For a tensor product the quotient factors as $p\otimes q$ where both first entries are $1$. Apply this product to every column. Restricting to the reference row of either factor shows that the multiplier on the other factor preserves its column set. The converse follows by tensoring. The same restrictions detect the sign condition.
\end{proof}

In particular, at every Walsh order $N\ge16$ there is a real example with $|\Gamma|=N/4$, obtained by tensoring the example of Corollary~\ref{realgap} with a Walsh matrix. For complex matrices tensoring the nonreal example of order $4$ with Walsh gives $|\Gamma|=N/2$.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Real order} & \textcolor{glowblue}{$12$} & \textcolor{glowblue}{$16$} & \textcolor{glowblue}{$20$} & \textcolor{glowblue}{$24$} & \textcolor{glowblue}{$28$} & \textcolor{glowblue}{$32$}\\
\hline
Upper bound on $|\Gamma|$ & $1$ & $4$ & $1$ & $2$ & $1$ & $8$\\
\hline
Readable matchings at most & $0$ & $3$ & $0$ & $1$ & $0$ & $7$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 6.}} The non-Walsh bound. At orders $12,20,28$ no matching is readable. Each matching, when available, uses half as many bonds as sites.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\section{Walsh measurements and rigidity}\label{direct}

Let $G=\mathbb{F}_2^r$, $r\ge1$, $N=2^r$ and write $x$ also for its integer label $\sum_{u=0}^{r-1}2^u x_u$. Addition within $G$ is bitwise. Write $\chi_s(x)=(-1)^{s\cdot x}$, $F_{sx}=\chi_s(x)/\sqrt N$. For a real stationary moment $C_{xy}=c(x+y)$, let $c(0)$ be known. A unit-modulus mask $z$ gives a flat unitary $U_z=F\operatorname{diag}(z)$ and the reading
$$y_s(z)=(U_z C U_z^*)_{ss}-c(0)$$
This is the case $H=\sqrt N F$ of Section~\ref{match}. The translation by $d\ne0$ pairs $x$ with $x+d$, and $c(d)$ is the common correlation on its pairs.

A physical realization of a single lag is the zero-field pair magnet on the bonds $\{x,x+d\}$. Mixtures obtained by first choosing a lag at random and then preparing its pair magnet are also stationary. Thus several small unknown correlations can already occur classically. For example, for $\sum_{d\ne0}|c(d)|<1$ choose $\rho$ strictly between this sum and $1$. Give each nonzero $c(d)$ the pair magnet of correlation $\rho\,sgn(c(d))$ with weight $|c(d)|/\rho$ and use independent fair spins with the remaining probability. This realizes all the prescribed values with $c(0)=1$.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,2.485) rectangle (0.3691,2.8276);
\fill[glowgold] (0.3825,2.485) rectangle (0.7516,2.8276);
\fill[black!7] (0.765,2.485) rectangle (1.1341,2.8276);
\fill[black!7] (1.1475,2.485) rectangle (1.5166,2.8276);
\fill[black!7] (1.53,2.485) rectangle (1.8991,2.8276);
\fill[black!7] (1.9125,2.485) rectangle (2.2816,2.8276);
\fill[black!7] (2.295,2.485) rectangle (2.6641,2.8276);
\fill[black!7] (2.6775,2.485) rectangle (3.0466,2.8276);
\fill[glowgold] (0,2.13) rectangle (0.3691,2.4726);
\fill[glowblue] (0.3825,2.13) rectangle (0.7516,2.4726);
\fill[black!7] (0.765,2.13) rectangle (1.1341,2.4726);
\fill[black!7] (1.1475,2.13) rectangle (1.5166,2.4726);
\fill[black!7] (1.53,2.13) rectangle (1.8991,2.4726);
\fill[black!7] (1.9125,2.13) rectangle (2.2816,2.4726);
\fill[black!7] (2.295,2.13) rectangle (2.6641,2.4726);
\fill[black!7] (2.6775,2.13) rectangle (3.0466,2.4726);
\fill[black!7] (0,1.775) rectangle (0.3691,2.1176);
\fill[black!7] (0.3825,1.775) rectangle (0.7516,2.1176);
\fill[glowblue] (0.765,1.775) rectangle (1.1341,2.1176);
\fill[glowgold] (1.1475,1.775) rectangle (1.5166,2.1176);
\fill[black!7] (1.53,1.775) rectangle (1.8991,2.1176);
\fill[black!7] (1.9125,1.775) rectangle (2.2816,2.1176);
\fill[black!7] (2.295,1.775) rectangle (2.6641,2.1176);
\fill[black!7] (2.6775,1.775) rectangle (3.0466,2.1176);
\fill[black!7] (0,1.42) rectangle (0.3691,1.7626);
\fill[black!7] (0.3825,1.42) rectangle (0.7516,1.7626);
\fill[glowgold] (0.765,1.42) rectangle (1.1341,1.7626);
\fill[glowblue] (1.1475,1.42) rectangle (1.5166,1.7626);
\fill[black!7] (1.53,1.42) rectangle (1.8991,1.7626);
\fill[black!7] (1.9125,1.42) rectangle (2.2816,1.7626);
\fill[black!7] (2.295,1.42) rectangle (2.6641,1.7626);
\fill[black!7] (2.6775,1.42) rectangle (3.0466,1.7626);
\fill[black!7] (0,1.065) rectangle (0.3691,1.4076);
\fill[black!7] (0.3825,1.065) rectangle (0.7516,1.4076);
\fill[black!7] (0.765,1.065) rectangle (1.1341,1.4076);
\fill[black!7] (1.1475,1.065) rectangle (1.5166,1.4076);
\fill[glowblue] (1.53,1.065) rectangle (1.8991,1.4076);
\fill[glowgold] (1.9125,1.065) rectangle (2.2816,1.4076);
\fill[black!7] (2.295,1.065) rectangle (2.6641,1.4076);
\fill[black!7] (2.6775,1.065) rectangle (3.0466,1.4076);
\fill[black!7] (0,0.71) rectangle (0.3691,1.0526);
\fill[black!7] (0.3825,0.71) rectangle (0.7516,1.0526);
\fill[black!7] (0.765,0.71) rectangle (1.1341,1.0526);
\fill[black!7] (1.1475,0.71) rectangle (1.5166,1.0526);
\fill[glowgold] (1.53,0.71) rectangle (1.8991,1.0526);
\fill[glowblue] (1.9125,0.71) rectangle (2.2816,1.0526);
\fill[black!7] (2.295,0.71) rectangle (2.6641,1.0526);
\fill[black!7] (2.6775,0.71) rectangle (3.0466,1.0526);
\fill[black!7] (0,0.355) rectangle (0.3691,0.6976);
\fill[black!7] (0.3825,0.355) rectangle (0.7516,0.6976);
\fill[black!7] (0.765,0.355) rectangle (1.1341,0.6976);
\fill[black!7] (1.1475,0.355) rectangle (1.5166,0.6976);
\fill[black!7] (1.53,0.355) rectangle (1.8991,0.6976);
\fill[black!7] (1.9125,0.355) rectangle (2.2816,0.6976);
\fill[glowblue] (2.295,0.355) rectangle (2.6641,0.6976);
\fill[glowgold] (2.6775,0.355) rectangle (3.0466,0.6976);
\fill[black!7] (0,0) rectangle (0.3691,0.3426);
\fill[black!7] (0.3825,0) rectangle (0.7516,0.3426);
\fill[black!7] (0.765,0) rectangle (1.1341,0.3426);
\fill[black!7] (1.1475,0) rectangle (1.5166,0.3426);
\fill[black!7] (1.53,0) rectangle (1.8991,0.3426);
\fill[black!7] (1.9125,0) rectangle (2.2816,0.3426);
\fill[glowgold] (2.295,0) rectangle (2.6641,0.3426);
\fill[glowblue] (2.6775,0) rectangle (3.0466,0.3426);
\node[] at (1.53,3.16) {$d=1$};
\fill[glowblue] (4.68,2.485) rectangle (5.0491,2.8276);
\fill[black!7] (5.0625,2.485) rectangle (5.4316,2.8276);
\fill[black!7] (5.445,2.485) rectangle (5.8141,2.8276);
\fill[glowgold] (5.8275,2.485) rectangle (6.1966,2.8276);
\fill[black!7] (6.21,2.485) rectangle (6.5791,2.8276);
\fill[black!7] (6.5925,2.485) rectangle (6.9616,2.8276);
\fill[black!7] (6.975,2.485) rectangle (7.3441,2.8276);
\fill[black!7] (7.3575,2.485) rectangle (7.7266,2.8276);
\fill[black!7] (4.68,2.13) rectangle (5.0491,2.4726);
\fill[glowblue] (5.0625,2.13) rectangle (5.4316,2.4726);
\fill[glowgold] (5.445,2.13) rectangle (5.8141,2.4726);
\fill[black!7] (5.8275,2.13) rectangle (6.1966,2.4726);
\fill[black!7] (6.21,2.13) rectangle (6.5791,2.4726);
\fill[black!7] (6.5925,2.13) rectangle (6.9616,2.4726);
\fill[black!7] (6.975,2.13) rectangle (7.3441,2.4726);
\fill[black!7] (7.3575,2.13) rectangle (7.7266,2.4726);
\fill[black!7] (4.68,1.775) rectangle (5.0491,2.1176);
\fill[glowgold] (5.0625,1.775) rectangle (5.4316,2.1176);
\fill[glowblue] (5.445,1.775) rectangle (5.8141,2.1176);
\fill[black!7] (5.8275,1.775) rectangle (6.1966,2.1176);
\fill[black!7] (6.21,1.775) rectangle (6.5791,2.1176);
\fill[black!7] (6.5925,1.775) rectangle (6.9616,2.1176);
\fill[black!7] (6.975,1.775) rectangle (7.3441,2.1176);
\fill[black!7] (7.3575,1.775) rectangle (7.7266,2.1176);
\fill[glowgold] (4.68,1.42) rectangle (5.0491,1.7626);
\fill[black!7] (5.0625,1.42) rectangle (5.4316,1.7626);
\fill[black!7] (5.445,1.42) rectangle (5.8141,1.7626);
\fill[glowblue] (5.8275,1.42) rectangle (6.1966,1.7626);
\fill[black!7] (6.21,1.42) rectangle (6.5791,1.7626);
\fill[black!7] (6.5925,1.42) rectangle (6.9616,1.7626);
\fill[black!7] (6.975,1.42) rectangle (7.3441,1.7626);
\fill[black!7] (7.3575,1.42) rectangle (7.7266,1.7626);
\fill[black!7] (4.68,1.065) rectangle (5.0491,1.4076);
\fill[black!7] (5.0625,1.065) rectangle (5.4316,1.4076);
\fill[black!7] (5.445,1.065) rectangle (5.8141,1.4076);
\fill[black!7] (5.8275,1.065) rectangle (6.1966,1.4076);
\fill[glowblue] (6.21,1.065) rectangle (6.5791,1.4076);
\fill[black!7] (6.5925,1.065) rectangle (6.9616,1.4076);
\fill[black!7] (6.975,1.065) rectangle (7.3441,1.4076);
\fill[glowgold] (7.3575,1.065) rectangle (7.7266,1.4076);
\fill[black!7] (4.68,0.71) rectangle (5.0491,1.0526);
\fill[black!7] (5.0625,0.71) rectangle (5.4316,1.0526);
\fill[black!7] (5.445,0.71) rectangle (5.8141,1.0526);
\fill[black!7] (5.8275,0.71) rectangle (6.1966,1.0526);
\fill[black!7] (6.21,0.71) rectangle (6.5791,1.0526);
\fill[glowblue] (6.5925,0.71) rectangle (6.9616,1.0526);
\fill[glowgold] (6.975,0.71) rectangle (7.3441,1.0526);
\fill[black!7] (7.3575,0.71) rectangle (7.7266,1.0526);
\fill[black!7] (4.68,0.355) rectangle (5.0491,0.6976);
\fill[black!7] (5.0625,0.355) rectangle (5.4316,0.6976);
\fill[black!7] (5.445,0.355) rectangle (5.8141,0.6976);
\fill[black!7] (5.8275,0.355) rectangle (6.1966,0.6976);
\fill[black!7] (6.21,0.355) rectangle (6.5791,0.6976);
\fill[glowgold] (6.5925,0.355) rectangle (6.9616,0.6976);
\fill[glowblue] (6.975,0.355) rectangle (7.3441,0.6976);
\fill[black!7] (7.3575,0.355) rectangle (7.7266,0.6976);
\fill[black!7] (4.68,0) rectangle (5.0491,0.3426);
\fill[black!7] (5.0625,0) rectangle (5.4316,0.3426);
\fill[black!7] (5.445,0) rectangle (5.8141,0.3426);
\fill[black!7] (5.8275,0) rectangle (6.1966,0.3426);
\fill[glowgold] (6.21,0) rectangle (6.5791,0.3426);
\fill[black!7] (6.5925,0) rectangle (6.9616,0.3426);
\fill[black!7] (6.975,0) rectangle (7.3441,0.3426);
\fill[glowblue] (7.3575,0) rectangle (7.7266,0.3426);
\node[] at (6.21,3.16) {$d=3$};
\fill[glowblue] (9.36,2.485) rectangle (9.7291,2.8276);
\fill[black!7] (9.7425,2.485) rectangle (10.1116,2.8276);
\fill[black!7] (10.125,2.485) rectangle (10.4941,2.8276);
\fill[black!7] (10.5075,2.485) rectangle (10.8766,2.8276);
\fill[black!7] (10.89,2.485) rectangle (11.2591,2.8276);
\fill[black!7] (11.2725,2.485) rectangle (11.6416,2.8276);
\fill[black!7] (11.655,2.485) rectangle (12.0241,2.8276);
\fill[glowgold] (12.0375,2.485) rectangle (12.4066,2.8276);
\fill[black!7] (9.36,2.13) rectangle (9.7291,2.4726);
\fill[glowblue] (9.7425,2.13) rectangle (10.1116,2.4726);
\fill[black!7] (10.125,2.13) rectangle (10.4941,2.4726);
\fill[black!7] (10.5075,2.13) rectangle (10.8766,2.4726);
\fill[black!7] (10.89,2.13) rectangle (11.2591,2.4726);
\fill[black!7] (11.2725,2.13) rectangle (11.6416,2.4726);
\fill[glowgold] (11.655,2.13) rectangle (12.0241,2.4726);
\fill[black!7] (12.0375,2.13) rectangle (12.4066,2.4726);
\fill[black!7] (9.36,1.775) rectangle (9.7291,2.1176);
\fill[black!7] (9.7425,1.775) rectangle (10.1116,2.1176);
\fill[glowblue] (10.125,1.775) rectangle (10.4941,2.1176);
\fill[black!7] (10.5075,1.775) rectangle (10.8766,2.1176);
\fill[black!7] (10.89,1.775) rectangle (11.2591,2.1176);
\fill[glowgold] (11.2725,1.775) rectangle (11.6416,2.1176);
\fill[black!7] (11.655,1.775) rectangle (12.0241,2.1176);
\fill[black!7] (12.0375,1.775) rectangle (12.4066,2.1176);
\fill[black!7] (9.36,1.42) rectangle (9.7291,1.7626);
\fill[black!7] (9.7425,1.42) rectangle (10.1116,1.7626);
\fill[black!7] (10.125,1.42) rectangle (10.4941,1.7626);
\fill[glowblue] (10.5075,1.42) rectangle (10.8766,1.7626);
\fill[glowgold] (10.89,1.42) rectangle (11.2591,1.7626);
\fill[black!7] (11.2725,1.42) rectangle (11.6416,1.7626);
\fill[black!7] (11.655,1.42) rectangle (12.0241,1.7626);
\fill[black!7] (12.0375,1.42) rectangle (12.4066,1.7626);
\fill[black!7] (9.36,1.065) rectangle (9.7291,1.4076);
\fill[black!7] (9.7425,1.065) rectangle (10.1116,1.4076);
\fill[black!7] (10.125,1.065) rectangle (10.4941,1.4076);
\fill[glowgold] (10.5075,1.065) rectangle (10.8766,1.4076);
\fill[glowblue] (10.89,1.065) rectangle (11.2591,1.4076);
\fill[black!7] (11.2725,1.065) rectangle (11.6416,1.4076);
\fill[black!7] (11.655,1.065) rectangle (12.0241,1.4076);
\fill[black!7] (12.0375,1.065) rectangle (12.4066,1.4076);
\fill[black!7] (9.36,0.71) rectangle (9.7291,1.0526);
\fill[black!7] (9.7425,0.71) rectangle (10.1116,1.0526);
\fill[glowgold] (10.125,0.71) rectangle (10.4941,1.0526);
\fill[black!7] (10.5075,0.71) rectangle (10.8766,1.0526);
\fill[black!7] (10.89,0.71) rectangle (11.2591,1.0526);
\fill[glowblue] (11.2725,0.71) rectangle (11.6416,1.0526);
\fill[black!7] (11.655,0.71) rectangle (12.0241,1.0526);
\fill[black!7] (12.0375,0.71) rectangle (12.4066,1.0526);
\fill[black!7] (9.36,0.355) rectangle (9.7291,0.6976);
\fill[glowgold] (9.7425,0.355) rectangle (10.1116,0.6976);
\fill[black!7] (10.125,0.355) rectangle (10.4941,0.6976);
\fill[black!7] (10.5075,0.355) rectangle (10.8766,0.6976);
\fill[black!7] (10.89,0.355) rectangle (11.2591,0.6976);
\fill[black!7] (11.2725,0.355) rectangle (11.6416,0.6976);
\fill[glowblue] (11.655,0.355) rectangle (12.0241,0.6976);
\fill[black!7] (12.0375,0.355) rectangle (12.4066,0.6976);
\fill[glowgold] (9.36,0) rectangle (9.7291,0.3426);
\fill[black!7] (9.7425,0) rectangle (10.1116,0.3426);
\fill[black!7] (10.125,0) rectangle (10.4941,0.3426);
\fill[black!7] (10.5075,0) rectangle (10.8766,0.3426);
\fill[black!7] (10.89,0) rectangle (11.2591,0.3426);
\fill[black!7] (11.2725,0) rectangle (11.6416,0.3426);
\fill[black!7] (11.655,0) rectangle (12.0241,0.3426);
\fill[glowblue] (12.0375,0) rectangle (12.4066,0.3426);
\node[] at (10.89,3.16) {$d=7$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 16.}} Ising pairs on $8$ sites. The moment matrices have diagonal $1$ in blue and correlation $1/2$ on the matched bonds in gold. One can mix these preparations.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Partition $G-\{0\}$ into $b$ nonempty classes $C_a$ and set $c(d)=\theta_a$ for $d\in C_a$. The entries of $\theta$ are the unknown parameters. A setting is direct for class $a$ if each output is $\theta_a$ up to a known sign. We measure gain by the least singular value of the real linear map from the class values to the retained readings, in Euclidean norms.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
If $c(0)>0$, then even for positive definite stationary inputs at least $b$ fixed scalar readings are necessary to identify all class values.
\end{proposition}

\begin{proof}
At $\theta=0$ the moment matrix is $c(0)I$. Small variations in every class preserve positive definiteness. Fewer than $b$ linear readings have a common nonzero kernel direction, so a sufficiently small variation in that direction is invisible.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

We first determine the full row of coefficients of a surviving detector.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{reading}
For each detector $s$ we have
$$y_s(z)=\sum_{d\ne0}\chi_s(d)c(d)R_z(d),\qquad R_z(d)=\frac1N\sum_x z(x)\overline{z(x+d)}$$
where $R_z$ is real and $R_z(0)=1$. In particular the coefficient of $\theta_a$ is $\sum_{d\in C_a}\chi_s(d)R_z(d)$.
\end{lemma}

\begin{proof}
The diagonal entry before subtraction is
$$\frac1N\sum_{x,y}\chi_s(x+y)c(x+y)z(x)\overline{z(y)}$$
by the definition of the Walsh matrix. Set $d=x+y$ and sum first over $x$. At $d=0$ the unit moduli give $c(0)$. Translation by $d$ interchanges the $2$ ends of each summand in the autocorrelation, so it equals its complex conjugate. Grouping the other lags by class proves the formula.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

For a fixed $a$, Fourier inversion on the detector labels recovers the function supported on $C_a$ with values $R_z(d)$ from the column of coefficients of $\theta_a$. In particular, if this column vanishes for every detector, each of those lag correlations vanishes. The relation with the power spectrum is
$$\left|\sum_x\chi_s(x)z(x)\right|^2=N\sum_d\chi_s(d)R_z(d)$$
by the same expansion with every lag given weight one.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{directmask}
For each $d_0\ne0$, a fourth-root mask gives $y_s(z)=\chi_s(d_0)c(d_0)$ for every $s$. Thus one representative from each class provides $b$ direct readings with gain one.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
To select $d_0\ne0$ take binary coordinates $u$ in a basis starting with $d_0$ and number the coordinates from $1$. Set
$$z(x)=\mathrm{i}^{u_2+\ldots+u_r}$$
Translation by $d_0$ leaves $z$ unchanged. Every other nonzero translation flips at least one of the coordinates from $2$ through $r$. In the product average over those bits a flipped coordinate contributes $(\mathrm{i}+\overline{\mathrm{i}})/2=0$. Thus $R_z$ is the indicator of $\{0,d_0\}$.

Choosing one representative per class gives a diagonal sign matrix for every set of detectors. The reading formula of Lemma~\ref{reading} gives the claimed gain in class-value coordinates.
\end{proof}

This mask brings the chosen bond into phase at every detector, up to its known sign. On every other family of bonds the relative phases cancel when summed over the sites. The spin correlations on those bonds can therefore change with temperature without requiring any new calibration.

The gain changes if the coordinates are rescaled by orbit sizes. The script \texttt{check\_XII.py} tests single-lag masks through $128$ sites.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.069,0) rectangle (0.4235,1.77);
\node[] at (0.2462,-0.28) {$0$};
\fill[glowblue] (0.5615,0) rectangle (0.9161,1.77);
\node[] at (0.7388,-0.28) {$1$};
\fill[glowblue] (1.0539,0) rectangle (1.4085,1.77);
\node[] at (1.2312,-0.28) {$2$};
\fill[glowblue] (1.5465,0) rectangle (1.9011,1.77);
\node[] at (1.7237,-0.28) {$3$};
\fill[glowblue] (2.0389,0) rectangle (2.3935,1.77);
\node[] at (2.2163,-0.28) {$4$};
\fill[glowblue] (2.5314,0) rectangle (2.8861,1.77);
\node[] at (2.7087,-0.28) {$5$};
\fill[glowblue] (3.0239,0) rectangle (3.3785,1.77);
\node[] at (3.2012,-0.28) {$6$};
\fill[glowblue] (3.5164,0) rectangle (3.871,1.77);
\node[] at (3.6938,-0.28) {$7$};
\draw[black!55] (0,0) to (3.94,0);
\node[] at (1.97,2.09) {No mask};
\fill[glowblue] (4.899,0) rectangle (5.2535,1.77);
\node[] at (5.0762,-0.28) {$0$};
\fill[glowblue] (5.3914,0) rectangle (5.746,1.77);
\node[] at (5.5687,-0.28) {$1$};
\node[] at (6.0613,-0.28) {$2$};
\node[] at (6.5537,-0.28) {$3$};
\fill[glowblue] (6.8689,0) rectangle (7.2235,1.77);
\node[] at (7.0463,-0.28) {$4$};
\fill[glowblue] (7.3614,0) rectangle (7.716,1.77);
\node[] at (7.5388,-0.28) {$5$};
\node[] at (8.0312,-0.28) {$6$};
\node[] at (8.5237,-0.28) {$7$};
\draw[black!55] (4.83,0) to (8.77,0);
\node[] at (6.8,2.09) {One quarter turn};
\fill[glowblue] (9.7289,0) rectangle (10.0835,1.77);
\node[] at (9.9062,-0.28) {$0$};
\fill[glowblue] (10.2215,0) rectangle (10.5761,1.77);
\node[] at (10.3987,-0.28) {$1$};
\node[] at (10.8912,-0.28) {$2$};
\node[] at (11.3837,-0.28) {$3$};
\node[] at (11.8763,-0.28) {$4$};
\node[] at (12.3688,-0.28) {$5$};
\node[] at (12.8613,-0.28) {$6$};
\node[] at (13.3537,-0.28) {$7$};
\draw[black!55] (9.66,0) to (13.6,0);
\node[] at (11.63,2.09) {Two quarter turns};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 17.}} Stepwise isolation of lag $1$. The bars give $R_z(d)$ including $d=0$. A quarter turn controlled by each successive bit suppresses half the remaining lags.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{signmask}
An individual nonzero lag can be isolated with gain one on the unrestricted stationary model by a real sign mask exactly when $r$ is odd.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Suppose $r$ is odd. In the coordinates starting with $d_0$ put
$$z(x)=(-1)^{u_2u_3+\ldots+u_{r-1}u_r}$$
A shift outside the first line yields a nonconstant linear sign times a constant.

For even $r$ no real sign mask can have $R_z$ supported on the line with $|R_z(d_0)|=1$. In fact its squared unnormalized Walsh coefficients would be $N(1\pm\chi_s(d_0))$, by the power spectrum identity. A nonzero one would equal $2N$, which is not an integer square. This obstruction concerns exact isolation with unit gain on unrestricted lags.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Binary dimension $r$} & \textcolor{glowblue}{$1$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$6$} & \textcolor{glowblue}{$7$}\\
\hline
Sites & $2$ & $4$ & $8$ & $16$ & $32$ & $64$ & $128$\\
\hline
Sign mask & yes & no & yes & no & yes & no & yes\\
\hline
Fourth roots & yes & yes & yes & yes & yes & yes & yes\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 7.}} Which phase alphabets can isolate one lag with unit gain? The obstruction for signs is the parity of the number of free bits.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The quotient by the selected line explains both constructions. A function of modulus one on a finite abelian group is called bent if its normalized Fourier transform has modulus one at every character. See Logachev, Sal'nikov and Yashchenko \cite{LSY} and, for $4$ phases on a binary group, Schmidt \cite{Schmidt}.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[All masks for a single lag]\label{bent}
On the full stationary model the masks isolating $d_0$ with unit gain are exactly
$$z(td_0+y)=\eta^t f(y),\qquad t\in\mathbb F_2,\quad \eta\in\{1,-1\}$$
where $y$ runs over a complement of the line and $f$ is bent on that complement.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Unit gain forces $z(x+d_0)=\eta z(x)$ by equality in the triangle inequality. The required zero coefficients reduce to zero autocorrelation of $f$ at every nonzero lag on the complement. The power spectrum formula following Lemma~\ref{reading} gives the equivalence. Conversely the factored autocorrelation has exactly the required support and values.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!32] (0,0.66) circle (0.47);
\draw[black!19] (-0.4512,0.66) to (0.4512,0.66);
\draw[black!19] (0,0.2088) to (0,1.1112);
\draw[glowblue,line width=1.02pt,->,>=stealth] (0,0.66) to (0.4512,0.66);
\filldraw[fill=white,draw=black!32] (1.34,0.66) circle (0.47);
\draw[black!19] (0.8888,0.66) to (1.7912,0.66);
\draw[black!19] (1.34,0.2088) to (1.34,1.1112);
\draw[glowblue,line width=1.02pt,->,>=stealth] (1.34,0.66) to (1.7912,0.66);
\filldraw[fill=white,draw=black!32] (2.68,0.66) circle (0.47);
\draw[black!19] (2.2288,0.66) to (3.1312,0.66);
\draw[black!19] (2.68,0.2088) to (2.68,1.1112);
\draw[glowblue,line width=1.02pt,->,>=stealth] (2.68,0.66) to (3.1312,0.66);
\filldraw[fill=white,draw=black!32] (4.02,0.66) circle (0.47);
\draw[black!19] (3.5688,0.66) to (4.4712,0.66);
\draw[black!19] (4.02,0.2088) to (4.02,1.1112);
\draw[glowblue,line width=1.02pt,->,>=stealth] (4.02,0.66) to (3.5688,0.66);
\fill[glowblue] (0.1715,1.52) rectangle (1.0535,2.38);
\fill[glowblue] (1.3965,1.52) rectangle (2.2785,2.38);
\fill[glowblue] (2.6215,1.52) rectangle (3.5035,2.38);
\fill[glowblue] (3.8465,1.52) rectangle (4.7285,2.38);
\draw[black!55] (0,1.52) to (4.9,1.52);
\node[] at (2.45,2.7) {Sign mask};
\filldraw[fill=white,draw=black!32] (7.1,0.66) circle (0.47);
\draw[black!19] (6.6488,0.66) to (7.5512,0.66);
\draw[black!19] (7.1,0.2088) to (7.1,1.1112);
\draw[glowgold,line width=1.02pt,->,>=stealth] (7.1,0.66) to (7.5512,0.66);
\filldraw[fill=white,draw=black!32] (8.44,0.66) circle (0.47);
\draw[black!19] (7.9888,0.66) to (8.8912,0.66);
\draw[black!19] (8.44,0.2088) to (8.44,1.1112);
\draw[glowgold,line width=1.02pt,->,>=stealth] (8.44,0.66) to (8.44,1.1112);
\filldraw[fill=white,draw=black!32] (9.78,0.66) circle (0.47);
\draw[black!19] (9.3288,0.66) to (10.2312,0.66);
\draw[black!19] (9.78,0.2088) to (9.78,1.1112);
\draw[glowgold,line width=1.02pt,->,>=stealth] (9.78,0.66) to (9.78,1.1112);
\filldraw[fill=white,draw=black!32] (11.12,0.66) circle (0.47);
\draw[black!19] (10.6688,0.66) to (11.5712,0.66);
\draw[black!19] (11.12,0.2088) to (11.12,1.1112);
\draw[glowgold,line width=1.02pt,->,>=stealth] (11.12,0.66) to (10.6688,0.66);
\fill[glowblue] (7.2715,1.52) rectangle (8.1535,2.38);
\fill[glowblue] (8.4965,1.52) rectangle (9.3785,2.38);
\fill[glowblue] (9.7215,1.52) rectangle (10.6035,2.38);
\fill[glowblue] (10.9465,1.52) rectangle (11.8285,2.38);
\draw[black!55] (7.1,1.52) to (12,1.52);
\node[] at (9.55,2.7) {Quarter turns};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 18.}} Two masks on a quotient of order $4$. The arrows are the values of $f$. Above them are the absolute values of its normalized Walsh transform, all equal to $1$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

In the sign case write $z(x)=(-1)^{g(x)}$. A direction $d$ is a linear structure of the Boolean function $g$ if $g(x+d)+g(x)$ is constant. These directions form a subspace, and are exactly the lags with $|R_z(d)|=1$. In the terminology of Carlet \cite{Carlet}, a function is partially bent when every derivative outside that subspace is balanced, meaning that its $2$ values occur equally often. Proposition~\ref{bent} identifies the direct sign masks with this case for the prescribed one-dimensional subspace of linear structures.

We now keep the sites labeled by $G$ but allow an arbitrary Hadamard matrix $H$, with reference row dephased. Write $h_s(x)=H_{sx}$ and use the normalized norm $\|f\|_2^2=N^{-1}\sum_x|f(x)|^2$ for functions on $G$. For the translation $T_d x=x+d$ the coefficient of $c(d)$ is
$$b_s(T_d,z)=R_{h_sz}(d)$$
where multiplication is pointwise. We ask how the simultaneous availability of such coefficients restricts the rows of $H$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Walsh rigidity]\label{rigid}
Suppose for each nonzero $d\in G$ some mask $z_d$ satisfies
$$|b_s(T_d,z_d)|\ge1-\varepsilon\quad\text{for all }s,\qquad 0\le\varepsilon<\frac{1-1/\sqrt2}{4}$$
with no restriction on the other coefficients. Then for a permutation $\sigma$ of the character labels and phases $\alpha_s$ one has
$$\|h_s-\alpha_s\chi_{\sigma(s)}\|_2\le\sqrt{8\varepsilon}$$
for every $s$. In particular exact direct readings of all individual lags exist if and only if the rows after dephasing are the Walsh characters up to order and phases.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For a fixed $d$ choose the sign $\eta_s$ of the response at $s$. Since it is a real average we have
$$\|T_d(h_s z_d)-\eta_s h_s z_d\|_2^2\le2\varepsilon$$
where $T_d f(x)=f(x+d)$. At row $0$ this bounds the change of the mask itself. Taking the quotient by that row and using the triangle inequality gives
$$\|T_d h_s-\eta_s\eta_0 h_s\|_2\le2\sqrt{2\varepsilon},\qquad |R_{h_s}(d)|\ge1-4\varepsilon$$
since all factors have modulus one.

Expand $h_s=\sum_j a_j\chi_j$ and set $p_j=|a_j|^2$. The $p_j$ sum to one. We have $R_{h_s}(d)=\sum_j p_j\chi_j(d)$ and therefore
$$\max_j p_j\ge\sum_j p_j^2=\frac1N\sum_d |R_{h_s}(d)|^2\ge(1-4\varepsilon)^2$$
by orthogonality. This exceeds $1/2$. By Bessel's inequality no character can be selected by $2$ orthogonal rows. Choosing the phase of a largest coefficient gives squared distance $2-2\max_j|a_j|\le8\varepsilon$.

At $\varepsilon=0$ this proves necessity with the given site labels. Conversely the row phases cancel from intensities and Proposition~\ref{directmask} provides the required masks after a row permutation.
\end{proof}

An arbitrary permutation of the columns preserves the number of readable matchings. It can change which matchings are the prescribed translations. This accounts for the distinction between Theorem~\ref{rigid} and Corollary~\ref{max}.

The estimates have a converse for approximate measurements. Suppose the maximum row distance in the theorem is at most $\delta$. Use a Walsh mask for lag $d$. The masked character is an exact eigenvector of $T_d$ with sign $\eta$, so the masked row $f$ satisfies $\|T_df-\eta f\|_2\le2\delta$. Hence the desired signed response is at least $1-2\delta^2$. For any other nonzero lag the response has modulus at most $2\delta$, by expanding the difference of the $2$ autocorrelations and applying Cauchy-Schwarz.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8,0);
\node[anchor=east] at (-0.025,0) {$0.5$};
\draw[black!17] (0,1.2) to (8,1.2);
\node[anchor=east] at (-0.025,1.2) {$0.75$};
\draw[black!17] (0,2.4) to (8,2.4);
\node[anchor=east] at (-0.025,2.4) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (1.6,0) to (1.6,-0.065);
\node[anchor=north] at (1.6,-0.07) {$0.1$};
\draw[black!55] (3.2,0) to (3.2,-0.065);
\node[anchor=north] at (3.2,-0.07) {$0.2$};
\draw[black!55] (4.8,0) to (4.8,-0.065);
\node[anchor=north] at (4.8,-0.07) {$0.3$};
\draw[black!55] (6.4,0) to (6.4,-0.065);
\node[anchor=north] at (6.4,-0.07) {$0.4$};
\draw[black!55] (8,0) to (8,-0.065);
\node[anchor=north] at (8,-0.07) {$0.5$};
\draw[black!55] (0,0) to (8,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (8.02,0) {$\delta$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.4) (0.1,2.3996) (0.2,2.3985) (0.3,2.3966) (0.4,2.394) (0.5,2.3906) (0.6,2.3865) (0.7,2.3816) (0.8,2.376) (0.9,2.3696) (1,2.3625) (1.1,2.3546) (1.2,2.346) (1.3,2.3366) (1.4,2.3265) (1.5,2.3156) (1.6,2.304) (1.7,2.2916) (1.8,2.2785) (1.9,2.2646) (2,2.25) (2.1,2.2346) (2.2,2.2185) (2.3,2.2016) (2.4,2.184) (2.5,2.1656) (2.6,2.1465) (2.7,2.1266) (2.8,2.106) (2.9,2.0846) (3,2.0625) (3.1,2.0396) (3.2,2.016) (3.3,1.9916) (3.4,1.9665) (3.5,1.9406) (3.6,1.914) (3.7,1.8866) (3.8,1.8585) (3.9,1.8296) (4,1.8) (4.1,1.7696) (4.2,1.7385) (4.3,1.7066) (4.4,1.674) (4.5,1.6406) (4.6,1.6065) (4.7,1.5716) (4.8,1.536) (4.9,1.4996) (5,1.4625) (5.1,1.4246) (5.2,1.386) (5.3,1.3466) (5.4,1.3065) (5.5,1.2656) (5.6,1.224) (5.7,1.1816) (5.8,1.1385) (5.9,1.0946) (6,1.05) (6.1,1.0046) (6.2,0.9585) (6.3,0.9116) (6.4,0.864) (6.5,0.8156) (6.6,0.7665) (6.7,0.7166) (6.8,0.666) (6.9,0.6146) (7,0.5625) (7.1,0.5096) (7.2,0.456) (7.3,0.4016) (7.4,0.3465) (7.5,0.2906) (7.6,0.234) (7.7,0.1766) (7.8,0.1185) (7.9,0.0596) (8,0)};
\draw[glowblue,line width=1.1pt] (8.65,1.32) to (9.32,1.32);
\node[anchor=west] at (9.45,1.32) {Guaranteed gain};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 19.}} Lower bound $1-2\delta^2$ on the selected response in absolute value when every row is within $\delta$ of the corresponding Walsh character up to phase.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Testing fewer translations]
Let $\nu$ be a probability on the binary group and put
$$\gamma=1-\max_{j\ne0}\sum_d\nu(d)\chi_j(d)>0$$
so the support generates the group. Suppose masks satisfy
$$\sum_d \nu(d)\big(1-|b_s(T_d,z_d)|\big)\le\varepsilon$$
for every row, with the coefficient at $0$ taken to be $1$. If $8\varepsilon/\gamma<1/2$, the rows can be matched with distinct characters up to phases with squared distances at most
$$2-2\sqrt{1-8\varepsilon/\gamma}$$
in the normalized norm.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Write $e_s(d)=1-|b_s(T_d,z_d)|$. The row quotient estimate in Theorem~\ref{rigid} gives
$$1-|R_{h_s}(d)|^2\le 2\big(\sqrt{e_s(d)}+\sqrt{e_0(d)}\big)^2\le4(e_s(d)+e_0(d))$$
so the mean loss is at most $8\varepsilon$. In the character expansion the same mean loss equals
$$\sum_{j,k}p_jp_k\left(1-\sum_d\nu(d)\chi_{j+k}(d)\right)\ge\gamma\left(1-\sum_jp_j^2\right)$$
by separation of the terms $j=k$. The selection and phase argument now applies.
\end{proof}

For the uniform measure on a basis of $r$ translations one has $\gamma=2/r$, since a nontrivial character changes sign at least once and can change sign exactly once. In particular exact unit response on a basis forces the entire Walsh table. More generally the coefficient $\gamma$ stays away from zero on some lists of length proportional to $r$. Indeed, sample $k$ uniform translations independently. For a fixed nontrivial character the probability that the sample mean exceeds $1/2$ is at most
$$e^{-k/4}\cosh(1/2)^k\le e^{-k/8}$$
by the exponential moment bound $\cosh(t)\le e^{t^2/2}$. Summing over the $2^r-1$ nontrivial characters proves existence for $k\ge 8r$ with $\gamma\ge1/2$.

\section{Isolation under deformations}

When only a subgroup of translations is readable, what can be done without knowing the other correlations? In the fixed binary labeling put
$$D=\{d\in G:H_{s,x+d}=\varepsilon_s(d)H_{sx}\text{ for every }s,x,\quad\varepsilon_s(d)=\pm1\}$$
for the dephased matrix. The set $D$ is a subgroup, since the signs multiply under composition. By Theorem~\ref{group} it consists of $0$ and all the readable translations. The requirement of a direct reading imposes additional orthogonality conditions.

Write $G=D\oplus W$ and $d=\dim D$, $r=\dim G$. In these coordinates Theorem~\ref{structure} gives
$$H_{\alpha i,ty}=\chi_\alpha(t) H_\alpha(i,y),\qquad (t,y)\in D\oplus W$$
with arbitrary Hadamard blocks on $W$. We allow $D$ to be any specified subgroup of readable translations in this representation, including cases with more translations at special parameter values.

Think of the magnet as an array of smaller samples. The coupling from each sample to the detectors can be poorly known. To select a correlation within a sample we have to remove the contributions from other samples too, even when their spins are correlated with ours. The free coordinates in $D$ allow this by imposing phases that cancel on summing over translates of unwanted bonds.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Transferring a smaller Walsh measurement]\label{lift}
Fix $V\subset D$ of dimension $v\ge1$. Suppose
$$v\le 2d-r$$
and take any phase mask $f$ on $V$. There is a mask $z$ on $G$, formed using only the values of $f$ times $4$th roots of unity, such that for every choice of the blocks and every stationary moment
$$y_{\alpha i}(z)=\sum_{b\in V-\{0\}}\chi_\alpha(b)c(b)R_f(b)$$
where $R_f$ uses the normalized average on $V$. Thus every coefficient outside $V$ vanishes, and each detector of the smaller problem occurs $2^{r-v}$ times. If $r-v$ is even, only sign changes of the values of $f$ are needed.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Write $D=V\oplus U\oplus E$ with $\dim U=\dim W$. Such a choice is possible by the inequality. Identify $U$ with the dual of $W$ and put
$$z(b,u,l,y)=f(b)(-1)^{u\cdot y}g(l)$$
where $g$ has zero autocorrelation off zero on $E$. In the coefficient at shift $(b',u',l',y')$ the factor from the block depends only on $y$, and the factor from the character on $D$ is a constant sign. The bilinear part of the mask contributes
$$(-1)^{u\cdot y'+u'\cdot y+u'\cdot y'}$$
so averaging over $u$ kills $y'\ne0$. At $y'=0$ the block factors cancel, and averaging over $y$ kills $u'\ne0$. Averaging over $l$ kills $l'\ne0$. The remaining average is exactly the one on $V$.

For an even number of coordinates in $E$ use the quadratic sign mask pairing successive bits, as in Proposition~\ref{signmask}. For an odd number use the same pairs and multiply by $\mathrm i$ raised to the last bit. Here $\dim E=2d-r-v$ has the parity of $r-v$. Finally each character of $V$ has $2^{d-v}$ extensions, each occurring $2^{r-d}$ times.
\end{proof}

For example, take $d=5$, $r=6$, $v=4$. A family of arbitrary Hadamard blocks of size $2$ now gives the entire $16$-site Walsh experiment inside a $64$-site experiment. All the remaining lags can vary independently. In particular any inverse norm computed for the smaller readings in the retained coordinates is unchanged, since the sets of possible measurement rows coincide.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,1.8) rectangle (0.579,2.379);
\fill[glowgold] (0.6,1.8) rectangle (1.179,2.379);
\fill[glowgold] (1.2,1.8) rectangle (1.779,2.379);
\fill[glowblue] (1.8,1.8) rectangle (2.379,2.379);
\fill[glowblue] (2.4,1.8) rectangle (2.979,2.379);
\fill[glowgold] (3,1.8) rectangle (3.579,2.379);
\fill[glowgold] (3.6,1.8) rectangle (4.179,2.379);
\fill[glowblue] (4.2,1.8) rectangle (4.779,2.379);
\fill[glowblue] (4.8,1.8) rectangle (5.379,2.379);
\fill[glowgold] (5.4,1.8) rectangle (5.979,2.379);
\fill[glowgold] (6,1.8) rectangle (6.579,2.379);
\fill[glowblue] (6.6,1.8) rectangle (7.179,2.379);
\fill[glowblue] (7.2,1.8) rectangle (7.779,2.379);
\fill[glowgold] (7.8,1.8) rectangle (8.379,2.379);
\fill[glowgold] (8.4,1.8) rectangle (8.979,2.379);
\fill[glowblue] (9,1.8) rectangle (9.579,2.379);
\fill[glowblue] (0,1.2) rectangle (0.579,1.779);
\fill[glowgold] (0.6,1.2) rectangle (1.179,1.779);
\fill[glowgold] (1.2,1.2) rectangle (1.779,1.779);
\fill[glowblue] (1.8,1.2) rectangle (2.379,1.779);
\fill[glowblue] (2.4,1.2) rectangle (2.979,1.779);
\fill[glowgold] (3,1.2) rectangle (3.579,1.779);
\fill[glowgold] (3.6,1.2) rectangle (4.179,1.779);
\fill[glowblue] (4.2,1.2) rectangle (4.779,1.779);
\fill[glowblue] (4.8,1.2) rectangle (5.379,1.779);
\fill[glowgold] (5.4,1.2) rectangle (5.979,1.779);
\fill[glowgold] (6,1.2) rectangle (6.579,1.779);
\fill[glowblue] (6.6,1.2) rectangle (7.179,1.779);
\fill[glowblue] (7.2,1.2) rectangle (7.779,1.779);
\fill[glowgold] (7.8,1.2) rectangle (8.379,1.779);
\fill[glowgold] (8.4,1.2) rectangle (8.979,1.779);
\fill[glowblue] (9,1.2) rectangle (9.579,1.779);
\fill[glowblue] (0,0.6) rectangle (0.579,1.179);
\fill[glowgold] (0.6,0.6) rectangle (1.179,1.179);
\fill[glowgold] (1.2,0.6) rectangle (1.779,1.179);
\fill[glowblue] (1.8,0.6) rectangle (2.379,1.179);
\fill[glowblue] (2.4,0.6) rectangle (2.979,1.179);
\fill[glowgold] (3,0.6) rectangle (3.579,1.179);
\fill[glowgold] (3.6,0.6) rectangle (4.179,1.179);
\fill[glowblue] (4.2,0.6) rectangle (4.779,1.179);
\fill[glowblue] (4.8,0.6) rectangle (5.379,1.179);
\fill[glowgold] (5.4,0.6) rectangle (5.979,1.179);
\fill[glowgold] (6,0.6) rectangle (6.579,1.179);
\fill[glowblue] (6.6,0.6) rectangle (7.179,1.179);
\fill[glowblue] (7.2,0.6) rectangle (7.779,1.179);
\fill[glowgold] (7.8,0.6) rectangle (8.379,1.179);
\fill[glowgold] (8.4,0.6) rectangle (8.979,1.179);
\fill[glowblue] (9,0.6) rectangle (9.579,1.179);
\fill[glowgold] (0,0) rectangle (0.579,0.579);
\fill[glowblue] (0.6,0) rectangle (1.179,0.579);
\fill[glowblue] (1.2,0) rectangle (1.779,0.579);
\fill[glowgold] (1.8,0) rectangle (2.379,0.579);
\fill[glowgold] (2.4,0) rectangle (2.979,0.579);
\fill[glowblue] (3,0) rectangle (3.579,0.579);
\fill[glowblue] (3.6,0) rectangle (4.179,0.579);
\fill[glowgold] (4.2,0) rectangle (4.779,0.579);
\fill[glowgold] (4.8,0) rectangle (5.379,0.579);
\fill[glowblue] (5.4,0) rectangle (5.979,0.579);
\fill[glowblue] (6,0) rectangle (6.579,0.579);
\fill[glowgold] (6.6,0) rectangle (7.179,0.579);
\fill[glowgold] (7.2,0) rectangle (7.779,0.579);
\fill[glowblue] (7.8,0) rectangle (8.379,0.579);
\fill[glowblue] (8.4,0) rectangle (8.979,0.579);
\fill[glowgold] (9,0) rectangle (9.579,0.579);
\node[] at (4.8,2.72) {$z(b,u,y)=f(b)(-1)^{uy}$};
\node[anchor=east] at (-0.1,2.1) {$(u,y)=(0,0)$};
\node[anchor=east] at (-0.1,1.5) {$(u,y)=(0,1)$};
\node[anchor=east] at (-0.1,0.9) {$(u,y)=(1,0)$};
\node[anchor=east] at (-0.1,0.3) {$(u,y)=(1,1)$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 20.}} Embedding a sign mask $f$ with $16$ entries into $64$ sites. Only the last copy changes sign, so every shift in the last bit cancels on averaging over $u$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

There is also a converse. It is enough to ask for transfer of the constant mask on $V$, or even to allow arbitrary signs on the desired coefficients.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Sharp dimension bound]\label{necess}
Suppose a single mask, independent of the blocks, gives unit modulus on each nonzero lag of $V$ and zero on every lag outside $V$, at every detector. Then $v\le 2d-r$. It suffices to vary just one nontrivial character block among matrices of the form
$$H_\alpha(i,y)=\chi_i(y)q(y),\qquad q\in\mathbb T^W$$
with the trivial character block equal to the Walsh table.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The all-ones row requires $z(t+b,y)=\eta_b z(t,y)$ for $b\in V$ by saturation. Thus the vectors $Z_y=(z(t,y))_{t\in D}$ all lie in the same character subspace for translations by $V$. This space has dimension $2^{d-v}$, since values on one representative per coset suffice.

At the row $i=0$ of the varying block the coefficient of a lag $(0,h)$ with $h\in W-\{0\}$ vanishes. Hence
$$\sum_y q(y+h)\overline{q(y)}\langle Z_{y+h},Z_y\rangle=0$$
for all $q$, using the scalar product linear on the left. The directed monomials are distinct characters of the torus. Thus $Z_y$ and $Z_{y+h}$ are orthogonal. There are $2^{r-d}$ nonzero mutually orthogonal vectors, which proves the bound.
\end{proof}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Finite alphabets]\label{finiteobstruction}
If $v>2d-r$, almost every choice of the varying block in Theorem~\ref{necess} excludes all masks of all cyclic levels with the required response on $V$ and zero outside it.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For a fixed mask the conditions are finitely many trigonometric polynomial equations, since the squared moduli of the required coefficients must be $1$ or $0$. At least one polynomial is nonzero by Theorem~\ref{necess}. Its zero set has Haar measure zero, by induction on the variables and the finite root bound in one variable. The cyclic masks form a countable set.
\end{proof}

In particular $2d\ge r+1$ suffices for direct isolation of each nonzero lag in $D$, using a separate mask for each line. If $r$ is odd signs suffice. When $2d\le r$ the obstruction to a universal mask leaves open the possibility of adapting it to the entries of the matrix. We examine this stronger question.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Dimension $r$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$6$} & \textcolor{glowblue}{$7$} & \textcolor{glowblue}{$8$}\\
\hline
Least $d$ & $2$ & $3$ & $3$ & $4$ & $4$ & $5$\\
\hline
Sites per orbit & $4$ & $8$ & $8$ & $16$ & $16$ & $32$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 8.}} Size of the readable subgroup sufficient to isolate any one of its nonzero lags for arbitrary blocks. Below these dimensions no single mask works for all deformations.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Masks at equality]\label{equality}
Suppose $v=2d-r\ge1$ and write $D=V\oplus U$. All the masks in Theorem~\ref{necess} working for every choice of the blocks are precisely
$$z(b,u,y)=\eta(b)\alpha_y\chi_{\sigma(y)}(u)$$
where $\eta$ is a character of $V$, $\alpha_y$ are arbitrary phases and $\sigma:W\to\widehat U$ is a bijection.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The trivial row gives the character $\eta$ along $V$, so write the mask as $\eta(b)f_y(u)$. Repeat the coefficient argument of Theorem~\ref{necess} for all shifts $(0,u',h)$ with $h\ne0$. It gives
$$\sum_u f_{y+h}(u+u')\overline{f_y(u)}=0$$
for all $u'$. Expanding both functions in characters shows that their Fourier supports are disjoint. As $|W|=|U|$, every support is a singleton. This proves the claimed form. Conversely, disjoint supports kill all shifts changing $y$ even with the block phases present, and the sum over characters kills all nonzero shifts of $u$ when $y$ stays fixed.
\end{proof}

For signs, writing $\alpha_y=(-1)^{g(y)}$ and choosing dual coordinates, the function on the quotient by $V$ after removing $\eta$ has the form
$$(-1)^{u\cdot\sigma(y)+g(y)}$$
with $\sigma$ a permutation. This is the Maiorana-McFarland construction of bent functions, described for instance by Carlet \cite{Bool}. Proposition~\ref{equality} characterizes its extension to arbitrary phases $\alpha_y$ by the requirement that the same mask work for every block deformation.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,1.77) rectangle (0.8082,2.3394);
\fill[glowblue] (0.8375,1.77) rectangle (1.6457,2.3394);
\fill[glowblue] (1.675,1.77) rectangle (2.4832,2.3394);
\fill[glowblue] (2.5125,1.77) rectangle (3.3207,2.3394);
\fill[glowblue] (0,1.18) rectangle (0.8082,1.7493);
\fill[glowgold] (0.8375,1.18) rectangle (1.6457,1.7493);
\fill[glowblue] (1.675,1.18) rectangle (2.4832,1.7493);
\fill[glowgold] (2.5125,1.18) rectangle (3.3207,1.7493);
\fill[glowblue] (0,0.59) rectangle (0.8082,1.1593);
\fill[glowblue] (0.8375,0.59) rectangle (1.6457,1.1593);
\fill[glowgold] (1.675,0.59) rectangle (2.4832,1.1593);
\fill[glowgold] (2.5125,0.59) rectangle (3.3207,1.1593);
\fill[glowblue] (0,0) rectangle (0.8082,0.5693);
\fill[glowgold] (0.8375,0) rectangle (1.6457,0.5693);
\fill[glowgold] (1.675,0) rectangle (2.4832,0.5693);
\fill[glowblue] (2.5125,0) rectangle (3.3207,0.5693);
\node[] at (1.675,2.68) {Characters};
\node[white] at (0.4188,2.065) {$+$};
\node[white] at (1.2563,2.065) {$+$};
\node[white] at (2.0938,2.065) {$+$};
\node[white] at (2.9312,2.065) {$+$};
\node[white] at (0.4188,1.475) {$+$};
\node[white] at (1.2563,1.475) {$-$};
\node[white] at (2.0938,1.475) {$+$};
\node[white] at (2.9312,1.475) {$-$};
\node[white] at (0.4188,0.885) {$+$};
\node[white] at (1.2563,0.885) {$+$};
\node[white] at (2.0938,0.885) {$-$};
\node[white] at (2.9312,0.885) {$-$};
\node[white] at (0.4188,0.295) {$+$};
\node[white] at (1.2563,0.295) {$-$};
\node[white] at (2.0938,0.295) {$-$};
\node[white] at (2.9312,0.295) {$+$};
\fill[glowblue] (4.5,1.77) rectangle (5.3082,2.3394);
\fill[glowblue] (5.3375,1.77) rectangle (6.1457,2.3394);
\fill[glowblue] (6.175,1.77) rectangle (6.9832,2.3394);
\fill[glowblue] (7.0125,1.77) rectangle (7.8207,2.3394);
\fill[glowblue] (4.5,1.18) rectangle (5.3082,1.7493);
\fill[glowblue] (5.3375,1.18) rectangle (6.1457,1.7493);
\fill[glowgold] (6.175,1.18) rectangle (6.9832,1.7493);
\fill[glowgold] (7.0125,1.18) rectangle (7.8207,1.7493);
\fill[glowblue] (4.5,0.59) rectangle (5.3082,1.1593);
\fill[glowgold] (5.3375,0.59) rectangle (6.1457,1.1593);
\fill[glowgold] (6.175,0.59) rectangle (6.9832,1.1593);
\fill[glowblue] (7.0125,0.59) rectangle (7.8207,1.1593);
\fill[glowblue] (4.5,0) rectangle (5.3082,0.5693);
\fill[glowgold] (5.3375,0) rectangle (6.1457,0.5693);
\fill[glowblue] (6.175,0) rectangle (6.9832,0.5693);
\fill[glowgold] (7.0125,0) rectangle (7.8207,0.5693);
\node[] at (6.175,2.68) {Permuted characters};
\node[white] at (4.9188,2.065) {$+$};
\node[white] at (5.7562,2.065) {$+$};
\node[white] at (6.5938,2.065) {$+$};
\node[white] at (7.4313,2.065) {$+$};
\node[white] at (4.9188,1.475) {$+$};
\node[white] at (5.7562,1.475) {$+$};
\node[white] at (6.5938,1.475) {$-$};
\node[white] at (7.4313,1.475) {$-$};
\node[white] at (4.9188,0.885) {$+$};
\node[white] at (5.7562,0.885) {$-$};
\node[white] at (6.5938,0.885) {$-$};
\node[white] at (7.4313,0.885) {$+$};
\node[white] at (4.9188,0.295) {$+$};
\node[white] at (5.7562,0.295) {$-$};
\node[white] at (6.5938,0.295) {$+$};
\node[white] at (7.4313,0.295) {$-$};
\fill[glowblue] (9,1.77) rectangle (9.8082,2.3394);
\fill[glowblue] (9.8375,1.77) rectangle (10.6457,2.3394);
\fill[glowgold] (10.675,1.77) rectangle (11.4832,2.3394);
\fill[glowgold] (11.5125,1.77) rectangle (12.3207,2.3394);
\fill[glowblue] (9,1.18) rectangle (9.8082,1.7493);
\fill[glowblue] (9.8375,1.18) rectangle (10.6457,1.7493);
\fill[glowblue] (10.675,1.18) rectangle (11.4832,1.7493);
\fill[glowblue] (11.5125,1.18) rectangle (12.3207,1.7493);
\fill[glowblue] (9,0.59) rectangle (9.8082,1.1593);
\fill[glowgold] (9.8375,0.59) rectangle (10.6457,1.1593);
\fill[glowblue] (10.675,0.59) rectangle (11.4832,1.1593);
\fill[glowgold] (11.5125,0.59) rectangle (12.3207,1.1593);
\fill[glowblue] (9,0) rectangle (9.8082,0.5693);
\fill[glowgold] (9.8375,0) rectangle (10.6457,0.5693);
\fill[glowgold] (10.675,0) rectangle (11.4832,0.5693);
\fill[glowblue] (11.5125,0) rectangle (12.3207,0.5693);
\node[] at (10.675,2.68) {Extra column signs};
\node[white] at (9.4187,2.065) {$+$};
\node[white] at (10.2562,2.065) {$+$};
\node[white] at (11.0938,2.065) {$-$};
\node[white] at (11.9313,2.065) {$-$};
\node[white] at (9.4187,1.475) {$+$};
\node[white] at (10.2562,1.475) {$+$};
\node[white] at (11.0938,1.475) {$+$};
\node[white] at (11.9313,1.475) {$+$};
\node[white] at (9.4187,0.885) {$+$};
\node[white] at (10.2562,0.885) {$-$};
\node[white] at (11.0938,0.885) {$+$};
\node[white] at (11.9313,0.885) {$-$};
\node[white] at (9.4187,0.295) {$+$};
\node[white] at (10.2562,0.295) {$-$};
\node[white] at (11.0938,0.295) {$-$};
\node[white] at (11.9313,0.295) {$+$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 21.}} At the dimension threshold, the $4$ columns indexed by $y$ use $4$ different Walsh characters on $U$. The free phases here are signs.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

When $v$ is smaller the supports can have several elements. In fact they must partition $\widehat U$. The conditions at lags $(0,u',0)$ say that the average of their squared Fourier moduli is uniform. Disjointness and Parseval then give $|U|/|W|$ points per support, all coefficients of modulus $\sqrt{|W|/|U|}$ in the character expansion. These conditions also suffice by the same calculation.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[An obstruction for a fixed matrix]
If $1\le d$ and $2d\le r$, there is a matrix of the indicated block form with entries among the $4$th roots of unity and with group of readable translations exactly $D$, for which no individual nonzero lag can be isolated at unit gain, even by an arbitrary complex mask chosen after seeing the matrix.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Write $n=2^{d-1}$, so $|D|=2n$ and $|W|\ge2n$. Take $H_\alpha(i,y)=\chi_i(y)q_\alpha(y)$. Use $q_0=1$. At each of $n-1$ distinct points of $W$ use $2$ more functions, one equal to $\mathrm i$ there and the other to $-1$ there, with value $1$ elsewhere. Use the last function with value $\mathrm i$ at another point $p$ and $1$ elsewhere. This accounts for $2n$ functions. The last one excludes every translation changing $y$, since a quotient at $p$ is imaginary. Thus the group is exactly $D$.

Suppose a nonzero lag in $D$ is isolated. By the trivial row the unit vectors $Z_y=|D|^{-1/2}(z(t,y))_{t\in D}$ all lie in a space of dimension $n$. As in Theorem~\ref{necess}, for each $h\ne0$ in $W$ we have
$$\sum_y q_\alpha(y+h)\overline{q_\alpha(y)}\langle Z_{y+h},Z_y\rangle=0$$
for every $\alpha$. At a point $a$ with $2$ functions subtract the equation for $q_0$ from each of theirs. Only the pair $a,a+h$ changes. With $c=\langle Z_a,Z_{a+h}\rangle$ we obtain
$$\operatorname{Re}((\mathrm i-1)c)=\operatorname{Re}(-2c)=0$$
and hence $c=0$. Thus the $n-1$ designated vectors are mutually orthogonal and orthogonal to all the others. All remaining vectors lie on the same line.

Choose $Z_p$ as unit vector on that line. Subtraction for the last function gives $\operatorname{Re}((\mathrm i-1)\langle Z_p,Z_y\rangle)=0$ at every other remaining point $y$. These scalar products are of modulus one, so each is $\pm(1-\mathrm i)/\sqrt2$. Take $h=p+y$ for any such $y$, which exists by the size of $W$. In the equation for $q_0$ the pair $p,y$ now contributes $\pm\sqrt2$. Every other unordered pair contributes $0$ or $\pm2$, an impossibility.
\end{proof}

This proof uses only the zero coefficients at lags $(0,h)$, in addition to saturation on the selected line. At order $8$ it gives a simple matrix with $d=1$ and $|W|=4$. Changing the phases while keeping the same subgroup can reverse the conclusion.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[The same translations with isolation]
For $d\ge1$ and $\dim W\ge2$ there is a matrix in the same block family with group of readable translations exactly $D$ for which every nonzero lag of $D$ can be isolated by a $4$th-root mask.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For a symmetric binary matrix $A$ put
$$f_A(y)=\mathrm i^{\sum_j A_{jj}y_j}(-1)^{\sum_{j<k} A_{jk}y_jy_k}$$
using integer exponents. Its quotient under translation by $h$ is $f_A(h)(-1)^{(Ah)\cdot y}$. In particular $f_A$ is bent if $A$ is invertible. We need a symmetric $B$ with $B$ and $B+I$ invertible. Use blocks
$$\begin{pmatrix}0&1\\
1&1\end{pmatrix},\qquad
\begin{pmatrix}0&1&0\\
1&0&1\\
0&1&1\end{pmatrix}$$
of sizes $2,3$ as needed, since both determinants and those after adding the identity are $1$ over $\mathbb F_2$.

Keep the Walsh blocks except at one nontrivial $\alpha$, where we multiply the columns by $f_B/f_I$. The quotient of this function by any nonzero translate is nonconstant since $B+I$ is invertible. Thus the translation subgroup is exactly $D$. To isolate a lag $b\in D-\{0\}$, take a complement of $\langle b\rangle$ in $D$. Use the product of $f_I$ on this complement and $f_I$ on $W$, constant along $b$. Each masked row is a character times this product, with the second factor replaced by $f_B$ on the exceptional block. The autocorrelation factors and vanishes off the required line.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!32] (0,2.16) circle (0.42);
\draw[black!19] (-0.4032,2.16) to (0.4032,2.16);
\draw[black!19] (0,1.7568) to (0,2.5632);
\draw[glowblue,line width=1.02pt,->,>=stealth] (0,2.16) to (0.4032,2.16);
\filldraw[fill=white,draw=black!32] (1.05,2.16) circle (0.42);
\draw[black!19] (0.6468,2.16) to (1.4532,2.16);
\draw[black!19] (1.05,1.7568) to (1.05,2.5632);
\draw[glowblue,line width=1.02pt,->,>=stealth] (1.05,2.16) to (1.05,2.5632);
\filldraw[fill=white,draw=black!32] (2.1,2.16) circle (0.42);
\draw[black!19] (1.6968,2.16) to (2.5032,2.16);
\draw[black!19] (2.1,1.7568) to (2.1,2.5632);
\draw[glowblue,line width=1.02pt,->,>=stealth] (2.1,2.16) to (2.1,2.5632);
\filldraw[fill=white,draw=black!32] (3.15,2.16) circle (0.42);
\draw[black!19] (2.7468,2.16) to (3.5532,2.16);
\draw[black!19] (3.15,1.7568) to (3.15,2.5632);
\draw[glowblue,line width=1.02pt,->,>=stealth] (3.15,2.16) to (2.7468,2.16);
\node[anchor=east] at (-0.6,2.16) {$f_I$};
\fill[glowblue] (5.14,1.77) rectangle (5.86,2.49);
\fill[glowblue] (6.14,1.77) rectangle (6.86,2.49);
\fill[glowblue] (7.14,1.77) rectangle (7.86,2.49);
\fill[glowblue] (8.14,1.77) rectangle (8.86,2.49);
\draw[black!55] (5,1.77) to (9,1.77);
\filldraw[fill=white,draw=black!32] (0,1.08) circle (0.42);
\draw[black!19] (-0.4032,1.08) to (0.4032,1.08);
\draw[black!19] (0,0.6768) to (0,1.4832);
\draw[glowgold,line width=1.02pt,->,>=stealth] (0,1.08) to (0.4032,1.08);
\filldraw[fill=white,draw=black!32] (1.05,1.08) circle (0.42);
\draw[black!19] (0.6468,1.08) to (1.4532,1.08);
\draw[black!19] (1.05,0.6768) to (1.05,1.4832);
\draw[glowgold,line width=1.02pt,->,>=stealth] (1.05,1.08) to (1.4532,1.08);
\filldraw[fill=white,draw=black!32] (2.1,1.08) circle (0.42);
\draw[black!19] (1.6968,1.08) to (2.5032,1.08);
\draw[black!19] (2.1,0.6768) to (2.1,1.4832);
\draw[glowgold,line width=1.02pt,->,>=stealth] (2.1,1.08) to (2.1,1.4832);
\filldraw[fill=white,draw=black!32] (3.15,1.08) circle (0.42);
\draw[black!19] (2.7468,1.08) to (3.5532,1.08);
\draw[black!19] (3.15,0.6768) to (3.15,1.4832);
\draw[glowgold,line width=1.02pt,->,>=stealth] (3.15,1.08) to (3.15,0.6768);
\node[anchor=east] at (-0.6,1.08) {$f_B$};
\fill[glowblue] (5.14,0.69) rectangle (5.86,1.41);
\fill[glowblue] (6.14,0.69) rectangle (6.86,1.41);
\fill[glowblue] (7.14,0.69) rectangle (7.86,1.41);
\fill[glowblue] (8.14,0.69) rectangle (8.86,1.41);
\draw[black!55] (5,0.69) to (9,0.69);
\filldraw[fill=white,draw=black!32] (0,0) circle (0.42);
\draw[black!19] (-0.4032,0) to (0.4032,0);
\draw[black!19] (0,-0.4032) to (0,0.4032);
\draw[sea,line width=1.02pt,->,>=stealth] (0,0) to (0.4032,0);
\filldraw[fill=white,draw=black!32] (1.05,0) circle (0.42);
\draw[black!19] (0.6468,0) to (1.4532,0);
\draw[black!19] (1.05,-0.4032) to (1.05,0.4032);
\draw[sea,line width=1.02pt,->,>=stealth] (1.05,0) to (1.05,-0.4032);
\filldraw[fill=white,draw=black!32] (2.1,0) circle (0.42);
\draw[black!19] (1.6968,0) to (2.5032,0);
\draw[black!19] (2.1,-0.4032) to (2.1,0.4032);
\draw[sea,line width=1.02pt,->,>=stealth] (2.1,0) to (2.5032,0);
\filldraw[fill=white,draw=black!32] (3.15,0) circle (0.42);
\draw[black!19] (2.7468,0) to (3.5532,0);
\draw[black!19] (3.15,-0.4032) to (3.15,0.4032);
\draw[sea,line width=1.02pt,->,>=stealth] (3.15,0) to (3.15,0.4032);
\node[anchor=east] at (-0.6,0) {$f_B/f_I$};
\fill[glowblue] (5.14,-0.39) rectangle (5.86,0.33);
\fill[glowblue] (6.14,-0.39) rectangle (6.86,0.33);
\fill[glowblue] (7.14,-0.39) rectangle (7.86,0.33);
\fill[glowblue] (8.14,-0.39) rectangle (8.86,0.33);
\draw[black!55] (5,-0.39) to (9,-0.39);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 22.}} The $2$ by $2$ choice of $B$. The phase vectors on the left are ordered by $00,10,01,11$. The heights on the right are their normalized Walsh moduli, all equal to $1$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

In particular one cannot decide isolation in a fixed labeled model from the subgroup of readable translations alone. The program \texttt{quotients.py} checks the positive examples and the block constructions with finite phases.

\smallskip
\noindent\textit{Averaging several masks.} Suppose now that one detector can be used several times. Can we remove the dependence on the unknown blocks by averaging its readings? We keep the deformation fixed during the measurements. We allow convex averages of intensities, with no bound on the phases of the masks. The choice between keeping one detector and changing detectors at each setting matters even within a single block.

Write $D=V\oplus U$ and put
$$n=|U|=2^{d-v},\qquad w=|W|=2^{r-d},\qquad M=\max(1,w/n)$$
so the dimension condition of Theorem~\ref{lift} is $M=1$. Use $k$ masks with weights $\lambda_l\ge0$ of sum one. For a common detector $(\alpha,i)$ let $B(b,a,h)$ be the coefficient of $c(b,a,h)$ in the average, with $b\in V,a\in U,h\in W$. Include the known diagonal by setting $B(0,0,0)=1$. Require
$$|B(b,0,0)|=1\qquad(b\in V)$$
and measure the remaining response by
$$\mathcal L=\frac1{|V|}\sum_{b\in V}\sum_{(a,h)\ne(0,0)}|B(b,a,h)|^2$$
This is the squared norm of the coefficients outside $V$ divided by the squared norm on $V$, including the diagonal. For the mean of $\mathcal L$ use one nontrivial block $H_\alpha(i,y)=\chi_i(y)q(y)$ as in Theorem~\ref{necess}, with independent uniform phases $q(y)$. The masks and weights are chosen before the phases.

For example, if the unknown correlations outside $V$ have Euclidean norm at most $a$, their contribution to the reading has absolute value at most $a\sqrt{|V|\mathcal L}$ by Cauchy-Schwarz. This estimate is useful if the stray correlations vary during a temperature scan and cannot be subtracted once and for all.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Several masks at one detector]\label{mixenergy}
For $k\ge1$ the minimum of $E\mathcal L$ is
$$\left(\frac1k-\frac nw\right)_+$$
where $x_+=\max(x,0)$. There is a list of $M$ masks such that the uniform average over any $k$ of them, $1\le k\le M$, attains this minimum. The full average gives exact isolation at every detector for arbitrary Hadamard blocks. The least number of masks for this universal isolation is
$$M=\max(1,2^{r+v-2d})$$
and the same number suffices to transfer any masked Walsh measurement on $V$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Every active mask has unit response on $V$, with the same signs as the average. Indeed all the coefficients are in $[-1,1]$. As the row changes by $\chi_\alpha(b)$ under translation by $b$, saturation as in Theorem~\ref{necess} gives
$$z_l(b,u,y)=\eta(b)f_{ly}(u)$$
with the same character $\eta$ for all active masks and $|f_{ly}(u)|=1$. Discard zero weights. For $j\in\widehat U$ put
$$F_{ly}(j)=\frac1n\sum_u f_{ly}(u)\chi_j(u),\qquad A_j(y,y')=\sum_l\lambda_l F_{ly}(j)\overline{F_{ly'}(j)}$$
so $A_j$ is positive semidefinite of rank at most $k$, with $\sum_j A_j(y,y)=1$ by Parseval. Expanding the shifted products and averaging in $u$ gives
$$B(b,a,h)=\frac{\eta(b)\chi_\alpha(b,a)\chi_i(h)}w \sum_{y,j}\chi_j(a)q(y)\overline{q(y+h)}A_j(y,y+h)$$
The squared modulus is independent of $b$. Summing it in $a$ separates the characters $j$ and gives a factor $n$. At $h=0$ the sum in $y$ is the trace of $A_j$. For $h\ne0$ the monomials in $q$ are orthogonal as $y$ varies. Including all shifts and then removing the terms on $V$ gives
$$E\mathcal L=\frac n{w^2}\sum_j\left((Tr\, A_j)^2+ Tr(A_j^2)-\sum_y A_j(y,y)^2\right)-1$$
This identity also holds for independent uniform fourth roots of unity. The $2$ sums of traces are bounded using
$$\sum_j(Tr\, A_j)^2\ge\frac{w^2}n,\qquad Tr(A_j^2)\ge\frac{(Tr\, A_j)^2}k$$
by Cauchy-Schwarz, while the sum of the diagonal squares is at most $w$. This gives the lower bound.

For $w<n$, repeat the mask of Theorem~\ref{lift} with $f=\eta$. For $w\ge n$ partition $W$ into $n$ sets $Y_j$ of size $M=w/n$, one for each $j\in\widehat U$. On $Y_j$ use any complex Hadamard matrix $L_j$ of order $M$ and put
$$z_l(b,u,y)=\eta(b)\chi_j(u)L_j(l,y),\qquad y\in Y_j$$
For any $k$ retained rows with equal weights, $A_j$ is supported on $Y_j\times Y_j$ with diagonal one there. Its $k$ nonzero eigenvalues are all $M/k$ by row orthogonality. This attains all bounds. For $k>M$ repeat masks in the full average and split their weights.

For the full list all $A_j$ are diagonal, so the cancellation for $h\ne0$ is independent of the phases of the detector row. The equal traces kill $a\ne0$ at $h=0$. Replacing $\eta$ by any phase mask $f$ on $V$ replaces the factor $\eta(b)$ by $R_f(b)$ and leaves both cancellations unchanged. This gives exactly the transfer of Theorem~\ref{lift}. Since a universal construction must work in the varying block, the lower bound proves minimality for isolation.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{$r$} & \textcolor{glowblue}{$d$} & \textcolor{glowblue}{$v$} & \textcolor{glowblue}{$n$} & \textcolor{glowblue}{$w$} & \textcolor{glowblue}{Masks required}\\
\hline
$6$ & $3$ & $1$ & $4$ & $8$ & $2$\\
\hline
$6$ & $3$ & $2$ & $2$ & $8$ & $4$\\
\hline
$6$ & $3$ & $3$ & $1$ & $8$ & $8$\\
\hline
$6$ & $4$ & $2$ & $4$ & $4$ & $1$\\
\hline
$6$ & $4$ & $3$ & $2$ & $4$ & $2$\\
\hline
$6$ & $4$ & $4$ & $1$ & $4$ & $4$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 9.}} Exact transfer at a common detector on $64$ sites. Increasing the dimension of $V$ by one can double the number of exposures.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

At equality there is a converse to the construction. In particular the appearance of Hadamard matrices a second time, now on the mask labels, is forced by optimality.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[The optimal lists]
For $w\ge n$ and $k\le M$ every minimizing list has uniform weights and the form in the proof of Theorem~\ref{mixenergy}, with $L_j$ any $k$ by $M$ matrix of phases having orthogonal rows. At $k=M$ these are exactly the universal lists of minimum size.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Equality in the diagonal bound requires exactly one $A_j(y,y)=1$ at each $y$. Thus all active functions $f_{ly}$ are multiples of the same character for this $y$, and equality of the traces gives $M$ points per character. The positive eigenvalues of each $A_j$ must number $k$ and equal $M/k$. In particular all weights are positive. On $Y_j$ these eigenvalues are the squared singular values of $L_j$ with row $l$ multiplied by $\sqrt{\lambda_l}$. Its row Gram matrix is $(M/k)I$. This gives both the weights and the orthogonality. The converse follows by substitution.
\end{proof}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Changing the detector]\label{mixdrift}
Keep the same block $\alpha$ but take independent uniform detector labels $i_l$ within it, independently of $q$. The minimum over masks and weights fixed in advance is
$$\min E\mathcal L=\frac1k\left(1-\frac nw\right)_+$$
If $w>n$, for any fixed finite list and almost every $q$ there is a choice of labels for which exact isolation fails even with convex weights chosen after seeing the phases and labels.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
At $h\ne0$ independence of the signs $\chi_{i_l}(h)$ with mean zero kills the mixed terms between masks. For one mask alone the contribution from these shifts is at least $1-n/w$ by the same trace estimate, using the rank one bound and omitting the term at $h=0$. Thus we get at least $(1-n/w)\sum_l\lambda_l^2$. For $w\ge n$ any single mask in the construction has equality and zero contribution at $h=0,a\ne0$. Repeating it with equal weights suffices. For $w<n$ the original lift still works.

For the last assertion ignore masks lacking unit response on $V$, since no convex average with the required signs can use them. For each remaining mask the vector of coefficients with $h\ne0$ is nonzero for almost every $q$, by the strictly positive mean square bound and the trigonometric polynomial argument of Corollary~\ref{finiteobstruction}. Take such a common $q$. For each mask these vectors sum to zero over the detector labels. Choose a real linear functional which does not vanish identically on any of the finitely many families, by avoiding a finite union of proper subspaces. For each mask some label makes the functional strictly positive. Taking those labels excludes zero from the convex hull.
\end{proof}

For instance, on $16$ sites with $d=2,v=1$ one has $n=2,w=4$. Split $W$ into $2$ pairs and take the Walsh matrix of order $2$ on each. Either mask alone has mean squared response $1/2$ outside the chosen line in our normalization. Their average gives zero there at a common detector, whereas independent labels give $1/4$ on average. The script \texttt{isolation.py} checks these formulas. The obstruction concerns convex averaging at unit gain. General inversion from separately labeled readings allows signed coefficients.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8,0);
\node[anchor=east] at (-0.025,0) {$0.0$};
\draw[black!17] (0,0.9) to (8,0.9);
\node[anchor=east] at (-0.025,0.9) {$0.25$};
\draw[black!17] (0,1.8) to (8,1.8);
\node[anchor=east] at (-0.025,1.8) {$0.5$};
\draw[black!17] (0,2.7) to (8,2.7);
\node[anchor=east] at (-0.025,2.7) {$0.75$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$1$};
\draw[black!55] (1,0) to (1,-0.065);
\node[anchor=north] at (1,-0.07) {$2$};
\draw[black!55] (2,0) to (2,-0.065);
\node[anchor=north] at (2,-0.07) {$3$};
\draw[black!55] (3,0) to (3,-0.065);
\node[anchor=north] at (3,-0.07) {$4$};
\draw[black!55] (4,0) to (4,-0.065);
\node[anchor=north] at (4,-0.07) {$5$};
\draw[black!55] (5,0) to (5,-0.065);
\node[anchor=north] at (5,-0.07) {$6$};
\draw[black!55] (6,0) to (6,-0.065);
\node[anchor=north] at (6,-0.07) {$7$};
\draw[black!55] (7,0) to (7,-0.065);
\node[anchor=north] at (7,-0.07) {$8$};
\draw[black!55] (0,0) to (8,0);
\draw[black!55] (0,0) to (0,2.7);
\node[anchor=west] at (8.02,0) {$k$};
\filldraw[glowblue] (0,2.7) circle (0.055);
\filldraw[glowblue] (1,0.9) circle (0.055);
\filldraw[glowblue] (2,0.3) circle (0.055);
\filldraw[glowblue] (3,0) circle (0.055);
\filldraw[glowblue] (4,0) circle (0.055);
\filldraw[glowblue] (5,0) circle (0.055);
\filldraw[glowblue] (6,0) circle (0.055);
\filldraw[glowblue] (7,0) circle (0.055);
\draw[glowblue,thick] plot coordinates {(0,2.7) (1,0.9) (2,0.3) (3,0) (4,0) (5,0) (6,0) (7,0)};
\draw[glowblue,thick] (8.35,2) to (9,2);
\node[anchor=west] at (9.1,2) {Same detector};
\filldraw[glowgold] (0,2.7) circle (0.055);
\filldraw[glowgold] (1,1.35) circle (0.055);
\filldraw[glowgold] (2,0.9) circle (0.055);
\filldraw[glowgold] (3,0.675) circle (0.055);
\filldraw[glowgold] (4,0.54) circle (0.055);
\filldraw[glowgold] (5,0.45) circle (0.055);
\filldraw[glowgold] (6,0.3857) circle (0.055);
\filldraw[glowgold] (7,0.3375) circle (0.055);
\draw[glowgold,thick] plot coordinates {(0,2.7) (1,1.35) (2,0.9) (3,0.675) (4,0.54) (5,0.45) (6,0.3857) (7,0.3375)};
\draw[glowgold,thick] (8.35,1.3) to (9,1.3);
\node[anchor=west] at (9.1,1.3) {Changing detector};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 23.}} Least mean leakage $E\mathcal L$ for $n/w=1/4$. At $4$ exposures a common detector permits perfect cancellation. Independent uniform labels leave $3/16$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\section{Commuting families and a switch}\label{families}

Consider the commuting families of \cite{HB,HM1}. Take $G=\mathbb F_2^\nu$ of size $m=2^\nu\ge4$, with $N=m^2$ sites in $G^2$. Choose phases $q_{ij}=q_{ji}$, one for each unordered pair from $G$ including repetitions. The ordinary family is
$$H(q)_{ia,jd}=(-1)^{(a+d)\cdot(i+j)}q_{ij}$$
with rows $(i,a)$ and columns $(j,d)$. Fix distinct coordinate vectors $s,t$ and put $h=s+t$. Write $p(a)=s$ for $a\cdot h=0$ and $p(a)=t$ otherwise. The switched family is
$$H'(q)_{ia,jd}=(-1)^{(a+d)\cdot(i+j)}
\begin{cases}
q_{0,p(a)}&i=0,\ j\in\{s,t\}\\
q_{0,p(d)}&j=0,\ i\in\{s,t\}\\
q_{ij}&\text{otherwise}
\end{cases}$$
with the same parameters. For example, on an even row of the first block row the phases in columns of blocks $s,t$ are both $q_{0s}$.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small

\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 24.}} Positions of the $2$ phases affected by the switch for $m=4$ with $s=1,t=2$. The Walsh signs multiplying them stay in place.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Orthogonal conjugacy]
Both families consist of Hadamard matrices. Each family commutes, and $H'(q)=RH(q)R^t$ for a fixed real orthogonal matrix $R$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Put $w_i(a)=(-1)^{i\cdot a}$ and use the orthonormal basis $g_{ij}=m^{-1/2}e_i\otimes w_{i+j}$. In this basis
$$m^{-1}H(q)g_{ij}=q_{ij}g_{ji}$$
by Walsh orthogonality. Each plane with $i\ne j$ therefore carries a scalar times the same interchange. The lines with $i=j$ carry scalars. This proves unitarity after division by $m$ and commutation.

Take $R$ replacing $g_{0s},g_{0t}$ by their normalized sum and difference, and do the same for $g_{s0},g_{t0}$. It fixes the other vectors. Block $(0,s)$ of $RH(q)R^t$ has entry
$$\frac{w_s(d)}2\left[q_{0s}(w_s(a)+w_t(a))+q_{0t}(w_s(a)-w_t(a))\right]$$
which selects the required phase since $w_t(a)=(-1)^{a\cdot h}w_s(a)$. In block $(0,t)$ the difference changes sign, giving the factor $w_t(a)w_t(d)$. Transposing gives the other $2$ changes. All entries still have modulus one.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,3.0469) rectangle (0.2232,3.2429);
\fill[black!7] (0.2313,3.0469) rectangle (0.4544,3.2429);
\fill[black!7] (0.4625,3.0469) rectangle (0.6857,3.2429);
\fill[black!7] (0.6938,3.0469) rectangle (0.9169,3.2429);
\fill[black!7] (0.925,3.0469) rectangle (1.1482,3.2429);
\fill[black!7] (1.1562,3.0469) rectangle (1.3794,3.2429);
\fill[black!7] (1.3875,3.0469) rectangle (1.6107,3.2429);
\fill[black!7] (1.6188,3.0469) rectangle (1.8419,3.2429);
\fill[black!7] (1.85,3.0469) rectangle (2.0732,3.2429);
\fill[black!7] (2.0813,3.0469) rectangle (2.3044,3.2429);
\fill[black!7] (2.3125,3.0469) rectangle (2.5357,3.2429);
\fill[black!7] (2.5438,3.0469) rectangle (2.7669,3.2429);
\fill[black!7] (2.775,3.0469) rectangle (2.9982,3.2429);
\fill[black!7] (3.0063,3.0469) rectangle (3.2294,3.2429);
\fill[black!7] (3.2375,3.0469) rectangle (3.4607,3.2429);
\fill[black!7] (3.4688,3.0469) rectangle (3.6919,3.2429);
\fill[black!7] (0,2.8438) rectangle (0.2232,3.0398);
\fill[black!7] (0.2313,2.8438) rectangle (0.4544,3.0398);
\fill[black!7] (0.4625,2.8438) rectangle (0.6857,3.0398);
\fill[black!7] (0.6938,2.8438) rectangle (0.9169,3.0398);
\fill[glowgold] (0.925,2.8438) rectangle (1.1482,3.0398);
\fill[black!7] (1.1562,2.8438) rectangle (1.3794,3.0398);
\fill[black!7] (1.3875,2.8438) rectangle (1.6107,3.0398);
\fill[black!7] (1.6188,2.8438) rectangle (1.8419,3.0398);
\fill[black!7] (1.85,2.8438) rectangle (2.0732,3.0398);
\fill[black!7] (2.0813,2.8438) rectangle (2.3044,3.0398);
\fill[black!7] (2.3125,2.8438) rectangle (2.5357,3.0398);
\fill[black!7] (2.5438,2.8438) rectangle (2.7669,3.0398);
\fill[black!7] (2.775,2.8438) rectangle (2.9982,3.0398);
\fill[black!7] (3.0063,2.8438) rectangle (3.2294,3.0398);
\fill[black!7] (3.2375,2.8438) rectangle (3.4607,3.0398);
\fill[black!7] (3.4688,2.8438) rectangle (3.6919,3.0398);
\fill[black!7] (0,2.6406) rectangle (0.2232,2.8366);
\fill[black!7] (0.2313,2.6406) rectangle (0.4544,2.8366);
\fill[black!7] (0.4625,2.6406) rectangle (0.6857,2.8366);
\fill[black!7] (0.6938,2.6406) rectangle (0.9169,2.8366);
\fill[black!7] (0.925,2.6406) rectangle (1.1482,2.8366);
\fill[black!7] (1.1562,2.6406) rectangle (1.3794,2.8366);
\fill[black!7] (1.3875,2.6406) rectangle (1.6107,2.8366);
\fill[black!7] (1.6188,2.6406) rectangle (1.8419,2.8366);
\fill[glowgold] (1.85,2.6406) rectangle (2.0732,2.8366);
\fill[black!7] (2.0813,2.6406) rectangle (2.3044,2.8366);
\fill[black!7] (2.3125,2.6406) rectangle (2.5357,2.8366);
\fill[black!7] (2.5438,2.6406) rectangle (2.7669,2.8366);
\fill[black!7] (2.775,2.6406) rectangle (2.9982,2.8366);
\fill[black!7] (3.0063,2.6406) rectangle (3.2294,2.8366);
\fill[black!7] (3.2375,2.6406) rectangle (3.4607,2.8366);
\fill[black!7] (3.4688,2.6406) rectangle (3.6919,2.8366);
\fill[black!7] (0,2.4375) rectangle (0.2232,2.6335);
\fill[black!7] (0.2313,2.4375) rectangle (0.4544,2.6335);
\fill[black!7] (0.4625,2.4375) rectangle (0.6857,2.6335);
\fill[black!7] (0.6938,2.4375) rectangle (0.9169,2.6335);
\fill[black!7] (0.925,2.4375) rectangle (1.1482,2.6335);
\fill[black!7] (1.1562,2.4375) rectangle (1.3794,2.6335);
\fill[black!7] (1.3875,2.4375) rectangle (1.6107,2.6335);
\fill[black!7] (1.6188,2.4375) rectangle (1.8419,2.6335);
\fill[black!7] (1.85,2.4375) rectangle (2.0732,2.6335);
\fill[black!7] (2.0813,2.4375) rectangle (2.3044,2.6335);
\fill[black!7] (2.3125,2.4375) rectangle (2.5357,2.6335);
\fill[black!7] (2.5438,2.4375) rectangle (2.7669,2.6335);
\fill[glowgold] (2.775,2.4375) rectangle (2.9982,2.6335);
\fill[black!7] (3.0063,2.4375) rectangle (3.2294,2.6335);
\fill[black!7] (3.2375,2.4375) rectangle (3.4607,2.6335);
\fill[black!7] (3.4688,2.4375) rectangle (3.6919,2.6335);
\fill[black!7] (0,2.2344) rectangle (0.2232,2.4304);
\fill[glowgold] (0.2313,2.2344) rectangle (0.4544,2.4304);
\fill[black!7] (0.4625,2.2344) rectangle (0.6857,2.4304);
\fill[black!7] (0.6938,2.2344) rectangle (0.9169,2.4304);
\fill[black!7] (0.925,2.2344) rectangle (1.1482,2.4304);
\fill[black!7] (1.1562,2.2344) rectangle (1.3794,2.4304);
\fill[black!7] (1.3875,2.2344) rectangle (1.6107,2.4304);
\fill[black!7] (1.6188,2.2344) rectangle (1.8419,2.4304);
\fill[black!7] (1.85,2.2344) rectangle (2.0732,2.4304);
\fill[black!7] (2.0813,2.2344) rectangle (2.3044,2.4304);
\fill[black!7] (2.3125,2.2344) rectangle (2.5357,2.4304);
\fill[black!7] (2.5438,2.2344) rectangle (2.7669,2.4304);
\fill[black!7] (2.775,2.2344) rectangle (2.9982,2.4304);
\fill[black!7] (3.0063,2.2344) rectangle (3.2294,2.4304);
\fill[black!7] (3.2375,2.2344) rectangle (3.4607,2.4304);
\fill[black!7] (3.4688,2.2344) rectangle (3.6919,2.4304);
\fill[black!7] (0,2.0312) rectangle (0.2232,2.2273);
\fill[black!7] (0.2313,2.0312) rectangle (0.4544,2.2273);
\fill[black!7] (0.4625,2.0312) rectangle (0.6857,2.2273);
\fill[black!7] (0.6938,2.0312) rectangle (0.9169,2.2273);
\fill[black!7] (0.925,2.0312) rectangle (1.1482,2.2273);
\fill[glowblue] (1.1562,2.0312) rectangle (1.3794,2.2273);
\fill[black!7] (1.3875,2.0312) rectangle (1.6107,2.2273);
\fill[black!7] (1.6188,2.0312) rectangle (1.8419,2.2273);
\fill[black!7] (1.85,2.0312) rectangle (2.0732,2.2273);
\fill[black!7] (2.0813,2.0312) rectangle (2.3044,2.2273);
\fill[black!7] (2.3125,2.0312) rectangle (2.5357,2.2273);
\fill[black!7] (2.5438,2.0312) rectangle (2.7669,2.2273);
\fill[black!7] (2.775,2.0312) rectangle (2.9982,2.2273);
\fill[black!7] (3.0063,2.0312) rectangle (3.2294,2.2273);
\fill[black!7] (3.2375,2.0312) rectangle (3.4607,2.2273);
\fill[black!7] (3.4688,2.0312) rectangle (3.6919,2.2273);
\fill[black!7] (0,1.8281) rectangle (0.2232,2.0241);
\fill[black!7] (0.2313,1.8281) rectangle (0.4544,2.0241);
\fill[black!7] (0.4625,1.8281) rectangle (0.6857,2.0241);
\fill[black!7] (0.6938,1.8281) rectangle (0.9169,2.0241);
\fill[black!7] (0.925,1.8281) rectangle (1.1482,2.0241);
\fill[black!7] (1.1562,1.8281) rectangle (1.3794,2.0241);
\fill[black!7] (1.3875,1.8281) rectangle (1.6107,2.0241);
\fill[black!7] (1.6188,1.8281) rectangle (1.8419,2.0241);
\fill[black!7] (1.85,1.8281) rectangle (2.0732,2.0241);
\fill[glowgold] (2.0813,1.8281) rectangle (2.3044,2.0241);
\fill[black!7] (2.3125,1.8281) rectangle (2.5357,2.0241);
\fill[black!7] (2.5438,1.8281) rectangle (2.7669,2.0241);
\fill[black!7] (2.775,1.8281) rectangle (2.9982,2.0241);
\fill[black!7] (3.0063,1.8281) rectangle (3.2294,2.0241);
\fill[black!7] (3.2375,1.8281) rectangle (3.4607,2.0241);
\fill[black!7] (3.4688,1.8281) rectangle (3.6919,2.0241);
\fill[black!7] (0,1.625) rectangle (0.2232,1.821);
\fill[black!7] (0.2313,1.625) rectangle (0.4544,1.821);
\fill[black!7] (0.4625,1.625) rectangle (0.6857,1.821);
\fill[black!7] (0.6938,1.625) rectangle (0.9169,1.821);
\fill[black!7] (0.925,1.625) rectangle (1.1482,1.821);
\fill[black!7] (1.1562,1.625) rectangle (1.3794,1.821);
\fill[black!7] (1.3875,1.625) rectangle (1.6107,1.821);
\fill[black!7] (1.6188,1.625) rectangle (1.8419,1.821);
\fill[black!7] (1.85,1.625) rectangle (2.0732,1.821);
\fill[black!7] (2.0813,1.625) rectangle (2.3044,1.821);
\fill[black!7] (2.3125,1.625) rectangle (2.5357,1.821);
\fill[black!7] (2.5438,1.625) rectangle (2.7669,1.821);
\fill[black!7] (2.775,1.625) rectangle (2.9982,1.821);
\fill[glowgold] (3.0063,1.625) rectangle (3.2294,1.821);
\fill[black!7] (3.2375,1.625) rectangle (3.4607,1.821);
\fill[black!7] (3.4688,1.625) rectangle (3.6919,1.821);
\fill[black!7] (0,1.4219) rectangle (0.2232,1.6179);
\fill[black!7] (0.2313,1.4219) rectangle (0.4544,1.6179);
\fill[glowgold] (0.4625,1.4219) rectangle (0.6857,1.6179);
\fill[black!7] (0.6938,1.4219) rectangle (0.9169,1.6179);
\fill[black!7] (0.925,1.4219) rectangle (1.1482,1.6179);
\fill[black!7] (1.1562,1.4219) rectangle (1.3794,1.6179);
\fill[black!7] (1.3875,1.4219) rectangle (1.6107,1.6179);
\fill[black!7] (1.6188,1.4219) rectangle (1.8419,1.6179);
\fill[black!7] (1.85,1.4219) rectangle (2.0732,1.6179);
\fill[black!7] (2.0813,1.4219) rectangle (2.3044,1.6179);
\fill[black!7] (2.3125,1.4219) rectangle (2.5357,1.6179);
\fill[black!7] (2.5438,1.4219) rectangle (2.7669,1.6179);
\fill[black!7] (2.775,1.4219) rectangle (2.9982,1.6179);
\fill[black!7] (3.0063,1.4219) rectangle (3.2294,1.6179);
\fill[black!7] (3.2375,1.4219) rectangle (3.4607,1.6179);
\fill[black!7] (3.4688,1.4219) rectangle (3.6919,1.6179);
\fill[black!7] (0,1.2188) rectangle (0.2232,1.4148);
\fill[black!7] (0.2313,1.2188) rectangle (0.4544,1.4148);
\fill[black!7] (0.4625,1.2188) rectangle (0.6857,1.4148);
\fill[black!7] (0.6938,1.2188) rectangle (0.9169,1.4148);
\fill[black!7] (0.925,1.2188) rectangle (1.1482,1.4148);
\fill[black!7] (1.1562,1.2188) rectangle (1.3794,1.4148);
\fill[glowgold] (1.3875,1.2188) rectangle (1.6107,1.4148);
\fill[black!7] (1.6188,1.2188) rectangle (1.8419,1.4148);
\fill[black!7] (1.85,1.2188) rectangle (2.0732,1.4148);
\fill[black!7] (2.0813,1.2188) rectangle (2.3044,1.4148);
\fill[black!7] (2.3125,1.2188) rectangle (2.5357,1.4148);
\fill[black!7] (2.5438,1.2188) rectangle (2.7669,1.4148);
\fill[black!7] (2.775,1.2188) rectangle (2.9982,1.4148);
\fill[black!7] (3.0063,1.2188) rectangle (3.2294,1.4148);
\fill[black!7] (3.2375,1.2188) rectangle (3.4607,1.4148);
\fill[black!7] (3.4688,1.2188) rectangle (3.6919,1.4148);
\fill[black!7] (0,1.0156) rectangle (0.2232,1.2116);
\fill[black!7] (0.2313,1.0156) rectangle (0.4544,1.2116);
\fill[black!7] (0.4625,1.0156) rectangle (0.6857,1.2116);
\fill[black!7] (0.6938,1.0156) rectangle (0.9169,1.2116);
\fill[black!7] (0.925,1.0156) rectangle (1.1482,1.2116);
\fill[black!7] (1.1562,1.0156) rectangle (1.3794,1.2116);
\fill[black!7] (1.3875,1.0156) rectangle (1.6107,1.2116);
\fill[black!7] (1.6188,1.0156) rectangle (1.8419,1.2116);
\fill[black!7] (1.85,1.0156) rectangle (2.0732,1.2116);
\fill[black!7] (2.0813,1.0156) rectangle (2.3044,1.2116);
\fill[glowblue] (2.3125,1.0156) rectangle (2.5357,1.2116);
\fill[black!7] (2.5438,1.0156) rectangle (2.7669,1.2116);
\fill[black!7] (2.775,1.0156) rectangle (2.9982,1.2116);
\fill[black!7] (3.0063,1.0156) rectangle (3.2294,1.2116);
\fill[black!7] (3.2375,1.0156) rectangle (3.4607,1.2116);
\fill[black!7] (3.4688,1.0156) rectangle (3.6919,1.2116);
\fill[black!7] (0,0.8125) rectangle (0.2232,1.0085);
\fill[black!7] (0.2313,0.8125) rectangle (0.4544,1.0085);
\fill[black!7] (0.4625,0.8125) rectangle (0.6857,1.0085);
\fill[black!7] (0.6938,0.8125) rectangle (0.9169,1.0085);
\fill[black!7] (0.925,0.8125) rectangle (1.1482,1.0085);
\fill[black!7] (1.1562,0.8125) rectangle (1.3794,1.0085);
\fill[black!7] (1.3875,0.8125) rectangle (1.6107,1.0085);
\fill[black!7] (1.6188,0.8125) rectangle (1.8419,1.0085);
\fill[black!7] (1.85,0.8125) rectangle (2.0732,1.0085);
\fill[black!7] (2.0813,0.8125) rectangle (2.3044,1.0085);
\fill[black!7] (2.3125,0.8125) rectangle (2.5357,1.0085);
\fill[black!7] (2.5438,0.8125) rectangle (2.7669,1.0085);
\fill[black!7] (2.775,0.8125) rectangle (2.9982,1.0085);
\fill[black!7] (3.0063,0.8125) rectangle (3.2294,1.0085);
\fill[glowgold] (3.2375,0.8125) rectangle (3.4607,1.0085);
\fill[black!7] (3.4688,0.8125) rectangle (3.6919,1.0085);
\fill[black!7] (0,0.6094) rectangle (0.2232,0.8054);
\fill[black!7] (0.2313,0.6094) rectangle (0.4544,0.8054);
\fill[black!7] (0.4625,0.6094) rectangle (0.6857,0.8054);
\fill[glowgold] (0.6938,0.6094) rectangle (0.9169,0.8054);
\fill[black!7] (0.925,0.6094) rectangle (1.1482,0.8054);
\fill[black!7] (1.1562,0.6094) rectangle (1.3794,0.8054);
\fill[black!7] (1.3875,0.6094) rectangle (1.6107,0.8054);
\fill[black!7] (1.6188,0.6094) rectangle (1.8419,0.8054);
\fill[black!7] (1.85,0.6094) rectangle (2.0732,0.8054);
\fill[black!7] (2.0813,0.6094) rectangle (2.3044,0.8054);
\fill[black!7] (2.3125,0.6094) rectangle (2.5357,0.8054);
\fill[black!7] (2.5438,0.6094) rectangle (2.7669,0.8054);
\fill[black!7] (2.775,0.6094) rectangle (2.9982,0.8054);
\fill[black!7] (3.0063,0.6094) rectangle (3.2294,0.8054);
\fill[black!7] (3.2375,0.6094) rectangle (3.4607,0.8054);
\fill[black!7] (3.4688,0.6094) rectangle (3.6919,0.8054);
\fill[black!7] (0,0.4062) rectangle (0.2232,0.6023);
\fill[black!7] (0.2313,0.4062) rectangle (0.4544,0.6023);
\fill[black!7] (0.4625,0.4062) rectangle (0.6857,0.6023);
\fill[black!7] (0.6938,0.4062) rectangle (0.9169,0.6023);
\fill[black!7] (0.925,0.4062) rectangle (1.1482,0.6023);
\fill[black!7] (1.1562,0.4062) rectangle (1.3794,0.6023);
\fill[black!7] (1.3875,0.4062) rectangle (1.6107,0.6023);
\fill[glowgold] (1.6188,0.4062) rectangle (1.8419,0.6023);
\fill[black!7] (1.85,0.4062) rectangle (2.0732,0.6023);
\fill[black!7] (2.0813,0.4062) rectangle (2.3044,0.6023);
\fill[black!7] (2.3125,0.4062) rectangle (2.5357,0.6023);
\fill[black!7] (2.5438,0.4062) rectangle (2.7669,0.6023);
\fill[black!7] (2.775,0.4062) rectangle (2.9982,0.6023);
\fill[black!7] (3.0063,0.4062) rectangle (3.2294,0.6023);
\fill[black!7] (3.2375,0.4062) rectangle (3.4607,0.6023);
\fill[black!7] (3.4688,0.4062) rectangle (3.6919,0.6023);
\fill[black!7] (0,0.2031) rectangle (0.2232,0.3991);
\fill[black!7] (0.2313,0.2031) rectangle (0.4544,0.3991);
\fill[black!7] (0.4625,0.2031) rectangle (0.6857,0.3991);
\fill[black!7] (0.6938,0.2031) rectangle (0.9169,0.3991);
\fill[black!7] (0.925,0.2031) rectangle (1.1482,0.3991);
\fill[black!7] (1.1562,0.2031) rectangle (1.3794,0.3991);
\fill[black!7] (1.3875,0.2031) rectangle (1.6107,0.3991);
\fill[black!7] (1.6188,0.2031) rectangle (1.8419,0.3991);
\fill[black!7] (1.85,0.2031) rectangle (2.0732,0.3991);
\fill[black!7] (2.0813,0.2031) rectangle (2.3044,0.3991);
\fill[black!7] (2.3125,0.2031) rectangle (2.5357,0.3991);
\fill[glowgold] (2.5438,0.2031) rectangle (2.7669,0.3991);
\fill[black!7] (2.775,0.2031) rectangle (2.9982,0.3991);
\fill[black!7] (3.0063,0.2031) rectangle (3.2294,0.3991);
\fill[black!7] (3.2375,0.2031) rectangle (3.4607,0.3991);
\fill[black!7] (3.4688,0.2031) rectangle (3.6919,0.3991);
\fill[black!7] (0,0) rectangle (0.2232,0.196);
\fill[black!7] (0.2313,0) rectangle (0.4544,0.196);
\fill[black!7] (0.4625,0) rectangle (0.6857,0.196);
\fill[black!7] (0.6938,0) rectangle (0.9169,0.196);
\fill[black!7] (0.925,0) rectangle (1.1482,0.196);
\fill[black!7] (1.1562,0) rectangle (1.3794,0.196);
\fill[black!7] (1.3875,0) rectangle (1.6107,0.196);
\fill[black!7] (1.6188,0) rectangle (1.8419,0.196);
\fill[black!7] (1.85,0) rectangle (2.0732,0.196);
\fill[black!7] (2.0813,0) rectangle (2.3044,0.196);
\fill[black!7] (2.3125,0) rectangle (2.5357,0.196);
\fill[black!7] (2.5438,0) rectangle (2.7669,0.196);
\fill[black!7] (2.775,0) rectangle (2.9982,0.196);
\fill[black!7] (3.0063,0) rectangle (3.2294,0.196);
\fill[black!7] (3.2375,0) rectangle (3.4607,0.196);
\fill[glowblue] (3.4688,0) rectangle (3.6919,0.196);
\fill[glowblue] (4.52,2) rectangle (5.01,2.49);
\node[anchor=west] at (5.2,2.245) {$4$ fixed modes};
\fill[glowgold] (4.52,1.2) rectangle (5.01,1.69);
\node[anchor=west] at (5.2,1.445) {$6$ exchanged pairs};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 25.}} Ordinary family at $m=4$ in the basis indexed by $(i,j)$. The colored entries have modulus one after division by $m$. Each exchanged pair has opposite eigenvalues.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Thus ordinary eigenvalues do not distinguish the tables. The distinction appears when we keep the sites as individual coordinates. We use row $(0,0)$ for dephasing in the multiplier calculation. By generic phases we mean outside a finite union of proper zero sets of Laurent polynomials in the phase parameters.

The distinction is natural for a spin array. A general orthogonal mixing preserves lengths but takes a typical Ising configuration outside the set of sign vectors. Nor can we make an arbitrary orthogonal change of coordinates on the detectors once all we have recorded are individual intensities. The relative phases between different detector amplitudes have been lost.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Effect of the switch]\label{switch}
At generic phases $\Lambda=\Gamma$ in both families. The multipliers send $(j,d)$ to $(j,d+b)$ with
$$b\in G\quad\text{for }H(q),\qquad b\in h^\perp\quad\text{for }H'(q)$$
and act on row $(i,a)$ by $(-1)^{i\cdot b}$. Thus the numbers of readable matchings are $m-1$ and $m/2-1$. The indicated translations persist at every choice of phases.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The indicated translations leave the block phases unchanged. The change in the signs is $(-1)^{(i+j)\cdot b}$ before dephasing, and the factor involving $j$ disappears under dephasing. This proves sufficiency.

For necessity consider the image $(j,d)$ of column $(0,0)$. Every multiplier has order dividing $N$ by Theorem~\ref{group}. If $j\ne0$, its entry on row $(j,0)$ contains $q_{jj}$ to power one in the quotient of the $2$ dephased columns. No other factor in this quotient involves $q_{jj}$. Thus the $N$th power of the quotient cannot be identically one. This excludes every $j\ne0$ at generic phases.

In the switched table with $j=0$ and $d\cdot h=1$ the quotient on row $(s,0)$ contains $q_{0t}/q_{0s}$ up to sign, giving the same exclusion. All remaining images of the anchor are attained by the translations just exhibited. The action is free, so this is the full list.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Sites $N$} & \textcolor{glowblue}{$16$} & \textcolor{glowblue}{$64$} & \textcolor{glowblue}{$256$} & \textcolor{glowblue}{$1024$}\\
\hline
Ordinary & $3$ & $7$ & $15$ & $31$\\
\hline
Switched & $1$ & $3$ & $7$ & $15$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 10.}} Number of readable matchings at generic phases. The switch leaves the spectrum alone but removes half the translations.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Fixed lines of the mean transfer]
With independent uniform phases on the circle, the mean pair transfers of these families have respectively $m$ and $m/2$ fixed orthogonal projections of rank one. All these projections are real.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
By Theorem~\ref{rankone} a fixed rank-one projection for the mean must occur for every matrix in the support. The generic list bounds their number, and the displayed sign vectors are independent of the phases.
\end{proof}

The full fixed algebra in \cite{HM1} uses blocks of several ranks. Here the rank-one part suffices to see the switch. In particular at $m=4$ the ordinary table has $3$ readable matchings and the switched table has one. The program \texttt{quotients.py} computes the column groups in finite examples.

If the unknown moments are supported only on the readable matchings, their recovery reduces to a Walsh problem with no extra conditions on $d$. Indeed for the block form of Theorem~\ref{structure} with sign group $D$ write
$$C=cI+\sum_{b\in D-\{0\}}\theta_bP_b,\qquad P_b e_{ty}=e_{t+b,y}$$
and use a mask $z(t,y)=f(t)$. The detector output at $(\chi,i)$ is $\sum_{b\ne0}\chi(b)R_f(b)\theta_b$, since the block factors cancel. Proposition~\ref{directmask} therefore gives direct readings of all the $\theta_b$. Theorem~\ref{lift} addresses the extra requirement of suppressing unknown lags outside this model.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!32] (0,0.2) circle (0.357);
\draw[black!19] (-0.3427,0.2) to (0.3427,0.2);
\draw[black!19] (0,-0.1427) to (0,0.5427);
\draw[glowblue,line width=1.02pt,->,>=stealth] (0,0.2) to (0.3427,0.2);
\filldraw[fill=white,draw=black!32] (0.98,0.2) circle (0.357);
\draw[black!19] (0.6373,0.2) to (1.3227,0.2);
\draw[black!19] (0.98,-0.1427) to (0.98,0.5427);
\draw[glowblue,line width=1.02pt,->,>=stealth] (0.98,0.2) to (1.3227,0.2);
\filldraw[fill=white,draw=black!32] (1.96,0.2) circle (0.357);
\draw[black!19] (1.6173,0.2) to (2.3027,0.2);
\draw[black!19] (1.96,-0.1427) to (1.96,0.5427);
\draw[glowblue,line width=1.02pt,->,>=stealth] (1.96,0.2) to (1.96,0.5427);
\filldraw[fill=white,draw=black!32] (2.94,0.2) circle (0.357);
\draw[black!19] (2.5973,0.2) to (3.2827,0.2);
\draw[black!19] (2.94,-0.1427) to (2.94,0.5427);
\draw[glowblue,line width=1.02pt,->,>=stealth] (2.94,0.2) to (2.94,0.5427);
\fill[glowblue] (-0.3071,1.32) rectangle (0.6337,2.44);
\node[] at (0.1633,1.04) {$1$};
\node[] at (1.47,1.04) {$2$};
\node[] at (2.7767,1.04) {$3$};
\draw[black!55] (-0.49,1.32) to (3.43,1.32);
\node[] at (1.47,2.76) {$b=1$};
\filldraw[fill=white,draw=black!32] (4.4,0.2) circle (0.357);
\draw[black!19] (4.0573,0.2) to (4.7427,0.2);
\draw[black!19] (4.4,-0.1427) to (4.4,0.5427);
\draw[glowgold,line width=1.02pt,->,>=stealth] (4.4,0.2) to (4.7427,0.2);
\filldraw[fill=white,draw=black!32] (5.38,0.2) circle (0.357);
\draw[black!19] (5.0373,0.2) to (5.7227,0.2);
\draw[black!19] (5.38,-0.1427) to (5.38,0.5427);
\draw[glowgold,line width=1.02pt,->,>=stealth] (5.38,0.2) to (5.38,0.5427);
\filldraw[fill=white,draw=black!32] (6.36,0.2) circle (0.357);
\draw[black!19] (6.0173,0.2) to (6.7027,0.2);
\draw[black!19] (6.36,-0.1427) to (6.36,0.5427);
\draw[glowgold,line width=1.02pt,->,>=stealth] (6.36,0.2) to (6.7027,0.2);
\filldraw[fill=white,draw=black!32] (7.34,0.2) circle (0.357);
\draw[black!19] (6.9973,0.2) to (7.6827,0.2);
\draw[black!19] (7.34,-0.1427) to (7.34,0.5427);
\draw[glowgold,line width=1.02pt,->,>=stealth] (7.34,0.2) to (7.34,0.5427);
\node[] at (4.5633,1.04) {$1$};
\fill[glowblue] (5.3996,1.32) rectangle (6.3404,2.44);
\node[] at (5.87,1.04) {$2$};
\node[] at (7.1767,1.04) {$3$};
\draw[black!55] (3.91,1.32) to (7.83,1.32);
\node[] at (5.87,2.76) {$b=2$};
\filldraw[fill=white,draw=black!32] (8.8,0.2) circle (0.357);
\draw[black!19] (8.4573,0.2) to (9.1427,0.2);
\draw[black!19] (8.8,-0.1427) to (8.8,0.5427);
\draw[sea,line width=1.02pt,->,>=stealth] (8.8,0.2) to (9.1427,0.2);
\filldraw[fill=white,draw=black!32] (9.78,0.2) circle (0.357);
\draw[black!19] (9.4373,0.2) to (10.1227,0.2);
\draw[black!19] (9.78,-0.1427) to (9.78,0.5427);
\draw[sea,line width=1.02pt,->,>=stealth] (9.78,0.2) to (9.78,0.5427);
\filldraw[fill=white,draw=black!32] (10.76,0.2) circle (0.357);
\draw[black!19] (10.4173,0.2) to (11.1027,0.2);
\draw[black!19] (10.76,-0.1427) to (10.76,0.5427);
\draw[sea,line width=1.02pt,->,>=stealth] (10.76,0.2) to (10.76,0.5427);
\filldraw[fill=white,draw=black!32] (11.74,0.2) circle (0.357);
\draw[black!19] (11.3973,0.2) to (12.0827,0.2);
\draw[black!19] (11.74,-0.1427) to (11.74,0.5427);
\draw[sea,line width=1.02pt,->,>=stealth] (11.74,0.2) to (12.0827,0.2);
\node[] at (8.9633,1.04) {$1$};
\node[] at (10.27,1.04) {$2$};
\fill[glowblue] (11.1063,1.32) rectangle (12.0471,2.44);
\node[] at (11.5767,1.04) {$3$};
\draw[black!55] (8.31,1.32) to (12.23,1.32);
\node[] at (10.27,2.76) {$b=3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 26.}} With $D$ of size $4$, masks constant across the other coordinates select each of the $3$ matched correlations. The bars omit the diagonal and the detector signs.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

There is a different obstruction when the alphabet is fixed in the displayed convention for $H(q)$ and $H'(q)$, with no phase corrections depending on the table.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Direct readings at generic phases]\label{nodirect}
Partition all nonzero lags of $G^2$ into classes and take an independent stationary correlation on each class. In either commuting family, for almost all phases, no mask of any cyclic level gives a direct signed unit reading of even one class at all detectors.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Set every class value equal to $1$, with diagonal $1$. For a direct mask the readings are signs. Their sum vanishes, so half are positive. Since the rows with $i=0$ number just $m<N/2$, at least one row $(i,a)$ with $i\ne0$ must give
$$\left|\sum_{j,d}H(q)_{ia,jd}z(j,d)\right|^2=2m^2$$
or the corresponding equality for $H'(q)$. This test also follows by linearity from a neighborhood of the identity if only strictly positive moments are allowed.

Fix $z$ and the row. For either family the sum on this row has the form
$$B+\sum_{j\ne0} q_{ij} A_j,\qquad |B|\le m,\quad |A_j|\le m$$
where $B$ comes from $j=0$ and is independent of all the indicated variables. The $A_j$ are fixed. If the squared modulus were identically $2m^2$, comparison of the nonconstant characters in those variables would give $A_j\bar A_k=0$ for distinct $j,k$ and $A_j\bar B=0$ for each $j$. With at most one nonzero term the squared modulus is at most $m^2$, a contradiction.

Thus every candidate row gives a proper trigonometric equation. There are finitely many rows and countably many cyclic masks. The zero set argument of Corollary~\ref{finiteobstruction} proves the assertion simultaneously for all partitions.
\end{proof}

In fact the same argument applies to any prescribed countable set of masks. An alphabet adapted to the entries of the matrix need not satisfy this obstruction. The distinction matters when comparing sign measurements in a fixed basis with the freedom to dephase the matrix.

\section{Redundant Walsh measurements}\label{extra}

Return to the normalized Walsh matrix $F$ of Section~\ref{direct}. A setting can be lost entirely. We want the remaining settings to recover the unknowns even when each of them supplies just one reading and the surviving label varies from setting to setting. We first allow continuously variable phases.

Let $C=F\operatorname{diag}(\lambda)F^t$ be a stationary moment on the same binary group. Since its diagonal is fixed, write $\lambda=c(0)\mathbf 1+v$, where $v$ belongs to a given real subspace $E\subset\mathbf 1^\perp$ of dimension $b$ with an algebraic basis.

Number the sites by distinct integers $j(x)$ from zero through $N-1$ and use integers $n_x$ with distinct nonzero ordered differences. For instance $n_x=2^{j(x)}$ works since the dyadic valuation and odd part of $2^a(2^d-1)$ recover both indices for positive differences. For real $t$ use the site program
$$U(t)=F\operatorname{diag}(e^{i n_x t})$$
All site entries have modulus $1/\sqrt N$. The relative programs $U(t)U(t')^*$ are simultaneously Walsh-diagonal. We claim commutation only for these relative programs. An output $r$ gives $w_r(t)^t\lambda$ with
$$w_{r,j}(t)=|(U(t)F)_{rj}|^2 =N^{-2}\sum_{x,y}(-1)^{(r+j)\cdot(x+y)}e^{i(n_x-n_y)t}$$
where $j$ is a spectral index.

The numbers $w_{r,j}$ are positive or zero and sum to one. Thus the detector measures a weighted mean of the mode intensities. With no phase shift only its own Walsh mode appears. Varying the pulse duration $t$ redistributes the weights in a way we can calculate without knowing the state of the magnet.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.6) to (8,0.6);
\node[anchor=east] at (-0.025,0.6) {$0.25$};
\draw[black!17] (0,1.2) to (8,1.2);
\node[anchor=east] at (-0.025,1.2) {$0.5$};
\draw[black!17] (0,1.8) to (8,1.8);
\node[anchor=east] at (-0.025,1.8) {$0.75$};
\draw[black!17] (0,2.4) to (8,2.4);
\node[anchor=east] at (-0.025,2.4) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2,0) to (2,-0.065);
\node[anchor=north] at (2,-0.07) {$0.25$};
\draw[black!55] (4,0) to (4,-0.065);
\node[anchor=north] at (4,-0.07) {$0.5$};
\draw[black!55] (6,0) to (6,-0.065);
\node[anchor=north] at (6,-0.07) {$0.75$};
\draw[black!55] (8,0) to (8,-0.065);
\node[anchor=north] at (8,-0.07) {$1$};
\draw[black!55] (0,0) to (8,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (8.02,0) {$t/\pi$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.4) (0.04,2.3957) (0.08,2.383) (0.12,2.3619) (0.16,2.3327) (0.2,2.2955) (0.24,2.2507) (0.28,2.1987) (0.32,2.14) (0.36,2.0749) (0.4,2.0042) (0.44,1.9283) (0.48,1.8479) (0.52,1.7638) (0.56,1.6765) (0.6,1.5869) (0.64,1.4955) (0.68,1.4033) (0.72,1.3108) (0.76,1.2188) (0.8,1.128) (0.84,1.0391) (0.88,0.9528) (0.92,0.8696) (0.96,0.7901) (1,0.7148) (1.04,0.6442) (1.08,0.5788) (1.12,0.5188) (1.16,0.4645) (1.2,0.4162) (1.24,0.3741) (1.28,0.3382) (1.32,0.3085) (1.36,0.285) (1.4,0.2677) (1.44,0.2563) (1.48,0.2506) (1.52,0.2503) (1.56,0.2551) (1.6,0.2646) (1.64,0.2784) (1.68,0.296) (1.72,0.317) (1.76,0.3408) (1.8,0.3668) (1.84,0.3946) (1.88,0.4236) (1.92,0.4532) (1.96,0.4829) (2,0.5121) (2.04,0.5404) (2.08,0.5673) (2.12,0.5922) (2.16,0.6148) (2.2,0.6347) (2.24,0.6516) (2.28,0.6651) (2.32,0.6751) (2.36,0.6813) (2.4,0.6836) (2.44,0.682) (2.48,0.6764) (2.52,0.6668) (2.56,0.6534) (2.6,0.6363) (2.64,0.6156) (2.68,0.5917) (2.72,0.5647) (2.76,0.5351) (2.8,0.5031) (2.84,0.4692) (2.88,0.4338) (2.92,0.3973) (2.96,0.3601) (3,0.3228) (3.04,0.2858) (3.08,0.2496) (3.12,0.2146) (3.16,0.1812) (3.2,0.15) (3.24,0.1212) (3.28,0.0954) (3.32,0.0727) (3.36,0.0536) (3.4,0.0382) (3.44,0.0269) (3.48,0.0197) (3.52,0.0169) (3.56,0.0185) (3.6,0.0245) (3.64,0.0349) (3.68,0.0496) (3.72,0.0686) (3.76,0.0916) (3.8,0.1185) (3.84,0.1489) (3.88,0.1826) (3.92,0.2193) (3.96,0.2585) (4,0.3) (4.04,0.3432) (4.08,0.3878) (4.12,0.4332) (4.16,0.4791) (4.2,0.525) (4.24,0.5703) (4.28,0.6147) (4.32,0.6576) (4.36,0.6987) (4.4,0.7376) (4.44,0.7739) (4.48,0.8071) (4.52,0.8371) (4.56,0.8635) (4.6,0.886) (4.64,0.9045) (4.68,0.9187) (4.72,0.9287) (4.76,0.9343) (4.8,0.9354) (4.84,0.9322) (4.88,0.9246) (4.92,0.9128) (4.96,0.8969) (5,0.8772) (5.04,0.8538) (5.08,0.827) (5.12,0.7971) (5.16,0.7645) (5.2,0.7295) (5.24,0.6924) (5.28,0.6536) (5.32,0.6136) (5.36,0.5726) (5.4,0.5313) (5.44,0.4898) (5.48,0.4487) (5.52,0.4082) (5.56,0.3689) (5.6,0.331) (5.64,0.2948) (5.68,0.2607) (5.72,0.2289) (5.76,0.1996) (5.8,0.1732) (5.84,0.1497) (5.88,0.1294) (5.92,0.1122) (5.96,0.0984) (6,0.0879) (6.04,0.0807) (6.08,0.0768) (6.12,0.0761) (6.16,0.0786) (6.2,0.084) (6.24,0.0923) (6.28,0.1033) (6.32,0.1167) (6.36,0.1323) (6.4,0.15) (6.44,0.1694) (6.48,0.1903) (6.52,0.2125) (6.56,0.2356) (6.6,0.2594) (6.64,0.2837) (6.68,0.3082) (6.72,0.3326) (6.76,0.3567) (6.8,0.3804) (6.84,0.4034) (6.88,0.4255) (6.92,0.4466) (6.96,0.4665) (7,0.4852) (7.04,0.5025) (7.08,0.5184) (7.12,0.5329) (7.16,0.5459) (7.2,0.5574) (7.24,0.5674) (7.28,0.5761) (7.32,0.5834) (7.36,0.5894) (7.4,0.5943) (7.44,0.598) (7.48,0.6008) (7.52,0.6028) (7.56,0.604) (7.6,0.6046) (7.64,0.6046) (7.68,0.6044) (7.72,0.6038) (7.76,0.6031) (7.8,0.6023) (7.84,0.6016) (7.88,0.6009) (7.92,0.6004) (7.96,0.6001) (8,0.6)};
\draw[glowblue,line width=1.1pt] (8.65,2.13) to (9.32,2.13);
\node[anchor=west] at (9.45,2.13) {$j=0$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,0) (0.04,0.0009) (0.08,0.0037) (0.12,0.0082) (0.16,0.0146) (0.2,0.0225) (0.24,0.0321) (0.28,0.043) (0.32,0.0553) (0.36,0.0687) (0.4,0.0831) (0.44,0.0983) (0.48,0.1141) (0.52,0.1303) (0.56,0.1468) (0.6,0.1632) (0.64,0.1795) (0.68,0.1954) (0.72,0.2108) (0.76,0.2255) (0.8,0.2392) (0.84,0.252) (0.88,0.2636) (0.92,0.2739) (0.96,0.2829) (1,0.2905) (1.04,0.2967) (1.08,0.3014) (1.12,0.3047) (1.16,0.3065) (1.2,0.307) (1.24,0.3062) (1.28,0.3042) (1.32,0.3012) (1.36,0.2973) (1.4,0.2926) (1.44,0.2874) (1.48,0.2818) (1.52,0.276) (1.56,0.2702) (1.6,0.2646) (1.64,0.2595) (1.68,0.255) (1.72,0.2513) (1.76,0.2487) (1.8,0.2473) (1.84,0.2473) (1.88,0.2488) (1.92,0.2519) (1.96,0.2568) (2,0.2636) (2.04,0.2723) (2.08,0.2829) (2.12,0.2954) (2.16,0.3098) (2.2,0.3261) (2.24,0.3441) (2.28,0.3638) (2.32,0.385) (2.36,0.4075) (2.4,0.4311) (2.44,0.4557) (2.48,0.481) (2.52,0.5066) (2.56,0.5325) (2.6,0.5582) (2.64,0.5835) (2.68,0.6081) (2.72,0.6317) (2.76,0.6541) (2.8,0.6749) (2.84,0.6939) (2.88,0.7109) (2.92,0.7255) (2.96,0.7376) (3,0.7471) (3.04,0.7537) (3.08,0.7574) (3.12,0.758) (3.16,0.7556) (3.2,0.75) (3.24,0.7414) (3.28,0.7298) (3.32,0.7153) (3.36,0.698) (3.4,0.6782) (3.44,0.6562) (3.48,0.632) (3.52,0.6061) (3.56,0.5788) (3.6,0.5505) (3.64,0.5214) (3.68,0.4921) (3.72,0.463) (3.76,0.4344) (3.8,0.4069) (3.84,0.3808) (3.88,0.3567) (3.92,0.3349) (3.96,0.3159) (4,0.3) (4.04,0.2877) (4.08,0.2793) (4.12,0.2751) (4.16,0.2754) (4.2,0.2805) (4.24,0.2905) (4.28,0.3056) (4.32,0.3259) (4.36,0.3514) (4.4,0.3821) (4.44,0.418) (4.48,0.4589) (4.52,0.5047) (4.56,0.5551) (4.6,0.6098) (4.64,0.6686) (4.68,0.731) (4.72,0.7966) (4.76,0.8649) (4.8,0.9354) (4.84,1.0076) (4.88,1.0809) (4.92,1.1547) (4.96,1.2284) (5,1.3014) (5.04,1.3731) (5.08,1.4427) (5.12,1.5098) (5.16,1.5737) (5.2,1.6338) (5.24,1.6896) (5.28,1.7405) (5.32,1.7861) (5.36,1.8259) (5.4,1.8595) (5.44,1.8866) (5.48,1.9069) (5.52,1.9202) (5.56,1.9263) (5.6,1.9251) (5.64,1.9166) (5.68,1.9007) (5.72,1.8777) (5.76,1.8476) (5.8,1.8108) (5.84,1.7674) (5.88,1.7178) (5.92,1.6625) (5.96,1.6019) (6,1.5364) (6.04,1.4667) (6.08,1.3932) (6.12,1.3168) (6.16,1.2378) (6.2,1.1571) (6.24,1.0753) (6.28,0.993) (6.32,0.9109) (6.36,0.8297) (6.4,0.75) (6.44,0.6725) (6.48,0.5977) (6.52,0.5262) (6.56,0.4585) (6.6,0.395) (6.64,0.3363) (6.68,0.2827) (6.72,0.2345) (6.76,0.1919) (6.8,0.1551) (6.84,0.1243) (6.88,0.0995) (6.92,0.0808) (6.96,0.0679) (7,0.0609) (7.04,0.0596) (7.08,0.0636) (7.12,0.0726) (7.16,0.0864) (7.2,0.1045) (7.24,0.1265) (7.28,0.1519) (7.32,0.1802) (7.36,0.2109) (7.4,0.2433) (7.44,0.2771) (7.48,0.3115) (7.52,0.3461) (7.56,0.3803) (7.6,0.4135) (7.64,0.4453) (7.68,0.4752) (7.72,0.5026) (7.76,0.5273) (7.8,0.5488) (7.84,0.5669) (7.88,0.5812) (7.92,0.5916) (7.96,0.5979) (8,0.6)};
\draw[glowgold,line width=1.1pt] (8.65,1.59) to (9.32,1.59);
\node[anchor=west] at (9.45,1.59) {$j=1$};
\draw[sea,line width=1.1pt] plot coordinates {(0,0) (0.04,0.003) (0.08,0.0119) (0.12,0.0268) (0.16,0.0473) (0.2,0.0733) (0.24,0.1045) (0.28,0.1406) (0.32,0.1811) (0.36,0.2257) (0.4,0.2739) (0.44,0.3251) (0.48,0.3788) (0.52,0.4345) (0.56,0.4915) (0.6,0.5492) (0.64,0.6071) (0.68,0.6645) (0.72,0.7209) (0.76,0.7756) (0.8,0.828) (0.84,0.8777) (0.88,0.9242) (0.92,0.9669) (0.96,1.0055) (1,1.0395) (1.04,1.0687) (1.08,1.0929) (1.12,1.1117) (1.16,1.1251) (1.2,1.133) (1.24,1.1353) (1.28,1.1321) (1.32,1.1236) (1.36,1.1099) (1.4,1.0912) (1.44,1.0679) (1.48,1.0402) (1.52,1.0086) (1.56,0.9735) (1.6,0.9354) (1.64,0.8948) (1.68,0.8523) (1.72,0.8084) (1.76,0.7637) (1.8,0.7188) (1.84,0.6743) (1.88,0.6308) (1.92,0.5889) (1.96,0.5492) (2,0.5121) (2.04,0.4783) (2.08,0.4482) (2.12,0.4222) (2.16,0.4008) (2.2,0.3843) (2.24,0.373) (2.28,0.3671) (2.32,0.3669) (2.36,0.3724) (2.4,0.3836) (2.44,0.4007) (2.48,0.4235) (2.52,0.4519) (2.56,0.4856) (2.6,0.5245) (2.64,0.5683) (2.68,0.6166) (2.72,0.6689) (2.76,0.7248) (2.8,0.7839) (2.84,0.8456) (2.88,0.9093) (2.92,0.9744) (2.96,1.0405) (3,1.1068) (3.04,1.1727) (3.08,1.2377) (3.12,1.3011) (3.16,1.3623) (3.2,1.4208) (3.24,1.476) (3.28,1.5275) (3.32,1.5747) (3.36,1.6171) (3.4,1.6545) (3.44,1.6864) (3.48,1.7127) (3.52,1.7329) (3.56,1.747) (3.6,1.7548) (3.64,1.7562) (3.68,1.7513) (3.72,1.7401) (3.76,1.7227) (3.8,1.6992) (3.84,1.6699) (3.88,1.635) (3.92,1.5948) (3.96,1.5497) (4,1.5) (4.04,1.4462) (4.08,1.3886) (4.12,1.3279) (4.16,1.2644) (4.2,1.1986) (4.24,1.1311) (4.28,1.0624) (4.32,0.993) (4.36,0.9233) (4.4,0.8539) (4.44,0.7853) (4.48,0.7178) (4.52,0.652) (4.56,0.5881) (4.6,0.5266) (4.64,0.4678) (4.68,0.412) (4.72,0.3594) (4.76,0.3102) (4.8,0.2646) (4.84,0.2227) (4.88,0.1846) (4.92,0.1503) (4.96,0.1199) (5,0.0932) (5.04,0.0703) (5.08,0.0509) (5.12,0.035) (5.16,0.0223) (5.2,0.0127) (5.24,0.006) (5.28,0.0019) (5.32,0.0001) (5.36,0.0004) (5.4,0.0026) (5.44,0.0062) (5.48,0.0112) (5.52,0.0171) (5.56,0.0238) (5.6,0.031) (5.64,0.0384) (5.68,0.0458) (5.72,0.0531) (5.76,0.06) (5.8,0.0665) (5.84,0.0723) (5.88,0.0774) (5.92,0.0818) (5.96,0.0852) (6,0.0879) (6.04,0.0896) (6.08,0.0906) (6.12,0.0907) (6.16,0.0902) (6.2,0.0891) (6.24,0.0875) (6.28,0.0856) (6.32,0.0834) (6.36,0.0813) (6.4,0.0792) (6.44,0.0774) (6.48,0.076) (6.52,0.0753) (6.56,0.0754) (6.6,0.0763) (6.64,0.0784) (6.68,0.0816) (6.72,0.0862) (6.76,0.0921) (6.8,0.0996) (6.84,0.1086) (6.88,0.1192) (6.92,0.1314) (6.96,0.1452) (7,0.1605) (7.04,0.1773) (7.08,0.1955) (7.12,0.215) (7.16,0.2357) (7.2,0.2574) (7.24,0.28) (7.28,0.3032) (7.32,0.3269) (7.36,0.3509) (7.4,0.375) (7.44,0.3989) (7.48,0.4224) (7.52,0.4452) (7.56,0.4673) (7.6,0.4882) (7.64,0.5079) (7.68,0.5262) (7.72,0.5427) (7.76,0.5574) (7.8,0.5701) (7.84,0.5807) (7.88,0.5891) (7.92,0.5951) (7.96,0.5988) (8,0.6)};
\draw[sea,line width=1.1pt] (8.65,1.05) to (9.32,1.05);
\node[anchor=west] at (9.45,1.05) {$j=2$};
\draw[violetink,line width=1.1pt] plot coordinates {(0,0) (0.04,0.0003) (0.08,0.0013) (0.12,0.003) (0.16,0.0055) (0.2,0.0087) (0.24,0.0127) (0.28,0.0177) (0.32,0.0237) (0.36,0.0307) (0.4,0.0389) (0.44,0.0483) (0.48,0.0591) (0.52,0.0714) (0.56,0.0852) (0.6,0.1007) (0.64,0.1178) (0.68,0.1368) (0.72,0.1575) (0.76,0.1802) (0.8,0.2047) (0.84,0.2311) (0.88,0.2595) (0.92,0.2896) (0.96,0.3215) (1,0.3551) (1.04,0.3903) (1.08,0.427) (1.12,0.4649) (1.16,0.5039) (1.2,0.5438) (1.24,0.5844) (1.28,0.6255) (1.32,0.6667) (1.36,0.7078) (1.4,0.7485) (1.44,0.7885) (1.48,0.8275) (1.52,0.8652) (1.56,0.9013) (1.6,0.9354) (1.64,0.9673) (1.68,0.9967) (1.72,1.0233) (1.76,1.0469) (1.8,1.0671) (1.84,1.0838) (1.88,1.0968) (1.92,1.106) (1.96,1.1111) (2,1.1121) (2.04,1.109) (2.08,1.1017) (2.12,1.0902) (2.16,1.0745) (2.2,1.0549) (2.24,1.0313) (2.28,1.0039) (2.32,0.973) (2.36,0.9388) (2.4,0.9016) (2.44,0.8616) (2.48,0.8192) (2.52,0.7747) (2.56,0.7285) (2.6,0.681) (2.64,0.6326) (2.68,0.5837) (2.72,0.5347) (2.76,0.486) (2.8,0.4381) (2.84,0.3913) (2.88,0.3461) (2.92,0.3028) (2.96,0.2617) (3,0.2233) (3.04,0.1877) (3.08,0.1553) (3.12,0.1263) (3.16,0.1009) (3.2,0.0792) (3.24,0.0613) (3.28,0.0474) (3.32,0.0374) (3.36,0.0313) (3.4,0.029) (3.44,0.0305) (3.48,0.0356) (3.52,0.0441) (3.56,0.0557) (3.6,0.0703) (3.64,0.0874) (3.68,0.1069) (3.72,0.1283) (3.76,0.1513) (3.8,0.1754) (3.84,0.2004) (3.88,0.2257) (3.92,0.251) (3.96,0.2759) (4,0.3) (4.04,0.3229) (4.08,0.3443) (4.12,0.3638) (4.16,0.3811) (4.2,0.3959) (4.24,0.4081) (4.28,0.4173) (4.32,0.4235) (4.36,0.4266) (4.4,0.4263) (4.44,0.4229) (4.48,0.4162) (4.52,0.4063) (4.56,0.3934) (4.6,0.3776) (4.64,0.3591) (4.68,0.3383) (4.72,0.3154) (4.76,0.2907) (4.8,0.2646) (4.84,0.2375) (4.88,0.2099) (4.92,0.1822) (4.96,0.1548) (5,0.1282) (5.04,0.1029) (5.08,0.0794) (5.12,0.0581) (5.16,0.0395) (5.2,0.024) (5.24,0.0121) (5.28,0.004) (5.32,0.0003) (5.36,0.001) (5.4,0.0067) (5.44,0.0173) (5.48,0.0332) (5.52,0.0544) (5.56,0.081) (5.6,0.113) (5.64,0.1503) (5.68,0.1928) (5.72,0.2403) (5.76,0.2927) (5.8,0.3495) (5.84,0.4105) (5.88,0.4753) (5.92,0.5435) (5.96,0.6145) (6,0.6879) (6.04,0.763) (6.08,0.8394) (6.12,0.9164) (6.16,0.9934) (6.2,1.0698) (6.24,1.1449) (6.28,1.2182) (6.32,1.289) (6.36,1.3567) (6.4,1.4208) (6.44,1.4807) (6.48,1.536) (6.52,1.5861) (6.56,1.6306) (6.6,1.6692) (6.64,1.7016) (6.68,1.7275) (6.72,1.7468) (6.76,1.7593) (6.8,1.7649) (6.84,1.7637) (6.88,1.7558) (6.92,1.7413) (6.96,1.7204) (7,1.6934) (7.04,1.6606) (7.08,1.6225) (7.12,1.5795) (7.16,1.532) (7.2,1.4807) (7.24,1.4261) (7.28,1.3688) (7.32,1.3095) (7.36,1.2488) (7.4,1.1874) (7.44,1.126) (7.48,1.0653) (7.52,1.0059) (7.56,0.9485) (7.6,0.8937) (7.64,0.8421) (7.68,0.7943) (7.72,0.7509) (7.76,0.7122) (7.8,0.6787) (7.84,0.6508) (7.88,0.6287) (7.92,0.6128) (7.96,0.6032) (8,0.6)};
\draw[violetink,line width=1.1pt] (8.65,0.51) to (9.32,0.51);
\node[anchor=west] at (9.45,0.51) {$j=3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 27.}} Weights of the $4$ Walsh modes at detector $r=0$. At $t=\pi$ one site has reversed sign and the detector samples all modes equally.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}
Let $L\ge b$ and choose $L$ rationally independent positive algebraic times. Any $b$ of the corresponding settings with one arbitrary known output each identify $v$. For fixed detector labels the minimum Hamming distance of the observation vectors is $L-b+1$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For each fixed $r$ these rows span $\mathbb{R}^N$ as $t$ varies. Indeed a vector orthogonal to every row must sum to zero by the constant coefficient. Its Walsh transform at every nonzero lag $x+y$ vanishes by isolation of the corresponding ordered difference. Fourier integration over one period extracts each coefficient. In particular the rows restricted to $E$ span its dual.

Choose an algebraic basis matrix $V_E$ for $E$. Given arbitrary outputs $r_1,\ldots,r_b$, the determinant with rows $w_{r_j}(t_j)^t V_E$ is not identically zero as a function of $b$ variables. Choose the rows successively outside the span of previous ones by the preceding paragraph.

After collecting terms this determinant is a nonzero finite Fourier polynomial with algebraic coefficients. If the $t_j$ are rationally independent algebraic numbers, distinct exponent vectors yield distinct algebraic arguments after multiplication by $i$. By Lindemann-Weierstrass \cite{lw}, the exponentials of distinct algebraic numbers are linearly independent over the algebraic numbers. Hence this determinant is nonzero. In particular there is no need to observe the same detector at different settings.

One can use square roots of distinct primes for the times. In this case successively adjoining prime square roots doubles the degree at each step. Indeed the independent sign changes on earlier roots have distinct characters on the squarefree products. If the next square root already belonged to the field, it would be a simultaneous eigenvector and hence a rational multiple of one such product, contrary to prime factorization after squaring. This also proves independence by induction. Every $b$ retained settings, with even one output per setting, now recover $v$ after subtracting the known uniform part.

For $L\ge b$ settings and one known detector label per setting the exact observation words have minimum distance $L-b+1$. The lower bound follows from injectivity on every $b$ settings. For equality take a nonzero vector of $E$ annihilated by $b-1$ chosen rows and compare its readings with those of zero. This argument concerns the full linear model. Thus $e$ erased settings and $s_0$ unknown scalar corruptions are uniquely correctable when $2s_0+e\le L-b$.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Settings $L$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$6$} & \textcolor{glowblue}{$7$} & \textcolor{glowblue}{$8$}\\
\hline
Minimum distance & $1$ & $2$ & $3$ & $4$ & $5$\\
\hline
Lost settings tolerated & $0$ & $1$ & $2$ & $3$ & $4$\\
\hline
Unknown errors corrected & $0$ & $0$ & $1$ & $1$ & $2$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 11.}} $4$ parameters with fixed detector labels. An erroneous reading of unknown location costs twice as much distance as an erasure.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The program \texttt{check\_IX.py} tests this design in dimension 16. The proof gives no uniform conditioning guarantee. Powers of $2$ can entail very high control frequencies. Polynomially bounded alternatives include $n_x=2N^2j(x)+j(x)^2$. Indeed each positive difference recovers its index difference by integer division by $2N^2$, and its remainder then determines the index sum.

For the class model one can retain the direct readings and use a common finite alphabet for all settings. The parameter $k$ counts the losses allowed. In the exponent of a phase an element of $G$ is identified with its integer label in the chosen binary basis.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Direct and redundant masks]\label{A}
Partition $G-\{0\}$ into $b$ nonempty classes. Suppose $c$ equals $\theta_a$ on class $a$. There are $b$ masks taking values in $\{1,\mathrm{i},-1,-\mathrm{i}\}$ that recover the $b$ parameters by signed coordinate readings with any one known output per mask. For $k\ge1$ append
$$z_j(x)=\omega^{jx},\qquad 1\le j\le k, \qquad \omega=e^{2\pi\mathrm{i}/Q},\qquad Q>2(N-1)k(k+1)$$
where $Q$ is a power of $2$ and the exponent uses integer labels. Any $b$ of these $b+k$ settings still suffice with any detector choices. For each choice of labels the resulting real linear code has distance $k+1$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Proposition~\ref{directmask} provides the signed coordinate readings.

For a formal variable $X$, the correlation of $z_j(x)=X^{jx}$, with conjugation replaced by inversion, factors as
$$R_j(d;X)=\prod_{u:\,d_u=1} \frac{X^{j2^u}+X^{-j2^u}}{2}$$
Indeed the integer difference $x-(x+d)$, where addition inside the parentheses is binary, has independent terms of either sign on the flipped bits. The entry in class $a$ at detector $s_j$ is
$$B_{ja}(X)=\sum_{d\in a}\chi_{s_j}(d)R_j(d;X)$$
Let $m_a$ be the greatest integer label in the class. The highest exponent is $jm_a$, with coefficient $\chi_{s_j}(m_a)2^{-\mathrm{wt}(m_a)}\ne0$, where $\mathrm{wt}$ counts set bits. All the $m_a$ are distinct.

Consider any square minor with rows in increasing order, columns in increasing order of $m_a$. Its greatest possible exponent is attained uniquely by matching the ordered lists. Indeed removing an inversion increases the exponent sum strictly. Taking a lower term also reduces the sum. Thus the determinant is a nonzero Laurent polynomial over $\mathbb Q$ supported between $-D_0$ and $D_0$ for $D_0=(N-1)k(k+1)/2$.

Multiplication by $X^{D_0}$ produces degree at most $2D_0$. The minimal polynomial of $\omega$ over the rationals is $X^{Q/2}+1$, irreducible by Eisenstein at $2$ after translation by $1$. Since $Q/2>2D_0$, every such minor survives specialization.

From any $b$ readings expand the determinant along the retained signed coordinate rows. The remaining minor uses the missing classes and the chosen extra settings. This proves recovery.

For fixed labels a nonzero word can vanish at most $b-1$ times, and $b-1$ equations have a nontrivial common nullspace. Thus the distance is $k+1$. $2$ words at that distance become indistinguishable after erasing positions and splitting the remaining differences between $2$ error patterns exactly at the usual failure threshold. Consequently $e$ known losses and $s$ errors at unknown positions are always correctable precisely when $e+2s\le k$, for worst-case errors and at most those budgets.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[anchor=east] at (-0.65,0.75) {$j=1$};
\filldraw[fill=white,draw=black!32] (0,0.75) circle (0.513);
\draw[black!19] (-0.4925,0.75) to (0.4925,0.75);
\draw[black!19] (0,0.2575) to (0,1.2425);
\draw[glowblue,line width=1.02pt,->,>=stealth] (0,0.75) to (0.4925,0.75);
\filldraw[fill=white,draw=black!32] (1.39,0.75) circle (0.513);
\draw[black!19] (0.8975,0.75) to (1.8825,0.75);
\draw[black!19] (1.39,0.2575) to (1.39,1.2425);
\draw[glowblue,line width=1.02pt,->,>=stealth] (1.39,0.75) to (1.8819,0.7742);
\filldraw[fill=white,draw=black!32] (2.78,0.75) circle (0.513);
\draw[black!19] (2.2875,0.75) to (3.2725,0.75);
\draw[black!19] (2.78,0.2575) to (2.78,1.2425);
\draw[glowblue,line width=1.02pt,->,>=stealth] (2.78,0.75) to (3.2701,0.7983);
\filldraw[fill=white,draw=black!32] (4.17,0.75) circle (0.513);
\draw[black!19] (3.6775,0.75) to (4.6625,0.75);
\draw[black!19] (4.17,0.2575) to (4.17,1.2425);
\draw[glowblue,line width=1.02pt,->,>=stealth] (4.17,0.75) to (4.6571,0.8223);
\filldraw[fill=white,draw=black!32] (5.56,0.75) circle (0.513);
\draw[black!19] (5.0675,0.75) to (6.0525,0.75);
\draw[black!19] (5.56,0.2575) to (5.56,1.2425);
\draw[glowblue,line width=1.02pt,->,>=stealth] (5.56,0.75) to (6.043,0.8461);
\filldraw[fill=white,draw=black!32] (6.95,0.75) circle (0.513);
\draw[black!19] (6.4575,0.75) to (7.4425,0.75);
\draw[black!19] (6.95,0.2575) to (6.95,1.2425);
\draw[glowblue,line width=1.02pt,->,>=stealth] (6.95,0.75) to (7.4277,0.8697);
\filldraw[fill=white,draw=black!32] (8.34,0.75) circle (0.513);
\draw[black!19] (7.8475,0.75) to (8.8325,0.75);
\draw[black!19] (8.34,0.2575) to (8.34,1.2425);
\draw[glowblue,line width=1.02pt,->,>=stealth] (8.34,0.75) to (8.8113,0.893);
\filldraw[fill=white,draw=black!32] (9.73,0.75) circle (0.513);
\draw[black!19] (9.2375,0.75) to (10.2225,0.75);
\draw[black!19] (9.73,0.2575) to (9.73,1.2425);
\draw[glowblue,line width=1.02pt,->,>=stealth] (9.73,0.75) to (10.1937,0.9159);
\node[anchor=east] at (-0.65,-0.5) {$j=2$};
\filldraw[fill=white,draw=black!32] (0,-0.5) circle (0.513);
\draw[black!19] (-0.4925,-0.5) to (0.4925,-0.5);
\draw[black!19] (0,-0.9925) to (0,-0.0075);
\draw[glowgold,line width=1.02pt,->,>=stealth] (0,-0.5) to (0.4925,-0.5);
\node[] at (0,-1.5) {$0$};
\filldraw[fill=white,draw=black!32] (1.39,-0.5) circle (0.513);
\draw[black!19] (0.8975,-0.5) to (1.8825,-0.5);
\draw[black!19] (1.39,-0.9925) to (1.39,-0.0075);
\draw[glowgold,line width=1.02pt,->,>=stealth] (1.39,-0.5) to (1.8801,-0.4517);
\node[] at (1.39,-1.5) {$1$};
\filldraw[fill=white,draw=black!32] (2.78,-0.5) circle (0.513);
\draw[black!19] (2.2875,-0.5) to (3.2725,-0.5);
\draw[black!19] (2.78,-0.9925) to (2.78,-0.0075);
\draw[glowgold,line width=1.02pt,->,>=stealth] (2.78,-0.5) to (3.263,-0.4039);
\node[] at (2.78,-1.5) {$2$};
\filldraw[fill=white,draw=black!32] (4.17,-0.5) circle (0.513);
\draw[black!19] (3.6775,-0.5) to (4.6625,-0.5);
\draw[black!19] (4.17,-0.9925) to (4.17,-0.0075);
\draw[glowgold,line width=1.02pt,->,>=stealth] (4.17,-0.5) to (4.6413,-0.357);
\node[] at (4.17,-1.5) {$3$};
\filldraw[fill=white,draw=black!32] (5.56,-0.5) circle (0.513);
\draw[black!19] (5.0675,-0.5) to (6.0525,-0.5);
\draw[black!19] (5.56,-0.9925) to (5.56,-0.0075);
\draw[glowgold,line width=1.02pt,->,>=stealth] (5.56,-0.5) to (6.015,-0.3115);
\node[] at (5.56,-1.5) {$4$};
\filldraw[fill=white,draw=black!32] (6.95,-0.5) circle (0.513);
\draw[black!19] (6.4575,-0.5) to (7.4425,-0.5);
\draw[black!19] (6.95,-0.9925) to (6.95,-0.0075);
\draw[glowgold,line width=1.02pt,->,>=stealth] (6.95,-0.5) to (7.3843,-0.2678);
\node[] at (6.95,-1.5) {$5$};
\filldraw[fill=white,draw=black!32] (8.34,-0.5) circle (0.513);
\draw[black!19] (7.8475,-0.5) to (8.8325,-0.5);
\draw[black!19] (8.34,-0.9925) to (8.34,-0.0075);
\draw[glowgold,line width=1.02pt,->,>=stealth] (8.34,-0.5) to (8.7495,-0.2264);
\node[] at (8.34,-1.5) {$6$};
\filldraw[fill=white,draw=black!32] (9.73,-0.5) circle (0.513);
\draw[black!19] (9.2375,-0.5) to (10.2225,-0.5);
\draw[black!19] (9.73,-0.9925) to (9.73,-0.0075);
\draw[glowgold,line width=1.02pt,->,>=stealth] (9.73,-0.5) to (10.1107,-0.1876);
\node[] at (9.73,-1.5) {$7$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 28.}} Extra masks at level $128$ for $8$ sites and $2$ losses, indexed by the integer site labels. The total phase variation in the second row is only $7\pi/32$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The proof uses only the distinct largest labels of a basis of the missing coordinates. This observation gives the following extension.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}
Direct masks on $b$ independent coordinates and the same $k$ extra masks give recovery from any $b$ settings on a rational linear lag space of dimension $b$.
\end{corollary}

\begin{proof}
Select $b$ independent lag coordinates and measure them by the direct masks. On the kernel of the retained coordinates take a rational basis in echelon form, ordering lags by decreasing label. The largest nonzero labels of the basis vectors are distinct. Their coefficients multiply the leading terms above by nonzero rational numbers. The determinant proof applies verbatim to that kernel. The direct gain one concerns the selected coordinates only.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Redundancy inside a Hadamard matrix]
In the block model of Theorem~\ref{lift}, let $1\le v\le 2d-r$. Partition the nonzero lags of $V$ into $b$ classes, leaving the other lags arbitrary. One can recover the $b$ class values from any $b$ of $b+k$ settings with the level in Theorem~\ref{A} computed at $N=2^v$. All inverse norms for any fixed selection of settings range over exactly the same values as in the smaller Walsh experiment.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Apply Theorem~\ref{lift} to each of the masks in Theorem~\ref{A}. The common level is divisible by $4$, so the additional phases do not change it. Restricting the character of each detector to $V$ gives the same row as in the smaller problem. Every combination of labels there occurs because the restriction map is onto and choices are independent.
\end{proof}

With moments supported on the readable matchings the same conclusion holds on their whole sign group by the block calculation in Section~\ref{families}. Without the support assumption the dimension bound ensures that the neglected correlations contribute exactly zero.

Exact recovery leaves open the size of the errors after inversion. In the general frame problem Holmes and Paulsen \cite{HP} study the effect of erased coefficients on reconstruction. Fickus and Mixon \cite{FM} ask for a bounded condition number after losing a fixed fraction of a frame. Here the number of losses is fixed, the inverse norm can grow and we retain the $b$ direct readings as a prescribed part of the design. This requirement makes the passage from one loss to $2$ losses particularly expensive.

For fixed detector labels multiply each direct row by its known sign. The data are then $(x,Vx)$ for an unknown $x\in\mathbb R^b$ and some $V\in M_{k\times b}(\mathbb R)$. Let $K$ be the maximum Euclidean inverse norm over the selections of $b$ readings, with $K=\infty$ for a singular selection. For masks we also maximize over the detector labels. With $2$ extra rows the inverse norm grows at least as fast as $b^{3/2}$. A product construction attains this order for the Walsh model. We give a bound for all $k\ge2$ and determine the asymptotic constant when the $2$ extra rows are unrestricted.

Suppose the retained readings have errors $e$ due to the finite number of spin configurations sampled. Then the error in the recovered correlations is at most $K\|e\|_2$. A nearly singular choice of detectors can force us to observe the magnet for a long time even when every lost reading can in principle be restored.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[The price of a second loss]\label{price}
Let $b\ge3$ and $k\ge2$. For any $k$ extra real rows appended to $b$ direct readings we have
$$K\ge\frac{\sqrt b}{2\sin(\pi/(2b))}\ge \frac{b^{3/2}}{\pi}$$
regardless of the size of the entries. In particular these bounds hold for any $k$ extra masks in Theorem~\ref{A}, even with the detectors fixed in advance.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Discard all but $2$ extra rows. If recovery always holds, the resulting matrix $V$ with $2$ rows has every pair of columns independent, by losing the corresponding pair of direct readings. Take
$$U=(VV^t)^{-1/2}V,\qquad P=I-U^tU$$
so the rows of $U$ are orthonormal and $P$ projects onto $\ker V$. For a pair of indices $S$ let $E_S$ be the inclusion of its coordinate space and $U_S=UE_S$.

Lose the direct readings in $S$. On the unit sphere of $\ker V$ the sum of squares of the surviving data is $1-\|E_S^t x\|^2$. The largest possible squared norm of the missing coordinates there is
$$\|E_S^tP\|^2=\|E_S^tPE_S\|=\|I_2-U_S^tU_S\|=1-\sigma_{\min}(U_S)^2$$
where $\sigma_{\min}$ denotes the least singular value. Consequently $K^{-1}\le \sigma_{\min}(U_S)$ for every pair. The restriction to the kernel is what removes the size of the extra rows from the estimate.

Write $r_i$ for the lengths of the columns of $U$ in cyclic order of their lines in the plane. Let $\varphi_i$ be the consecutive angular gaps modulo $\pi$, including the last gap, so that
$$\sum_i\varphi_i=\pi,\qquad\sum_i r_i^2=2$$
by the projective ordering and the row norms. For a consecutive pair take coefficients proportional to $1/r_i$ and $\pm1/r_{i+1}$, choosing the sign which gives the difference of the unit vectors at angle $\varphi_i$. Normalizing the coefficients gives
$$K^{-1}\sqrt{r_i^{-2}+r_{i+1}^{-2}}\le 2\sin(\varphi_i/2)$$
with cyclic indices. By the quadratic mean inequality and convexity of $x^{-1/2}$ the sum of the square roots on the left is at least $\sqrt2\sum_i r_i^{-1}\ge b^{3/2}$. The sum on the right is at most $2b\sin(\pi/(2b))$ by concavity. Division proves the first inequality and $\sin u\le u$ gives the second.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{$b$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$7$} & \textcolor{glowblue}{$15$} & \textcolor{glowblue}{$31$} & \textcolor{glowblue}{$63$}\\
\hline
$\sqrt b/(2\sin(\pi/(2b)))$ & $1.73$ & $5.94$ & $18.53$ & $54.96$ & $159.19$\\
\hline
$b^{3/2}/\pi$ & $1.65$ & $5.90$ & $18.49$ & $54.94$ & $159.17$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 12.}} Lower bounds for the worst amplification with at least $2$ extra readings. The rounded bounds nearly coincide even for small systems.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

There are $2$ natural error norms here. We can ask for the original correlations $x$ alone or the complete list of readings $(x,Vx)$ including the lost entries. Write $K_*$ for the worst inverse norm in the second problem. Projection onto the first $b$ coordinates gives $K\le K_*$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[The real linear problem]
For $k=2$ and $n=b+2$, the minimum of $K_*$ over real extra rows is
$$\min_V K_*=\frac{\sqrt n}{2\sin(\pi/(2n))}$$
for every $b\ge1$. The minimum is attained with entries of $V$ in $[-1,1]$. With or without this restriction, the infimum of $K$ is asymptotic to $b^{3/2}/\pi$ as $b$ tends to infinity.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The complete readings $w=(x,Vx)$ fill the kernel of $B=[V,-I_2]$. Put $U=(BB^t)^{-1/2}B$. When the pair $S$ is erased and $C$ survives, the least value of $\|w_C\|$ over unit vectors in this kernel is
$$\sqrt{1-\|I_2-U_S^tU_S\|}=\sigma_{\min}(U_S)$$
by the projection calculation in Theorem~\ref{price}. Thus $K_*^{-1}$ is the least of these singular values. The cyclic gap argument there applies to all $n$ columns of $U$, whose squared lengths sum to $2$. This gives the lower bound.

Take $P$ with unit columns at angles $j\pi/n$ for $0\le j<n$. Summing the double angles gives $PP^t=(n/2)I_2$. Choose a pair $S_0$ maximizing $|\det P_{S_0}|$ and put these columns last. Then
$$-P_{S_0}^{-1}P=[V,-I_2]$$
with $|V_{ij}|\le1$ by Cramer's rule. The kernel is unchanged. We may therefore use $\sqrt{2/n}\,P$ for the orthonormal rows. The smallest squared singular value over all pairs is
$$\frac2n(1-\cos(\pi/n))=\frac4n\sin^2(\pi/(2n))$$
with equality for neighbors. This proves the formula for $K_*$. The assertion for $K$ follows from $K\le K_*$ and Theorem~\ref{price}.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=black!2,draw=black!25] (0,0) circle (1.24);
\draw[glowblue,thick] (1.0739,0.62) to (-1.0739,-0.62);
\draw[glowblue,thick] (0,1.24) to (-0,-1.24);
\draw[glowblue,thick] (-1.0739,0.62) to (1.0739,-0.62);
\node[] at (0,-1.62) {$n=3$};
\filldraw[fill=black!2,draw=black!25] (4.5,0) circle (1.24);
\draw[glowgold,thick] (5.6793,0.3832) to (3.3207,-0.3832);
\draw[glowgold,thick] (5.2289,1.0032) to (3.7711,-1.0032);
\draw[glowgold,thick] (4.5,1.24) to (4.5,-1.24);
\draw[glowgold,thick] (3.7711,1.0032) to (5.2289,-1.0032);
\draw[glowgold,thick] (3.3207,0.3832) to (5.6793,-0.3832);
\node[] at (4.5,-1.62) {$n=5$};
\filldraw[fill=black!2,draw=black!25] (9,0) circle (1.24);
\draw[sea,thick] (10.2212,0.2153) to (7.7788,-0.2153);
\draw[sea,thick] (10.0739,0.62) to (7.9261,-0.62);
\draw[sea,thick] (9.7971,0.9499) to (8.2029,-0.9499);
\draw[sea,thick] (9.4241,1.1652) to (8.5759,-1.1652);
\draw[sea,thick] (9,1.24) to (9,-1.24);
\draw[sea,thick] (8.5759,1.1652) to (9.4241,-1.1652);
\draw[sea,thick] (8.2029,0.9499) to (9.7971,-0.9499);
\draw[sea,thick] (7.9261,0.62) to (10.0739,-0.62);
\draw[sea,thick] (7.7788,0.2153) to (10.2212,-0.2153);
\node[] at (9,-1.62) {$n=9$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 29.}} The $n=b+2$ column directions before the change of basis. Each line counts once, so the separation is $\pi/n$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

There is an extra constraint for masks. Each setting specifies all its possible detector rows simultaneously. For one extra setting on the full Walsh model the constant mask gives coefficients of modulus $1$ on every lag. Replacing a lost coordinate uses just one subtraction of a signed sum of the other coordinates, with inverse norm at most $1+\sqrt b$. For $2$ extra settings the following construction attains the order in Theorem~\ref{price} uniformly in the labels.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[A product mask for 2 losses]\label{product}
In the full Walsh model $b=N-1$, append the constant mask and
$$z(x)=\prod_{u=0}^{r-1}e^{\mathrm i\theta_u x_u},\qquad \cos\theta_u=e^{-2^u/N},\quad 0<\theta_u<\pi/2$$
to the $b$ direct masks. Every $b$ settings suffice with arbitrary known detectors and
$$K\le 1+8N(1+\sqrt{2N})$$
both for these masks and after rounding each entry of $z$ to the nearest root of unity of order $128N$. Thus the best order of $K$ for $2$ losses is $b^{3/2}$ even with a cyclic level linear in $N$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Averaging independently over the bits gives
$$R_z(d)=\prod_{u:\,d_u=1}\cos\theta_u=e^{-d/N}$$
with the integer label $d$. These values are at least $1/e$ and distinct values differ by at least $1/(eN)$ by the mean value theorem. The rounding is performed on the phase of each complete mask entry. Each difference of phases changes by at most $2\pi/(128N)$, hence the same bound holds for the change of an autocorrelation. The new values are greater than $1/4$ and their gaps exceed $1/(4N)$ since $1/e-\pi/32>1/4$.

When the direct readings at $d,d'$ are lost, the $2$ extra rows restricted to those coordinates have first row $(\pm1,\pm1)$ and second row $(\pm R(d),\pm R(d'))$ with $R$ the original or rounded autocorrelation. The absolute determinant is either the sum or the absolute difference of the $2$ positive values, hence at least $1/(4N)$. The adjugate has norm at most $2$ by the entry bounds. The inverse norm on these $2$ coordinates is at most $8N$.

More generally if the retained extra rows are $[D,E]$ on the lost and known coordinates respectively, then for readings $u,v$ the reconstructed vector in that order is
$$(D^{-1}(u-Ev),v)$$
with operator norm at most $1+\|D^{-1}\|(1+\|E\|)$. Here $\|E\|\le\sqrt{2N}$. If only one direct reading is lost the scalar inverse has modulus at most $4$, and if none is lost the gain is one. This proves the bound, and Theorem~\ref{price} gives the order as $N$ increases.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.0525,0) rectangle (0.3225,2.1808);
\fill[glowblue] (0.4275,0) rectangle (0.6975,2.1137);
\fill[glowblue] (0.8025,0) rectangle (1.0725,2.0486);
\fill[glowblue] (1.1775,0) rectangle (1.4475,1.9856);
\fill[glowblue] (1.5525,0) rectangle (1.8225,1.9245);
\fill[glowblue] (1.9275,0) rectangle (2.1975,1.8653);
\fill[glowblue] (2.3025,0) rectangle (2.5725,1.8079);
\fill[glowblue] (2.6775,0) rectangle (2.9475,1.7523);
\fill[glowblue] (3.0525,0) rectangle (3.3225,1.6984);
\fill[glowblue] (3.4275,0) rectangle (3.6975,1.6461);
\fill[glowblue] (3.8025,0) rectangle (4.0725,1.5955);
\fill[glowblue] (4.1775,0) rectangle (4.4475,1.5464);
\fill[glowblue] (4.5525,0) rectangle (4.8225,1.4988);
\fill[glowblue] (4.9275,0) rectangle (5.1975,1.4527);
\fill[glowblue] (5.3025,0) rectangle (5.5725,1.408);
\fill[glowblue] (5.6775,0) rectangle (5.9475,1.3647);
\draw[black!55] (0,0) to (6,0);
\node[] at (3,2.5008) {$d=1,\ldots,16$};
\fill[glowblue] (6.3725,0) rectangle (6.6425,1.3227);
\fill[glowblue] (6.7475,0) rectangle (7.0175,1.282);
\fill[glowblue] (7.1225,0) rectangle (7.3925,1.2426);
\fill[glowblue] (7.4975,0) rectangle (7.7675,1.2043);
\fill[glowblue] (7.8725,0) rectangle (8.1425,1.1673);
\fill[glowblue] (8.2475,0) rectangle (8.5175,1.1314);
\fill[glowblue] (8.6225,0) rectangle (8.8925,1.0966);
\fill[glowblue] (8.9975,0) rectangle (9.2675,1.0628);
\fill[glowblue] (9.3725,0) rectangle (9.6425,1.0301);
\fill[glowblue] (9.7475,0) rectangle (10.0175,0.9984);
\fill[glowblue] (10.1225,0) rectangle (10.3925,0.9677);
\fill[glowblue] (10.4975,0) rectangle (10.7675,0.9379);
\fill[glowblue] (10.8725,0) rectangle (11.1425,0.9091);
\fill[glowblue] (11.2475,0) rectangle (11.5175,0.8811);
\fill[glowblue] (11.6225,0) rectangle (11.8925,0.854);
\draw[black!55] (6.32,0) to (11.945,0);
\node[] at (9.1325,1.6427) {$d=17,\ldots,31$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 30.}} Positive lag responses of the product mask on $32$ sites. In integer order the ratio of successive heights is $e^{-1/32}$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

For a numerical comparison, the following are worst inverse norms from \texttt{losses.py}. The last column uses the $2$ geometric masks of Theorem~\ref{A} with $Q=16N$. The product mask is rounded at $Q=128N$ in the fourth column.
\begin{center}
\begin{tabular}{|c|r|r|r|r|}\hline
$N$ & Lower bound & Product & Rounded & Geometric\\
 \hline
$8$ & $5.94$ & $63.63$ & $64.09$ & $1716.12$\\
$16$ & $18.53$ & $187.66$ & $187.75$ & $9449.99$\\
$32$ & $54.96$ & $552.28$ & $553.66$ & $52658.06$\\
 \hline
\end{tabular}
\end{center}

These are rounded numerical values, including the first bound of Theorem~\ref{price}. The code uses just the relative detector label. Indeed multiplying the columns by a character changes the labels on both extra rows by the same translation and only changes signs on the direct readings. The loss of one direct reading is checked separately.

\smallskip
\noindent\textit{The cost of arbitrary detector labels.} For unrestricted real rows the lines of the columns can run around the whole projective circle. Walsh detectors can move any chosen pair of columns into the same quadrant. We show that this halves the available angle, at the cost of a small correction for the other columns.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}\label{quadrant}
In the full Walsh model with $b=N-1\ge7$ and $k\ge2$ extra masks, allowing arbitrary known detector labels gives
$$\sqrt{K^2+1}\ge\frac{2}{\pi}(b-1)\sqrt{b-3}$$
and hence $\liminf K/b^{3/2}\ge 2/\pi$ for any sequence of such designs.
For $k=2$ allow instead the extra rows $(a_d)_d$ and $(\chi_s(d)c_d)_d$ with $a_d,c_d\in[-1,1]$ arbitrary. Then
$$\lim_{N\to\infty}\frac{\inf_{a,c} K}{b^{3/2}}=\frac2\pi$$
where $K$ includes the maximum over the relative detector label $s$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Keep just $2$ extra rows and suppose $K$ finite. Write their entries at lag $d$ as $a_d,\chi_s(d)c_d$, taking the first detector trivial. We have $0<|a_d|,|c_d|\le1$ by considering a single lost coordinate with just one extra row. Put
$$A=1+\sum_d a_d^2,\quad C=1+\sum_d c_d^2,\quad \rho=(AC)^{-1/2},\quad u_d=\binom{|a_d|/\sqrt A}{|c_d|/\sqrt C}$$
and let $r_d=\|u_d\|$, $w_d=r_d^2/(2(1-\rho))$. We have $\sum w_d\le1$ since $1/A+1/C\ge2\rho$.

For lost coordinates $i,j$ write $V=[D,E]$ as above. The norm of $D^{-1}[I,-E]$ is at most $K$. Conjugating the squared inequality by $D$ and adding $DD^t$ gives
$$(K^2+1)DD^t\ge I+VV^t$$
in the order of symmetric matrices. Here $\chi_s(d)=(-1)^{s\cdot d}$. Average over $s$ subject to $\chi_s(d)=\operatorname{sgn}(a_dc_d)$ at $d=i,j$. These conditions are compatible since the $2$ binary vectors are independent. Scale both sides on the left and right by $\operatorname{diag}(A^{-1/2},C^{-1/2})$. On the left the columns of the scaled $D$ are now $u_i,u_j$ up to signs. On the right the diagonal is $(1,1)$ and all lags outside the span of $i,j$ cancel in the off-diagonal entry. The contributions from $i,j$ are at most $(r_i^2+r_j^2)/2$ and that from the only other lag $i+j$ has modulus at most $\rho$. We conclude that
$$(K^2+1)(u_iu_i^t+u_ju_j^t)\ge (1-\rho)(1-w_i-w_j)I$$
independently of the pair.

Order the $u_i$ by angle in the first quadrant. For each adjacent pair with gap $\varphi$, apply the resulting least singular value bound to the coefficients $1/r_i,-1/r_j$. The difference of the unit vectors has length at most $\varphi$, so
$$\sqrt{K^2+1}\,\varphi\ge \sqrt{\frac{1-w_i-w_j}{2}\left(\frac1{w_i}+\frac1{w_j}\right)} \ge\sqrt2\,f(w_i+w_j),\qquad f(t)=\sqrt{1/t-1}$$
by the harmonic mean inequality. The average of the $b-1$ arguments is at most $t_0=2/(b-1)$. The tangent at $t_0$ lies below $f$ on $(0,1]$. Indeed $f$ is convex up to $3/4$, then concave, and the tangent vanishes at $3t_0-2t_0^2\le1$. Summing the decreasing affine lower bound gives at least $(b-1)f(t_0)$ for the sum of the values of $f$. The gaps sum to at most $\pi/2$, proving the lower bound.

To see what the detector signs alone cost, observe that the lower estimate used only the bounds on $a_d,c_d$ and the freedom to choose $s$. For the reverse estimate put $\delta=\pi/(2N)$ and assign the angles $\delta,2\delta,\ldots,b\delta$ to the nonzero lags in some order. Write
$$a_d=\cos\theta_d,\qquad c_d=\sin\theta_d,\qquad e_s=\sum_{d\ne0}\chi_s(d)a_dc_d$$
where $\theta_d$ is the angle assigned to $d$. Reflection about $\pi/4$ shows that both squared row norms are $b/2$.

We can arrange that $\max_{s\ne0}|e_s|=o(b)$. Indeed, take a uniform random ordering. For fixed $s\ne0$ the signs have one more minus than plus. Their assignment to the weights $a_dc_d\in[0,1/2]$ has the same law as choosing one weight for a minus sign, pairing the rest uniformly and giving opposite signs within each pair by independent fair coins. Conditional on the pairs and the single weight $u$, the sum $e_s+u$ is a sum of independent random signs times differences $h$ with $|h|\le1/2$. Since $\cosh(th)\le e^{t^2h^2/2}$, its conditional exponential moment is at most $e^{bt^2/16}$. Applying the exponential bound to both tails and optimizing in $t$ gives
$$P(|e_s|>1/2+v)\le2e^{-4v^2/b}$$
for $v>0$. Take $v=\sqrt{b\log b}$ and sum over the $b$ nonzero labels.

Fix such an ordering. If $2$ direct readings are lost, the columns of $D$ have angles $\alpha,\beta$ obtained by giving the corresponding angles the signs prescribed by $s$. Their difference in absolute value belongs to $[\delta,\pi-\delta]$. The squared norm of the inverse on this selection is at most
$$1+\|D^{-1}[I,-E]\|^2=\|D^{-1}(I+VV^t)(D^{-1})^t\|$$
by the reconstruction formula. Bounding the norm by the trace gives the upper estimate
$$\frac{b+2-e_s(\sin(2\alpha)+\sin(2\beta))}{\sin^2(\alpha-\beta)}\le\frac{b+2+o(b)}{\sin^2\delta}$$
uniformly in $s$. Indeed $e_s=o(b)$ for $s\ne0$, while for $s=0$ both angles are positive and $e_0>0$, so the correction decreases the numerator.

For one lost direct reading the same calculation with a single retained row gives at most $(1+b/2)/\sin^2\delta$, since each entry has modulus at least $\sin\delta$. With all direct readings present the norm is $1$. As $\sin\delta$ is asymptotic to $\pi/(2b)$, these estimates prove the limit.
\end{proof}

The angles here prescribe the $2$ rows freely before the detector signs are applied. To attain the same constant with masks one would also have to meet the autocorrelation constraints.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!55] (-1.73,0) to (1.73,0);
\draw[black!55] (0,-1.46) to (0,1.56);
\draw[glowblue,very thick,->,>=stealth] (0,0) to (1.6253,0.7258);
\draw[glowgold,very thick,->,>=stealth] (0,0) to (-1.4383,1.0487);
\node[] at (0,-1.72) {Original directions};
\draw[black!55] (4.27,0) to (7.73,0);
\draw[black!55] (6,-1.46) to (6,1.56);
\draw[glowblue,very thick,->,>=stealth] (6,0) to (7.6253,0.7258);
\draw[glowgold,very thick,->,>=stealth] (6,0) to (7.4383,1.0487);
\node[] at (6,-1.72) {After sign changes};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 31.}} Column signs can place any chosen pair of lag vectors in one quadrant. These $2$ directions then differ by only $0.21$ radians.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\smallskip
\noindent\textit{$3$ losses.} A third mask introduces a new issue. The signs in a determinant of order $3$ can produce cancellation even with separated ratios. We use a short arc of a parabola, so that its $4$ reflections stay apart.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}\label{parabola}
For $N=2^r\ge4$, append to the $N-1$ direct masks the $3$ product masks
$$z_j(x)=\prod_{u=0}^{r-1}e^{\mathrm i\theta_{ju}x_u},\qquad \cos\theta_{ju}=e^{-j2^u/(10N)},\qquad j=0,1,2$$
with angles in $[0,\pi/2]$. Any $N-1$ settings suffice with one arbitrary known detector per setting, with
$$K\le1+1500N^2(1+\sqrt{3N})$$
also after rounding the entries to the nearest roots of order $32768N^2$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
As in Theorem~\ref{product}, the autocorrelations are $t_d^j$ with $t_d=e^{-d/(10N)}$. These numbers $t_d$ belong to $(0.9,1)$ with gaps at least $h=9/(100N)$. For $3$ lost direct readings the columns of $D$ are, up to individual signs,
$$(1,x,y)^t,\qquad (x,y)=(\pm t_d,\pm t_d^2)$$
with the $2$ signs arbitrary. If all points are in the same quadrant, reflect them into the first. The inverse has as rows the coefficients of the Lagrange polynomials
$$\frac{(t-t_i)(t-t_j)}{(t_k-t_i)(t_k-t_j)}$$
for the $3$ choices of $k$. Each coefficient has modulus at most $2/h^2$, so the norm is at most $6/h^2$.

If just $2$ lie in the same quadrant, reflect these into the first. The determinant in modulus is
$$|t_i-t_j|\cdot |y-(t_i+t_j)x+t_it_j|$$
for the third point $(x,y)$. The second factor exceeds one, since either $x<-0.9$, or $x>0.9$ and $y<-0.81$. If all quadrants differ, replacing each point by the corresponding corner $(\pm1,\pm1)$ gives absolute determinant $4$. Each of the $6$ products changes by at most $0.1+0.19$, so the original determinant has modulus greater than $2$. The adjugate has norm at most $6$ in both cases.

For $2$ surviving extra rows, their exponents $p<q$ give absolute determinant at least
$$(t_it_j)^p|t_i^{q-p}-t_j^{q-p}|\ge0.81h$$
and the adjugate has norm at most $2$. A single entry has modulus at least $0.81$. Thus all the required inverses have norm at most $6/h^2<750N^2$. Rounding changes each autocorrelation by at most $2\pi/(32768N^2)$, hence $D$ by less than $1/(1500N^2)$ in norm. The inverse bound after rounding is therefore $1500N^2$. Use $\|E\|\le\sqrt{3N}$ in the reconstruction formula.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!55] (-4.42,0) to (4.42,0);
\draw[black!55] (0,-1.54) to (0,1.54);
\filldraw[glowblue] (-3.9503,-1.5215) circle (0.042);
\filldraw[glowblue] (-3.9012,-1.4839) circle (0.042);
\filldraw[glowblue] (-3.8528,-1.4473) circle (0.042);
\filldraw[glowblue] (-3.8049,-1.4115) circle (0.042);
\filldraw[glowblue] (-3.7577,-1.3767) circle (0.042);
\filldraw[glowblue] (-3.711,-1.3427) circle (0.042);
\filldraw[glowblue] (-3.6649,-1.3096) circle (0.042);
\node[] at (-2.35,-1.09) {$-t,-t^2$};
\filldraw[glowgold] (-3.9503,1.5215) circle (0.042);
\filldraw[glowgold] (-3.9012,1.4839) circle (0.042);
\filldraw[glowgold] (-3.8528,1.4473) circle (0.042);
\filldraw[glowgold] (-3.8049,1.4115) circle (0.042);
\filldraw[glowgold] (-3.7577,1.3767) circle (0.042);
\filldraw[glowgold] (-3.711,1.3427) circle (0.042);
\filldraw[glowgold] (-3.6649,1.3096) circle (0.042);
\node[] at (-2.35,1.09) {$-t,t^2$};
\filldraw[sea] (3.9503,-1.5215) circle (0.042);
\filldraw[sea] (3.9012,-1.4839) circle (0.042);
\filldraw[sea] (3.8528,-1.4473) circle (0.042);
\filldraw[sea] (3.8049,-1.4115) circle (0.042);
\filldraw[sea] (3.7577,-1.3767) circle (0.042);
\filldraw[sea] (3.711,-1.3427) circle (0.042);
\filldraw[sea] (3.6649,-1.3096) circle (0.042);
\node[] at (2.35,-1.09) {$t,-t^2$};
\filldraw[violetink] (3.9503,1.5215) circle (0.042);
\filldraw[violetink] (3.9012,1.4839) circle (0.042);
\filldraw[violetink] (3.8528,1.4473) circle (0.042);
\filldraw[violetink] (3.8049,1.4115) circle (0.042);
\filldraw[violetink] (3.7577,1.3767) circle (0.042);
\filldraw[violetink] (3.711,1.3427) circle (0.042);
\filldraw[violetink] (3.6649,1.3096) circle (0.042);
\node[] at (2.35,1.09) {$t,t^2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 32.}} Possible signed pairs after division by the first coefficient on $8$ sites, with $t=e^{-d/80}$. The $4$ short arcs are shown with different horizontal and vertical scales.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The exponent $5/2$ is forced if the extra measurements come from a quadratic interpolation problem. This holds even when we can choose the nodes and change the basis of polynomials.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
Suppose that at one choice of detectors the $3$ extra rows have columns $\pm M(1,t_i,t_i^2)^t$ with $M$ a fixed invertible matrix and $t_i$ real. Then $K\ge c b^{5/2}$ for an absolute $c>0$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
We may order the nodes strictly since coincidences give a singular selection. For $b$ large, take the interval between the first and third quartiles, of length $L$. It contains $3$ consecutive nodes $t_i,t_j,t_k$ of diameter at most $8L/b$, by summing the diameters of consecutive triples. With $S=\{i,j,k\}$ the kernel argument of Theorem~\ref{price} gives
$$K^{-1}\le\sigma_{\min}(U_S)=\min_{0\ne v\in\operatorname{row}(V)}\frac{\|v_S\|}{\|v\|},\qquad U=(VV^t)^{-1/2}V$$
since the rows of $U$ form an orthonormal basis. Use the values of $(t-t_i)(t-t_j)$ with the prescribed column signs. On $S$ their norm is at most $64L^2/b^2$. On the more distant outer quarter each factor has modulus at least $L/3$ for large $b$, giving a total norm at least a constant times $\sqrt b L^2$. This proves the estimate, reducing $c$ for bounded $b$.
\end{proof}

At the trivial detectors Theorem~\ref{parabola} gives exactly these columns before rounding. The same lower bound up to a constant holds after rounding. Indeed use the same linear combination of the $3$ rows for $i=1,j=2,k=3$. Its coefficients are bounded, so the first $3$ values remain $O(N^{-2})$ and the last half stay bounded away from zero as $N$ grows. The program \texttt{corners.py} tests the inverse norms before and after rounding. At $N=8$ the respective worst values are about $63215$ and $63228$. The order estimate still allows large errors on small tables. To see how restrictive the quadratic construction is, we first drop the requirement that the rows arise from masks.

\smallskip
\noindent\textit{Three losses and narrow strips.} What is the price of keeping the direct readings if we can choose the other $3$ rows freely? Denote the infimum of $K$ in this real linear problem by $K_3(b)$. With $2$ losses the obstruction was a small angle between $2$ lines. With $3$ losses it is a triple of points close to a line.

For example, consider the $3$ columns of a matrix $P_S$ of the form
$$P_S=\begin{pmatrix}1&1&1\\0&1/2&1\\0&h&0\end{pmatrix},\qquad
P_S\begin{pmatrix}1\\-2\\1\end{pmatrix}=\begin{pmatrix}0\\0\\-2h\end{pmatrix}$$
with $0<h\le1/2$. The first $2$ rows miss the fluctuation $(1,-2,1)^t$ completely. The last row sees it with gain $\sqrt{2/3}\,h$ after normalization. The $3$ points given by the last $2$ coordinates stay separated as $h$ decreases to zero.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[sea!13] (-0.3,0) rectangle (4.3,1.8);
\draw[sea,thick] (-0.3,0) to (4.3,0);
\draw[sea,thick] (-0.3,1.8) to (4.3,1.8);
\draw[sea,dashed] (-0.3,0.9) to (4.3,0.9);
\draw[black!60] (0,0) to (2,1.8) to (4,0);
\fill[glowblue] (0,0) circle (2.4pt);
\fill[glowblue] (4,0) circle (2.4pt);
\fill[glowgold] (2,1.8) circle (2.4pt);
\node[below] at (0,-0.06) {$+1$};
\node[below] at (4,-0.06) {$+1$};
\node[above] at (2,1.86) {$-2$};
\node[below] at (2,-0.06) {$h=0.45$};
\fill[sea!13] (6.2,0) rectangle (10.8,0.36);
\draw[sea,thick] (6.2,0) to (10.8,0);
\draw[sea,thick] (6.2,0.36) to (10.8,0.36);
\draw[sea,dashed] (6.2,0.18) to (10.8,0.18);
\draw[black!60] (6.5,0) to (8.5,0.36) to (10.5,0);
\fill[glowblue] (6.5,0) circle (2.4pt);
\fill[glowblue] (10.5,0) circle (2.4pt);
\fill[glowgold] (8.5,0.36) circle (2.4pt);
\node[below] at (6.5,-0.06) {$+1$};
\node[below] at (10.5,-0.06) {$+1$};
\node[above] at (8.5,0.42) {$-2$};
\node[below] at (8.5,-0.06) {$h=0.09$};
\draw[glowgold,densely dotted] (8.5,0.85) to (8.5,1.8);
\draw[glowgold] (8.5,1.8) circle (2.4pt);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 33.}} The same fluctuation at $2$ widths. Moving the middle point toward the base divides the signal by $5$, even though all pair distances are still at least $1/2$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

In the Motzkin-Schmidt problem a strip is the closed region between $2$ parallel lines. Its width is their distance. For a configuration of $n$ points in the unit square take the least width of a strip containing at least $3$ of them. Write $\Phi(n)$ for the maximum of this number over the configurations. The maximum exists by compactness, since for each triple we minimize the range of its orthogonal projection over the unit circle. We have $0<\Phi(n)\le1$ for $n\ge3$ by taking points in general position and by considering a horizontal strip.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Three real rows]\label{strips}
For $b\ge13$ the best inverse norm with $3$ extra real readings satisfies
$$\frac{\sqrt{b/18}}{\Phi(\lceil b/6\rceil)}\le K_3(b)\le\frac{9\sqrt{3(b+3)}}{\Phi(b+3)}$$
and some choice of rows with entries in $[-1,1]$ satisfies the upper bound.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Suppose $K$ finite. Losing any $3$ direct readings shows that every triple of columns of $V$ is independent. Put $U=(VV^t)^{-1/2}V$. For any triple $S$ of erased direct readings we have
$$K^{-1}\le\sigma_{\min}(U_S)$$
by restricting to $\ker V$ as in Theorem~\ref{price}. The squared column lengths sum to $3$, so at least $b/2$ columns have length at most $\sqrt{6/b}$. At least $\lceil b/6\rceil$ of these have the same coordinate of largest modulus, say the first one. They have the form
$$u_i=t_i(1,x_i,y_i)^t,\qquad |t_i|\le\sqrt{6/b},\quad |x_i|,|y_i|\le1$$
by division by that coordinate.

In this square of side $2$ some triple lies in a strip of width at most $2\Phi(\lceil b/6\rceil)$. Write its middle line as $\alpha+\beta x+\gamma y=0$, with $\beta^2+\gamma^2=1$. The vector $(\alpha,\beta,\gamma)$ has norm at least one, and its product with each selected column has modulus at most $\sqrt{6/b}\,\Phi(\lceil b/6\rceil)$. Testing $U_S^t$ on the normalized vector proves the lower estimate.

Conversely, let $n=b+3$ and choose points realizing $w=\Phi(n)$. Give $P$ the columns $(1,x_i,y_i)^t$ of this configuration. For any unit vector $(\alpha,\beta,\gamma)$ put $g=\sqrt{\beta^2+\gamma^2}$. If $g\ge1/2$, the range of the $3$ values of $\alpha+\beta x_i+\gamma y_i$ on any triple is at least $gw$. At least one value has modulus at least $w/4$. For $g<1/2$ every value has modulus at least
$$|\alpha|-\sqrt2\,g>\frac{\sqrt3-\sqrt2}2>\frac w9$$
since $w\le1$. Thus $\sigma_{\min}(P_S)\ge w/9$ for every triple.

Choose a triple $S_0$ maximizing $|\det P_{S_0}|$ and put these columns last. As for $2$ losses, $-P_{S_0}^{-1}P=[V,-I_3]$ gives entries of $V$ in $[-1,1]$ by Cramer's rule. The complete readings form $\ker P$. Since $PP^t\le3nI_3$, the matrix $U=(PP^t)^{-1/2}P$ satisfies
$$\sigma_{\min}(U_S)\ge\frac{w}{9\sqrt{3n}}$$
for every triple of erased positions, including any of the last $3$. Projecting onto the kernel as in the calculation of $K_*$ gives the upper estimate for the complete readings, hence for $K$.
\end{proof}

The comparison works in both directions. Taking $b=n-3$ in the upper estimate for the converse, we obtain
$$n\Phi(n)\to0\quad\Longleftrightarrow\quad K_3(b)/b^{3/2}\to\infty$$
as the respective sizes tend to infinity. The strip estimate on the left is the result reported in the manuscript contributed by Speciel \cite{Spe}. Applying it here, the cost of $3$ losses grows faster than $b^{3/2}$. The same conclusion holds for masks and for any $k\ge3$, since we may fix the detectors and discard all but $3$ extra rows before making the remaining deletions.

Bhowmick and Gottwald \cite{BG} construct a sequence in the square giving $\Phi(n)\ge10^{-13}n^{-194/103}$. Hence
$$K_3(b)=O(b^{491/206}),\qquad \frac{491}{206}=\frac12+\frac{194}{103}<\frac52$$
even with bounded entries. Leaving the parabola therefore improves the exponent for real rows. The point construction does not prescribe autocorrelations of masks, or control the reflections introduced by changing detectors. It leaves the upper bound for the Walsh experiment open to improvement.

There is also a bound for any fixed $k\ge3$. Lefmann \cite{Lef} gives $n=b+k$ points in the unit cube of dimension $k-1$ with every simplex on $k$ points of volume at least $c_k(\log n)/n^{k-1}$. Adjoin a first coordinate equal to one. Each determinant on $k$ columns has modulus $(k-1)!$ times the volume and every singular value is at most $k$. The product formula for the determinant gives
$$\sigma_{\min}(P_S)\ge c'_k\frac{\log n}{n^{k-1}},\qquad PP^t\le knI_k$$
for the resulting matrix. Choosing the last $k$ columns by the same maximal determinant rule gives $k$ real rows with entries in $[-1,1]$ and $K=O_k(b^{k-1/2}/\log b)$ as $b$ tends to infinity.

\smallskip
\noindent\textit{Arbitrary classes.} For any fixed number of losses one can also obtain a polynomial bound for arbitrary Hadamard matrices and classes of unequal sizes.

Consider real symmetric matrices $A_1,\ldots,A_b$ with entries $0,1$, zero diagonal, disjoint supports and at least one pair in each support. The unknown part of the moment is $\sum_j x_j A_j$. Thus each $x_j$ is a common correlation on a prescribed set of pairs. For a fixed row $h$ of an unnormalized Hadamard matrix and a mask $z$ let
$$v_j(z)=\frac1N\sum_{x,y} A_j(x,y)h_x\bar h_y z_x\bar z_y$$
be the coefficient of the $j$th unknown at that detector. In this formula $x,y$ denote sites. The vector $v(z)$ is real and $\sum_j |v_j(z)|\le N-1$ by disjointness. We use masks whose entries are independent uniform $Q$th roots of unity.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[$2$ sites suffice for a probability estimate]\label{small}
Fix $t$ of the coordinates and a real unit vector $c$ supported on them. Then
$$P\left(|c^tv(z)|<\frac{1}{N\sqrt t\,Q^2}\right)\le\frac5Q$$
uniformly in the row $h$ and the supports.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Take $j$ with $|c_j|\ge1/\sqrt t$ and a pair $x,y$ in its support. Condition on all phases except $u=z_x$ and $w=z_y$. Pairing the opposite directions of the edges gives
$$c^tv(z)=a(w)+\operatorname{Re}\left(u(B+D\bar w)\right),\qquad |D|=\frac{2|c_j|}{N}$$
where $a(w)$ is real and $B,D$ are fixed. The size of $D$ follows because no other class contains the chosen pair.

For fixed $w$ with $R=|B+D\bar w|>0$, the probability of absolute value less than $\delta$ is at most $\sqrt{\delta/R}+2/Q$. Indeed on $[0,\pi]$ an interval of length $l$ has cosine variation at least $2\sin^2(l/2)\ge 2l^2/\pi^2$. The allowed phases of $u$ lie on at most $2$ arcs, each of length at most $\pi\sqrt{\delta/R}$. Counting grid points on these arcs gives the bound.

Order the $Q$ values of $\bar w$ by angular distance to the direction of $-B/D$, using any direction if $B=0$. The $i$th distance is at least $\pi(i-1)/Q$. For a unit point at angular distance $\theta$ from the direction of a complex number, the distance to the number is at least $\sin(\theta/2)\ge\theta/\pi$, by comparison with the chord to its radial projection. Thus $R\ge |D|(i-1)/Q$. Charge the nearest point probability $1/Q$ and sum over the rest. We obtain
$$P(|c^tv(z)|<\delta)\le\frac3Q+2\sqrt{\frac{\delta}{|D|}}$$
using $\sum_{i=1}^{Q-1} i^{-1/2}\le2\sqrt Q$. Taking $\delta=1/(N\sqrt t\,Q^2)$ proves the estimate.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Level $Q$} & \textcolor{glowblue}{$10$} & \textcolor{glowblue}{$20$} & \textcolor{glowblue}{$50$} & \textcolor{glowblue}{$100$}\\
\hline
Probability bound & $1/2$ & $1/4$ & $1/10$ & $1/20$\\
\hline
Cutoff times $N\sqrt t$ & $1/100$ & $1/400$ & $1/2500$ & $1/10000$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 13.}} Chance of a small projection in a prescribed unit direction. The estimate uses the random phases on just one pair of sites.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Polynomial bounds for any fixed number of losses]\label{polynomial}
Suppose $b$ direct readings are available for the pair classes. Add $k\ge1$ independent random masks of level $Q$, one on each of $k$ arbitrary prescribed Hadamard matrices. Put
$$J=\sum_{t=1}^{\min(k,b)}t\binom kt\binom bt N^t$$
and take $Q\ge10J$. With probability at least $1/2$, simultaneously for every choice of detectors, any $b$ settings recover the parameters and
$$K\le 1+NkQ^2(1+\sqrt k N)$$
where $K$ includes all losses and detector choices. In particular for the Walsh class model with $b\le N-1$ and fixed $k$ one can take a common cyclic level $O_k(N^{2k})$ and obtain $K=O_k(N^{4k+2})$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
If $t$ direct settings are lost, $t$ extra settings survive. The matrix $D$ on the missing coordinates is square of size $t$. Choose these coordinates, these extra settings, their detector labels and one distinguished row. This gives exactly $J$ tests over all sizes. The direct detector signs play no role.

Condition on all masks except the distinguished one and choose a unit vector orthogonal to the other $t-1$ rows on the missing coordinates. Lemma~\ref{small} shows that the probability of distance less than $1/(N\sqrt t\,Q^2)$ from their span is at most $5/Q$. This remains true if these other rows are dependent. A union bound gives total failure probability at most $5J/Q$.

On success every such matrix is invertible. The column of $D^{-1}$ corresponding to a row is orthogonal to the other rows and pairs to one with the given row. Its norm is the reciprocal of the distance just estimated. Hence
$$\|D^{-1}\|\le\|D^{-1}\|_F\le NtQ^2$$
and the known coordinates enter through a matrix of norm at most $\sqrt t N$. The reconstruction formula in Theorem~\ref{product} gives the assertion. For Walsh measurements choose the least power of $2$ at least $10J$, which includes the direct phases. Now $J=O_k(N^{2k})$ and the stated powers follow.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Sites $N$} & \textcolor{glowblue}{$k=1$} & \textcolor{glowblue}{$k=2$} & \textcolor{glowblue}{$k=3$}\\
\hline
$4$ & $120$ & $1200$ & $5160$\\
\hline
$8$ & $560$ & $28000$ & $619920$\\
\hline
$16$ & $2400$ & $542400$ & $57530400$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 14.}} Sufficient random phase levels $10J$ for the full Walsh model. These count all detector choices, so they are conservative.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

There are $2$ different uses of finiteness here. Theorem~\ref{A} supplies explicit geometric masks at a low phase level and guarantees exact rank. Theorem~\ref{polynomial} gives a probability of success and a bound on inversion, even if the extra measurements use different Hadamard matrices. For $k=2$ on the full Walsh model the product construction has much smaller powers of $N$. The optimal order of the inverse norm for $k\ge3$ remains open.

\section{Walsh calibration on 16 sites}

We first use the switch to specify which correlations are equal. The measuring matrix in this section is the Walsh table $4F$. This separates the effects of the class partition from those of changing the matrix in the apparatus.

Here is how the Walsh switch of \cite{HB} gives a calibration problem with $4$ unknowns. Write a lag as $(\delta,e)$, with $2$ high bits $\delta$ and $2$ low bits $e$. Choose binary coordinates with the switching direction labeled $1$ in the first factor and its orthogonal line labeled $\{0,2\}$ in the second. Within a block ($\delta=0$) the odd lags $1,3$ have equal correlations, leaving $2$ separate. Between blocks only $\delta$ matters, and the switch identifies $\delta=2$ with $\delta=3$. Thus $\delta=1$ accounts for the lags $4$ through $7$, and the paired values account for $8$ through $15$.

For a fixed spin there are $2$ equivalent neighbors in its block, one further partner in that block, $4$ neighbors in a second block and $8$ in the other half of the sample. In a scan at varying temperature the $4$ unknowns are the correlations with one neighbor of each kind. No assumption about the temperature dependence of these correlations is needed.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!7] (0,3.3188) rectangle (0.234,3.5323);
\fill[glowblue] (0.2425,3.3188) rectangle (0.4765,3.5323);
\fill[glowgold] (0.485,3.3188) rectangle (0.719,3.5323);
\fill[glowblue] (0.7275,3.3188) rectangle (0.9615,3.5323);
\fill[sea] (0.97,3.3188) rectangle (1.204,3.5323);
\fill[sea] (1.2125,3.3188) rectangle (1.4465,3.5323);
\fill[sea] (1.455,3.3188) rectangle (1.689,3.5323);
\fill[sea] (1.6975,3.3188) rectangle (1.9315,3.5323);
\fill[violetink] (1.94,3.3188) rectangle (2.174,3.5323);
\fill[violetink] (2.1825,3.3188) rectangle (2.4165,3.5323);
\fill[violetink] (2.425,3.3188) rectangle (2.659,3.5323);
\fill[violetink] (2.6675,3.3188) rectangle (2.9015,3.5323);
\fill[violetink] (2.91,3.3188) rectangle (3.144,3.5323);
\fill[violetink] (3.1525,3.3188) rectangle (3.3865,3.5323);
\fill[violetink] (3.395,3.3188) rectangle (3.629,3.5323);
\fill[violetink] (3.6375,3.3188) rectangle (3.8715,3.5323);
\fill[glowblue] (0,3.0975) rectangle (0.234,3.311);
\fill[black!7] (0.2425,3.0975) rectangle (0.4765,3.311);
\fill[glowblue] (0.485,3.0975) rectangle (0.719,3.311);
\fill[glowgold] (0.7275,3.0975) rectangle (0.9615,3.311);
\fill[sea] (0.97,3.0975) rectangle (1.204,3.311);
\fill[sea] (1.2125,3.0975) rectangle (1.4465,3.311);
\fill[sea] (1.455,3.0975) rectangle (1.689,3.311);
\fill[sea] (1.6975,3.0975) rectangle (1.9315,3.311);
\fill[violetink] (1.94,3.0975) rectangle (2.174,3.311);
\fill[violetink] (2.1825,3.0975) rectangle (2.4165,3.311);
\fill[violetink] (2.425,3.0975) rectangle (2.659,3.311);
\fill[violetink] (2.6675,3.0975) rectangle (2.9015,3.311);
\fill[violetink] (2.91,3.0975) rectangle (3.144,3.311);
\fill[violetink] (3.1525,3.0975) rectangle (3.3865,3.311);
\fill[violetink] (3.395,3.0975) rectangle (3.629,3.311);
\fill[violetink] (3.6375,3.0975) rectangle (3.8715,3.311);
\fill[glowgold] (0,2.8763) rectangle (0.234,3.0898);
\fill[glowblue] (0.2425,2.8763) rectangle (0.4765,3.0898);
\fill[black!7] (0.485,2.8763) rectangle (0.719,3.0898);
\fill[glowblue] (0.7275,2.8763) rectangle (0.9615,3.0898);
\fill[sea] (0.97,2.8763) rectangle (1.204,3.0898);
\fill[sea] (1.2125,2.8763) rectangle (1.4465,3.0898);
\fill[sea] (1.455,2.8763) rectangle (1.689,3.0898);
\fill[sea] (1.6975,2.8763) rectangle (1.9315,3.0898);
\fill[violetink] (1.94,2.8763) rectangle (2.174,3.0898);
\fill[violetink] (2.1825,2.8763) rectangle (2.4165,3.0898);
\fill[violetink] (2.425,2.8763) rectangle (2.659,3.0898);
\fill[violetink] (2.6675,2.8763) rectangle (2.9015,3.0898);
\fill[violetink] (2.91,2.8763) rectangle (3.144,3.0898);
\fill[violetink] (3.1525,2.8763) rectangle (3.3865,3.0898);
\fill[violetink] (3.395,2.8763) rectangle (3.629,3.0898);
\fill[violetink] (3.6375,2.8763) rectangle (3.8715,3.0898);
\fill[glowblue] (0,2.655) rectangle (0.234,2.8685);
\fill[glowgold] (0.2425,2.655) rectangle (0.4765,2.8685);
\fill[glowblue] (0.485,2.655) rectangle (0.719,2.8685);
\fill[black!7] (0.7275,2.655) rectangle (0.9615,2.8685);
\fill[sea] (0.97,2.655) rectangle (1.204,2.8685);
\fill[sea] (1.2125,2.655) rectangle (1.4465,2.8685);
\fill[sea] (1.455,2.655) rectangle (1.689,2.8685);
\fill[sea] (1.6975,2.655) rectangle (1.9315,2.8685);
\fill[violetink] (1.94,2.655) rectangle (2.174,2.8685);
\fill[violetink] (2.1825,2.655) rectangle (2.4165,2.8685);
\fill[violetink] (2.425,2.655) rectangle (2.659,2.8685);
\fill[violetink] (2.6675,2.655) rectangle (2.9015,2.8685);
\fill[violetink] (2.91,2.655) rectangle (3.144,2.8685);
\fill[violetink] (3.1525,2.655) rectangle (3.3865,2.8685);
\fill[violetink] (3.395,2.655) rectangle (3.629,2.8685);
\fill[violetink] (3.6375,2.655) rectangle (3.8715,2.8685);
\fill[sea] (0,2.4337) rectangle (0.234,2.6473);
\fill[sea] (0.2425,2.4337) rectangle (0.4765,2.6473);
\fill[sea] (0.485,2.4337) rectangle (0.719,2.6473);
\fill[sea] (0.7275,2.4337) rectangle (0.9615,2.6473);
\fill[black!7] (0.97,2.4337) rectangle (1.204,2.6473);
\fill[glowblue] (1.2125,2.4337) rectangle (1.4465,2.6473);
\fill[glowgold] (1.455,2.4337) rectangle (1.689,2.6473);
\fill[glowblue] (1.6975,2.4337) rectangle (1.9315,2.6473);
\fill[violetink] (1.94,2.4337) rectangle (2.174,2.6473);
\fill[violetink] (2.1825,2.4337) rectangle (2.4165,2.6473);
\fill[violetink] (2.425,2.4337) rectangle (2.659,2.6473);
\fill[violetink] (2.6675,2.4337) rectangle (2.9015,2.6473);
\fill[violetink] (2.91,2.4337) rectangle (3.144,2.6473);
\fill[violetink] (3.1525,2.4337) rectangle (3.3865,2.6473);
\fill[violetink] (3.395,2.4337) rectangle (3.629,2.6473);
\fill[violetink] (3.6375,2.4337) rectangle (3.8715,2.6473);
\fill[sea] (0,2.2125) rectangle (0.234,2.426);
\fill[sea] (0.2425,2.2125) rectangle (0.4765,2.426);
\fill[sea] (0.485,2.2125) rectangle (0.719,2.426);
\fill[sea] (0.7275,2.2125) rectangle (0.9615,2.426);
\fill[glowblue] (0.97,2.2125) rectangle (1.204,2.426);
\fill[black!7] (1.2125,2.2125) rectangle (1.4465,2.426);
\fill[glowblue] (1.455,2.2125) rectangle (1.689,2.426);
\fill[glowgold] (1.6975,2.2125) rectangle (1.9315,2.426);
\fill[violetink] (1.94,2.2125) rectangle (2.174,2.426);
\fill[violetink] (2.1825,2.2125) rectangle (2.4165,2.426);
\fill[violetink] (2.425,2.2125) rectangle (2.659,2.426);
\fill[violetink] (2.6675,2.2125) rectangle (2.9015,2.426);
\fill[violetink] (2.91,2.2125) rectangle (3.144,2.426);
\fill[violetink] (3.1525,2.2125) rectangle (3.3865,2.426);
\fill[violetink] (3.395,2.2125) rectangle (3.629,2.426);
\fill[violetink] (3.6375,2.2125) rectangle (3.8715,2.426);
\fill[sea] (0,1.9912) rectangle (0.234,2.2048);
\fill[sea] (0.2425,1.9912) rectangle (0.4765,2.2048);
\fill[sea] (0.485,1.9912) rectangle (0.719,2.2048);
\fill[sea] (0.7275,1.9912) rectangle (0.9615,2.2048);
\fill[glowgold] (0.97,1.9912) rectangle (1.204,2.2048);
\fill[glowblue] (1.2125,1.9912) rectangle (1.4465,2.2048);
\fill[black!7] (1.455,1.9912) rectangle (1.689,2.2048);
\fill[glowblue] (1.6975,1.9912) rectangle (1.9315,2.2048);
\fill[violetink] (1.94,1.9912) rectangle (2.174,2.2048);
\fill[violetink] (2.1825,1.9912) rectangle (2.4165,2.2048);
\fill[violetink] (2.425,1.9912) rectangle (2.659,2.2048);
\fill[violetink] (2.6675,1.9912) rectangle (2.9015,2.2048);
\fill[violetink] (2.91,1.9912) rectangle (3.144,2.2048);
\fill[violetink] (3.1525,1.9912) rectangle (3.3865,2.2048);
\fill[violetink] (3.395,1.9912) rectangle (3.629,2.2048);
\fill[violetink] (3.6375,1.9912) rectangle (3.8715,2.2048);
\fill[sea] (0,1.77) rectangle (0.234,1.9835);
\fill[sea] (0.2425,1.77) rectangle (0.4765,1.9835);
\fill[sea] (0.485,1.77) rectangle (0.719,1.9835);
\fill[sea] (0.7275,1.77) rectangle (0.9615,1.9835);
\fill[glowblue] (0.97,1.77) rectangle (1.204,1.9835);
\fill[glowgold] (1.2125,1.77) rectangle (1.4465,1.9835);
\fill[glowblue] (1.455,1.77) rectangle (1.689,1.9835);
\fill[black!7] (1.6975,1.77) rectangle (1.9315,1.9835);
\fill[violetink] (1.94,1.77) rectangle (2.174,1.9835);
\fill[violetink] (2.1825,1.77) rectangle (2.4165,1.9835);
\fill[violetink] (2.425,1.77) rectangle (2.659,1.9835);
\fill[violetink] (2.6675,1.77) rectangle (2.9015,1.9835);
\fill[violetink] (2.91,1.77) rectangle (3.144,1.9835);
\fill[violetink] (3.1525,1.77) rectangle (3.3865,1.9835);
\fill[violetink] (3.395,1.77) rectangle (3.629,1.9835);
\fill[violetink] (3.6375,1.77) rectangle (3.8715,1.9835);
\fill[violetink] (0,1.5488) rectangle (0.234,1.7623);
\fill[violetink] (0.2425,1.5488) rectangle (0.4765,1.7623);
\fill[violetink] (0.485,1.5488) rectangle (0.719,1.7623);
\fill[violetink] (0.7275,1.5488) rectangle (0.9615,1.7623);
\fill[violetink] (0.97,1.5488) rectangle (1.204,1.7623);
\fill[violetink] (1.2125,1.5488) rectangle (1.4465,1.7623);
\fill[violetink] (1.455,1.5488) rectangle (1.689,1.7623);
\fill[violetink] (1.6975,1.5488) rectangle (1.9315,1.7623);
\fill[black!7] (1.94,1.5488) rectangle (2.174,1.7623);
\fill[glowblue] (2.1825,1.5488) rectangle (2.4165,1.7623);
\fill[glowgold] (2.425,1.5488) rectangle (2.659,1.7623);
\fill[glowblue] (2.6675,1.5488) rectangle (2.9015,1.7623);
\fill[sea] (2.91,1.5488) rectangle (3.144,1.7623);
\fill[sea] (3.1525,1.5488) rectangle (3.3865,1.7623);
\fill[sea] (3.395,1.5488) rectangle (3.629,1.7623);
\fill[sea] (3.6375,1.5488) rectangle (3.8715,1.7623);
\fill[violetink] (0,1.3275) rectangle (0.234,1.541);
\fill[violetink] (0.2425,1.3275) rectangle (0.4765,1.541);
\fill[violetink] (0.485,1.3275) rectangle (0.719,1.541);
\fill[violetink] (0.7275,1.3275) rectangle (0.9615,1.541);
\fill[violetink] (0.97,1.3275) rectangle (1.204,1.541);
\fill[violetink] (1.2125,1.3275) rectangle (1.4465,1.541);
\fill[violetink] (1.455,1.3275) rectangle (1.689,1.541);
\fill[violetink] (1.6975,1.3275) rectangle (1.9315,1.541);
\fill[glowblue] (1.94,1.3275) rectangle (2.174,1.541);
\fill[black!7] (2.1825,1.3275) rectangle (2.4165,1.541);
\fill[glowblue] (2.425,1.3275) rectangle (2.659,1.541);
\fill[glowgold] (2.6675,1.3275) rectangle (2.9015,1.541);
\fill[sea] (2.91,1.3275) rectangle (3.144,1.541);
\fill[sea] (3.1525,1.3275) rectangle (3.3865,1.541);
\fill[sea] (3.395,1.3275) rectangle (3.629,1.541);
\fill[sea] (3.6375,1.3275) rectangle (3.8715,1.541);
\fill[violetink] (0,1.1062) rectangle (0.234,1.3198);
\fill[violetink] (0.2425,1.1062) rectangle (0.4765,1.3198);
\fill[violetink] (0.485,1.1062) rectangle (0.719,1.3198);
\fill[violetink] (0.7275,1.1062) rectangle (0.9615,1.3198);
\fill[violetink] (0.97,1.1062) rectangle (1.204,1.3198);
\fill[violetink] (1.2125,1.1062) rectangle (1.4465,1.3198);
\fill[violetink] (1.455,1.1062) rectangle (1.689,1.3198);
\fill[violetink] (1.6975,1.1062) rectangle (1.9315,1.3198);
\fill[glowgold] (1.94,1.1062) rectangle (2.174,1.3198);
\fill[glowblue] (2.1825,1.1062) rectangle (2.4165,1.3198);
\fill[black!7] (2.425,1.1062) rectangle (2.659,1.3198);
\fill[glowblue] (2.6675,1.1062) rectangle (2.9015,1.3198);
\fill[sea] (2.91,1.1062) rectangle (3.144,1.3198);
\fill[sea] (3.1525,1.1062) rectangle (3.3865,1.3198);
\fill[sea] (3.395,1.1062) rectangle (3.629,1.3198);
\fill[sea] (3.6375,1.1062) rectangle (3.8715,1.3198);
\fill[violetink] (0,0.885) rectangle (0.234,1.0985);
\fill[violetink] (0.2425,0.885) rectangle (0.4765,1.0985);
\fill[violetink] (0.485,0.885) rectangle (0.719,1.0985);
\fill[violetink] (0.7275,0.885) rectangle (0.9615,1.0985);
\fill[violetink] (0.97,0.885) rectangle (1.204,1.0985);
\fill[violetink] (1.2125,0.885) rectangle (1.4465,1.0985);
\fill[violetink] (1.455,0.885) rectangle (1.689,1.0985);
\fill[violetink] (1.6975,0.885) rectangle (1.9315,1.0985);
\fill[glowblue] (1.94,0.885) rectangle (2.174,1.0985);
\fill[glowgold] (2.1825,0.885) rectangle (2.4165,1.0985);
\fill[glowblue] (2.425,0.885) rectangle (2.659,1.0985);
\fill[black!7] (2.6675,0.885) rectangle (2.9015,1.0985);
\fill[sea] (2.91,0.885) rectangle (3.144,1.0985);
\fill[sea] (3.1525,0.885) rectangle (3.3865,1.0985);
\fill[sea] (3.395,0.885) rectangle (3.629,1.0985);
\fill[sea] (3.6375,0.885) rectangle (3.8715,1.0985);
\fill[violetink] (0,0.6638) rectangle (0.234,0.8773);
\fill[violetink] (0.2425,0.6638) rectangle (0.4765,0.8773);
\fill[violetink] (0.485,0.6638) rectangle (0.719,0.8773);
\fill[violetink] (0.7275,0.6638) rectangle (0.9615,0.8773);
\fill[violetink] (0.97,0.6638) rectangle (1.204,0.8773);
\fill[violetink] (1.2125,0.6638) rectangle (1.4465,0.8773);
\fill[violetink] (1.455,0.6638) rectangle (1.689,0.8773);
\fill[violetink] (1.6975,0.6638) rectangle (1.9315,0.8773);
\fill[sea] (1.94,0.6638) rectangle (2.174,0.8773);
\fill[sea] (2.1825,0.6638) rectangle (2.4165,0.8773);
\fill[sea] (2.425,0.6638) rectangle (2.659,0.8773);
\fill[sea] (2.6675,0.6638) rectangle (2.9015,0.8773);
\fill[black!7] (2.91,0.6638) rectangle (3.144,0.8773);
\fill[glowblue] (3.1525,0.6638) rectangle (3.3865,0.8773);
\fill[glowgold] (3.395,0.6638) rectangle (3.629,0.8773);
\fill[glowblue] (3.6375,0.6638) rectangle (3.8715,0.8773);
\fill[violetink] (0,0.4425) rectangle (0.234,0.656);
\fill[violetink] (0.2425,0.4425) rectangle (0.4765,0.656);
\fill[violetink] (0.485,0.4425) rectangle (0.719,0.656);
\fill[violetink] (0.7275,0.4425) rectangle (0.9615,0.656);
\fill[violetink] (0.97,0.4425) rectangle (1.204,0.656);
\fill[violetink] (1.2125,0.4425) rectangle (1.4465,0.656);
\fill[violetink] (1.455,0.4425) rectangle (1.689,0.656);
\fill[violetink] (1.6975,0.4425) rectangle (1.9315,0.656);
\fill[sea] (1.94,0.4425) rectangle (2.174,0.656);
\fill[sea] (2.1825,0.4425) rectangle (2.4165,0.656);
\fill[sea] (2.425,0.4425) rectangle (2.659,0.656);
\fill[sea] (2.6675,0.4425) rectangle (2.9015,0.656);
\fill[glowblue] (2.91,0.4425) rectangle (3.144,0.656);
\fill[black!7] (3.1525,0.4425) rectangle (3.3865,0.656);
\fill[glowblue] (3.395,0.4425) rectangle (3.629,0.656);
\fill[glowgold] (3.6375,0.4425) rectangle (3.8715,0.656);
\fill[violetink] (0,0.2213) rectangle (0.234,0.4348);
\fill[violetink] (0.2425,0.2213) rectangle (0.4765,0.4348);
\fill[violetink] (0.485,0.2213) rectangle (0.719,0.4348);
\fill[violetink] (0.7275,0.2213) rectangle (0.9615,0.4348);
\fill[violetink] (0.97,0.2213) rectangle (1.204,0.4348);
\fill[violetink] (1.2125,0.2213) rectangle (1.4465,0.4348);
\fill[violetink] (1.455,0.2213) rectangle (1.689,0.4348);
\fill[violetink] (1.6975,0.2213) rectangle (1.9315,0.4348);
\fill[sea] (1.94,0.2213) rectangle (2.174,0.4348);
\fill[sea] (2.1825,0.2213) rectangle (2.4165,0.4348);
\fill[sea] (2.425,0.2213) rectangle (2.659,0.4348);
\fill[sea] (2.6675,0.2213) rectangle (2.9015,0.4348);
\fill[glowgold] (2.91,0.2213) rectangle (3.144,0.4348);
\fill[glowblue] (3.1525,0.2213) rectangle (3.3865,0.4348);
\fill[black!7] (3.395,0.2213) rectangle (3.629,0.4348);
\fill[glowblue] (3.6375,0.2213) rectangle (3.8715,0.4348);
\fill[violetink] (0,0) rectangle (0.234,0.2135);
\fill[violetink] (0.2425,0) rectangle (0.4765,0.2135);
\fill[violetink] (0.485,0) rectangle (0.719,0.2135);
\fill[violetink] (0.7275,0) rectangle (0.9615,0.2135);
\fill[violetink] (0.97,0) rectangle (1.204,0.2135);
\fill[violetink] (1.2125,0) rectangle (1.4465,0.2135);
\fill[violetink] (1.455,0) rectangle (1.689,0.2135);
\fill[violetink] (1.6975,0) rectangle (1.9315,0.2135);
\fill[sea] (1.94,0) rectangle (2.174,0.2135);
\fill[sea] (2.1825,0) rectangle (2.4165,0.2135);
\fill[sea] (2.425,0) rectangle (2.659,0.2135);
\fill[sea] (2.6675,0) rectangle (2.9015,0.2135);
\fill[glowblue] (2.91,0) rectangle (3.144,0.2135);
\fill[glowgold] (3.1525,0) rectangle (3.3865,0.2135);
\fill[glowblue] (3.395,0) rectangle (3.629,0.2135);
\fill[black!7] (3.6375,0) rectangle (3.8715,0.2135);
\fill[glowblue] (4.6,2.77) rectangle (5.08,3.25);
\node[anchor=west] at (5.42,3.01) {$1,3$};
\node[anchor=west] at (8.7,3.01) {$16$ bonds};
\fill[glowgold] (4.6,1.99) rectangle (5.08,2.47);
\node[anchor=west] at (5.42,2.23) {$2$};
\node[anchor=west] at (8.7,2.23) {$8$ bonds};
\fill[sea] (4.6,1.21) rectangle (5.08,1.69);
\node[anchor=west] at (5.42,1.45) {$4$ through $7$};
\node[anchor=west] at (8.7,1.45) {$32$ bonds};
\fill[violetink] (4.6,0.43) rectangle (5.08,0.91);
\node[anchor=west] at (5.42,0.67) {$8$ through $15$};
\node[anchor=west] at (8.7,0.67) {$64$ bonds};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 34.}} Correlation matrix with each class in one color. Its $120$ unordered bonds appear twice each. The known diagonal is gray.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[$16$ sites]\label{B}
For the $4$ classes
$$\{1,3\},\quad \{2\},\quad \{4,5,6,7\},\quad \{8,\ldots,15\}$$
there are $5$ masks with $4$ phases such that any $4$ settings give an invertible measurement with one arbitrary known detector per setting. The largest Euclidean inverse norm over all these restrictions is exactly $3+\sqrt5$. For $6$ settings with $2$ redundant masks, Theorem~\ref{A} permits $Q=256$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Take the standard bit vectors $1,2,4,8$ as representatives for the 4 classes. For each, use the single-lag mask from Section~\ref{direct}, with the remaining standard vectors as complement. Add $z(x)=\mathrm{i}^{a_x}$ with the following exponents in integer order from $0$ to $15$
$$a=(0,1,2,3,3,2,0,2,3,3,0,1,3,1,1,1)$$
Direct summation gives
$$16R_z=(16,0,-4,-4,0,0,0,-4,-4,-4,4,0,4,-4,0,0)$$
Thus the last row $v$ on class values has absolute entries $1/4$ in the first 3 positions and $1/4$ or $3/4$ in the fourth, since the last class has 5 signed terms and the first 3 have one each. The value $5/4$ is excluded because the 5 signs at $8,9,10,12,13$ cannot all agree. Equality at $8,9$ would require $\chi_s(1)=1$ while equality at $12,13$ requires $\chi_s(1)=-1$. The value $3/4$ in modulus occurs at detector $1$.

If systematic row $h$ is missing, the Gram matrix of the retained measurements is
$$I-e_he_h^t+vv^t$$
Its 2 possibly exceptional eigenvalues have sum $1+\|v\|^2$ and product $v_h^2$ by restriction to the plane generated by $e_h,v$. The smaller root decreases with the sum and increases with the product at a fixed sum. The worst choices realize sum $7/4$ and product $1/16$, attained together for $s=1$ and $h=1,2,3$ in one-based class numbering. The smallest singular value is therefore
$$\sqrt{(7-3\sqrt5)/8}=(3-\sqrt5)/4$$
The all-systematic case has gain one. Taking the reciprocal proves the stability assertion. With 2 extra settings the bound on $Q$ becomes $Q>180$, so $Q=256$ is available by Theorem~\ref{A}.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowgold] (0,1.83) rectangle (0.7044,2.4186);
\fill[glowblue] (0.73,1.83) rectangle (1.4345,2.4186);
\fill[glowblue] (1.46,1.83) rectangle (2.1644,2.4186);
\fill[glowgold] (2.19,1.83) rectangle (2.8944,2.4186);
\fill[glowgold] (2.92,1.83) rectangle (3.6244,2.4186);
\fill[glowblue] (3.65,1.83) rectangle (4.3544,2.4186);
\fill[glowblue] (4.38,1.83) rectangle (5.0844,2.4186);
\fill[glowgold] (5.11,1.83) rectangle (5.8144,2.4186);
\fill[glowgold] (5.84,1.83) rectangle (6.5444,2.4186);
\fill[glowblue] (6.57,1.83) rectangle (7.2744,2.4186);
\fill[glowblue] (7.3,1.83) rectangle (8.0045,2.4186);
\fill[glowgold] (8.03,1.83) rectangle (8.7344,2.4186);
\fill[glowgold] (8.76,1.83) rectangle (9.4644,2.4186);
\fill[glowblue] (9.49,1.83) rectangle (10.1944,2.4186);
\fill[glowblue] (10.22,1.83) rectangle (10.9244,2.4186);
\fill[glowgold] (10.95,1.83) rectangle (11.6544,2.4186);
\fill[glowgold] (0,1.22) rectangle (0.7044,1.8087);
\fill[glowgold] (0.73,1.22) rectangle (1.4345,1.8087);
\fill[glowblue] (1.46,1.22) rectangle (2.1644,1.8087);
\fill[glowblue] (2.19,1.22) rectangle (2.8944,1.8087);
\fill[glowgold] (2.92,1.22) rectangle (3.6244,1.8087);
\fill[glowgold] (3.65,1.22) rectangle (4.3544,1.8087);
\fill[glowblue] (4.38,1.22) rectangle (5.0844,1.8087);
\fill[glowblue] (5.11,1.22) rectangle (5.8144,1.8087);
\fill[glowgold] (5.84,1.22) rectangle (6.5444,1.8087);
\fill[glowgold] (6.57,1.22) rectangle (7.2744,1.8087);
\fill[glowblue] (7.3,1.22) rectangle (8.0045,1.8087);
\fill[glowblue] (8.03,1.22) rectangle (8.7344,1.8087);
\fill[glowgold] (8.76,1.22) rectangle (9.4644,1.8087);
\fill[glowgold] (9.49,1.22) rectangle (10.1944,1.8087);
\fill[glowblue] (10.22,1.22) rectangle (10.9244,1.8087);
\fill[glowblue] (10.95,1.22) rectangle (11.6544,1.8087);
\fill[glowgold] (0,0.61) rectangle (0.7044,1.1986);
\fill[glowblue] (0.73,0.61) rectangle (1.4345,1.1986);
\fill[glowblue] (1.46,0.61) rectangle (2.1644,1.1986);
\fill[glowgold] (2.19,0.61) rectangle (2.8944,1.1986);
\fill[glowblue] (2.92,0.61) rectangle (3.6244,1.1986);
\fill[glowgold] (3.65,0.61) rectangle (4.3544,1.1986);
\fill[glowgold] (4.38,0.61) rectangle (5.0844,1.1986);
\fill[glowblue] (5.11,0.61) rectangle (5.8144,1.1986);
\fill[glowgold] (5.84,0.61) rectangle (6.5444,1.1986);
\fill[glowblue] (6.57,0.61) rectangle (7.2744,1.1986);
\fill[glowblue] (7.3,0.61) rectangle (8.0045,1.1986);
\fill[glowgold] (8.03,0.61) rectangle (8.7344,1.1986);
\fill[glowblue] (8.76,0.61) rectangle (9.4644,1.1986);
\fill[glowgold] (9.49,0.61) rectangle (10.1944,1.1986);
\fill[glowgold] (10.22,0.61) rectangle (10.9244,1.1986);
\fill[glowblue] (10.95,0.61) rectangle (11.6544,1.1986);
\fill[glowgold] (0,0) rectangle (0.7044,0.5887);
\fill[glowblue!87!black] (0.73,0) rectangle (1.4345,0.5887);
\fill[glowgold!87!black] (1.46,0) rectangle (2.1644,0.5887);
\fill[glowblue] (2.19,0) rectangle (2.8944,0.5887);
\fill[glowgold] (2.92,0) rectangle (3.6244,0.5887);
\fill[glowgold] (3.65,0) rectangle (4.3544,0.5887);
\fill[glowgold!87!black] (4.38,0) rectangle (5.0844,0.5887);
\fill[glowgold!87!black] (5.11,0) rectangle (5.8144,0.5887);
\fill[glowblue] (5.84,0) rectangle (6.5444,0.5887);
\fill[glowgold!87!black] (6.57,0) rectangle (7.2744,0.5887);
\fill[glowblue!87!black] (7.3,0) rectangle (8.0045,0.5887);
\fill[glowgold] (8.03,0) rectangle (8.7344,0.5887);
\fill[glowblue] (8.76,0) rectangle (9.4644,0.5887);
\fill[glowblue] (9.49,0) rectangle (10.1944,0.5887);
\fill[glowblue!87!black] (10.22,0) rectangle (10.9244,0.5887);
\fill[glowblue!87!black] (10.95,0) rectangle (11.6544,0.5887);
\node[white] at (0.365,2.135) {$-1$};
\node[white] at (1.095,2.135) {$1$};
\node[white] at (1.825,2.135) {$1$};
\node[white] at (2.555,2.135) {$-1$};
\node[white] at (3.285,2.135) {$-1$};
\node[white] at (4.015,2.135) {$1$};
\node[white] at (4.745,2.135) {$1$};
\node[white] at (5.475,2.135) {$-1$};
\node[white] at (6.205,2.135) {$-1$};
\node[white] at (6.935,2.135) {$1$};
\node[white] at (7.665,2.135) {$1$};
\node[white] at (8.395,2.135) {$-1$};
\node[white] at (9.125,2.135) {$-1$};
\node[white] at (9.855,2.135) {$1$};
\node[white] at (10.585,2.135) {$1$};
\node[white] at (11.315,2.135) {$-1$};
\node[white] at (0.365,1.525) {$-1$};
\node[white] at (1.095,1.525) {$-1$};
\node[white] at (1.825,1.525) {$1$};
\node[white] at (2.555,1.525) {$1$};
\node[white] at (3.285,1.525) {$-1$};
\node[white] at (4.015,1.525) {$-1$};
\node[white] at (4.745,1.525) {$1$};
\node[white] at (5.475,1.525) {$1$};
\node[white] at (6.205,1.525) {$-1$};
\node[white] at (6.935,1.525) {$-1$};
\node[white] at (7.665,1.525) {$1$};
\node[white] at (8.395,1.525) {$1$};
\node[white] at (9.125,1.525) {$-1$};
\node[white] at (9.855,1.525) {$-1$};
\node[white] at (10.585,1.525) {$1$};
\node[white] at (11.315,1.525) {$1$};
\node[white] at (0.365,0.915) {$-1$};
\node[white] at (1.095,0.915) {$1$};
\node[white] at (1.825,0.915) {$1$};
\node[white] at (2.555,0.915) {$-1$};
\node[white] at (3.285,0.915) {$1$};
\node[white] at (4.015,0.915) {$-1$};
\node[white] at (4.745,0.915) {$-1$};
\node[white] at (5.475,0.915) {$1$};
\node[white] at (6.205,0.915) {$-1$};
\node[white] at (6.935,0.915) {$1$};
\node[white] at (7.665,0.915) {$1$};
\node[white] at (8.395,0.915) {$-1$};
\node[white] at (9.125,0.915) {$1$};
\node[white] at (9.855,0.915) {$-1$};
\node[white] at (10.585,0.915) {$-1$};
\node[white] at (11.315,0.915) {$1$};
\node[white] at (0.365,0.305) {$-1$};
\node[white] at (1.095,0.305) {$3$};
\node[white] at (1.825,0.305) {$-3$};
\node[white] at (2.555,0.305) {$1$};
\node[white] at (3.285,0.305) {$-1$};
\node[white] at (4.015,0.305) {$-1$};
\node[white] at (4.745,0.305) {$-3$};
\node[white] at (5.475,0.305) {$-3$};
\node[white] at (6.205,0.305) {$1$};
\node[white] at (6.935,0.305) {$-3$};
\node[white] at (7.665,0.305) {$3$};
\node[white] at (8.395,0.305) {$-1$};
\node[white] at (9.125,0.305) {$1$};
\node[white] at (9.855,0.305) {$1$};
\node[white] at (10.585,0.305) {$3$};
\node[white] at (11.315,0.305) {$3$};
\node[anchor=east] at (-0.15,2.135) {$C_1$};
\node[anchor=east] at (-0.15,1.525) {$C_2$};
\node[anchor=east] at (-0.15,0.915) {$C_3$};
\node[anchor=east] at (-0.15,0.305) {$C_4$};
\node[] at (0.365,2.7) {$0$};
\node[] at (1.095,2.7) {$1$};
\node[] at (1.825,2.7) {$2$};
\node[] at (2.555,2.7) {$3$};
\node[] at (3.285,2.7) {$4$};
\node[] at (4.015,2.7) {$5$};
\node[] at (4.745,2.7) {$6$};
\node[] at (5.475,2.7) {$7$};
\node[] at (6.205,2.7) {$8$};
\node[] at (6.935,2.7) {$9$};
\node[] at (7.665,2.7) {$10$};
\node[] at (8.395,2.7) {$11$};
\node[] at (9.125,2.7) {$12$};
\node[] at (9.855,2.7) {$13$};
\node[] at (10.585,2.7) {$14$};
\node[] at (11.315,2.7) {$15$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 35.}} Response of the fifth mask at the $16$ detectors. Divide the entries by $4$ to obtain the coefficients of the correlations. Only the last class changes in absolute value.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The script \texttt{check\_XII.py} tests all restrictions of the 5 settings. With 2 extra settings, it tests the entries and second-order minors for the $256$th-root example by reduction modulo $7681$.

One can solve a related extremal problem in any dimension if there are no sums within the classes.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{singlegain}
For $b\ge2$ independent singleton lags with the other lags known, one additional arbitrary mask has best worst squared gain
$$\frac{b+1-\sqrt{(b+1)^2-4}}{2}$$
when the first $b$ readings are direct.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Take $b\ge2$ singleton lags with other lags known. The extra row $v$ at any detector has $|v_j|\le1$. Write $s=\|v\|^2\le b$. Lose a smallest coordinate, whose squared value is at most $s/b$. By the Gram calculation in Theorem~\ref{B} the smaller exceptional squared singular value is at most the smaller root of
$$u^2-(1+s)u+s/b=0$$
The polynomial is negative at $1/b$. Hence the smaller root is less than $1/b$ and increases with $s$ by implicit differentiation. Taking $s=b$ gives the stated bound. The constant mask attains it since all lag correlations equal one. Thus one extra setting cannot give a dimension-independent inverse bound in this systematic design.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Singletons $b$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$7$} & \textcolor{glowblue}{$15$}\\
\hline
Best gain & $0.6180$ & $0.5176$ & $0.4569$ & $0.3564$ & $0.2505$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 15.}} One extra mask for independent singleton lags. The gain decreases as more unknowns have to share the same reserve reading.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

In the $4$-class problem the singleton forces restrictions on the alphabet even when the remaining $3$ readings involve sums.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{excluded}
If each of the $4$ classes in Theorem~\ref{B} has a direct unit-gain mask working for every detector, then the common cyclic level cannot be $1,2,3,5,6$ or $7$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Return to the classes on 16 sites of Theorem~\ref{B}. For unrestricted stationary lags a direct reading requires $R_z(d)=\pm1$ at the chosen lag and zero at all other nonzero lags. Thus each nonvanishing unnormalized Walsh sum has squared modulus $32$. At odd prime level a vanishing autocorrelation gives a sum of 16 prime-order roots equal to zero. The minimal polynomial $1+X+\ldots+X^{Q-1}$ forces equal multiplicities. This excludes $Q=3,5,7$.

At level $6$ a squared Walsh modulus is an Eisenstein norm $a^2-ab+b^2$ with integral $a,b$. If even then both integers are even by reduction modulo $2$. Repeating shows the $2$-adic valuation must be even for a nonzero norm, excluding $32$. Proposition~\ref{signmask} excludes real masks.

The same exclusion holds for direct signed coordinate readings on the 4 classes. The mask for the singleton $\{2\}$ gives zero coefficients on every other class for every detector. Fourier inversion in each such sum forces $R_z$ to vanish there. The singleton coefficient has modulus one.
\end{proof}

At level $4$ the obstruction to a second redundant setting concerns pairs of masks. We give the enumeration and the exact tests used in the proof.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}\label{fourthroots}
For the same $4$ classes, among designs with $4$ direct unit-gain masks and one extra fourth-root mask, the best worst inverse norm after one loss is $3+\sqrt5$. With $2$ extra fourth-root masks recovery after any $2$ losses is impossible.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Write $z(x)=\mathrm{i}^{a_x}$. Global phase changes nothing. Multiplication by a character permutes detector labels independently per mask. Normalize $a_0=0$ and $a_d\in\{0,1\}$ at the 4 standard bit vectors, uniquely within each orbit. This leaves $2^4 4^{11}=67108864$ words. The program \texttt{mask\_profiles.cpp} enumerates these words, with a second implementation in \texttt{cuda\_masks.py}. For each compute
$$V_{sj}=\sum_{d\in C_j}\chi_s(d) \sum_{x<x+d}2\cos\!\left(\frac{\pi(a_x-a_{x+d})}{2}\right)$$
with integer order and binary addition. Pairing ends gives $V=16v$ row by row. A redundant mask is admissible precisely if all entries are nonzero by expansion along 3 surviving coordinate rows.

The independent enumerations in \texttt{cuda\_masks.py} and \texttt{mask\_profiles.cpp} give $5242880$ admissible masks. The former uses all 16 ordered terms and the 8 detector labels from $0$ to $7$ since toggling the high bit only negates the final coordinate. The latter recursively assigns phases in site order. Each assignment adds new unordered pairs to the corresponding lag sums and undoes these additions on return. This visits every normalized word once and uses all 16 detector labels.

For each admissible mask the CPU records a witness row with
$$A=256+\sum_j V_{sj}^2,\quad h=\min_j V_{sj}^2$$
A floating-point estimate selects the witness. Correctness needs only that the row occurs. The exact polynomial with a smallest coordinate missing is $u^2-Au/256+h/256$. Substitution of $u_0=(7-3\sqrt5)/8$ and multiplication by $2048$ gives
$$(448-A)(7-3\sqrt5)+8(h-16)$$
The script \texttt{check\_XII.py} verifies by integer comparison that this is $\le0$ for every pair in the histogram. Thus every mask has a loss with squared gain at most $u_0$. Theorem~\ref{B} gives equality.

For each admissible mask form the 6 sets
$$D_{ij}=\{V_{si}/V_{sj}:0\le s<16\},\qquad i<j$$
A pair of admissible masks tolerates 2 arbitrary losses precisely when corresponding sets are disjoint for every $i,j$. Indeed the only further tests are the $2$-row determinants on the $2$ missing coordinates. A common ratio makes such a determinant vanish and labels may be selected independently.

The C++ enumeration uses reduced fractions with positive denominators and merges identical lists of 6 sets. It finds $112$ distinct lists and zero compatible ordered pairs. This excludes level $4$ for 2 extra masks.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{Fourth-root masks} & \textcolor{glowblue}{Count} & \textcolor{glowblue}{Fraction}\\
\hline
Normalized & $67108864$ & $1$\\
\hline
Admissible & $5242880$ & $5/64$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 16.}} One coordinate may be lost. Only $5$ in $64$ masks avoid all zero coefficients after normalization by common phase and character.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The obstruction for pairs disappears at level $8$. The following result collects the sharp alphabet bounds in the Walsh basis.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Sharp levels and conditioning]\label{opt}
On the $16$ sites require one direct mask for each of the $4$ classes, giving signed coordinate readings with unit gain for every detector. Require recovery from any $4$ settings with independently chosen known detectors. The smallest common cyclic root level is
$$Q_{\min}=4\ \text{for one extra mask},\qquad Q_{\min}=8\ \text{for }2\text{ extra masks}$$
At level $4$ with one extra mask the best worst inverse norm is $3+\sqrt5$. At level $8$ with $2$ extra masks an explicit design has $26.303<K<26.304$. The lower bounds at level $4$ use finite enumeration. For $b\ge2$ independent singleton lags with other lags known, one additional arbitrary mask has best worst squared gain
$$\frac{b+1-\sqrt{(b+1)^2-4}}{2}$$
when the first $b$ readings are direct.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Lemma~\ref{excluded} and the construction of Theorem~\ref{B} give the minimum level with one extra mask. Proposition~\ref{fourthroots} gives the optimum at that level and excludes level $4$ with $2$ extras. By the same lemma it remains to exhibit a level-$8$ solution. Proposition~\ref{singlegain} gives the separate assertion on singleton lags.

Keep the direct masks and take the following $2$ lists of exponents of $e^{\pi\mathrm i/4}$, in site order from $0$ to $15$
$$\begin{aligned}
&(4,5,5,5,6,7,7,6,7,1,4,0,1,7,7,4)\\
&(0,5,1,7,2,1,1,1,2,4,3,4,0,6,4,1)
\end{aligned}$$
obtained by simulated annealing. Pairing opposite directions puts $16$ times each row in $\mathbb Z[\sqrt2]$. Using multiplication $(a,b)(c,d)=(ac+2bd,ad+bc)$ and equality componentwise, all $128$ entries and $6\cdot16^2=1536$ cross determinants are nonzero.

After removing signs on direct rows there are $1+8\cdot16+6\cdot16^2=1665$ restrictions. Let $M$ be $16$ times a restriction. The exact test in \texttt{check\_XII.py} applies Sylvester's criterion to
$$m^2 M^tM-256000000 I$$
for $m=26304,26303$. Positivity is equivalent to an inverse norm less than $m/1000$ in the original scale. For signs of $a+b\sqrt2$ with opposite signs of the summands it suffices to compare $a^2$ and $2b^2$. All restrictions pass the first test. Exactly $1657$ pass the second and the other $8$ have negative determinant in the second test.

In fact the worst inverse norm is explicit. The $8$ exceptions retain direct readings $1,2,3$ and the first extra mask with detector label in $\{0,1,4,5,8,9,12,13\}$. At label $0$, putting $u=\sqrt2$, the extra row is given by
$$16v=(8+2u,2+2u,6+2u,2-2u)$$
and throughout these $8$ cases we have $A=256+\|16v\|^2=396+56u$ and $h=(16v_4)^2=12-8u$. The Gram calculation of Theorem~\ref{B} gives $256x^2-Ax+h=0$ for the $2$ exceptional eigenvalues. Taking the reciprocal of the smaller one gives
$$K^2=\frac{A+\sqrt{A^2-1024h}}{2h}$$
for this pair of masks, proving the claimed interval and identifying every maximizing restriction up to direct signs.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!32] (0,1.04) circle (0.342);
\draw[black!19] (-0.3283,1.04) to (0.3283,1.04);
\draw[black!19] (0,0.7117) to (0,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (0,1.04) to (-0.3283,1.04);
\node[] at (0,1.76) {$0$};
\filldraw[fill=white,draw=black!32] (0.793,1.04) circle (0.342);
\draw[black!19] (0.4647,1.04) to (1.1213,1.04);
\draw[black!19] (0.793,0.7117) to (0.793,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (0.793,1.04) to (0.5608,0.8078);
\node[] at (0.793,1.76) {$1$};
\filldraw[fill=white,draw=black!32] (1.586,1.04) circle (0.342);
\draw[black!19] (1.2577,1.04) to (1.9143,1.04);
\draw[black!19] (1.586,0.7117) to (1.586,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (1.586,1.04) to (1.3538,0.8078);
\node[] at (1.586,1.76) {$2$};
\filldraw[fill=white,draw=black!32] (2.379,1.04) circle (0.342);
\draw[black!19] (2.0507,1.04) to (2.7073,1.04);
\draw[black!19] (2.379,0.7117) to (2.379,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (2.379,1.04) to (2.1468,0.8078);
\node[] at (2.379,1.76) {$3$};
\filldraw[fill=white,draw=black!32] (3.172,1.04) circle (0.342);
\draw[black!19] (2.8437,1.04) to (3.5003,1.04);
\draw[black!19] (3.172,0.7117) to (3.172,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (3.172,1.04) to (3.172,0.7117);
\node[] at (3.172,1.76) {$4$};
\filldraw[fill=white,draw=black!32] (3.965,1.04) circle (0.342);
\draw[black!19] (3.6367,1.04) to (4.2933,1.04);
\draw[black!19] (3.965,0.7117) to (3.965,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (3.965,1.04) to (4.1972,0.8078);
\node[] at (3.965,1.76) {$5$};
\filldraw[fill=white,draw=black!32] (4.758,1.04) circle (0.342);
\draw[black!19] (4.4297,1.04) to (5.0863,1.04);
\draw[black!19] (4.758,0.7117) to (4.758,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (4.758,1.04) to (4.9902,0.8078);
\node[] at (4.758,1.76) {$6$};
\filldraw[fill=white,draw=black!32] (5.551,1.04) circle (0.342);
\draw[black!19] (5.2227,1.04) to (5.8793,1.04);
\draw[black!19] (5.551,0.7117) to (5.551,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (5.551,1.04) to (5.551,0.7117);
\node[] at (5.551,1.76) {$7$};
\filldraw[fill=white,draw=black!32] (6.344,1.04) circle (0.342);
\draw[black!19] (6.0157,1.04) to (6.6723,1.04);
\draw[black!19] (6.344,0.7117) to (6.344,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (6.344,1.04) to (6.5762,0.8078);
\node[] at (6.344,1.76) {$8$};
\filldraw[fill=white,draw=black!32] (7.137,1.04) circle (0.342);
\draw[black!19] (6.8087,1.04) to (7.4653,1.04);
\draw[black!19] (7.137,0.7117) to (7.137,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (7.137,1.04) to (7.3692,1.2722);
\node[] at (7.137,1.76) {$9$};
\filldraw[fill=white,draw=black!32] (7.93,1.04) circle (0.342);
\draw[black!19] (7.6017,1.04) to (8.2583,1.04);
\draw[black!19] (7.93,0.7117) to (7.93,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (7.93,1.04) to (7.6017,1.04);
\node[] at (7.93,1.76) {$10$};
\filldraw[fill=white,draw=black!32] (8.723,1.04) circle (0.342);
\draw[black!19] (8.3947,1.04) to (9.0513,1.04);
\draw[black!19] (8.723,0.7117) to (8.723,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (8.723,1.04) to (9.0513,1.04);
\node[] at (8.723,1.76) {$11$};
\filldraw[fill=white,draw=black!32] (9.516,1.04) circle (0.342);
\draw[black!19] (9.1877,1.04) to (9.8443,1.04);
\draw[black!19] (9.516,0.7117) to (9.516,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (9.516,1.04) to (9.7482,1.2722);
\node[] at (9.516,1.76) {$12$};
\filldraw[fill=white,draw=black!32] (10.309,1.04) circle (0.342);
\draw[black!19] (9.9807,1.04) to (10.6373,1.04);
\draw[black!19] (10.309,0.7117) to (10.309,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (10.309,1.04) to (10.5412,0.8078);
\node[] at (10.309,1.76) {$13$};
\filldraw[fill=white,draw=black!32] (11.102,1.04) circle (0.342);
\draw[black!19] (10.7737,1.04) to (11.4303,1.04);
\draw[black!19] (11.102,0.7117) to (11.102,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (11.102,1.04) to (11.3342,0.8078);
\node[] at (11.102,1.76) {$14$};
\filldraw[fill=white,draw=black!32] (11.895,1.04) circle (0.342);
\draw[black!19] (11.5667,1.04) to (12.2233,1.04);
\draw[black!19] (11.895,0.7117) to (11.895,1.3683);
\draw[glowblue,line width=1.02pt,->,>=stealth] (11.895,1.04) to (11.5667,1.04);
\node[] at (11.895,1.76) {$15$};
\filldraw[fill=white,draw=black!32] (0,0) circle (0.342);
\draw[black!19] (-0.3283,0) to (0.3283,0);
\draw[black!19] (0,-0.3283) to (0,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (0,0) to (0.3283,0);
\filldraw[fill=white,draw=black!32] (0.793,0) circle (0.342);
\draw[black!19] (0.4647,0) to (1.1213,0);
\draw[black!19] (0.793,-0.3283) to (0.793,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (0.793,0) to (0.5608,-0.2322);
\filldraw[fill=white,draw=black!32] (1.586,0) circle (0.342);
\draw[black!19] (1.2577,0) to (1.9143,0);
\draw[black!19] (1.586,-0.3283) to (1.586,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (1.586,0) to (1.8182,0.2322);
\filldraw[fill=white,draw=black!32] (2.379,0) circle (0.342);
\draw[black!19] (2.0507,0) to (2.7073,0);
\draw[black!19] (2.379,-0.3283) to (2.379,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (2.379,0) to (2.6112,-0.2322);
\filldraw[fill=white,draw=black!32] (3.172,0) circle (0.342);
\draw[black!19] (2.8437,0) to (3.5003,0);
\draw[black!19] (3.172,-0.3283) to (3.172,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (3.172,0) to (3.172,0.3283);
\filldraw[fill=white,draw=black!32] (3.965,0) circle (0.342);
\draw[black!19] (3.6367,0) to (4.2933,0);
\draw[black!19] (3.965,-0.3283) to (3.965,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (3.965,0) to (4.1972,0.2322);
\filldraw[fill=white,draw=black!32] (4.758,0) circle (0.342);
\draw[black!19] (4.4297,0) to (5.0863,0);
\draw[black!19] (4.758,-0.3283) to (4.758,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (4.758,0) to (4.9902,0.2322);
\filldraw[fill=white,draw=black!32] (5.551,0) circle (0.342);
\draw[black!19] (5.2227,0) to (5.8793,0);
\draw[black!19] (5.551,-0.3283) to (5.551,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (5.551,0) to (5.7832,0.2322);
\filldraw[fill=white,draw=black!32] (6.344,0) circle (0.342);
\draw[black!19] (6.0157,0) to (6.6723,0);
\draw[black!19] (6.344,-0.3283) to (6.344,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (6.344,0) to (6.344,0.3283);
\filldraw[fill=white,draw=black!32] (7.137,0) circle (0.342);
\draw[black!19] (6.8087,0) to (7.4653,0);
\draw[black!19] (7.137,-0.3283) to (7.137,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (7.137,0) to (6.8087,0);
\filldraw[fill=white,draw=black!32] (7.93,0) circle (0.342);
\draw[black!19] (7.6017,0) to (8.2583,0);
\draw[black!19] (7.93,-0.3283) to (7.93,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (7.93,0) to (7.6978,0.2322);
\filldraw[fill=white,draw=black!32] (8.723,0) circle (0.342);
\draw[black!19] (8.3947,0) to (9.0513,0);
\draw[black!19] (8.723,-0.3283) to (8.723,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (8.723,0) to (8.3947,0);
\filldraw[fill=white,draw=black!32] (9.516,0) circle (0.342);
\draw[black!19] (9.1877,0) to (9.8443,0);
\draw[black!19] (9.516,-0.3283) to (9.516,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (9.516,0) to (9.8443,0);
\filldraw[fill=white,draw=black!32] (10.309,0) circle (0.342);
\draw[black!19] (9.9807,0) to (10.6373,0);
\draw[black!19] (10.309,-0.3283) to (10.309,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (10.309,0) to (10.309,-0.3283);
\filldraw[fill=white,draw=black!32] (11.102,0) circle (0.342);
\draw[black!19] (10.7737,0) to (11.4303,0);
\draw[black!19] (11.102,-0.3283) to (11.102,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (11.102,0) to (10.7737,0);
\filldraw[fill=white,draw=black!32] (11.895,0) circle (0.342);
\draw[black!19] (11.5667,0) to (12.2233,0);
\draw[black!19] (11.895,-0.3283) to (11.895,0.3283);
\draw[glowgold,line width=1.02pt,->,>=stealth] (11.895,0) to (12.1272,0.2322);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 36.}} The $2$ extra settings at level $8$, with the same site labels for both rows. A phase step is one eighth of a turn.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The search program \texttt{pairs.cpp} varies the exponents and estimates the worst inverse norm to select candidate pairs. The exact checks use only the displayed exponents. The least possible inverse norm at level $8$ remains open.

\smallskip
\noindent\textit{Joint inversion in the Walsh basis.} Keep the classes of Theorem~\ref{B}, the same Walsh table and one arbitrary known detector at each retained setting. We now allow the $4$ surviving readings to be inverted together without requiring any of them to isolate a class. Write $K$ for the largest Euclidean inverse norm over the restrictions, taking $K=\infty$ for a singular restriction. There are $2$ distinct costs. A common cyclic level specifies all allowed roots. The cardinality of a common alphabet counts distinct symbols and permits arbitrary angles.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Cyclic alphabets under joint inversion]\label{freewalsh}
For $m=4,5,6$ settings, the minimum cyclic levels for recovery from every $4$ are respectively $2,2,3$. For $5$ sign masks the optimum is
$$\min K=\frac{2}{\sqrt{\alpha}}\simeq37.9792,\qquad f(x)=x^4-58x^3+570x^2-1444x+4$$
where $\alpha$ is the smallest positive root of $f$. There are $6$ ternary masks giving $19884\le K<19885$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
All masks at level one coincide, so equal detector choices already preclude rank $4$. Consider the following lists. Each string gives the exponents at sites $0$ through $15$ of the root $\exp(2\pi{\mathrm i}/Q)$, using $Q=2$ in the first column and $Q=3$ in the second.
$$\begin{array}{|c|c|}\hline
\text{Binary}&\text{Ternary}\\
 \hline
\mathrm{0000011001101111}&\mathrm{0001000100021222}\\
\mathrm{0001011001111111}&\mathrm{0011002201220122}\\
\mathrm{0001011101101100}&\mathrm{0101021201022121}\\
\mathrm{0001011001111100}&\mathrm{0000011100110211}\\
\mathrm{0001011101110001}&\mathrm{0011001101021202}\\
&\mathrm{0001000201111222}\\
 \hline
\end{array}$$
Multiply every row by $16$. For each lag sum over the $8$ pairs $x<x+d$. Equal symbols contribute $2$ and unequal symbols contribute $-2$ in the binary case or $-1$ in the ternary case. Multiply by detector characters and add within each class. The $4$ resulting entries are integers bounded in absolute value by $32,16,64,128$ respectively.

A mask allowing the zero row is inadmissible. For the remaining masks divide each row by the greatest common divisor of its absolute entries and choose the sign making the first nonzero component positive. The set of these primitive directions is its projective profile. For a gain test also store the \emph{smallest} divisor producing each such direction. Indeed replacing any row by a larger multiple adds a positive semidefinite matrix to the Gram matrix. By independent labels all smallest multiples are attainable simultaneously in a fixed choice of directions. Thus the minimum singular value is preserved by this reduction.

Binary masks can be normalized by setting the exponents at $0,1,2,4,8$ to zero. An overall sign fixes the first and an independent character fixes the remaining $4$, permuting detector labels. Enumerate the $2^{11}=2048$ remaining words. This gives $28$ distinct viable projective profiles, or $29$ with divisors. A profile cannot recur in a successful design, since $2$ proportional rows could be selected. For each of the $\binom{28}{4}$ quadruples take all pairs of directions in its first $2$ and last $2$ profiles. Form the $6$ $2$-column minors of each row pair in lexicographic order. Their dot product after reversing the second vector and multiplying its entries by $(1,-1,1,1,-1,1)$ is the $4$-row determinant by Laplace expansion. Keep the quadruple if every such dot product is nonzero. To extend a list by one, require all sublists of the previous length to have survived. The resulting counts at lengths $4$, $5$ and $6$ are
$$2610,\quad 57,\quad 0$$
These counts concern profile sets, with no ordering or detector multiplicities. The binary list displayed above works, and so does any $4$-element sublist. For the ternary list all $127840$ reduced $4$-row choices have nonzero determinant. These checks, implemented in \texttt{r4\_XII.py}, establish the $3$ minimal levels.

For the scaled $4$-row matrix $M$ put $G_0=MM^t$ and write
$$\det(tI+G_0)=t^4+a t^3+b' t^2+c t+d$$
With $p_i={Tr}\, G_0^i$ the coefficients given by Newton's identities are $a=p_1$, $b'=(p_1^2-p_2)/2$, $c=(p_1^3-3p_1p_2+2p_3)/6$ and $d=(\det M)^2$. For rational $v$ the test $\lambda_{\min}(G_0)>v$ is equivalent to strict positivity of every coefficient after substituting $t-v$ for $t$. Positive shifted eigenvalues give positive coefficients. A shifted eigenvalue $\le0$ would yield a root at some $t\ge0$. All tests thus use integer arithmetic. In the implementation $p_1\le87040$ by the entry bounds, so products up to degree $3$ in $G_0$ and the stated Newton numerators fit signed 64-bit integers. The fourth coefficient and rational comparisons use unbounded integers.

Use the polynomial $f$ in the statement. With $l=2773117844/10^{12}$ and $h=l+10^{-12}$ we have $f(l)>0>f(h)$ by substitution. Its derivative is negative throughout $[0,1/100]$, so $l<\alpha<h$. Restoring the divisors in the $57$ successful sets of profiles gives $60$ lists of length $5$. In 58 of these some restriction fails the strict test at $64l$. In each of the other $2$, every restriction passes at $64h$ or has
$$(a,b',c,d)=(3712,2334720,378535936,67108864)$$
This list occurs in each of the $2$ and gives $\det(xI-G_0)=64^4 f(x/64)$. The displayed binary design is one of the optimizers. After division of rows by 16 its minimum squared singular value is $64\alpha/256=\alpha/4$. Finally all ternary restrictions pass at $256/19885^2$ and at least one fails at $256/19884^2$. This proves the theorem.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Settings} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$6$}\\
\hline
Joint inversion & $2$ & $2$ & $3$\\
\hline
Direct readings & $4$ & $4$ & $8$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 17.}} Minimum cyclic levels when every $4$ settings must suffice. Joint inversion buys a smaller alphabet at the cost of solving a linear system even when no reading is lost.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

A smaller common alphabet need not be a smaller group of roots. We now rule out even $2$ arbitrary phases for $6$ masks on this Walsh table. The computer-assisted proof keeps the angle as an indeterminate.

In a device with only $2$ phase positions the separation of these positions can in principle be adjusted. A negative result for signs alone does not exclude such a device. In fact there are $2$ versions of the question, depending on whether the separation may be changed between exposures.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Common and varying pairs of phases]\label{pairwalsh}
For $m=4,5,6$ settings, the minimum cardinalities of a common phase alphabet are respectively $2,2,3$. With $6$ settings it suffices to use $2$ different pairs of phases sharing one symbol, each mask using only one pair. One explicit design has $127787<K<127788$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Normalize a common pair by an overall phase to $1,e^{{\mathrm i}\theta}$, with $u=\cos\theta<1$ and $t=(1+u)/(1-u)$. Use signs $\varepsilon_x$ to encode the $2$ choices. Set $R(d)=\sum_x\varepsilon_x\varepsilon_{x+d}$, and write $\chi_s(d)=(-1)^{s\cdot d}$. Imaginary parts cancel in each lag, since translating $x$ by $d$ conjugates the product. For a lag class $C_j$ the row coefficient is
$$W_{sj}=\frac{a_{sj}+t b_{sj}}{16(1+t)},\quad a_{sj}=\sum_{d\in C_j}\chi_s(d)R(d),\quad b_{sj}=16\sum_{d\in C_j}\chi_s(d)$$
Indeed equal symbols have real product one and different symbols have real product $u$. Complementing all bits preserves all rows, so one bit may be fixed.

The program \texttt{angle\_profiles.py} implements the following reduction.

For each of the $2^{15}$ words retain all $16$ row numerators over $\mathbb Q(t)$. Discard a word if any row is identically zero. A row with proportional constant and linear parts reduces to any nonzero one of those parts as a constant row. Otherwise its entries have no common nonconstant factor, since a common root would force proportionality. Divide the resulting list of $8$ integers by its gcd, making its first nonzero entry positive. This gives a unique representative up to a nonzero rational function, by coprimality in $\mathbb Q[t]$. Store the set of distinct representatives as a profile. Words having the same vector of all $R(d)$ give the same profile, so only one of each kind is needed. $2$ copies of the same profile cannot occur in a successful family. An adversary could select proportional rows. Any dependence over the field among chosen rows implies that the minors of the original rows are zero polynomials, including at exceptional angles where some canceled factors vanish. Conversely, simultaneous independence over the field for all choices of $4$ rows gives success for every $t\ge0$ outside a finite set, by taking the product of the original determinants.

Call a family admissible if every choice of $k\le4$ distinct profiles supplies independent rows for every selection of one row per profile. For size at least $4$ this is equivalent to the $4$-row condition by extension. We obtained the following exact counts of unordered families.
$$\begin{array}{|c|rrrrrr|}\hline
k&1&2&3&4&5&6\\
 \hline
\#&176&13774&525592&6770587&4502478&0\\
 \hline
\end{array}$$
The programs \texttt{angle\_family.cpp} and \texttt{angle\_test.py} reproduce the table as follows.
\begin{enumerate}
\item Enumerate words and profiles as above. Sort by profile size and then lexicographically. Pairs fail exactly when the $2$ profiles intersect.
\item For triples passing every pair test, check the $4$ signed minors of order $3$ for every choice of rows. A choice fails if all minors vanish at each of $2,-2,-1,0$. These values are algebraic tests and need not be physical angles.
\item For quadruples passing every triple test, dot the signed minors with the fourth row. A choice fails if this determinant vanishes at the same $4$ points and at $1$. Degrees are at most $3$ and $4$ respectively. All sampled entries have magnitude at most $384$, so $24\cdot384^4<2^{63}$ suffices for signed arithmetic.
\item Extend an increasing prefix by each eligible next profile $x$. From the remaining larger candidates retain $y$ precisely if the pair $x,y$ and all triples and quadruples containing $x,y$ and earlier indices pass. Inductively these are exactly the tests newly required for adjoining $y$ to the enlarged prefix. Each admissible family occurs once. As there are no admissible families of $6$, no branch reaches $7$.
\end{enumerate}
In the implementation the address for a quadruple $a<b<c<d$ is $a+\binom b2+\binom c3+\binom d4$. With profiles numbered from zero this is its rank by sorting on the largest entry first, then the next largest and so on, by counting smaller last entries recursively. No table collisions occur. The test excludes all larger families as well.

One common symbol cannot work since the same detector can repeat the same row. For $4$ and $5$ settings an alphabet of $2$ signs suffices by Theorem~\ref{freewalsh}. For $6$ settings the verification in \texttt{variable\_masks.py} uses the following words ordered by sites $0$ through $15$. A zero gives phase one and a one gives $\exp({\mathrm i}\arccos u)$.
$$\begin{array}{|c|ccc|}\hline
u&\multicolumn{3}{c}{\text{words}}\\
 \hline
-6/7&0001111001100000&0001111111100000&0001011011100000\\
 -2/3&0001101010000000&0001100010000000&1001011010111000\\
 \hline
\end{array}$$
For $u=n/d$ scale each row by $16d$. If $m$ counts the mismatched symbols for a lag among the $16$ ordered ends, its integer coefficient before applying the Walsh sign is $16d-(d-n)m$. Form the rows by summing the signed coefficients over each class. For each $4$-word subset, form all Cartesian products of the $4$ lists of distinct rows. Over $137154$ selections covering $\binom64 16^4=983040$ labeled choices, the smallest absolute determinant after row scaling is $640$. This proves the cardinality assertions.

Write $W$ for the matrix of $4$ physical rows in any restriction. For this witness the largest $\|W^{-1}\|_2$ over $4$-row restrictions is strictly between $127787$ and $127788$. In fact $A=336W$ has integer entries. Direct cofactor summation for every restriction verifies
$$336^2\|\operatorname{adj}(A)\|_F^2<127788^2\det(A)^2$$
For the reverse bound use zero-based settings $(0,1,3,4)$ and labels $(7,12,13,8)$. The integer vector
$$v=(334724471401,854988308010,-393313654238,-47527789790)^t$$
satisfies $336^2\|v\|^2>127787^2\|Av\|^2$. Thus this witness is very ill-conditioned. It illustrates a distinction in control requirements. The ternary witness of Theorem~\ref{freewalsh} has smaller worst inverse norm.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=black!2,draw=black!30] (0,0) circle (1.15);
\draw[black!20] (-1.15,0) to (1.15,0);
\draw[glowblue,line width=1.2pt,->,>=stealth] (0,0) to (1.15,0);
\draw[glowblue,line width=1.2pt,->,>=stealth] (0,0) to (-0.9857,0.5923);
\draw[black!50,dashed] (-0.9857,0.5923) to (-0.9857,0);
\node[] at (0,-1.56) {$\cos\theta=-6/7$};
\filldraw[fill=black!2,draw=black!30] (6,0) circle (1.15);
\draw[black!20] (4.85,0) to (7.15,0);
\draw[glowgold,line width=1.2pt,->,>=stealth] (6,0) to (7.15,0);
\draw[glowgold,line width=1.2pt,->,>=stealth] (6,0) to (5.2333,0.8572);
\draw[black!50,dashed] (5.2333,0.8572) to (5.2333,0);
\node[] at (6,-1.56) {$\cos\theta=-2/3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 37.}} One reference position and $2$ choices of separation give a common alphabet of size $3$. Each separation is used for $3$ masks.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The restriction to the Walsh table matters. We next change the table while keeping the same classes and show how a single pair of signs can then suffice for $6$ settings.

\section{Sign masks for the switched matrix}\label{sign}

We now put the switch into the measurement itself. Use $H'(q)$ of Section~\ref{families} as displayed there, without dephasing, for $m=4$, $s=1$, $t=2$, $h=3$. The indices $0,1,2,3$ represent the usual binary vectors. The detector label is $4i+a$. For the site label $x$ use its $2$ high bits to enumerate $j$ and its $2$ low bits to enumerate $d$ in the respective orders
$$(0,3,1,2),\qquad (0,1,3,2)$$
which give linear changes of coordinates. In particular lag $2$ translates $d$ by $h$. In these labels we use the classes
$$C_1=\{1,3\},\quad C_2=\{2\},\quad C_3=\{4,5,6,7\},\quad C_4=\{8,\ldots,15\}$$
and keep them also for comparison with $H(q)$.

This change of apparatus can be tested on a single sample. Keep its $4$ correlations, apply the same sign patterns to the sites and compare a row of the ordinary and the switched array. The values of the correlations need not be known to compare the ranks, since the rank depends only on the coefficients with which they enter the intensities.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Block $j$} & \textcolor{glowblue}{$d=0$} & \textcolor{glowblue}{$d=1$} & \textcolor{glowblue}{$d=3$} & \textcolor{glowblue}{$d=2$}\\
\hline
$0$ & $0$ & $1$ & $2$ & $3$\\
\hline
$3$ & $4$ & $5$ & $6$ & $7$\\
\hline
$1$ & $8$ & $9$ & $10$ & $11$\\
\hline
$2$ & $12$ & $13$ & $14$ & $15$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 18.}} Physical site labels in the switched experiment. Lag $2$ exchanges the first and third sites in each block, and the second and fourth.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

For a mask $z$ and detector $e=4i+a$ put $f(x)=H'(q)_{ia,jd}z(x)$. The corresponding row $r$ on the $4$ class values is real and given by
$$16r_k=\sum_x\sum_{b\in C_k} f(x+b)\overline{f(x)}$$
by expanding the diagonal intensity. The normalization $16$ comes from the squared row norm. The sum for a class joining different blocks factors through the sums of $f$ within each block, since all $4$ low bit patterns occur for each allowed high part of a lag.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[An adapted direct reading]
For every choice of the phases of the switched matrix there is a direct mask for $C_2$. With $b_0=b_h=h$, $b_s=b_t=0$, take
$$z(j,d)=(-1)^{d\cdot j}\alpha_j\chi_{b_j}(d),\qquad (\alpha_0,\alpha_h,\alpha_s,\alpha_t)=(\bar q_{0h},\mathrm i\bar q_{hh},1,\mathrm i)$$
where $\chi_b(d)=(-1)^{b\cdot d}$. The reading at $(i,a)$ is $\chi_i(h)\theta_2$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
After dropping the constant row sign $\chi_i(a)$ the masked row on block $j$ is
$$f_j(d)=\chi_a(j)\alpha_j\chi_{i+b_j}(d)\phi_{ia,jd}$$
where $\phi$ is the phase in the switched formula. This phase is invariant under translation of $d$ by $h$, and $b_j\cdot h=0$. Hence $f_j(d+h)=\chi_i(h)f_j(d)$, giving the required coefficient of $\theta_2$.

For $i=s,t$ the $2$ terms from the within-block lags $s,t$ cancel since $t=s+h$ and $\chi_i(h)=-1$. For $i=0,h$ the phase is constant within each block. Each of these lags then contributes opposite signs on the $2$ blocks with $b_j=0$ and the $2$ blocks with $b_j=h$. Thus the first coefficient vanishes in all cases.

Put $S_j=\sum_d f_j(d)$. For $i=s,t$ every $S_j$ vanishes by translation by $h$. For $i=0$ only $S_s,S_t$ survive. They have a common phase factor $q_{0,p(a)}$ and their ratio is $\pm\mathrm i$. For $i=h$ only $S_0,S_h$ survive, again with ratio $\pm\mathrm i$ by the choice of $\alpha_0,\alpha_h$. Thus $\operatorname{Re}(S_j\bar S_k)=0$ whenever $j\ne k$. Pairing opposite directions in the sums between blocks proves the last $2$ cancellations.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!32] (0,0.65) circle (0.324);
\draw[black!19] (-0.311,0.65) to (0.311,0.65);
\draw[black!19] (0,0.339) to (0,0.961);
\draw[glowblue,line width=1.02pt,->,>=stealth] (0,0.65) to (0.311,0.65);
\node[] at (0,-0.05) {$0$};
\filldraw[fill=white,draw=black!32] (0.75,0.65) circle (0.324);
\draw[black!19] (0.439,0.65) to (1.061,0.65);
\draw[black!19] (0.75,0.339) to (0.75,0.961);
\draw[glowblue,line width=1.02pt,->,>=stealth] (0.75,0.65) to (0.439,0.65);
\node[] at (0.75,-0.05) {$1$};
\filldraw[fill=white,draw=black!32] (1.5,0.65) circle (0.324);
\draw[black!19] (1.189,0.65) to (1.811,0.65);
\draw[black!19] (1.5,0.339) to (1.5,0.961);
\draw[glowblue,line width=1.02pt,->,>=stealth] (1.5,0.65) to (1.811,0.65);
\node[] at (1.5,-0.05) {$2$};
\filldraw[fill=white,draw=black!32] (2.25,0.65) circle (0.324);
\draw[black!19] (1.939,0.65) to (2.561,0.65);
\draw[black!19] (2.25,0.339) to (2.25,0.961);
\draw[glowblue,line width=1.02pt,->,>=stealth] (2.25,0.65) to (1.939,0.65);
\node[] at (2.25,-0.05) {$3$};
\node[] at (1.125,1.47) {$j=0$};
\filldraw[fill=white,draw=black!32] (3.35,0.65) circle (0.324);
\draw[black!19] (3.039,0.65) to (3.661,0.65);
\draw[black!19] (3.35,0.339) to (3.35,0.961);
\draw[glowgold,line width=1.02pt,->,>=stealth] (3.35,0.65) to (3.35,0.961);
\node[] at (3.35,-0.05) {$4$};
\filldraw[fill=white,draw=black!32] (4.1,0.65) circle (0.324);
\draw[black!19] (3.789,0.65) to (4.411,0.65);
\draw[black!19] (4.1,0.339) to (4.1,0.961);
\draw[glowgold,line width=1.02pt,->,>=stealth] (4.1,0.65) to (4.1,0.961);
\node[] at (4.1,-0.05) {$5$};
\filldraw[fill=white,draw=black!32] (4.85,0.65) circle (0.324);
\draw[black!19] (4.539,0.65) to (5.161,0.65);
\draw[black!19] (4.85,0.339) to (4.85,0.961);
\draw[glowgold,line width=1.02pt,->,>=stealth] (4.85,0.65) to (4.85,0.961);
\node[] at (4.85,-0.05) {$6$};
\filldraw[fill=white,draw=black!32] (5.6,0.65) circle (0.324);
\draw[black!19] (5.289,0.65) to (5.911,0.65);
\draw[black!19] (5.6,0.339) to (5.6,0.961);
\draw[glowgold,line width=1.02pt,->,>=stealth] (5.6,0.65) to (5.6,0.961);
\node[] at (5.6,-0.05) {$7$};
\node[] at (4.475,1.47) {$j=3$};
\filldraw[fill=white,draw=black!32] (6.7,0.65) circle (0.324);
\draw[black!19] (6.389,0.65) to (7.011,0.65);
\draw[black!19] (6.7,0.339) to (6.7,0.961);
\draw[sea,line width=1.02pt,->,>=stealth] (6.7,0.65) to (7.011,0.65);
\node[] at (6.7,-0.05) {$8$};
\filldraw[fill=white,draw=black!32] (7.45,0.65) circle (0.324);
\draw[black!19] (7.139,0.65) to (7.761,0.65);
\draw[black!19] (7.45,0.339) to (7.45,0.961);
\draw[sea,line width=1.02pt,->,>=stealth] (7.45,0.65) to (7.139,0.65);
\node[] at (7.45,-0.05) {$9$};
\filldraw[fill=white,draw=black!32] (8.2,0.65) circle (0.324);
\draw[black!19] (7.889,0.65) to (8.511,0.65);
\draw[black!19] (8.2,0.339) to (8.2,0.961);
\draw[sea,line width=1.02pt,->,>=stealth] (8.2,0.65) to (7.889,0.65);
\node[] at (8.2,-0.05) {$10$};
\filldraw[fill=white,draw=black!32] (8.95,0.65) circle (0.324);
\draw[black!19] (8.639,0.65) to (9.261,0.65);
\draw[black!19] (8.95,0.339) to (8.95,0.961);
\draw[sea,line width=1.02pt,->,>=stealth] (8.95,0.65) to (9.261,0.65);
\node[] at (8.95,-0.05) {$11$};
\node[] at (7.825,1.47) {$j=1$};
\filldraw[fill=white,draw=black!32] (10.05,0.65) circle (0.324);
\draw[black!19] (9.739,0.65) to (10.361,0.65);
\draw[black!19] (10.05,0.339) to (10.05,0.961);
\draw[violetink,line width=1.02pt,->,>=stealth] (10.05,0.65) to (10.05,0.961);
\node[] at (10.05,-0.05) {$12$};
\filldraw[fill=white,draw=black!32] (10.8,0.65) circle (0.324);
\draw[black!19] (10.489,0.65) to (11.111,0.65);
\draw[black!19] (10.8,0.339) to (10.8,0.961);
\draw[violetink,line width=1.02pt,->,>=stealth] (10.8,0.65) to (10.8,0.961);
\node[] at (10.8,-0.05) {$13$};
\filldraw[fill=white,draw=black!32] (11.55,0.65) circle (0.324);
\draw[black!19] (11.239,0.65) to (11.861,0.65);
\draw[black!19] (11.55,0.339) to (11.55,0.961);
\draw[violetink,line width=1.02pt,->,>=stealth] (11.55,0.65) to (11.55,0.339);
\node[] at (11.55,-0.05) {$14$};
\filldraw[fill=white,draw=black!32] (12.3,0.65) circle (0.324);
\draw[black!19] (11.989,0.65) to (12.611,0.65);
\draw[black!19] (12.3,0.339) to (12.3,0.961);
\draw[violetink,line width=1.02pt,->,>=stealth] (12.3,0.65) to (12.3,0.339);
\node[] at (12.3,-0.05) {$15$};
\node[] at (11.175,1.47) {$j=2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 38.}} Adapted mask with $q_{0h}=q_{hh}=1$. The $2$ pairs in each block have the relative sign required for lag $2$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The factors $\bar q_{0h},\bar q_{hh}$ are essential to this construction. Theorem~\ref{nodirect} explains why a fixed finite alphabet cannot suffice for such direct readings generically. The program \texttt{quotients.py} illustrates the calculation.

We now fix the masks once and for all, allowing an inversion of $4$ readings together. A sign mask is encoded in hexadecimal by a word of $16$ bits, with the most significant bit at site $0$ and bit $1$ giving sign $-1$. Order the independent phases as
$$\mathbf q=(q_{00},q_{01},q_{02},q_{03},q_{11},q_{12},q_{13},q_{22},q_{23},q_{33})$$
and number the masks from $1$ to $6$. Write $r_{t,e}$ for the row at setting $t$ and detector $e$. A restriction $M$ consists of $4$ rows with distinct settings in increasing order and arbitrary detector labels. There are $\binom64 16^4=983040$ such choices.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[$6$ fixed sign masks]\label{six}
Consider the masks
$$\mathcal S=(\texttt{3305},\texttt{2105},\texttt{2115},\texttt{2501},\texttt{0101},\texttt{1153})$$
on the $4$-class model. For the ordinary matrix $H(q)$ some restriction is singular at every choice of phases. For the switched matrix $H'(q)$ all restrictions are invertible at generic phases. On the circle
$$\mathbf q=(z,-1,1,1,1,z,z,-z,-z,z),\qquad |z|=1$$
the exceptions comprise exactly $283$ real parts of $z$, all rational. For $z$ a root of unity the design works precisely when its order lies outside $\{1,2,3,4,6\}$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For the ordinary table, put $u=-\operatorname{Re}(q_{03}\bar q_{33})/2$. Grouping the terms of the row formula by the $2$ high bits gives
$$r_{1,8}=(-1,1,0,0),\quad r_{2,12}=(0,-1/2,u,0),\quad r_{6,13}=(-1/2,0,u,0)$$
so $r_{1,8}+2r_{2,12}=2r_{6,13}$. No fourth row can restore the rank.

For the switched table on the circle, every entry of $f$ has the form $\varepsilon_x z^{n_x}$ with $\varepsilon_x=\pm1$ and $n_x=0,1$. Put $X=\operatorname{Re}z$. In the sum for $16r_k$ add $\varepsilon_x\varepsilon_{x+b}$ to the constant term when the $2$ exponents agree and to the coefficient of $X$ otherwise. This works since reversing a pair conjugates its product. For example $16r_{1,8}=(-32,16,0,0)$ on this circle.

For clarity we give the full counting procedure of \texttt{switched.py}. Compute these $2$ integer sums for each class, each of the $6$ words and each of the $16$ detectors. The first $2$ slopes and the third constant term vanish throughout, giving
$$16r=(a,b,cX,d+eX),\qquad a,b,c,d,e\in\mathbb Z$$
for every row. Retain the distinct lists $(a,b,c,d,e)$ separately at each setting. Their counts in setting order are $3,6,12,6,6,6$.

For each choice of $4$ settings take the Cartesian product of their retained lists. In each product element use the letters $a,b,c,d,e$ for the resulting columns of length $4$. Compute
$$A=\det[a,b,c,d],\qquad B=\det[a,b,c,e],\qquad \det(16M)=X(A+BX)$$
by integer expansion. Start a set with $0$ and insert the reduced fraction $-A/B$ whenever $B\ne0$ and $|A|\le |B|$. In $22032$ products the count with $A=B=0$ is zero and the final set has size $283$. It contains $-1,-1/2,0,1/2,1$. This proves the assertion on the circle by a finite enumeration.

For a root of unity a rational $X$ makes $2X=z+\bar z$ a rational algebraic integer, hence an integer. The $5$ possibilities just listed give precisely the excluded orders. Finally, every restriction determinant in the full parameter space is a Laurent polynomial. Its restriction to the circle is nonzero as a polynomial, so all the determinants are simultaneously nonzero away from a finite union of proper zero sets.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Order of $z$} & \textcolor{glowblue}{$1$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$6$} & \textcolor{glowblue}{$7$} & \textcolor{glowblue}{$8$} & \textcolor{glowblue}{$9$} & \textcolor{glowblue}{$10$}\\
\hline
Every restriction works & no & no & no & no & yes & no & yes & yes & yes & yes\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 19.}} Switched matrix on the specified circle, with the $6$ fixed sign words. The order of $z$ can be smaller than the common level of the matrix entries.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Alphabet and distance]
At all the successful switched parameters the minimum size of a mask alphabet for recovery under $2$ losses with $6$ masks is $2$. For any fixed choice of labels the linear code has minimum distance $3$.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
An alphabet of size one gives the same mask each time and the same detector could survive each time. The sign construction proves sufficiency. A nonzero word cannot vanish at $4$ positions. Conversely $3$ prescribed rows annihilate a common nonzero vector in dimension $4$.
\end{proof}

The level in Theorem~\ref{opt} concerns the Walsh table with $4$ direct readings required. In Theorem~\ref{six} only the masks use signs. The fixed measuring matrix can contain phases of higher order, and all $4$ readings can enter the inversion. The failure on $H(q)$ concerns this particular list of masks.

\smallskip
\noindent\textit{Sharp level for the $10$ block parameters.} Keep the $6$ sign masks $\mathcal S$ of Theorem~\ref{six}. Here the grid condition is on the entries of $\mathbf q$. It is independent of the hardware used to realize the fixed signs.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[All cyclic grids for the switched design]\label{allgrids}
For the $4$-class model with these words, there exist $10$ $Q$th roots of unity giving invertible restrictions for every choice of $4$ distinct settings and every choice of their labels if and only if $Q\ge7$. If the same cyclic group must contain the mask signs as well, the possible orders are exactly the even integers at least $8$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
First consider the exclusions, using \texttt{grid.py} and \texttt{grid.cpp}. Normalize $q_{00}=1$ by a common phase. For $Q=1,2,3,4,6$ restrict all labels to $0,1,2,3$, so only the first $4$ edge parameters enter. List all $Q^3$ assignments of the other $3$. For $Q=5$ use all labels and $9$ free exponents. Multiplying every exponent by the same nonzero residue is a field automorphism, so retain just the zero vector and the vectors with first nonzero exponent one. This gives $1+(5^9-1)/4=488282$ tests of assignments.

For each assignment and each row use the signed ordered pairs of Theorem~\ref{six}, replacing a phase ratio with exponent difference $d$ by $2\cos(2\pi d/Q)$. This doubles the already scaled row because opposite terms occur together. These weights are integers except at level $5$. There use $x=2\cos(2\pi/5)$, with $x^2=1-x$ and weights $2,x,-1-x$ according to the distance from zero. A determinant vanishes precisely when both integer coefficients vanish. Signed 64-bit arithmetic suffices. In coefficient one-norm the entry bound is $256$, multiplication costs at most a factor of $2$ beyond the product of norms, and $24\cdot8\cdot256^4<2^{63}$.

Loop over $4$-subsets of the settings and the corresponding label products until a zero determinant is found. Save the $4$ row indices and try saved choices first on subsequent assignments, always recomputing the rows. The numbers of newly saved tests for $Q=1,2,3,4,5,6$ in the program order are $1,2,5,2,156,13$. No assignment survives. This part is exhaustive and does not use modular zero tests.

For existence write $\mathbf q=z^{\mathbf d}$ entrywise with $z$ a primitive $Q$th root. Our default exponents are
$$\mathbf d=(0,3,4,3,0,1,2,1,1,2)$$
At $9$ use $(0,3,6,2,7,0,7,0,8,4)$. At $8,10,12,14,16,18,20,30$ use the circle in Theorem~\ref{six}. For the default choice each determinant times $16^4 z^{16}$ is an integer polynomial of degree at most $32$ because each exponent difference has modulus at most $4$. At $Q=7$ the finite certificate gives nonzero values for all these determinants, so none of these polynomials vanishes identically. Thus all orders with $\varphi(Q)>32$ work. Since
$$\frac{\varphi(Q)^2}{Q}=\prod_{p^e\parallel Q}p^{e-2}(p-1)^2\ge\frac12$$
over prime powers, one need only consider $7\le Q\le2048$ with $\varphi(Q)\le32$. There are $58$ such orders.

The certificate \texttt{roots.py} takes the first prime $p>10^8$ congruent to one modulo $Q$, by trial division. For increasing integers $b\ge2$ take the first $g=b^{(p-1)/Q}$ of exact order $Q$ modulo $p$. Evaluate the signed sums using $g^{d_u-d_v}$, and for all $15\cdot16^4$ restrictions expand the determinants in pairs of rows, reducing the $2$-row minors before multiplication. The $6$ products have total absolute bound $6p^2<2^{63}$. For instance $Q=7$ gives $p=100000223$ and $g=55174320$. Every residue in all $58$ runs is nonzero. Evaluation is legitimate since $p$ does not divide $Q$ and an element of exact order $Q$ is a root of the cyclotomic polynomial modulo $p$. A complex zero would give a modular zero.

The independent computation \texttt{levels\_gpu.py} builds rows directly from the site bits and the switch and scans every labeled choice on the GPU. It agrees with the integer certificate. Finally $-1$ belongs to the cyclic grid exactly at even orders.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[anchor=east] at (-0.33,1) {Block phases};
\fill[black!10] (0.78,0.72) rectangle (1.33,1.28);
\node[] at (1.055,1.7) {$1$};
\fill[black!10] (1.56,0.72) rectangle (2.11,1.28);
\node[] at (1.835,1.7) {$2$};
\fill[black!10] (2.34,0.72) rectangle (2.89,1.28);
\node[] at (2.615,1.7) {$3$};
\fill[black!10] (3.12,0.72) rectangle (3.67,1.28);
\node[] at (3.395,1.7) {$4$};
\fill[black!10] (3.9,0.72) rectangle (4.45,1.28);
\node[] at (4.175,1.7) {$5$};
\fill[black!10] (4.68,0.72) rectangle (5.23,1.28);
\node[] at (4.955,1.7) {$6$};
\fill[sea] (5.46,0.72) rectangle (6.01,1.28);
\node[] at (5.735,1.7) {$7$};
\fill[sea] (6.24,0.72) rectangle (6.79,1.28);
\node[] at (6.515,1.7) {$8$};
\fill[sea] (7.02,0.72) rectangle (7.57,1.28);
\node[] at (7.295,1.7) {$9$};
\fill[sea] (7.8,0.72) rectangle (8.35,1.28);
\node[] at (8.075,1.7) {$10$};
\fill[sea] (8.58,0.72) rectangle (9.13,1.28);
\node[] at (8.855,1.7) {$11$};
\fill[sea] (9.36,0.72) rectangle (9.91,1.28);
\node[] at (9.635,1.7) {$12$};
\node[anchor=east] at (-0.33,0) {Including signs};
\fill[black!10] (0.78,-0.28) rectangle (1.33,0.28);
\fill[black!10] (1.56,-0.28) rectangle (2.11,0.28);
\fill[black!10] (2.34,-0.28) rectangle (2.89,0.28);
\fill[black!10] (3.12,-0.28) rectangle (3.67,0.28);
\fill[black!10] (3.9,-0.28) rectangle (4.45,0.28);
\fill[black!10] (4.68,-0.28) rectangle (5.23,0.28);
\fill[black!10] (5.46,-0.28) rectangle (6.01,0.28);
\fill[sea] (6.24,-0.28) rectangle (6.79,0.28);
\fill[black!10] (7.02,-0.28) rectangle (7.57,0.28);
\fill[sea] (7.8,-0.28) rectangle (8.35,0.28);
\fill[black!10] (8.58,-0.28) rectangle (9.13,0.28);
\fill[sea] (9.36,-0.28) rectangle (9.91,0.28);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 39.}} Admissible cyclic levels in green for the switched design. At odd levels it matters whether the external sign controls must belong to the same grid.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

This threshold is specific to $\mathcal S$ and $H'$. It neither minimizes the inverse norm nor limits a search over other masks. The grid for the $10$ parameters is distinct from the number of different symbols in a variable mask on a fixed Walsh table.

\section{Conditioning along a circle}

Write $K=\max_M\|M^{-1}\|_2$ for the worst Euclidean inverse norm, with $K=\infty$ when some restriction is singular. An error vector of norm $\delta$ in the $4$ retained intensities gives an error of norm at most $K\delta$ in the recovered class values. A large value of $K$ matters even if every determinant is nonzero.

Here the phase difference in the $2$ switched blocks is a directly controllable quantity. As it tends to zero the switch becomes invisible. This offers an experimental check on any proposed choice of masks that relies on the switch to restore a missing direction.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Sensitivity to the switch]
For the switched table and the masks $\mathcal S$ one has
$$K\ge\frac{12}{|q_{01}-q_{02}|^2}$$
with the infinite value understood at equality of the phases. If the entries of any unnormalized measuring Hadamard matrix of this order change by at most $\delta$, the least gain $1/K$ for fixed masks changes by at most $4\sqrt{85}\,\delta$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
In the relation in Theorem~\ref{six} only $r_{1,8}$ changes upon switching. Its first entry becomes $(-3+\operatorname{Re}(q_{01}\bar q_{02}))/2$, since the $8$ ordered terms of the first block acquire the ratios of the $2$ phases in opposite orders. Its other entries stay fixed, as the translation by $h$ preserves the phases and the sums of the other $3$ blocks vanish. Thus
$$r_{1,8}+2r_{2,12}-2r_{6,13}=(-|q_{01}-q_{02}|^2/4,0,0,0)$$
and the coefficient vector on these rows has norm $3$. Extend by any fourth setting and test the transpose of the restriction on the normalized vector.

For the second assertion each normalized masked row changes in Euclidean norm by at most $\delta$. Its coefficient on a class $C_k$ is the quadratic form of the sum of $|C_k|$ permutation matrices, with operator norm at most $|C_k|$. The coefficient therefore changes by at most $2|C_k|\delta$. Sum the squares over $4$ rows and use $\sum_k|C_k|^2=85$. The Frobenius norm bounds the change in each least singular value by the variational formula, and taking the minimum preserves the bound.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (7,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.6) to (7,0.6);
\node[anchor=east] at (-0.025,0.6) {$0.1$};
\draw[black!17] (0,1.2) to (7,1.2);
\node[anchor=east] at (-0.025,1.2) {$0.2$};
\draw[black!17] (0,1.8) to (7,1.8);
\node[anchor=east] at (-0.025,1.8) {$0.3$};
\draw[black!17] (0,2.4) to (7,2.4);
\node[anchor=east] at (-0.025,2.4) {$0.4$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (1.75,0) to (1.75,-0.065);
\node[anchor=north] at (1.75,-0.07) {$0.25$};
\draw[black!55] (3.5,0) to (3.5,-0.065);
\node[anchor=north] at (3.5,-0.07) {$0.5$};
\draw[black!55] (5.25,0) to (5.25,-0.065);
\node[anchor=north] at (5.25,-0.07) {$0.75$};
\draw[black!55] (7,0) to (7,-0.065);
\node[anchor=north] at (7,-0.07) {$1$};
\draw[black!55] (0,0) to (7,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (7.02,0) {$\phi/\pi$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0) (0.07,0.0005) (0.14,0.002) (0.21,0.0044) (0.28,0.0079) (0.35,0.0123) (0.42,0.0177) (0.49,0.0241) (0.56,0.0314) (0.63,0.0397) (0.7,0.0489) (0.77,0.0591) (0.84,0.0702) (0.91,0.0822) (0.98,0.0952) (1.05,0.109) (1.12,0.1237) (1.19,0.1393) (1.26,0.1557) (1.33,0.1729) (1.4,0.191) (1.47,0.2098) (1.54,0.2295) (1.61,0.2499) (1.68,0.271) (1.75,0.2929) (1.82,0.3155) (1.89,0.3387) (1.96,0.3626) (2.03,0.3871) (2.1,0.4122) (2.17,0.4379) (2.24,0.4642) (2.31,0.491) (2.38,0.5182) (2.45,0.546) (2.52,0.5742) (2.59,0.6029) (2.66,0.6319) (2.73,0.6613) (2.8,0.691) (2.87,0.721) (2.94,0.7513) (3.01,0.7819) (3.08,0.8126) (3.15,0.8436) (3.22,0.8747) (3.29,0.9059) (3.36,0.9372) (3.43,0.9686) (3.5,1) (3.57,1.0314) (3.64,1.0628) (3.71,1.0941) (3.78,1.1253) (3.85,1.1564) (3.92,1.1874) (3.99,1.2181) (4.06,1.2487) (4.13,1.279) (4.2,1.309) (4.27,1.3387) (4.34,1.3681) (4.41,1.3971) (4.48,1.4258) (4.55,1.454) (4.62,1.4818) (4.69,1.509) (4.76,1.5358) (4.83,1.5621) (4.9,1.5878) (4.97,1.6129) (5.04,1.6374) (5.11,1.6613) (5.18,1.6845) (5.25,1.7071) (5.32,1.729) (5.39,1.7501) (5.46,1.7705) (5.53,1.7902) (5.6,1.809) (5.67,1.8271) (5.74,1.8443) (5.81,1.8607) (5.88,1.8763) (5.95,1.891) (6.02,1.9048) (6.09,1.9178) (6.16,1.9298) (6.23,1.9409) (6.3,1.9511) (6.37,1.9603) (6.44,1.9686) (6.51,1.9759) (6.58,1.9823) (6.65,1.9877) (6.72,1.9921) (6.79,1.9956) (6.86,1.998) (6.93,1.9995) (7,2)};
\draw[glowblue,line width=1.1pt] (7.65,1.32) to (8.32,1.32);
\node[anchor=west] at (8.45,1.32) {Gain ceiling};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 40.}} Upper bound for $1/K$ when $q_{01}\bar q_{02}=e^{\mathrm i\phi}$. Even the best possible gain vanishes at least quadratically as the phases merge.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

We first give $2$ finite phase examples. In addition to $\mathcal S$ consider the list
$$\mathcal B=(\texttt{3d01},\texttt{27cd},\texttt{4262},\texttt{204a},\texttt{548a},\texttt{304d})$$
with the same convention. In the ordinary matrix settings $2,3$ at detectors $4,7$ give the same row. Indeed the formula of Section~\ref{sign} gives for both
$$\left(0,-\frac14,\frac{\operatorname{Re}(q_{01}\bar q_{13})}2,\frac{\operatorname{Re}((q_{01}+q_{13})\bar q_{12})}2\right)$$
by grouping opposite ordered pairs. We use this list to illustrate the size of the variation in $K$ between successful sign designs.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Finite matrix phases]\label{finitephase}
For $H'(q)$ use the order of phases of Section~\ref{sign} and write $\mathbf q=\exp(2\pi\mathrm i\,t/Q)$ entrywise. With the choices
$$\begin{array}{|c|c|c|}\hline
\text{masks}&Q&t\\
 \hline
\mathcal B&32&(9,31,24,29,0,5,6,16,24,30)\\
\mathcal S&16&(11,8,0,0,0,11,11,3,3,11)\\
 \hline
\end{array}$$
all restrictions are invertible. Their respective worst inverse norms satisfy
$$267568.378<K_{\mathcal B}<267568.379,\qquad 900.914<K_{\mathcal S}<900.915$$
where the second choice belongs to the circle of Theorem~\ref{six}.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
We describe the exact calculations in \texttt{switched.py}. First compute the coefficients of $q_u\bar q_v$ in $16r_k$, where $u,v$ index the $10$ phases. Add the product of the $2$ signs for each ordered pair with these indices. The coefficients are integers symmetric in $u,v$. For a rank test reduce modulo the prime $p=167772161$ by sending the primitive root to $3^{(p-1)/Q}$. The residues are respectively $17334830$ and $116878283$. Each raised to $Q/2$ gives $-1$, so the cyclotomic polynomial vanishes there. Expand every determinant in the first $2$ rows against the complementary minors of the last $2$. In each case all $983040$ residues are nonzero, proving nonvanishing before reduction.

For the norm calculation set $S=10^{20}$. Pair symmetry allows us to replace $q_u\bar q_v$ by the cosine of its argument. Enclose $S\cos(2\pi k/Q)$ by integer endpoints. Start at $Q=4$ and pass from an interval $[a,b]$ at denominator $Q/2$ to the interval for the absolute value at $Q$ given by
$$\left[\left[\sqrt{S(S+a)/2}\right],\ \min\left(S,1+\left[\sqrt{S(S+b)/2}\right]\right)\right]$$
by the half-angle formula. Apply the sign from the quadrant. The largest widths $w$ for the required differences of exponents are $3$ and $1$, respectively. Replace each scaled cosine by its lower endpoint before multiplying by its signed coefficient, giving an integer matrix $A$ for each restriction. Since each entry uses at most $128$ ordered pairs we have
$$\|A-16SM\|_2\le\|A-16SM\|_F\le e,\qquad e=4\cdot128w$$
without requiring a sign for the total error.

Write $K_{-},K_{+}$ for the proposed lower and upper bounds in each case. With the decimals read as fractions, the matrix
$$K_{+}^2AA^t-(16S+K_{+}e)^2 I$$
is positive definite in all $983040$ tests for each design. Check the first $2$ leading minors, then the first diagonal entry and determinant of the Schur complement of order $2$, clearing positive denominators. Thus the least singular value of $A$ exceeds $16S/K_{+}+e$. This proves the upper bound by the error estimate.

For the lower bound the matrix $K_{-}^2AA^t-(16S-K_{-}e)^2I$ has negative determinant for the following choices of settings and detectors, respectively
$$\begin{array}{|c|c|c|}\hline
\mathcal B&(1,2,5,6)&(9,13,14,6)\\
\mathcal S&(2,3,4,5)&(4,10,14,0)\\
 \hline
\end{array}$$
as verified by the same integer calculation. Since $16S>K_{-}e$, some singular value of $A$ is less than $16S/K_{-}-e$. The error estimate proves $K>K_{-}$.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Masks} & \textcolor{glowblue}{Grid} & \textcolor{glowblue}{$K$ to $2$ decimals} & \textcolor{glowblue}{$1/K$ to $3$ significant digits}\\
\hline
$\mathcal B$ & $32$ & $267568.38$ & $3.74\cdot10^{-6}$\\
\hline
$\mathcal S$ & $16$ & $900.91$ & $1.11\cdot10^{-3}$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 20.}} Both finite designs recover the correlations exactly in the absence of noise. Their worst gains differ by nearly $3$ orders of magnitude.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

There is a subtlety in applying the generic group calculation of Theorem~\ref{switch} on the circle. The phases $q_{01},q_{02}$ are opposite there. This permits an extra permutation, which also gives an ordinary design.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Transport of the masks]\label{transport}
At $m=4$, assume $q_{02}=-q_{01}$. Replace $q_{02}$ and $q_{20}$ by $q_{01}$ and keep the other phases, obtaining $q^*$. Interchanging sites $1$ and $3$ in the masks transports the entire experiment on $H'(q)$ to $H(q^*)$ up to detector labels. In particular
$$\widetilde{\mathcal S}=(\texttt{6305},\texttt{2105},\texttt{2115},\texttt{2501},\texttt{0101},\texttt{4153})$$
works generically on the ordinary family. On the image of the circle it has exactly the same exceptions and inverse norms as $\mathcal S$ on the switched family.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Let $\tau$ interchange $s,t$ in $G$ while fixing $0,h$. Thus $\tau a=a+(a\cdot h)h$. Permute the rows of $H(q^*)$ by $\tau$ on the second coordinate of block $i=0$ only, and the columns by $\tau$ on the second coordinate of block $j=0$ only.

For $i=0$, $j=s,t$ the sign gains a factor $(-1)^{a\cdot h}$ and the common phase is $q_{01}$. This gives exactly the switched phase $q_{0,p(a)}$. At $j=h$ the sign does not change. Transposition treats $j=0$, and the constant block at $(0,0)$ is unchanged. The resulting matrix is therefore $H'(q)$.

In the integer site labels this column permutation interchanges $1$ and $3$ only. The class of every pair is preserved. Inside the first block the permutation interchanges the odd lags and fixes lag $2$, and between blocks the low bits do not affect the class. Thus the moment matrix is unchanged by the simultaneous permutation of its rows and columns. Moving the permutation through the mask permutes its entries, and permuting the output rows just relabels the detectors. In hexadecimal the interchange exchanges the bits of weights $4$ and $1$ in the first digit. This gives the displayed words. Theorem~\ref{six} now supplies successful ordinary parameters, which imply generic success by the same polynomial argument.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,2.1) rectangle (0.6948,2.6307);
\fill[glowblue] (0.72,2.1) rectangle (1.4148,2.6307);
\fill[glowgold] (1.44,2.1) rectangle (2.1348,2.6307);
\fill[glowgold] (2.16,2.1) rectangle (2.8548,2.6307);
\fill[glowblue] (2.88,2.1) rectangle (3.5748,2.6307);
\fill[glowblue] (3.6,2.1) rectangle (4.2948,2.6307);
\fill[glowgold] (4.32,2.1) rectangle (5.0148,2.6307);
\fill[glowgold] (5.04,2.1) rectangle (5.7348,2.6307);
\fill[glowblue] (5.76,2.1) rectangle (6.4548,2.6307);
\fill[glowblue] (6.48,2.1) rectangle (7.1748,2.6307);
\fill[glowblue] (7.2,2.1) rectangle (7.8948,2.6307);
\fill[glowblue] (7.92,2.1) rectangle (8.6148,2.6307);
\fill[glowblue] (8.64,2.1) rectangle (9.3348,2.6307);
\fill[glowgold] (9.36,2.1) rectangle (10.0548,2.6307);
\fill[glowblue] (10.08,2.1) rectangle (10.7748,2.6307);
\fill[glowgold] (10.8,2.1) rectangle (11.4948,2.6307);
\fill[glowblue] (0,1.55) rectangle (0.6948,2.0808);
\fill[glowblue] (0.72,1.55) rectangle (1.4148,2.0808);
\fill[glowblue] (1.44,1.55) rectangle (2.1348,2.0808);
\fill[glowgold] (2.16,1.55) rectangle (2.8548,2.0808);
\fill[glowblue] (2.88,1.55) rectangle (3.5748,2.0808);
\fill[glowblue] (3.6,1.55) rectangle (4.2948,2.0808);
\fill[glowblue] (4.32,1.55) rectangle (5.0148,2.0808);
\fill[glowgold] (5.04,1.55) rectangle (5.7348,2.0808);
\fill[glowblue] (5.76,1.55) rectangle (6.4548,2.0808);
\fill[glowgold] (6.48,1.55) rectangle (7.1748,2.0808);
\fill[glowblue] (7.2,1.55) rectangle (7.8948,2.0808);
\fill[glowgold] (7.92,1.55) rectangle (8.6148,2.0808);
\fill[glowblue] (8.64,1.55) rectangle (9.3348,2.0808);
\fill[glowblue] (9.36,1.55) rectangle (10.0548,2.0808);
\fill[glowgold] (10.08,1.55) rectangle (10.7748,2.0808);
\fill[glowgold] (10.8,1.55) rectangle (11.4948,2.0808);
\node[white] at (0.36,2.375) {$+$};
\node[white] at (1.08,2.375) {$+$};
\node[white] at (1.8,2.375) {$-$};
\node[white] at (2.52,2.375) {$-$};
\node[white] at (3.24,2.375) {$+$};
\node[white] at (3.96,2.375) {$+$};
\node[white] at (4.68,2.375) {$-$};
\node[white] at (5.4,2.375) {$-$};
\node[white] at (6.12,2.375) {$+$};
\node[white] at (6.84,2.375) {$+$};
\node[white] at (7.56,2.375) {$+$};
\node[white] at (8.28,2.375) {$+$};
\node[white] at (9,2.375) {$+$};
\node[white] at (9.72,2.375) {$-$};
\node[white] at (10.44,2.375) {$+$};
\node[white] at (11.16,2.375) {$-$};
\node[white] at (0.36,1.825) {$+$};
\node[white] at (1.08,1.825) {$+$};
\node[white] at (1.8,1.825) {$+$};
\node[white] at (2.52,1.825) {$-$};
\node[white] at (3.24,1.825) {$+$};
\node[white] at (3.96,1.825) {$+$};
\node[white] at (4.68,1.825) {$+$};
\node[white] at (5.4,1.825) {$-$};
\node[white] at (6.12,1.825) {$+$};
\node[white] at (6.84,1.825) {$-$};
\node[white] at (7.56,1.825) {$+$};
\node[white] at (8.28,1.825) {$-$};
\node[white] at (9,1.825) {$+$};
\node[white] at (9.72,1.825) {$+$};
\node[white] at (10.44,1.825) {$-$};
\node[white] at (11.16,1.825) {$-$};
\node[anchor=east] at (-0.1,2.375) {$3305$};
\node[anchor=east] at (-0.1,1.825) {$1153$};
\fill[glowblue] (0,0.55) rectangle (0.6948,1.0808);
\fill[glowgold] (0.72,0.55) rectangle (1.4148,1.0808);
\fill[glowgold] (1.44,0.55) rectangle (2.1348,1.0808);
\fill[glowblue] (2.16,0.55) rectangle (2.8548,1.0808);
\fill[glowblue] (2.88,0.55) rectangle (3.5748,1.0808);
\fill[glowblue] (3.6,0.55) rectangle (4.2948,1.0808);
\fill[glowgold] (4.32,0.55) rectangle (5.0148,1.0808);
\fill[glowgold] (5.04,0.55) rectangle (5.7348,1.0808);
\fill[glowblue] (5.76,0.55) rectangle (6.4548,1.0808);
\fill[glowblue] (6.48,0.55) rectangle (7.1748,1.0808);
\fill[glowblue] (7.2,0.55) rectangle (7.8948,1.0808);
\fill[glowblue] (7.92,0.55) rectangle (8.6148,1.0808);
\fill[glowblue] (8.64,0.55) rectangle (9.3348,1.0808);
\fill[glowgold] (9.36,0.55) rectangle (10.0548,1.0808);
\fill[glowblue] (10.08,0.55) rectangle (10.7748,1.0808);
\fill[glowgold] (10.8,0.55) rectangle (11.4948,1.0808);
\fill[glowblue] (0,0) rectangle (0.6948,0.5308);
\fill[glowgold] (0.72,0) rectangle (1.4148,0.5308);
\fill[glowblue] (1.44,0) rectangle (2.1348,0.5308);
\fill[glowblue] (2.16,0) rectangle (2.8548,0.5308);
\fill[glowblue] (2.88,0) rectangle (3.5748,0.5308);
\fill[glowblue] (3.6,0) rectangle (4.2948,0.5308);
\fill[glowblue] (4.32,0) rectangle (5.0148,0.5308);
\fill[glowgold] (5.04,0) rectangle (5.7348,0.5308);
\fill[glowblue] (5.76,0) rectangle (6.4548,0.5308);
\fill[glowgold] (6.48,0) rectangle (7.1748,0.5308);
\fill[glowblue] (7.2,0) rectangle (7.8948,0.5308);
\fill[glowgold] (7.92,0) rectangle (8.6148,0.5308);
\fill[glowblue] (8.64,0) rectangle (9.3348,0.5308);
\fill[glowblue] (9.36,0) rectangle (10.0548,0.5308);
\fill[glowgold] (10.08,0) rectangle (10.7748,0.5308);
\fill[glowgold] (10.8,0) rectangle (11.4948,0.5308);
\node[white] at (0.36,0.825) {$+$};
\node[white] at (1.08,0.825) {$-$};
\node[white] at (1.8,0.825) {$-$};
\node[white] at (2.52,0.825) {$+$};
\node[white] at (3.24,0.825) {$+$};
\node[white] at (3.96,0.825) {$+$};
\node[white] at (4.68,0.825) {$-$};
\node[white] at (5.4,0.825) {$-$};
\node[white] at (6.12,0.825) {$+$};
\node[white] at (6.84,0.825) {$+$};
\node[white] at (7.56,0.825) {$+$};
\node[white] at (8.28,0.825) {$+$};
\node[white] at (9,0.825) {$+$};
\node[white] at (9.72,0.825) {$-$};
\node[white] at (10.44,0.825) {$+$};
\node[white] at (11.16,0.825) {$-$};
\node[white] at (0.36,0.275) {$+$};
\node[white] at (1.08,0.275) {$-$};
\node[white] at (1.8,0.275) {$+$};
\node[white] at (2.52,0.275) {$+$};
\node[white] at (3.24,0.275) {$+$};
\node[white] at (3.96,0.275) {$+$};
\node[white] at (4.68,0.275) {$+$};
\node[white] at (5.4,0.275) {$-$};
\node[white] at (6.12,0.275) {$+$};
\node[white] at (6.84,0.275) {$-$};
\node[white] at (7.56,0.275) {$+$};
\node[white] at (8.28,0.275) {$-$};
\node[white] at (9,0.275) {$+$};
\node[white] at (9.72,0.275) {$+$};
\node[white] at (10.44,0.275) {$-$};
\node[white] at (11.16,0.275) {$-$};
\node[anchor=east] at (-0.1,0.825) {$6305$};
\node[anchor=east] at (-0.1,0.275) {$4153$};
\node[black] at (0.36,2.97) {$0$};
\node[glowgold] at (1.08,2.97) {$1$};
\node[black] at (1.8,2.97) {$2$};
\node[glowgold] at (2.52,2.97) {$3$};
\node[black] at (3.24,2.97) {$4$};
\node[black] at (3.96,2.97) {$5$};
\node[black] at (4.68,2.97) {$6$};
\node[black] at (5.4,2.97) {$7$};
\node[black] at (6.12,2.97) {$8$};
\node[black] at (6.84,2.97) {$9$};
\node[black] at (7.56,2.97) {$10$};
\node[black] at (8.28,2.97) {$11$};
\node[black] at (9,2.97) {$12$};
\node[black] at (9.72,2.97) {$13$};
\node[black] at (10.44,2.97) {$14$};
\node[black] at (11.16,2.97) {$15$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 41.}} Original masks above and transported masks below. The switch of sites $1,3$ changes just $2$ words of $\mathcal S$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The transport also allows an exact computation of the groups throughout the circle. In particular a generic point of this particular circle need not have the generic group of the full family.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Multipliers on the circle]
Along the circle of Theorem~\ref{six} both the ordinary and the switched matrices have $\Lambda=\Gamma$, with
$$|\Gamma|=4\quad (z\ne-1),\qquad |\Gamma|=16\quad (z=-1)$$
and for $z\ne-1$ only one of the $3$ switched matchings is a translation in the given site labels.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
By Theorem~\ref{transport} it suffices to study the ordinary formula with $q_{02}=q_{20}=u$, where $u=1$ for the original table and $u=-1$ after transport. Divide by the entries in the first row and then the first column. The column at $(j,d)$ has entries
$$\chi_a(j)\chi_i(d) R_j(i),\qquad R_j(i)=\frac{q_{ij}q_{00}}{q_{i0}q_{0j}}$$
with $R_0=1$. The last $3$ vectors, in order $i=0,1,2,3$, are
$$\begin{aligned}
R_1&=(1,z,-uz^2,-z^2)\\
R_2&=(1,-uz^2,-z^2,-uz^2)\\
R_3&=(1,-z^2,-uz^2,z^2)
\end{aligned}$$
by substitution. Let $[R]$ denote the class modulo multiplication by characters of $i$. The multipliers with first block displacement $k$ exist precisely when
$$[R_k][R_j]=[R_{k+j}]\qquad\text{for all }j$$
since a multiplier is itself a column and the character in $a$ forces the new block label. The free character in $i$ then selects the low coordinate. Every successful $k$ gives $4$ multipliers.

For $k=1$ the vector $R_1^2$ must be a character. Its values at $2,3$ agree, so its value at $1$ must be $1$, forcing $z^2=1$. For $k=2,3$ use $j=1$. The ratio $R_kR_1/R_{k+1}$ at $i=1$ equals $uz$, again forcing $z=\pm1$. In these real cases the test for any nonzero $k$ reduces to $R_1R_2R_3=(1,uz,-1,u)$ being a character. This holds precisely at $z=-1$. All successful columns in these cases, and all columns at $k=0$ in general, give signs.

For the switched table conjugate the low translations by the permutation in Theorem~\ref{transport}. Translation by $h$ is unchanged. The other $2$ translations interchange their roles on the first block only, so neither is a translation on all sites.
\end{proof}

Thus the number of readable matchings is constant at all but one point, whereas the fixed list of words has many exceptional real parts. The group controls the response on individual matchings. The determinant test also sees the position of the masks relative to the sites.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Point} & \textcolor{glowblue}{Ordinary matchings} & \textcolor{glowblue}{Switched matchings} & \textcolor{glowblue}{Switched translations}\\
\hline
$z\ne-1$ & $3$ & $3$ & $1$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 21.}} Matchings on the circle away from $z=-1$. Relabeling sites can remove a translation without removing the corresponding pairing.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

To vary the matrix continuously use $\mathcal S$ and the circle in Theorem~\ref{six}. The worst inverse norm is a function $K(X)$ of $X=\operatorname{Re}z$ alone. The following optimization keeps the masks fixed.

In fact $K(-X)=K(X)$. Write a detector label as $e=4i+a$ with $0\le i,a\le3$, and use $\oplus$ for binary addition without carries. For the $6$ settings take the lists
$$h_1=h_2=h_6=(1,1,1,1),\qquad h_3=(2,2,1,1),\qquad h_4=h_5=(1,2,2,2)$$
indexed from $0$. At setting $t$ put $\sigma_t(e)=4i+(a\oplus h_t(i))$. In the lists of $5$ coefficients in the proof of Theorem~\ref{six}, this permutation fixes the first, second and fourth entries and reverses the other $2$ signs. This follows by substitution in the integer sums there and is checked for all $96$ rows by \texttt{switched.py}. Thus
$$r_{t,e}(-X)=r_{t,\sigma_t(e)}(X)$$
and the family of restrictions is unchanged. The $283$ exceptional values consist of zero and $141$ opposite pairs. It suffices to optimize on $[0,1]$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Optimization on the circle]\label{optcircle}
Over the whole interval of real parts we have
$$739.749<\min_{-1\le X\le1} K(X)<739.750$$
and the upper bound holds at $X=168195929/200000000$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The reciprocal $1/K$ is the minimum of finitely many continuous least singular values. It has a positive maximum by Theorem~\ref{six}, so the minimum in the statement exists. At the specified rational value every row is rational. Clearing denominators and applying the positive definiteness test of Theorem~\ref{finitephase} with zero error gives all $983040$ upper tests at $739.750$.

For the lower bound it suffices to find for every $X$ one failing restriction at $739.749$. Put $R=16M$ and form
$$P(X)=24\det\left(739749^2 R^t R-16000^2 I\right)$$
for each restriction. If this is negative, some singular value of $M$ is strictly less than $1000/739749$. Only columns $3,4$ of $R$ depend on $X$ and both are affine. In each determinant product the dependence occurs at most once per such row and once per such column of the Gram matrix. Thus $P$ has degree at most $4$.

Use the $22032$ products in Theorem~\ref{six}. Interpolation at $0,1,-1,2,-2$ gives $8718$ distinct polynomials, with the factor $24$ clearing the interpolation denominators. To verify the bound on an interval $[a/d,(a+1)/d]$ choose the polynomial smallest at the midpoint, breaking ties lexicographically by coefficients in ascending degree. Form the integer polynomial
$$d^4(1+t)^4P\left(\frac{a+(a+1)t}{d(1+t)}\right)$$
and check whether all $5$ coefficients are strictly negative. If so, $P$ is negative throughout the closed interval, including the right endpoint by the leading coefficient. Otherwise bisect and repeat on the $2$ halves, choosing a polynomial afresh on each half.

Starting with $[-1,0]$ and $[0,1]$ this calculation in \texttt{switched.py} ends with $216$ intervals and greatest denominator $2^{20}$. This covers the full range including all exceptional points and proves the strict lower bound.
\end{proof}

To see whether the restriction to the circle matters, allow all $10$ phases to move independently. The program \texttt{sixwords.py} uses successive linear programs for the smallest singular values of the most restrictive selections. The resulting angles suffice for a direct proof of strict improvement.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Improvement outside the circle]
Keep the $6$ words $\mathcal S$ of Theorem~\ref{six}. On the switched matrix take $\mathbf q=\exp(2\pi\mathrm i\,t/10^9)$ entrywise with
$$\begin{aligned}
t=(&92997436,500741169,2505654,1149452,0,\\
&91768623,91646325,593293307,594245422,93001626)
\end{aligned}$$
in the phase order of Section~\ref{sign}. Then the worst inverse norm satisfies
$$721.271<K<721.272$$
which improves on every point of the circle.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
We use the integer Gram tests of Theorem~\ref{finitephase} with the same scale $S=10^{20}$. The denominator $10^9$ requires a different enclosure of the cosines. Put
$$p=3.141592653589793238462643383279$$
as an exact decimal. The alternating series for the arctangent with $24$ and $25$ terms, applied to Machin's identity $\pi=16\arctan(1/5)-4\arctan(1/239)$, gives $p\le\pi\le p+10^{-30}$.

Reduce each exponent difference by periodicity and evenness to $0\le j\le 10^9/2$. For $x=2pj/10^9$ take
$$\sum_{l=0}^{20}\frac{(-1)^l x^{2l}}{(2l)!},\qquad \text{with error at most }\frac{4^{42}}{42!}+10^{-30}$$
by Taylor's formula through degree $41$ and the derivative bound for cosine. For $j=0$ take $1$ exactly. Scaling and rounding the endpoints outwards gives integer intervals of maximum width $1$ for the required cosines. Thus the same operator error bound $e=512$ applies.

With $K_{+}=721.272$ all $983040$ upper tests in \texttt{switched.py} are positive definite. At the lower value $721.271$ the determinant of the lower test is negative for settings $(1,2,3,4)$ and detectors $(4,13,6,0)$. These integer comparisons give the strict interval. Theorem~\ref{optcircle} proves the last claim.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!32] (0,1.26) circle (0.438);
\draw[black!19] (-0.4205,1.26) to (0.4205,1.26);
\draw[black!19] (0,0.8395) to (0,1.6805);
\draw[glowblue,line width=1.02pt,->,>=stealth] (0,1.26) to (0.3536,1.4875);
\node[] at (0,2.1) {$1$};
\filldraw[fill=white,draw=black!32] (1.11,1.26) circle (0.438);
\draw[black!19] (0.6895,1.26) to (1.5305,1.26);
\draw[black!19] (1.11,0.8395) to (1.11,1.6805);
\draw[glowblue,line width=1.02pt,->,>=stealth] (1.11,1.26) to (0.6895,1.26);
\node[] at (1.11,2.1) {$2$};
\filldraw[fill=white,draw=black!32] (2.22,1.26) circle (0.438);
\draw[black!19] (1.7995,1.26) to (2.6405,1.26);
\draw[black!19] (2.22,0.8395) to (2.22,1.6805);
\draw[glowblue,line width=1.02pt,->,>=stealth] (2.22,1.26) to (2.6405,1.26);
\node[] at (2.22,2.1) {$3$};
\filldraw[fill=white,draw=black!32] (3.33,1.26) circle (0.438);
\draw[black!19] (2.9095,1.26) to (3.7505,1.26);
\draw[black!19] (3.33,0.8395) to (3.33,1.6805);
\draw[glowblue,line width=1.02pt,->,>=stealth] (3.33,1.26) to (3.7505,1.26);
\node[] at (3.33,2.1) {$4$};
\filldraw[fill=white,draw=black!32] (4.44,1.26) circle (0.438);
\draw[black!19] (4.0195,1.26) to (4.8605,1.26);
\draw[black!19] (4.44,0.8395) to (4.44,1.6805);
\draw[glowblue,line width=1.02pt,->,>=stealth] (4.44,1.26) to (4.8605,1.26);
\node[] at (4.44,2.1) {$5$};
\filldraw[fill=white,draw=black!32] (5.55,1.26) circle (0.438);
\draw[black!19] (5.1295,1.26) to (5.9705,1.26);
\draw[black!19] (5.55,0.8395) to (5.55,1.6805);
\draw[glowblue,line width=1.02pt,->,>=stealth] (5.55,1.26) to (5.9036,1.4875);
\node[] at (5.55,2.1) {$6$};
\filldraw[fill=white,draw=black!32] (6.66,1.26) circle (0.438);
\draw[black!19] (6.2395,1.26) to (7.0805,1.26);
\draw[black!19] (6.66,0.8395) to (6.66,1.6805);
\draw[glowblue,line width=1.02pt,->,>=stealth] (6.66,1.26) to (7.0136,1.4875);
\node[] at (6.66,2.1) {$7$};
\filldraw[fill=white,draw=black!32] (7.77,1.26) circle (0.438);
\draw[black!19] (7.3495,1.26) to (8.1905,1.26);
\draw[black!19] (7.77,0.8395) to (7.77,1.6805);
\draw[glowblue,line width=1.02pt,->,>=stealth] (7.77,1.26) to (7.4164,1.0325);
\node[] at (7.77,2.1) {$8$};
\filldraw[fill=white,draw=black!32] (8.88,1.26) circle (0.438);
\draw[black!19] (8.4595,1.26) to (9.3005,1.26);
\draw[black!19] (8.88,0.8395) to (8.88,1.6805);
\draw[glowblue,line width=1.02pt,->,>=stealth] (8.88,1.26) to (8.5264,1.0325);
\node[] at (8.88,2.1) {$9$};
\filldraw[fill=white,draw=black!32] (9.99,1.26) circle (0.438);
\draw[black!19] (9.5695,1.26) to (10.4105,1.26);
\draw[black!19] (9.99,0.8395) to (9.99,1.6805);
\draw[glowblue,line width=1.02pt,->,>=stealth] (9.99,1.26) to (10.3436,1.4875);
\node[] at (9.99,2.1) {$10$};
\node[anchor=east] at (-0.61,1.26) {On circle};
\filldraw[fill=white,draw=black!32] (0,0) circle (0.438);
\draw[black!19] (-0.4205,0) to (0.4205,0);
\draw[black!19] (0,-0.4205) to (0,0.4205);
\draw[glowgold,line width=1.02pt,->,>=stealth] (0,0) to (0.3507,0.232);
\filldraw[fill=white,draw=black!32] (1.11,0) circle (0.438);
\draw[black!19] (0.6895,0) to (1.5305,0);
\draw[black!19] (1.11,-0.4205) to (1.11,0.4205);
\draw[glowgold,line width=1.02pt,->,>=stealth] (1.11,0) to (0.6895,-0.002);
\filldraw[fill=white,draw=black!32] (2.22,0) circle (0.438);
\draw[black!19] (1.7995,0) to (2.6405,0);
\draw[black!19] (2.22,-0.4205) to (2.22,0.4205);
\draw[glowgold,line width=1.02pt,->,>=stealth] (2.22,0) to (2.6404,0.0066);
\filldraw[fill=white,draw=black!32] (3.33,0) circle (0.438);
\draw[black!19] (2.9095,0) to (3.7505,0);
\draw[black!19] (3.33,-0.4205) to (3.33,0.4205);
\draw[glowgold,line width=1.02pt,->,>=stealth] (3.33,0) to (3.7505,0.003);
\filldraw[fill=white,draw=black!32] (4.44,0) circle (0.438);
\draw[black!19] (4.0195,0) to (4.8605,0);
\draw[black!19] (4.44,-0.4205) to (4.44,0.4205);
\draw[glowgold,line width=1.02pt,->,>=stealth] (4.44,0) to (4.8605,0);
\filldraw[fill=white,draw=black!32] (5.55,0) circle (0.438);
\draw[black!19] (5.1295,0) to (5.9705,0);
\draw[black!19] (5.55,-0.4205) to (5.55,0.4205);
\draw[glowgold,line width=1.02pt,->,>=stealth] (5.55,0) to (5.9025,0.2292);
\filldraw[fill=white,draw=black!32] (6.66,0) circle (0.438);
\draw[black!19] (6.2395,0) to (7.0805,0);
\draw[black!19] (6.66,-0.4205) to (6.66,0.4205);
\draw[glowgold,line width=1.02pt,->,>=stealth] (6.66,0) to (7.0127,0.229);
\filldraw[fill=white,draw=black!32] (7.77,0) circle (0.438);
\draw[black!19] (7.3495,0) to (8.1905,0);
\draw[black!19] (7.77,-0.4205) to (7.77,0.4205);
\draw[glowgold,line width=1.02pt,->,>=stealth] (7.77,0) to (7.4197,-0.2326);
\filldraw[fill=white,draw=black!32] (8.88,0) circle (0.438);
\draw[black!19] (8.4595,0) to (9.3005,0);
\draw[black!19] (8.88,-0.4205) to (8.88,0.4205);
\draw[glowgold,line width=1.02pt,->,>=stealth] (8.88,0) to (8.5311,-0.2347);
\filldraw[fill=white,draw=black!32] (9.99,0) circle (0.438);
\draw[black!19] (9.5695,0) to (10.4105,0);
\draw[black!19] (9.99,-0.4205) to (9.99,0.4205);
\draw[glowgold,line width=1.02pt,->,>=stealth] (9.99,0) to (10.3407,0.232);
\node[anchor=east] at (-0.61,0) {Off circle};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 42.}} Phase choices certifying $K<739.750$ and $K<721.272$ in the displayed order of the $10$ parameters. Small adjustments outside the circle suffice to distinguish these bounds.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The $10$ phases here are specified by the displayed integers. The comparison does not require the numerical search to have reached a local optimum. Minimization over the whole family for $\mathcal S$ remains open, as does the problem with variable words. The inverse norms are still large compared to the Walsh examples, which use different phase alphabets and direct readings.

\section{Schedules over a number field}

For a linear amplitude measurement, independence of every selection of $n$ rows in dimension $n$ is a classical question about frames. See Alexeev, Cahill and Mixon \cite{ACM}. Bandeira, Chen and Mixon \cite{BCM} use masked Fourier vectors with this independence property in phase retrieval. Here we require a common finite alphabet for the amplitudes and the second moments. The matrices at different settings can vary.

For example, the same crossed wires can be used to record the instantaneous field of a fixed spin configuration or to measure the mean squared field in a fluctuating sample. In the first experiment a row acts linearly on the spin amplitudes. In the second experiment its products with its conjugate act on the pair moments. A single schedule of phase settings can serve both experiments, even if a different Hadamard matrix is used at each setting.

Let $\mathbb K\subset\mathbb{C}$ be a fixed conjugation-stable number field. Let $H_j$ be normalized complex Hadamard matrices of order $n\ge2$ with entries in $\mathbb K$. Let $\mathcal V$ be any real $b$-dimensional space of zero-diagonal self-adjoint matrices with a real basis whose entries are in $\mathbb K$. Assume $1\le b\le L$. A known trace can be removed from flat intensity data. Define $P$ to be any odd prime at least $n$ and set
$$w_x=2Px+(x^2\bmod P),\quad 0\le x<n,\qquad W=\max_x w_x,\qquad D=\frac{W L(L+1)}{2}$$
where the residue is the least integer in $[0,P-1]$.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Site $x$} & \textcolor{glowblue}{$0$} & \textcolor{glowblue}{$1$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$}\\
\hline
Square modulo $5$ & $0$ & $1$ & $4$ & $4$ & $1$\\
\hline
Weight $w_x$ & $0$ & $11$ & $24$ & $34$ & $41$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 22.}} Integer phase weights for $P=n=5$. The $10$ positive differences are distinct, so each frequency identifies a pair of sites.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[A finite alphabet for a field of models]\label{C}
Let $Q$ be a power of $2$ with $Q>4D[\mathbb K:\mathbb Q]$. Put $\omega=e^{2\pi\mathrm i/Q}$ and set
$$U_j=H_j\operatorname{diag}(\omega^{jw_x}),\qquad 1\le j\le L$$
Then any $b$ distinct settings, with one arbitrary known detector per setting, identify every $A\in\mathcal V$ from $(U_j A U_j^*)_{ss}$. Simultaneously any $n$ amplitude rows from distinct settings span $\mathbb{C}^n$ when $L\ge n$. For the standard cyclic Fourier matrices of prime order $n$, any $n$ distinct labeled amplitude rows span $\mathbb C^n$, allowing several rows from one setting. The latter conclusion holds for cyclic Fourier matrices of arbitrary order, and more generally whenever all square minors on consecutive columns of each $H_j$ are nonzero, under the sufficient bound
$$Q>2WL\max(L+1,n)[\mathbb K:\mathbb Q]$$
which requires no increase when $L\ge n-1$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
The weights $w_x$ are strictly increasing. Their nonzero ordered differences are distinct. Equality of $2$ positive differences implies equality of the corresponding index differences since the difference of $2$ remainder differences has absolute value less than $2P$. Reducing modulo $P$ now identifies the corresponding index sums, since the common index difference is invertible. As $P$ is odd and the labels lie in $[0,P-1]$, this determines both indices. Negative differences follow by reversal.

Complexify the real self-adjoint basis of $\mathcal V$. It stays independent since the self-adjoint and skew-adjoint parts of a zero complex combination must each vanish. In the directed off-diagonal coordinates ordered by decreasing $w_x-w_y$, perform elimination over $\mathbb K$ on these basis vectors. This gives a basis of the complex span with distinct leading exponents $\mu_a$. The new vectors need not be self-adjoint. For the detector $s_j$, the coefficient of the directed entry $(x,y)$ is
$$H_j(s_j,x)\overline{H_j(s_j,y)}X^{j(w_x-w_y)}$$
Every spatial factor is nonzero. Each basis column therefore has highest exponent $j\mu_a$ with nonzero coefficient, even if $\mu_a<0$. The ordering argument of Section~\ref{extra} proves that the determinant from any $b$ distinct settings is a nonzero Laurent polynomial over $\mathbb K$ supported on $[-D,D]$. The tower law gives
$$[\mathbb K(\omega):\mathbb K]\ge \frac{Q}{2[\mathbb K:\mathbb Q]}>2D$$
Thus the determinant cannot vanish at $\omega$. The original real map is injective. The field bound matters since spatial factors chosen from a larger field could incorporate the inverse phases themselves.

For amplitude rows the exponents are $jw_x$. When the settings differ the same argument applies with degree at most $D$. With several rows from one setting collect the selected rows by setting before expanding the determinant. The greatest exponent forces the ordered consecutive blocks of columns by the interchange argument between different settings. Its coefficient is a signed product of square minors on these blocks. The degree is at most $nLW$, since the setting index can now occur more than once. The enlarged bound on $Q$ makes the degree of $\omega$ over $\mathbb K$ larger than this estimate.

On a cyclic Fourier table the minor for distinct row labels $s_1,\ldots,s_l$ and consecutive columns starting at $a$ is, up to normalization,
$$\left(\prod_i \xi^{as_i}\right)\prod_{i<j}(\xi^{s_j}-\xi^{s_i}),\qquad \xi=e^{2\pi\mathrm i/n}$$
by the Vandermonde formula. This never vanishes. For prime order the stronger theorem on arbitrary minors is recalled by Tao \cite{Tao}.

It remains to justify the original bound for prime $n$ even if $L<n-1$. Remove the common normalization from every row so the coefficients belong to $\mathbb Q(\xi)$. For odd prime $n$ the product $\xi\omega$ has order $nQ$, and its powers generate both roots since the orders are coprime. The cyclotomic degree formula gives
$$[\mathbb Q(\xi,\omega):\mathbb Q(\xi)]=\frac{\varphi(nQ)}{\varphi(n)}=Q/2$$
where $\varphi$ is Euler's function. For $n=2$ the same conclusion holds since $\xi=-1$. The field $\mathbb K$ contains $\xi$ by division of entries, so $[\mathbb K:\mathbb Q]\ge n-1$. Thus
$$Q/2>WL(L+1)[\mathbb K:\mathbb Q]\ge nLW$$
since $(L+1)(n-1)\ge n$. This proves the prime assertion without increasing the phase level.
\end{proof}

With an injective starting map $D_{\rm in}$ into $\mathbb{C}^n\otimes Y$, the matrix $B$ of selected amplitude rows consequently gives an injective $(B\otimes I_Y)D_{\rm in}$ under the corresponding row hypotheses by injectivity of $B\otimes I_Y$. Intensities involve products of entries of a row. For example, with $r_j$ surviving detectors at setting $j$ and known trace, a necessary condition for recovery of all complex off-diagonal entries of a self-adjoint matrix is
$$\sum_j\min(r_j,n-1)\ge n(n-1)$$
Indeed the sum in a complete setting is fixed, and each off-diagonal pair contributes $2$ real unknowns. Counting dimensions alone gives no sufficiency statement.

$2$ different facts govern the design. Uniform autocorrelation on a prescribed line gives the systematic measurements. Distinct leading exponents in an ordinary determinant give the redundant measurements. The latter argument also works when the signals have no stationary structure.

The distinction between the column hypotheses is visible at order $4$. In the standard Walsh order the rows at $0,2$ give a zero minor on columns $0,1$, since they agree there. Thus the leading coefficient argument with consecutive blocks need not apply to a repeated setting in a Walsh measurement.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,0.965) rectangle (1.8673,1.8962);
\fill[glowblue] (1.935,0.965) rectangle (3.8023,1.8962);
\fill[glowblue] (0,0) rectangle (1.8673,0.9312);
\fill[glowblue] (1.935,0) rectangle (3.8023,0.9312);
\node[] at (1.935,2.25) {Columns $0,1$};
\node[white] at (0.9675,1.4475) {$+$};
\node[white] at (2.9025,1.4475) {$+$};
\node[white] at (0.9675,0.4825) {$+$};
\node[white] at (2.9025,0.4825) {$+$};
\node[] at (1.93,-0.42) {$\det=0$};
\fill[glowblue] (6.2,0.965) rectangle (8.0673,1.8962);
\fill[glowblue] (8.135,0.965) rectangle (10.0023,1.8962);
\fill[glowblue] (6.2,0) rectangle (8.0673,0.9312);
\fill[glowgold] (8.135,0) rectangle (10.0023,0.9312);
\node[] at (8.135,2.25) {Columns $1,2$};
\node[white] at (7.1675,1.4475) {$+$};
\node[white] at (9.1025,1.4475) {$+$};
\node[white] at (7.1675,0.4825) {$+$};
\node[white] at (9.1025,0.4825) {$-$};
\node[] at (8.13,-0.42) {$\det=-2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 43.}} Same Walsh rows $0,2$, different choices of consecutive columns. The signs are displayed before normalization.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

Vanishing subdeterminants of a Hadamard matrix need not prevent simultaneous amplitude and intensity measurements. One can change the weights to separate all the assignments of columns to settings in the determinant. The argument uses only orthogonality and the common entry modulus.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Assigning columns]\label{assign}
Let $A_j$ consist of $r_j$ rows of a normalized Hadamard matrix of order $n$, with $\sum_j r_j=n$. The columns can be partitioned into sets $J_j$ of sizes $r_j$ so that every $A_j$ restricted to $J_j$ is invertible, omitting empty sets.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For a column set $J$ each restriction $A_j|_J$ has operator norm at most one. Hence its rank is at least its squared Frobenius norm $|J|r_j/n$. Summing gives
$$\sum_j\operatorname{rank}(A_j|_J)\ge |J|$$
for every $J$. In the direct sum of the row coordinate spaces take for each column $x$ the list of its copies, one from each $A_j$, supported on the corresponding summand. The span of the lists indexed by $J$ has the dimension on the left.

For completeness the independent representatives argument of Rado \cite{Rado} works as follows. Use induction on the number of lists, the case of one list being immediate. If some nonempty proper collection has span of dimension its size, choose independent representatives there, then pass to the quotient by that span. The dimension condition persists on the remaining lists by applying the original inequality to their union with this collection. If all proper nonempty inequalities are strict, choose any nonzero vector in the last list and pass to the quotient by its line. Each remaining span loses at most one dimension. Lifting the representatives proves the assertion in both cases. Since we obtain a basis of the direct sum, the number chosen in each summand is exactly $r_j$.
\end{proof}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Simultaneous finite phases]
With the field, matrices and models of Theorem~\ref{C}, take instead
$$w_x=(L+1)^x,\qquad W=(L+1)^{n-1},\qquad Q>2W L(L+1)[\mathbb K:\mathbb Q]$$
where $Q$ is a power of $2$. The same settings $U_j=H_j\operatorname{diag}(\omega^{jw_x})$ give both recovery of every such intensity model from one known detector in each of any $b$ settings and independence of every $n$ distinct labeled amplitude rows, with any multiplicities of the settings.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Put $B=L+1$. The ordered nonzero differences of the weights are distinct, since the highest power of $B$ dividing $B^y(B^a-1)$ recovers $y$ for $a>0$, and the remaining factor recovers $a$. Thus the intensity proof of Theorem~\ref{C} applies.

For any choice of $n$ amplitude rows expand the determinant along the groups of rows selected at each setting, first using the variable $X$ for $\omega$. A partition of the columns contributes a signed product of minors times
$$X^{\sum_x j(x)B^x}$$
where $j(x)$ is the setting receiving column $x$. Distinct partitions have distinct exponents by uniqueness of base $B$ expansion. Lemma~\ref{assign} gives at least one nonzero coefficient. The degree is at most $L\sum_{x=0}^{n-1} B^x=B^n-1$, which is less than $W L(L+1)$ for $L\ge1$. The degree of $\omega$ over $\mathbb K$ exceeds this bound, proving independence.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Sites $n$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$6$} & \textcolor{glowblue}{$7$}\\
\hline
Largest weight & $5$ & $25$ & $125$ & $625$ & $3125$ & $15625$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 23.}} Allowing repeated settings in an arbitrary amplitude test. For $L=4$ the positional weights grow by a factor of $5$ at each new site.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

This last price in phase levels grows exponentially in the order. The smaller bound of Theorem~\ref{C} still gives the full intensity assertion. It would be useful to know whether a common polynomial bound in the order and number of settings can give both assertions for arbitrary Hadamard matrices over a fixed field.

For real Hadamard matrices even a test involving just $2$ columns restricts the alphabet. Here we consider all $n$-row selections in the amplitude problem. We allow different real Hadamard matrices at the different settings.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[A lower bound for real matrices]
Let $n,L\ge2$ and let $H_j$ be normalized real Hadamard matrices of order $n$. Choose masks $z_j$ and write $g$ for the least singular value in the worst selection of $n$ distinct labeled rows of the matrices $H_j\operatorname{diag}(z_j)$. Put $m=\max(n,L)$. Then
$$g\le\sqrt{1-\cos\left(\frac{\pi}{2m}\right)}$$
and for cyclic masks of level $Q$ with $g>0$ one has $Q/\gcd(Q,2)\ge m$. The last inequality is strict if $m$ is even and $\min(n,L)\ge3$. The gain bound is attained for $n=2$ at level $2L$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Fix columns $x\ne y$ and settings $j\ne k$. In either real matrix the $2$ columns agree at exactly $n/2$ rows and are opposite at the other $n/2$. Choose one half at each setting, independently. In the resulting square matrix both selected columns have norm one and their scalar product, up to an overall sign, is
$$\frac12\left(z_j(x)\overline{z_j(y)}\ \pm\ z_k(x)\overline{z_k(y)}\right)$$
where either sign is available. If $\theta$ is the angular distance modulo $\pi$ between the $2$ phases in this expression, the larger modulus is $\cos(\theta/2)$. The smaller eigenvalue of the Gram matrix of the $2$ columns is then $1-\cos(\theta/2)$. Restricting the test vectors to these coordinates bounds $g^2$ from above.

Fixing $x,y$ and varying the setting gives $L$ points on a circle of circumference $\pi$, so some distance is at most $\pi/L$. Fixing $j,k$ and varying the column instead gives $n$ points $z_j(x)\overline{z_k(x)}$ modulo signs, and the same angle is now the distance for $x,y$. The smaller of the $2$ bounds gives the assertion on $g$.

Positive gain requires distinct points in both tests. The cyclic alphabet modulo signs has order $Q/\gcd(Q,2)$, proving the size bound. Suppose this order equals $m$ and is even. For $n=m$ the ratios for each pair of settings run through the whole quotient group as $x$ varies. Their product in this group is its unique element of order $2$, by pairing inverses. With $3$ settings the first to second ratios times the second to third ratios give the first to third ratios. Taking products would make the square of this element equal to itself. For $L=m$ the same argument applies with $3$ columns and products over settings.

Finally for $n=2$ take $z_j=(1,e^{\pi\mathrm i j/L})$. Rows within one setting are orthogonal. Between settings the ratios modulo signs are equally spaced, and either sign is available by choice of detector. The $2$-column calculation now gives the exact worst gain.
\end{proof}

In particular, when $n$ and $L$ are powers of $2$ at least $4$, a common level which is itself a power of $2$ must be at least $4\max(n,L)$. Even with unrestricted phases, inversion after arbitrary amplitude losses down to $n$ rows has worst norm at least $1/(\sqrt2\sin(\pi/(4m)))$. The restriction to real underlying matrices concerns the half rows used in the proof. The masks themselves are complex.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (7,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.8) to (7,0.8);
\node[anchor=east] at (-0.025,0.8) {$0.2$};
\draw[black!17] (0,1.6) to (7,1.6);
\node[anchor=east] at (-0.025,1.6) {$0.4$};
\draw[black!17] (0,2.4) to (7,2.4);
\node[anchor=east] at (-0.025,2.4) {$0.6$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$2$};
\draw[black!55] (0.6364,0) to (0.6364,-0.065);
\node[anchor=north] at (0.6364,-0.07) {$4$};
\draw[black!55] (1.9091,0) to (1.9091,-0.065);
\node[anchor=north] at (1.9091,-0.07) {$8$};
\draw[black!55] (3.1818,0) to (3.1818,-0.065);
\node[anchor=north] at (3.1818,-0.07) {$12$};
\draw[black!55] (4.4545,0) to (4.4545,-0.065);
\node[anchor=north] at (4.4545,-0.07) {$16$};
\draw[black!55] (5.7273,0) to (5.7273,-0.065);
\node[anchor=north] at (5.7273,-0.07) {$20$};
\draw[black!55] (7,0) to (7,-0.065);
\node[anchor=north] at (7,-0.07) {$24$};
\draw[black!55] (0,0) to (7,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (7.02,0) {$m$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.1648) (0.3182,1.4641) (0.6364,1.1036) (0.9545,0.8849) (1.2727,0.7384) (1.5909,0.6334) (1.9091,0.5545) (2.2273,0.493) (2.5455,0.4438) (2.8636,0.4036) (3.1818,0.37) (3.5,0.3416) (3.8182,0.3172) (4.1364,0.2961) (4.4545,0.2776) (4.7727,0.2613) (5.0909,0.2467) (5.4091,0.2338) (5.7273,0.2221) (6.0455,0.2115) (6.3636,0.2019) (6.6818,0.1931) (7,0.1851)};
\draw[glowblue,line width=1.1pt] (7.65,1.32) to (8.32,1.32);
\node[anchor=west] at (8.45,1.32) {Upper bound};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 44.}} Ceiling on the least gain $g$ for real tables, where $m=\max(n,L)$. For $n=2$ the bound is sharp.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\smallskip
\noindent\textit{A common grid without arithmetic assumptions.} The preceding construction uses one explicit progression for an entire field of models. If the tables and the model are specified before choosing the masks, even transcendental entries cause no obstruction. We also remove the consecutive minor condition for repeated settings. Write $\mu_Q$ for the $Q$th roots of unity.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Simultaneous finite design]\label{finiteall}
Fix arbitrary normalized complex Hadamard matrices $H_1,\ldots,H_L$ of order $n$ and a real $b$-dimensional space $\mathcal V$ of zero-diagonal self-adjoint matrices, $1\le b\le L$. There are masks $z_j\in\mu_Q^n$ such that every $n$ distinct labeled rows of the stacked matrices $H_j\operatorname{diag}(z_j)$ are independent and any $b$ settings with one arbitrary known detector each identify all of $\mathcal V$, provided
$$Q>\binom{nL}{n}-\binom{n(L-1)}n+2n^b\binom{L-1}{b-1}$$
The same masks can serve a finite list of experiments by adding the corresponding bounds on the right.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Use independent variables $z_{jx}$ and replace conjugation of these variables by inversion. For the amplitude determinant expand by row groups. Distinct partitions of the sites give distinct monomials since the receiving setting of each site can be read from the monomial. Lemma~\ref{assign} supplies a nonzero coefficient. Each variable occurs to degree at most one and can occur only if that setting is represented.

For an intensity row at a fixed setting and label, the real functionals obtained as its mask varies on the torus span $\mathcal V^*$. Indeed a matrix killed by all these functionals has every off-diagonal entry zero by extracting the coefficients of the distinct characters $z_x/z_y$. All spatial factors are nonzero. The zero diagonal then gives the zero matrix. One may therefore select successive independent functionals in any prescribed list of $b$ distinct settings and labels. Their determinant in fixed real coordinates is a nonzero Laurent polynomial. At a given variable the exponents lie between $-1$ and $1$ because only one row involves that setting.

Take the product over all required determinants. The Laurent ring is a domain. For each variable at most $\binom{nL}{n}-\binom{n(L-1)}n$ amplitude factors and $n^b\binom{L-1}{b-1}$ intensity factors involve its setting. After multiplying by a monomial to clear the negative powers, each degree is below $Q$. A nonzero polynomial with these individual degrees cannot vanish throughout the grid, by univariate interpolation in one variable at a time. A product over a finite list gives the last assertion. The same proof gives success outside a proper real algebraic subset of the torus. No mask can be chosen first for all possible tables at once, since the table can absorb its inverse.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{$n$} & \textcolor{glowblue}{$L$} & \textcolor{glowblue}{$b$} & \textcolor{glowblue}{Amplitude term} & \textcolor{glowblue}{Intensity term} & \textcolor{glowblue}{Sufficient level}\\
\hline
$2$ & $3$ & $2$ & $9$ & $16$ & $26$\\
\hline
$3$ & $3$ & $2$ & $64$ & $36$ & $101$\\
\hline
$4$ & $3$ & $2$ & $425$ & $64$ & $490$\\
\hline
$4$ & $4$ & $3$ & $1325$ & $384$ & $1710$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 24.}} Grid sizes from counting polynomial degrees, without any field assumption. A single grid serves both measurements.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The bound here is for exact recovery and can be large. For a prescribed retained fraction we can instead control the gain with a polynomial number of independent phases.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Adversarial retention]\label{retention}
In the same model put $0<\rho\le1$, $Q\ge24n/\rho$ and $\delta=\rho^2/(128n^4)$. Use independent uniform grid entries. Except on an event of probability at most
$$(1+4/\delta)^b\exp(-(2\log 2-1)\rho L/4)$$
every selection of $h\ge\rho L$ settings and one known label per setting has least gain at least $(\delta/2)\sqrt{h/2}$ from Frobenius to Euclidean norm on $\mathcal V$. The selection may depend on the masks. For a list of spaces one may sum the failure bounds.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For a fixed unit $A\in\mathcal V$ choose an entry of modulus at least $1/n$, necessarily off the diagonal. In the $2$-site calculation in Lemma~\ref{small}, the magnitude of $D$ is twice this modulus divided by $n$, hence at least $2/n^2$. This uses flatness and holds separately at every label. The bound $3/Q+2\sqrt{\delta/|D|}$ is at most $\rho/(4n)$. Call a setting bad for $A$ if any label gives absolute value below $\delta$. A union bound gives probability at most $\rho/4$ per setting, with independence across settings. For the number $S$ of bad settings, $E[2^S]\le(1+\rho/4)^L$. Markov's inequality gives the displayed exponential factor for $S\ge\rho L/2$.

Choose a $\delta/2$-net on the unit sphere in $\mathcal V$ of size at most $(1+4/\delta)^b$, by comparing disjoint balls of radius $\delta/4$ about a maximal separated set to the ball of radius $1+\delta/4$. Apply a union bound over this net. Each row functional has norm at most one, being the Frobenius product with a unit rank-one projector. Thus each unit input has magnitude at least $\delta/2$ at every label in all settings good for its nearest net point. At least $h/2$ of the retained settings are good, giving the result.
\end{proof}

This proof gives a useful probability only when the displayed bound is below one. It concerns the intensity data. The exact amplitude property in Theorem~\ref{finiteall} has a different sample requirement.

\smallskip
\noindent\textit{Small fixed alphabets with scalar losses.} Suppose the budget counts individual readings, with no restriction on how the losses are distributed among the settings. With $3$ phases the critical fraction of deletions is $2/9$. To see where this number comes from, take $3$ independent points among the cube roots of unity. They form a triangle of positive area in exactly $6$ of the $27$ cases. The signed area is a linear combination of self-adjoint pair measurements.

For any $Q\ge3$ put
$$p_Q=\left(1-\frac1Q\right)\left(1-\frac2Q\right)$$
and use arbitrary normalized Hadamard matrices and a real space $\mathcal V$ of zero-diagonal self-adjoint matrices as in Theorem~\ref{finiteall}. Here $b=\dim\mathcal V$ need not be bounded by $L$. At one setting, write $X_s(A)$ for $n$ times the reading at detector $s$. If the detector row before masking is $h/\sqrt n$, then
$$X_s(A)=\sum_{i\ne j}a_{ij}z_i\bar z_j,\qquad a_{ij}=h_i\bar h_j A_{ij}$$
where the $z_i$ are independent uniform points of $\mu_Q$. Since the characters $z_i\bar z_j$ are distinct, $E|X_s(A)|^2=\|A\|_F^2$. The question is how often a fixed fraction of this signal survives. The program \texttt{check4.py} tests the second moment and elementary tail bounds on small grids.

This distinction matters even with identical apparatus. A pulse can fail and leave a whole column of readings blank. Alternatively we might discard individual saturated readings in every column. In the latter case it is the fraction of all scalar observations lost that matters, and the decision may depend on their values.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0,1.785) rectangle (0.727,2.3592);
\fill[black!7] (0.7533,1.785) rectangle (1.4803,2.3592);
\fill[black!7] (1.5067,1.785) rectangle (2.2336,2.3592);
\fill[black!7] (2.26,1.785) rectangle (2.987,2.3592);
\fill[black!7] (3.0133,1.785) rectangle (3.7403,2.3592);
\fill[black!7] (3.7667,1.785) rectangle (4.4936,2.3592);
\fill[black!7] (0,1.19) rectangle (0.727,1.7642);
\fill[glowblue] (0.7533,1.19) rectangle (1.4803,1.7642);
\fill[black!7] (1.5067,1.19) rectangle (2.2336,1.7642);
\fill[black!7] (2.26,1.19) rectangle (2.987,1.7642);
\fill[black!7] (3.0133,1.19) rectangle (3.7403,1.7642);
\fill[black!7] (3.7667,1.19) rectangle (4.4936,1.7642);
\fill[black!7] (0,0.595) rectangle (0.727,1.1692);
\fill[black!7] (0.7533,0.595) rectangle (1.4803,1.1692);
\fill[glowblue] (1.5067,0.595) rectangle (2.2336,1.1692);
\fill[black!7] (2.26,0.595) rectangle (2.987,1.1692);
\fill[black!7] (3.0133,0.595) rectangle (3.7403,1.1692);
\fill[black!7] (3.7667,0.595) rectangle (4.4936,1.1692);
\fill[black!7] (0,0) rectangle (0.727,0.5742);
\fill[black!7] (0.7533,0) rectangle (1.4803,0.5742);
\fill[black!7] (1.5067,0) rectangle (2.2336,0.5742);
\fill[black!7] (2.26,0) rectangle (2.987,0.5742);
\fill[black!7] (3.0133,0) rectangle (3.7403,0.5742);
\fill[black!7] (3.7667,0) rectangle (4.4936,0.5742);
\node[] at (2.26,2.7) {Retained settings};
\fill[glowgold] (6,1.785) rectangle (6.727,2.3592);
\fill[glowgold] (6.7533,1.785) rectangle (7.4803,2.3592);
\fill[black!7] (7.5067,1.785) rectangle (8.2336,2.3592);
\fill[black!7] (8.26,1.785) rectangle (8.987,2.3592);
\fill[glowgold] (9.0133,1.785) rectangle (9.7403,2.3592);
\fill[black!7] (9.7667,1.785) rectangle (10.4936,2.3592);
\fill[glowgold] (6,1.19) rectangle (6.727,1.7642);
\fill[glowgold] (6.7533,1.19) rectangle (7.4803,1.7642);
\fill[glowgold] (7.5067,1.19) rectangle (8.2336,1.7642);
\fill[glowgold] (8.26,1.19) rectangle (8.987,1.7642);
\fill[black!7] (9.0133,1.19) rectangle (9.7403,1.7642);
\fill[glowgold] (9.7667,1.19) rectangle (10.4936,1.7642);
\fill[black!7] (6,0.595) rectangle (6.727,1.1692);
\fill[glowgold] (6.7533,0.595) rectangle (7.4803,1.1692);
\fill[glowgold] (7.5067,0.595) rectangle (8.2336,1.1692);
\fill[glowgold] (8.26,0.595) rectangle (8.987,1.1692);
\fill[glowgold] (9.0133,0.595) rectangle (9.7403,1.1692);
\fill[black!7] (9.7667,0.595) rectangle (10.4936,1.1692);
\fill[glowgold] (6,0) rectangle (6.727,0.5742);
\fill[black!7] (6.7533,0) rectangle (7.4803,0.5742);
\fill[black!7] (7.5067,0) rectangle (8.2336,0.5742);
\fill[glowgold] (8.26,0) rectangle (8.987,0.5742);
\fill[glowgold] (9.0133,0) rectangle (9.7403,0.5742);
\fill[glowgold] (9.7667,0) rectangle (10.4936,0.5742);
\node[] at (8.26,2.7) {Retained readings};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 45.}} Two ways to lose data. Each column represents one exposure on $4$ detectors. On the left one reading survives per retained setting, while on the right the losses are counted one detector at a time.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[A uniform reading threshold]\label{gridmass}
There is a number $\gamma_Q>0$ depending only on $Q$ such that for every $A\in\mathcal V$ with $\|A\|_F=1$ and any prescribed set $S$ of $m\ge1$ detectors with $2m<Q$,
$$P\left(\min_{s\in S}|X_s(A)|\ge\gamma_Q\right)\ge \left(1-\frac{m}{Q}\right)\left(1-\frac{2m}{Q}\right)$$
In particular the bound for a single detector is $p_Q$. One can take $\gamma_Q=cQ^{-11}$ with an absolute $0<c\le1$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Put $e_i=(\sum_j|A_{ij}|^2)^{1/2}$, so $\sum_i e_i^2=1$. We first give a comparison with independent circular complex Gaussians of variance $1$. We use the replacement argument in the invariance principle of Mossel, O'Donnell and Oleszkiewicz \cite{MOO}. Here is the estimate for our quadratic readings. For a smooth real function $f$ with bounded third derivative the error in the expectation of $f(X_s)$ on replacing the phases by these Gaussians is at most
$$C\|f'''\|_\infty\sum_i e_i^3$$
Indeed replace the variables one at a time. With the others fixed the expression has the form $u+2\operatorname{Re}(z_i v)$ where $v=\sum_{j\ne i}a_{ij}\bar z_j$. The constant, linear and quadratic terms of Taylor's formula at $u$ have the same conditional expectations since $E(z_i)=E(z_i^2)=0$ and $E|z_i|^2=1$ for both laws. The third order error is bounded by a constant times $\|f'''\|_\infty E|v|^3$, since both third absolute moments are bounded. Even with both laws present $E|v|^4\le2e_i^4$, by matching the indices of the $2$ factors with those of their conjugates and using $E|z_j|^4\le2$. This proves the estimate. The same argument for the real part of a linear sum $\sum_j d_j z_j$ gives the error $C\|f'''\|_\infty\sum_j|d_j|^3$.

The Gaussian quadratic form has the law of $\sum_j\lambda_j Y_j$ with independent exponential variables of mean one and $\sum_j\lambda_j^2=1$, by unitary diagonalization of $(a_{ij})$. Its density is bounded by $2$ if some $|\lambda_j|\ge1/2$, by conditioning on the other variables. Otherwise the modulus of its characteristic function satisfies
$$\prod_j(1+\lambda_j^2t^2)^{-1/2}\le(1+t^2/4)^{-2}$$
by concavity of $\log(1+ut^2)$ on $0\le u\le1/4$. Fourier inversion again bounds the density by $2$. The same bound holds for the real part of a Gaussian linear sum with $\sum_j|d_j|^2=1$.

Take $a=1/(16Q)$ and a smooth cutoff between $0$ and $1$ equal to $1$ on $[-a,a]$ and supported on $[-2a,2a]$, with third derivative bounded by $C/a^3$. For $\max_i e_i\le\eta=c_0Q^{-4}$ with $c_0>0$ sufficiently small we obtain
$$P(|X_s|\le a)\le8a+C\eta/a^3\le1/Q$$
and we can take a union bound over the $m$ detectors. The same estimate applies to a normalized linear sum with $\max_j|d_j|\le\eta$ by taking the real part. If some $|d_j|>\eta$, condition on the other variables. The possible sums are separated by more than $2\eta\sin(\pi/Q)$. Thus in either case the probability that a normalized linear sum has modulus below $\eta\sin(\pi/Q)$ is at most $1/Q$, taking $\eta\le a$.

It remains to consider $e_i>\eta$ for some $i$. At each detector $v/e_i$ is a normalized linear sum of the conjugate phases at the other sites. With probability at least $1-m/Q$ over these sites, all $m$ coefficients $v$ have modulus at least $\eta^2\sin(\pi/Q)$ by the linear estimate. For each of these detectors the polynomial
$$z_i X_s=vz_i^2+uz_i+\bar v$$
cannot have modulus strictly below $4|v|\sin^2(\pi/Q)/3$ at $3$ grid points. Indeed interpolation at these points writes the leading coefficient as a sum of $3$ values divided by products of $2$ differences, each difference of modulus at least $2\sin(\pi/Q)$. Excluding at most $2m$ points in all proves the lemma since $\sin(\pi/Q)\ge2/Q$.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.6) to (8,0.6);
\node[anchor=east] at (-0.025,0.6) {$0.25$};
\draw[black!17] (0,1.2) to (8,1.2);
\node[anchor=east] at (-0.025,1.2) {$0.5$};
\draw[black!17] (0,1.8) to (8,1.8);
\node[anchor=east] at (-0.025,1.8) {$0.75$};
\draw[black!17] (0,2.4) to (8,2.4);
\node[anchor=east] at (-0.025,2.4) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$3$};
\draw[black!55] (0.7273,0) to (0.7273,-0.065);
\node[anchor=north] at (0.7273,-0.07) {$5$};
\draw[black!55] (2.5455,0) to (2.5455,-0.065);
\node[anchor=north] at (2.5455,-0.07) {$10$};
\draw[black!55] (4.3636,0) to (4.3636,-0.065);
\node[anchor=north] at (4.3636,-0.07) {$15$};
\draw[black!55] (6.1818,0) to (6.1818,-0.065);
\node[anchor=north] at (6.1818,-0.07) {$20$};
\draw[black!55] (8,0) to (8,-0.065);
\node[anchor=north] at (8,-0.07) {$25$};
\draw[black!55] (0,0) to (8,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (8.02,0) {$Q$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0.5333) (0.3636,0.9) (0.7273,1.152) (1.0909,1.3333) (1.4545,1.4694) (1.8182,1.575) (2.1818,1.6593) (2.5455,1.728) (2.9091,1.7851) (3.2727,1.8333) (3.6364,1.8746) (4,1.9102) (4.3636,1.9413) (4.7273,1.9688) (5.0909,1.9931) (5.4545,2.0148) (5.8182,2.0343) (6.1818,2.052) (6.5455,2.068) (6.9091,2.0826) (7.2727,2.096) (7.6364,2.1083) (8,2.1197)};
\draw[glowblue,line width=1.1pt] (8.65,1.86) to (9.32,1.86);
\node[anchor=west] at (9.45,1.86) {$m=1$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0.7273,0.288) (1.0909,0.5333) (1.4545,0.7347) (1.8182,0.9) (2.1818,1.037) (2.5455,1.152) (2.9091,1.2496) (3.2727,1.3333) (3.6364,1.4059) (4,1.4694) (4.3636,1.5253) (4.7273,1.575) (5.0909,1.6194) (5.4545,1.6593) (5.8182,1.6953) (6.1818,1.728) (6.5455,1.7578) (6.9091,1.7851) (7.2727,1.8102) (7.6364,1.8333) (8,1.8547)};
\draw[glowgold,line width=1.1pt] (8.65,1.32) to (9.32,1.32);
\node[anchor=west] at (9.45,1.32) {$m=2$};
\draw[violetink,line width=1.1pt] plot coordinates {(2.1818,0.1481) (2.5455,0.288) (2.9091,0.4165) (3.2727,0.5333) (3.6364,0.6391) (4,0.7347) (4.3636,0.8213) (4.7273,0.9) (5.0909,0.9716) (5.4545,1.037) (5.8182,1.097) (6.1818,1.152) (6.5455,1.2027) (6.9091,1.2496) (7.2727,1.293) (7.6364,1.3333) (8,1.3709)};
\draw[violetink,line width=1.1pt] (8.65,0.78) to (9.32,0.78);
\node[anchor=west] at (9.45,0.78) {$m=4$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 46.}} Lower bound on the chance that all $m$ prescribed detectors exceed the reading threshold in modulus. The curves start at $Q=2m+1$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

We pass from one direction to a whole model. The number of independent settings needed for a fixed margin below $p_Q$ is at most linear in $b=\dim\mathcal V$. The $n$ readings within each setting can be dependent. We use the small ball method of Koltchinskii and Mendelson \cite{KM}, averaging over detectors before we compare different inputs.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Sharp scalar deletion fraction]\label{smallgrid32}
Use independent uniform masks of level $Q\ge3$ at $L$ settings. For $0<\varepsilon<p_Q$ assume
$$L\ge\frac{256b}{\gamma_Q^2\varepsilon^2}$$
Then with probability at least $1-e^{-L\varepsilon^2/8}$, after any deletion of at most $[(p_Q-\varepsilon)nL]$ readings the least gain on $\mathcal V$ from Frobenius to Euclidean norm is at least
$$\gamma_Q\sqrt{\frac{\varepsilon L}{8n}}$$
With deletion budget $[ p_Q nL]$ there are tables and a model on which every choice of grid masks fails, for every $L$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Put $\phi(t)=\min(1,(2|t|/\gamma_Q-1)_+)$. For setting $j$ let $F_j(A)$ be the average of $\phi(X_{j,s}(A))$ over the $n$ labels. By Lemma~\ref{gridmass}, $E(F_j(A))\ge p_Q$ on the unit sphere of $\mathcal V$. On this sphere put
$$D=\sup_A\frac1L\sum_j(E(F_j(A))-F_j(A))$$
Replacing the means by independent copies inside the supremum can only increase the expectation. Exchanging each pair of copies independently and separating the $2$ sums then gives
$$E(D)\le\frac2L E\sup_A\sum_j\sigma_j F_j(A)$$
with independent uniform signs $\sigma_j$. Moving the label averages outside the supremum bounds the right side by the same expression with $\phi(X_{j,s_j}(A))$ at independent uniform labels $s_j$.

We can replace each $\phi(X)$ in this last bound by $2X/\gamma_Q$. Indeed, holding the other signs fixed, twice the average supremum for one sign is
$$\sup_{A,B}(u_A+u_B+\phi(X(A))-\phi(X(B)))$$
where $u$ collects the other terms. Bound the difference by $2|X(A)-X(B)|/\gamma_Q$ and drop the absolute value by interchanging $A,B$. This proves the replacement. The expected squared Euclidean norm of the signed sum of the linear functionals $X_{j,s_j}$ is $Lb$ by sign averaging and the second moment identity in an orthonormal basis. Consequently
$$E(D)\le\frac4{\gamma_Q}\sqrt{\frac bL}\le\frac{\varepsilon}4$$
Changing one mask changes $D$ by at most $1/L$. Reveal the masks successively. Each increment of the conditional mean lies conditionally in an interval of length $1/L$ and has mean zero. Its conditional exponential moment at $t$ is at most $e^{t^2/(8L^2)}$ since the second derivative of the logarithm is a tilted variance at most $1/(4L^2)$. Multiplication and the exponential Markov bound give $P(D>\varepsilon/2)\le e^{-L\varepsilon^2/8}$.

On the complementary event every unit input has at least $(p_Q-\varepsilon/2)nL$ readings of modulus at least $\gamma_Q/(2n)$. Even after the allowed losses at least $\varepsilon nL/2$ such readings remain. Squaring and summing proves the gain bound.

For sharpness take $n=Q$, every table the cyclic Fourier table, and the full zero-diagonal self-adjoint space of dimension $n(n-1)$. On $3$ sites choose the input whose scaled reading is
$$\operatorname{Im}(w_1\bar w_2+w_2\bar w_3+w_3\bar w_1)$$
where the $w_i$ are the effective detector phases including the mask. This is obtained by entries $1/(2\mathrm i)$ around the directed triangle and their conjugates in reverse. Its modulus is twice the area of the triangle. Thus the reading vanishes precisely when $2$ points coincide, since a line meets the circle at most twice. Rephase the input by an independent uniform diagonal of level $Q$. At each detector the $3$ new phases are independent uniform grid points. For any fixed masks the mean support size is therefore $p_Q nL$. Some rephasing has support at most its integer part. Erasing this support hides a nonzero input.
\end{proof}

Even without losses the gain order cannot be improved on the full model. Each unscaled row functional has squared norm $1-1/n$ after removing its diagonal. The sum of squared singular values is $L(n-1)$ in dimension $n(n-1)$, giving least gain at most $\sqrt{L/n}$. For signs alone and a real table every imaginary skew direction vanishes. The program \texttt{triangle.py} checks the triangle obstruction on finite grids.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!7] (0,1.86) rectangle (0.8974,2.7574);
\fill[black!7] (0.93,1.86) rectangle (1.8275,2.7574);
\fill[black!7] (1.86,1.86) rectangle (2.7574,2.7574);
\fill[black!7] (0,0.93) rectangle (0.8974,1.8275);
\fill[black!7] (0.93,0.93) rectangle (1.8275,1.8275);
\fill[sea] (1.86,0.93) rectangle (2.7574,1.8275);
\fill[black!7] (0,0) rectangle (0.8974,0.8974);
\fill[sea] (0.93,0) rectangle (1.8275,0.8974);
\fill[black!7] (1.86,0) rectangle (2.7574,0.8974);
\node[] at (1.395,3.11) {$Q=3$};
\node[] at (1.395,-0.37) {$2/9$};
\fill[black!7] (3.54,2.232) rectangle (4.0785,2.7705);
\fill[black!7] (4.098,2.232) rectangle (4.6365,2.7705);
\fill[black!7] (4.656,2.232) rectangle (5.1945,2.7705);
\fill[black!7] (5.214,2.232) rectangle (5.7525,2.7705);
\fill[black!7] (5.772,2.232) rectangle (6.3105,2.7705);
\fill[black!7] (3.54,1.674) rectangle (4.0785,2.2125);
\fill[black!7] (4.098,1.674) rectangle (4.6365,2.2125);
\fill[sea] (4.656,1.674) rectangle (5.1945,2.2125);
\fill[sea] (5.214,1.674) rectangle (5.7525,2.2125);
\fill[sea] (5.772,1.674) rectangle (6.3105,2.2125);
\fill[black!7] (3.54,1.116) rectangle (4.0785,1.6545);
\fill[sea] (4.098,1.116) rectangle (4.6365,1.6545);
\fill[black!7] (4.656,1.116) rectangle (5.1945,1.6545);
\fill[sea] (5.214,1.116) rectangle (5.7525,1.6545);
\fill[sea] (5.772,1.116) rectangle (6.3105,1.6545);
\fill[black!7] (3.54,0.558) rectangle (4.0785,1.0965);
\fill[sea] (4.098,0.558) rectangle (4.6365,1.0965);
\fill[sea] (4.656,0.558) rectangle (5.1945,1.0965);
\fill[black!7] (5.214,0.558) rectangle (5.7525,1.0965);
\fill[sea] (5.772,0.558) rectangle (6.3105,1.0965);
\fill[black!7] (3.54,0) rectangle (4.0785,0.5385);
\fill[sea] (4.098,0) rectangle (4.6365,0.5385);
\fill[sea] (4.656,0) rectangle (5.1945,0.5385);
\fill[sea] (5.214,0) rectangle (5.7525,0.5385);
\fill[black!7] (5.772,0) rectangle (6.3105,0.5385);
\node[] at (4.935,3.11) {$Q=5$};
\node[] at (4.935,-0.37) {$12/25$};
\fill[black!7] (7.08,2.4413) rectangle (7.4165,2.7778);
\fill[black!7] (7.4287,2.4413) rectangle (7.7653,2.7778);
\fill[black!7] (7.7775,2.4413) rectangle (8.114,2.7778);
\fill[black!7] (8.1263,2.4413) rectangle (8.4628,2.7778);
\fill[black!7] (8.475,2.4413) rectangle (8.8115,2.7778);
\fill[black!7] (8.8238,2.4413) rectangle (9.1603,2.7778);
\fill[black!7] (9.1725,2.4413) rectangle (9.509,2.7778);
\fill[black!7] (9.5213,2.4413) rectangle (9.8578,2.7778);
\fill[black!7] (7.08,2.0925) rectangle (7.4165,2.429);
\fill[black!7] (7.4287,2.0925) rectangle (7.7653,2.429);
\fill[sea] (7.7775,2.0925) rectangle (8.114,2.429);
\fill[sea] (8.1263,2.0925) rectangle (8.4628,2.429);
\fill[sea] (8.475,2.0925) rectangle (8.8115,2.429);
\fill[sea] (8.8238,2.0925) rectangle (9.1603,2.429);
\fill[sea] (9.1725,2.0925) rectangle (9.509,2.429);
\fill[sea] (9.5213,2.0925) rectangle (9.8578,2.429);
\fill[black!7] (7.08,1.7437) rectangle (7.4165,2.0803);
\fill[sea] (7.4287,1.7437) rectangle (7.7653,2.0803);
\fill[black!7] (7.7775,1.7437) rectangle (8.114,2.0803);
\fill[sea] (8.1263,1.7437) rectangle (8.4628,2.0803);
\fill[sea] (8.475,1.7437) rectangle (8.8115,2.0803);
\fill[sea] (8.8238,1.7437) rectangle (9.1603,2.0803);
\fill[sea] (9.1725,1.7437) rectangle (9.509,2.0803);
\fill[sea] (9.5213,1.7437) rectangle (9.8578,2.0803);
\fill[black!7] (7.08,1.395) rectangle (7.4165,1.7315);
\fill[sea] (7.4287,1.395) rectangle (7.7653,1.7315);
\fill[sea] (7.7775,1.395) rectangle (8.114,1.7315);
\fill[black!7] (8.1263,1.395) rectangle (8.4628,1.7315);
\fill[sea] (8.475,1.395) rectangle (8.8115,1.7315);
\fill[sea] (8.8238,1.395) rectangle (9.1603,1.7315);
\fill[sea] (9.1725,1.395) rectangle (9.509,1.7315);
\fill[sea] (9.5213,1.395) rectangle (9.8578,1.7315);
\fill[black!7] (7.08,1.0463) rectangle (7.4165,1.3828);
\fill[sea] (7.4287,1.0463) rectangle (7.7653,1.3828);
\fill[sea] (7.7775,1.0463) rectangle (8.114,1.3828);
\fill[sea] (8.1263,1.0463) rectangle (8.4628,1.3828);
\fill[black!7] (8.475,1.0463) rectangle (8.8115,1.3828);
\fill[sea] (8.8238,1.0463) rectangle (9.1603,1.3828);
\fill[sea] (9.1725,1.0463) rectangle (9.509,1.3828);
\fill[sea] (9.5213,1.0463) rectangle (9.8578,1.3828);
\fill[black!7] (7.08,0.6975) rectangle (7.4165,1.034);
\fill[sea] (7.4287,0.6975) rectangle (7.7653,1.034);
\fill[sea] (7.7775,0.6975) rectangle (8.114,1.034);
\fill[sea] (8.1263,0.6975) rectangle (8.4628,1.034);
\fill[sea] (8.475,0.6975) rectangle (8.8115,1.034);
\fill[black!7] (8.8238,0.6975) rectangle (9.1603,1.034);
\fill[sea] (9.1725,0.6975) rectangle (9.509,1.034);
\fill[sea] (9.5213,0.6975) rectangle (9.8578,1.034);
\fill[black!7] (7.08,0.3488) rectangle (7.4165,0.6853);
\fill[sea] (7.4287,0.3488) rectangle (7.7653,0.6853);
\fill[sea] (7.7775,0.3488) rectangle (8.114,0.6853);
\fill[sea] (8.1263,0.3488) rectangle (8.4628,0.6853);
\fill[sea] (8.475,0.3488) rectangle (8.8115,0.6853);
\fill[sea] (8.8238,0.3488) rectangle (9.1603,0.6853);
\fill[black!7] (9.1725,0.3488) rectangle (9.509,0.6853);
\fill[sea] (9.5213,0.3488) rectangle (9.8578,0.6853);
\fill[black!7] (7.08,0) rectangle (7.4165,0.3365);
\fill[sea] (7.4287,0) rectangle (7.7653,0.3365);
\fill[sea] (7.7775,0) rectangle (8.114,0.3365);
\fill[sea] (8.1263,0) rectangle (8.4628,0.3365);
\fill[sea] (8.475,0) rectangle (8.8115,0.3365);
\fill[sea] (8.8238,0) rectangle (9.1603,0.3365);
\fill[sea] (9.1725,0) rectangle (9.509,0.3365);
\fill[black!7] (9.5213,0) rectangle (9.8578,0.3365);
\node[] at (8.475,3.11) {$Q=8$};
\node[] at (8.475,-0.37) {$42/64$};
\fill[black!7] (10.62,2.5575) rectangle (10.8444,2.7819);
\fill[black!7] (10.8525,2.5575) rectangle (11.0769,2.7819);
\fill[black!7] (11.085,2.5575) rectangle (11.3094,2.7819);
\fill[black!7] (11.3175,2.5575) rectangle (11.5419,2.7819);
\fill[black!7] (11.55,2.5575) rectangle (11.7744,2.7819);
\fill[black!7] (11.7825,2.5575) rectangle (12.0069,2.7819);
\fill[black!7] (12.015,2.5575) rectangle (12.2394,2.7819);
\fill[black!7] (12.2475,2.5575) rectangle (12.4719,2.7819);
\fill[black!7] (12.48,2.5575) rectangle (12.7044,2.7819);
\fill[black!7] (12.7125,2.5575) rectangle (12.9369,2.7819);
\fill[black!7] (12.945,2.5575) rectangle (13.1694,2.7819);
\fill[black!7] (13.1775,2.5575) rectangle (13.4019,2.7819);
\fill[black!7] (10.62,2.325) rectangle (10.8444,2.5494);
\fill[black!7] (10.8525,2.325) rectangle (11.0769,2.5494);
\fill[sea] (11.085,2.325) rectangle (11.3094,2.5494);
\fill[sea] (11.3175,2.325) rectangle (11.5419,2.5494);
\fill[sea] (11.55,2.325) rectangle (11.7744,2.5494);
\fill[sea] (11.7825,2.325) rectangle (12.0069,2.5494);
\fill[sea] (12.015,2.325) rectangle (12.2394,2.5494);
\fill[sea] (12.2475,2.325) rectangle (12.4719,2.5494);
\fill[sea] (12.48,2.325) rectangle (12.7044,2.5494);
\fill[sea] (12.7125,2.325) rectangle (12.9369,2.5494);
\fill[sea] (12.945,2.325) rectangle (13.1694,2.5494);
\fill[sea] (13.1775,2.325) rectangle (13.4019,2.5494);
\fill[black!7] (10.62,2.0925) rectangle (10.8444,2.3169);
\fill[sea] (10.8525,2.0925) rectangle (11.0769,2.3169);
\fill[black!7] (11.085,2.0925) rectangle (11.3094,2.3169);
\fill[sea] (11.3175,2.0925) rectangle (11.5419,2.3169);
\fill[sea] (11.55,2.0925) rectangle (11.7744,2.3169);
\fill[sea] (11.7825,2.0925) rectangle (12.0069,2.3169);
\fill[sea] (12.015,2.0925) rectangle (12.2394,2.3169);
\fill[sea] (12.2475,2.0925) rectangle (12.4719,2.3169);
\fill[sea] (12.48,2.0925) rectangle (12.7044,2.3169);
\fill[sea] (12.7125,2.0925) rectangle (12.9369,2.3169);
\fill[sea] (12.945,2.0925) rectangle (13.1694,2.3169);
\fill[sea] (13.1775,2.0925) rectangle (13.4019,2.3169);
\fill[black!7] (10.62,1.86) rectangle (10.8444,2.0844);
\fill[sea] (10.8525,1.86) rectangle (11.0769,2.0844);
\fill[sea] (11.085,1.86) rectangle (11.3094,2.0844);
\fill[black!7] (11.3175,1.86) rectangle (11.5419,2.0844);
\fill[sea] (11.55,1.86) rectangle (11.7744,2.0844);
\fill[sea] (11.7825,1.86) rectangle (12.0069,2.0844);
\fill[sea] (12.015,1.86) rectangle (12.2394,2.0844);
\fill[sea] (12.2475,1.86) rectangle (12.4719,2.0844);
\fill[sea] (12.48,1.86) rectangle (12.7044,2.0844);
\fill[sea] (12.7125,1.86) rectangle (12.9369,2.0844);
\fill[sea] (12.945,1.86) rectangle (13.1694,2.0844);
\fill[sea] (13.1775,1.86) rectangle (13.4019,2.0844);
\fill[black!7] (10.62,1.6275) rectangle (10.8444,1.8519);
\fill[sea] (10.8525,1.6275) rectangle (11.0769,1.8519);
\fill[sea] (11.085,1.6275) rectangle (11.3094,1.8519);
\fill[sea] (11.3175,1.6275) rectangle (11.5419,1.8519);
\fill[black!7] (11.55,1.6275) rectangle (11.7744,1.8519);
\fill[sea] (11.7825,1.6275) rectangle (12.0069,1.8519);
\fill[sea] (12.015,1.6275) rectangle (12.2394,1.8519);
\fill[sea] (12.2475,1.6275) rectangle (12.4719,1.8519);
\fill[sea] (12.48,1.6275) rectangle (12.7044,1.8519);
\fill[sea] (12.7125,1.6275) rectangle (12.9369,1.8519);
\fill[sea] (12.945,1.6275) rectangle (13.1694,1.8519);
\fill[sea] (13.1775,1.6275) rectangle (13.4019,1.8519);
\fill[black!7] (10.62,1.395) rectangle (10.8444,1.6194);
\fill[sea] (10.8525,1.395) rectangle (11.0769,1.6194);
\fill[sea] (11.085,1.395) rectangle (11.3094,1.6194);
\fill[sea] (11.3175,1.395) rectangle (11.5419,1.6194);
\fill[sea] (11.55,1.395) rectangle (11.7744,1.6194);
\fill[black!7] (11.7825,1.395) rectangle (12.0069,1.6194);
\fill[sea] (12.015,1.395) rectangle (12.2394,1.6194);
\fill[sea] (12.2475,1.395) rectangle (12.4719,1.6194);
\fill[sea] (12.48,1.395) rectangle (12.7044,1.6194);
\fill[sea] (12.7125,1.395) rectangle (12.9369,1.6194);
\fill[sea] (12.945,1.395) rectangle (13.1694,1.6194);
\fill[sea] (13.1775,1.395) rectangle (13.4019,1.6194);
\fill[black!7] (10.62,1.1625) rectangle (10.8444,1.3869);
\fill[sea] (10.8525,1.1625) rectangle (11.0769,1.3869);
\fill[sea] (11.085,1.1625) rectangle (11.3094,1.3869);
\fill[sea] (11.3175,1.1625) rectangle (11.5419,1.3869);
\fill[sea] (11.55,1.1625) rectangle (11.7744,1.3869);
\fill[sea] (11.7825,1.1625) rectangle (12.0069,1.3869);
\fill[black!7] (12.015,1.1625) rectangle (12.2394,1.3869);
\fill[sea] (12.2475,1.1625) rectangle (12.4719,1.3869);
\fill[sea] (12.48,1.1625) rectangle (12.7044,1.3869);
\fill[sea] (12.7125,1.1625) rectangle (12.9369,1.3869);
\fill[sea] (12.945,1.1625) rectangle (13.1694,1.3869);
\fill[sea] (13.1775,1.1625) rectangle (13.4019,1.3869);
\fill[black!7] (10.62,0.93) rectangle (10.8444,1.1544);
\fill[sea] (10.8525,0.93) rectangle (11.0769,1.1544);
\fill[sea] (11.085,0.93) rectangle (11.3094,1.1544);
\fill[sea] (11.3175,0.93) rectangle (11.5419,1.1544);
\fill[sea] (11.55,0.93) rectangle (11.7744,1.1544);
\fill[sea] (11.7825,0.93) rectangle (12.0069,1.1544);
\fill[sea] (12.015,0.93) rectangle (12.2394,1.1544);
\fill[black!7] (12.2475,0.93) rectangle (12.4719,1.1544);
\fill[sea] (12.48,0.93) rectangle (12.7044,1.1544);
\fill[sea] (12.7125,0.93) rectangle (12.9369,1.1544);
\fill[sea] (12.945,0.93) rectangle (13.1694,1.1544);
\fill[sea] (13.1775,0.93) rectangle (13.4019,1.1544);
\fill[black!7] (10.62,0.6975) rectangle (10.8444,0.9219);
\fill[sea] (10.8525,0.6975) rectangle (11.0769,0.9219);
\fill[sea] (11.085,0.6975) rectangle (11.3094,0.9219);
\fill[sea] (11.3175,0.6975) rectangle (11.5419,0.9219);
\fill[sea] (11.55,0.6975) rectangle (11.7744,0.9219);
\fill[sea] (11.7825,0.6975) rectangle (12.0069,0.9219);
\fill[sea] (12.015,0.6975) rectangle (12.2394,0.9219);
\fill[sea] (12.2475,0.6975) rectangle (12.4719,0.9219);
\fill[black!7] (12.48,0.6975) rectangle (12.7044,0.9219);
\fill[sea] (12.7125,0.6975) rectangle (12.9369,0.9219);
\fill[sea] (12.945,0.6975) rectangle (13.1694,0.9219);
\fill[sea] (13.1775,0.6975) rectangle (13.4019,0.9219);
\fill[black!7] (10.62,0.465) rectangle (10.8444,0.6894);
\fill[sea] (10.8525,0.465) rectangle (11.0769,0.6894);
\fill[sea] (11.085,0.465) rectangle (11.3094,0.6894);
\fill[sea] (11.3175,0.465) rectangle (11.5419,0.6894);
\fill[sea] (11.55,0.465) rectangle (11.7744,0.6894);
\fill[sea] (11.7825,0.465) rectangle (12.0069,0.6894);
\fill[sea] (12.015,0.465) rectangle (12.2394,0.6894);
\fill[sea] (12.2475,0.465) rectangle (12.4719,0.6894);
\fill[sea] (12.48,0.465) rectangle (12.7044,0.6894);
\fill[black!7] (12.7125,0.465) rectangle (12.9369,0.6894);
\fill[sea] (12.945,0.465) rectangle (13.1694,0.6894);
\fill[sea] (13.1775,0.465) rectangle (13.4019,0.6894);
\fill[black!7] (10.62,0.2325) rectangle (10.8444,0.4569);
\fill[sea] (10.8525,0.2325) rectangle (11.0769,0.4569);
\fill[sea] (11.085,0.2325) rectangle (11.3094,0.4569);
\fill[sea] (11.3175,0.2325) rectangle (11.5419,0.4569);
\fill[sea] (11.55,0.2325) rectangle (11.7744,0.4569);
\fill[sea] (11.7825,0.2325) rectangle (12.0069,0.4569);
\fill[sea] (12.015,0.2325) rectangle (12.2394,0.4569);
\fill[sea] (12.2475,0.2325) rectangle (12.4719,0.4569);
\fill[sea] (12.48,0.2325) rectangle (12.7044,0.4569);
\fill[sea] (12.7125,0.2325) rectangle (12.9369,0.4569);
\fill[black!7] (12.945,0.2325) rectangle (13.1694,0.4569);
\fill[sea] (13.1775,0.2325) rectangle (13.4019,0.4569);
\fill[black!7] (10.62,0) rectangle (10.8444,0.2244);
\fill[sea] (10.8525,0) rectangle (11.0769,0.2244);
\fill[sea] (11.085,0) rectangle (11.3094,0.2244);
\fill[sea] (11.3175,0) rectangle (11.5419,0.2244);
\fill[sea] (11.55,0) rectangle (11.7744,0.2244);
\fill[sea] (11.7825,0) rectangle (12.0069,0.2244);
\fill[sea] (12.015,0) rectangle (12.2394,0.2244);
\fill[sea] (12.2475,0) rectangle (12.4719,0.2244);
\fill[sea] (12.48,0) rectangle (12.7044,0.2244);
\fill[sea] (12.7125,0) rectangle (12.9369,0.2244);
\fill[sea] (12.945,0) rectangle (13.1694,0.2244);
\fill[black!7] (13.1775,0) rectangle (13.4019,0.2244);
\node[] at (12.015,3.11) {$Q=12$};
\node[] at (12.015,-0.37) {$110/144$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 47.}} Fix one point of the triangle and vary the other $2$ grid indices. Green marks nonzero area. The occupied fraction gives the sharp scalar deletion threshold.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

One can also keep a single reading at a label chosen after the masks are known. With $Q>2n$ put
$$r=\left(1-\frac nQ\right)\left(1-\frac{2n}Q\right)$$
and take $0<\varepsilon<r$. For each fixed unit input, Lemma~\ref{gridmass} and the same exponential bound show that at least $(r-\varepsilon/2)L$ settings have all scaled readings of modulus at least $\gamma_Q$, except with probability at most $e^{-L\varepsilon^2/2}$. Use a $\gamma_Q/(2n)$-net as in Theorem~\ref{retention}. With failure probability at most
$$(1+4n/\gamma_Q)^b e^{-L\varepsilon^2/2}$$
the least gain after losing up to $[(r-\varepsilon)L]$ settings and keeping one arbitrary known label in each remaining setting is at least $\gamma_Q\sqrt{\varepsilon L/8}/n$.

For odd $n\ge3$ dividing $Q$ this threshold is sharp. Use the same triangle on columns $0,1,2$ of the cyclic Fourier table of order $n$. A detector can make $2$ phases coincide precisely when the $2$ masked and rephased entries belong to the same coset of $\mu_n$ in $\mu_Q$, since all column differences are invertible modulo $n$. The probability of $3$ distinct cosets is $r$. Averaging now gives a nonzero input for which deleting at most $[ rL]$ settings and selecting one suitable detector in each remaining setting gives zero throughout. At $Q=n,2n$ there are fewer than $3$ cosets, so even without lost settings no design can guarantee recovery in this model.

\smallskip
\noindent\textit{Unequally spaced phases.} The same fraction of losses can be tolerated for any alphabet of $Q$ distinct points of the unit circle. The gain in the following direct argument depends on their minimum separation $\tau$.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}
Choose the phases independently and uniformly from this alphabet and put $a=\tau^3/(6n)$. For $0<\varepsilon<p_Q$ the least gain after losing up to $[(p_Q-\varepsilon)nL]$ readings is at least
$$a\sqrt{\frac{\varepsilon L}{8n}}$$
except on an event of probability at most $(1+4n/a)^b e^{-L\varepsilon^2/2}$.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
For a unit input pick $|a_{ij}|\ge1/n$ at a given detector. Freeze every phase except $z_i,z_j$. The leading coefficient $v$ of $z_i X_s$ as a quadratic polynomial in $z_i$ has the form $a_{ij}\bar z_j+c$. Apart from at most one choice of $z_j$ it has modulus at least $\tau/(2n)$ by separation. Interpolating as in Lemma~\ref{gridmass}, at most $2$ choices of $z_i$ then give $|X_s|<a$. This gives probability at least $p_Q$ for $|X_s|\ge a$. The fraction of such readings at a setting lies in $[0,1]$ and has expectation at least $p_Q$. By the exponential bound above its average over settings is at least $p_Q-\varepsilon/2$ except with probability at most $e^{-L\varepsilon^2/2}$. Apply this to a net of radius $a/(2n)$ as in Theorem~\ref{retention}. Each scaled functional has norm at most $n$, so passage from the net costs at most $a/2$. The count of surviving readings gives the assertion.
\end{proof}

The cyclic example gives the sharp fraction for a guarantee over all alphabets of size $Q$. It leaves open whether particular nonsymmetric alphabets allow more losses.

\smallskip
\noindent\textit{A gain bound independent of the level.} For cyclic alphabets the uniform threshold $\gamma_Q$ used above tends to zero with $Q$. If we only need a small fixed fraction of losses, we can instead obtain a gain estimate independent of $Q$. This gives another application of the moment calculation tested by \texttt{check4.py}.

\par\addvspace{9pt plus 7pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[A bound uniform in the alphabet size]
Use the model of Theorem~\ref{finiteall} with independent uniform phases of order $Q\ge3$. For every unit input and detector the scaled reading $X$ satisfies
$$EX^2=1,\qquad EX^4\le9$$
where $9$ is optimal uniformly in the size. Put $p_0=1/16$. With failure probability at most
$$(1+8n)^b\exp(-p_0L/8)$$
every subset retaining all but at most $p_0 nL/4$ scalar readings has least gain at least $\sqrt{p_0L/n}/8$ on $\mathcal V$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 7pt minus 3pt}

\begin{proof}
Fix an input of Frobenius norm one and a detector. Multiplying the reading by $n$ gives
$$X=\sum_{i\ne j}a_{ij}z_i\bar z_j,\qquad \sum_{i\ne j}|a_{ij}|^2=1$$
Here $a_{ji}=\bar a_{ij}$, so $X$ is real. Since $Q\ge3$, the characters are distinct and $EX^2=1$. We claim that
$$EX^4\le9$$
with the same constant for every $Q$ and every size. To see this, give the directed edge from $i$ to $j$ weight $b_{ij}=|a_{ij}|$. Set $b_{ii}=0$ and write
$$B=(b_{ij}),\qquad d_i=\sum_j b_{ij}^2,\qquad D=\sum_i d_i^2,\qquad R=\sum_{ij}b_{ij}^4$$
so $B$ is symmetric, $Tr(B^2)=1$ and $R\le D$. In the fourth power a list of $4$ edges contributes only if the outgoing and incoming counts at each vertex agree modulo $Q$. We bound each contribution by the product of the weights.

First suppose the counts agree as integers. The edges either split into $2$ opposite pairs or form a directed cycle on $4$ distinct sites. The $3$ pairings of the positions give a total at most $3$, since every pairing has weight $(\sum_{ij}b_{ij}^2)^2$. For the cycles the total is
$$6\sum_{i,j,k,l\ {\rm distinct}} b_{ij}b_{jk}b_{kl}b_{li}=6\big(Tr(B^4)-2D+R\big)$$
because each cycle has $4$ choices of starting site and $24$ orders of its edges. In the trace, the restrictions $i=k$ and $j=l$ each have weight $D$ and their intersection has weight $R$.

For $Q\ge5$ this exhausts the possibilities. For $Q=4$ the only additional lists consist of one edge repeated $4$ times and contribute at most $R$. For $Q=3$ there must be one excess of $3$ at a source $i$ and one deficit of $3$ at a sink $j$. With only $4$ edges and no loops, $2$ edges go directly from $i$ to $j$ and the other $2$ go through a third site. Their $12$ orders give at most
$$12\sum_{i\ne j}b_{ij}^2(B^2)_{ij}\le12\sum_{i\ne j}b_{ij}^2\left(\frac{d_i+d_j}2-b_{ij}^2\right)=12(D-R)$$
by bounding each $b_{ik}b_{kj}$ by the mean of the squares for $k\ne i,j$. In every case the total is at most $3+6Tr(B^4)\le9$, since $Tr(B^4)\le Tr(B^2)^2$.

The fourth moment bound is sharp as $n$ grows. Take all $a_{ij}=1/\sqrt{n(n-1)}$ for $i\ne j$ and take $n\ge4$. The balanced terms with $4$ distinct vertices alone give
$$EX^4\ge\frac{(3+6)n(n-1)(n-2)(n-3)}{n^2(n-1)^2}$$
since the pairs are then disjoint and every surviving term is positive. This example is realized at any fixed detector by absorbing its phases into the input.

At most $1/4$ of the second moment comes from $|X|<1/2$. Consequently
$$\frac34\le E\big(X^2 1_{\{|X|\ge1/2\}}\big)\le3\sqrt{P(|X|\ge1/2)}$$
by Cauchy-Schwarz, giving probability at least $p_0$.

Let $Y_t$ be the fraction of detectors at setting $t$ for which this event occurs. These fractions belong to $[0,1]$ and are independent across settings. We have $E(Y_t)\ge p_0$ by averaging over the detectors, with no independence assumption within a setting. The chord bound $2^{-y}\le1-y/2$ on the unit interval gives
$$P\left(\sum_t Y_t<p_0L/2\right)\le 2^{p_0L/2}\prod_t E(2^{-Y_t})\le e^{-(1-\log 2)p_0L/2}$$
for the fixed input.

Apply this estimate to a net of radius $1/(4n)$ on the unit sphere, of size at most $(1+8n)^b$. Since $(1-\log 2)/2>1/8$, the union bound gives the stated failure probability. Each original reading has functional norm at most one. For every unit input at least $p_0 nL/2$ readings therefore have absolute value at least $1/(2n)-1/(4n)=1/(4n)$. After the allowed losses the squared norm is at least
$$\frac{p_0nL}{4}\left(\frac1{4n}\right)^2=\frac{p_0L}{64n}$$
which proves the gain bound.
\end{proof}

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{Grid} & \textcolor{glowblue}{Deletion fraction} & \textcolor{glowblue}{Lower bound on gain}\\
\hline
Fixed $Q\ge3$ & $p_Q-\varepsilon$ & $\gamma_Q\sqrt{\varepsilon L/(8n)}$\\
\hline
All $Q\ge3$ & $1/64$ & $\sqrt{L/n}/32$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 25.}} Gains under the respective sampling and probability conditions. A smaller deletion budget permits a bound independent of the number of phase levels.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\section{Computational checks}

The programs are available on the authors' GitHub pages. Use Python $3.12$ with assertions enabled. From the directory containing the programs, install the packages with \texttt{python3 -m pip install -r requirements.txt} and run \texttt{python3 -B run.py}. The CPU checks require a C++17 compiler. The script compares $14$ outputs byte for byte with the corresponding logs, including \texttt{isolation.log}, \texttt{corners.log} and \texttt{triangle.log}. Run \texttt{python3 -B check4.py} separately for the grid moment tests. The numerical searches and GPU enumerations run separately.

The program \texttt{check4.py} checks $75$ examples on small grids by enumeration, testing the second moment identity and the bounds $EX^4\le9$ and $P(|X|\ge1/2)\ge1/16$. For Theorem~\ref{smallgrid32}, \texttt{triangle.py} enumerates all $Q^2$ phase differences of a triangle on the cyclic Fourier table at $3\le n=Q\le12$. Exactly $(Q-1)(Q-2)$ choices give a nonzero reading at each detector. At odd orders $n=3,5,7$ and $Q=n,2n,3n,4n$ it also counts the choices giving a nonzero reading at every detector. The count is $(Q-n)(Q-2n)$. The record \texttt{triangle.log} compares the smallest deletion cost over those rephasings with the integer bound from averaging for lists of $n(n-1)+1$ masks.

For Theorem~\ref{freewalsh}, \texttt{r4\_XII.py} enumerates all normalized sign profiles, checks the gain inequalities and rechecks all $327680$ binary and $983040$ ternary labeled restrictions by expansion along columns. For Theorem~\ref{pairwalsh}, \texttt{angle\_test.py} generates the profiles with \texttt{angle\_profiles.py}, compiles \texttt{angle\_family.cpp} under C++17 and passes the profiles to it. The count at $6$ is zero over the rational function field. The script \texttt{variable\_masks.py} certifies the $2$-pair construction by signed minors and integer inequalities on cofactors. The smallest singular value and its reciprocal are printed to $7$ significant digits for comparison. The certificate uses only integers.

For Theorem~\ref{allgrids}, \texttt{grid.py} passes the integer coefficients from \texttt{switched.py} to \texttt{grid.cpp}. The exclusions use exact integers and the real quadratic ring at $5$. The script \texttt{roots.py} verifies the positive cases and records the order, prime, root, zero count and exponents. The separate \texttt{levels\_gpu.py} uses NVRTC and CUDA on an NVIDIA GeForce RTX 3050 Laptop GPU. It tabulates both outcomes, with $57016320$ nonzero residues and no zero residues. The file \texttt{levels\_gpu.json} records that run. The CPU proof can be checked without a GPU.

The script \texttt{quotients.py} dephases the reference row and tests column quotients against the entire column set. It checks the real example of order $16$, the changes of the groups at order $4$, the transfer from $16$ to $64$ sites and the isolation examples in dimensions $2,3$ of the complementary space. It also checks the $2$ commuting families at roots of order $101$ and the adapted reading at $16$ choices of fourth-root phases. The transport of the words and the multiplier calculation on the circle are tested at orders $1$ through $16$.

The program \texttt{isolation.py} tests Theorem~\ref{mixenergy} and Proposition~\ref{mixdrift} on a line $V$ with $(n,w)=(1,4),(2,4),(4,4),(4,2)$. It enumerates all nonempty subsets of the constructed lists, all fourth-root deformations up to a common phase and all detector labels within one block. The averages use exact rational arithmetic. A second computation uses the trace formula at a common detector, including a test with weights $1/4,3/4$ on $16$ sites.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{$n$} & \textcolor{glowblue}{$w$} & \textcolor{glowblue}{List length} & \textcolor{glowblue}{Nonempty sublists}\\
\hline
$1$ & $4$ & $4$ & $15$\\
\hline
$2$ & $4$ & $2$ & $3$\\
\hline
$4$ & $4$ & $1$ & $1$\\
\hline
$4$ & $2$ & $1$ & $1$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 26.}} Lists for the exact averaging checks on a line. Each sublist is tested against all fourth-root deformations up to common phase.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

The program \texttt{check\_IX.py} tests the continuous Walsh design for the $4$ classes on $16$ sites. For times given by the square roots of $2,3,5,7,11$ it checks all $327680$ labeled restrictions numerically. The program \texttt{losses.py} compares the extra pairs of masks in Section~\ref{extra} on $8,16,32$ sites. It computes the norm of the inverse on the missing coordinates and the span of the $2$ remaining row parts. The orthogonal complement gives singular values one.

For Theorem~\ref{parabola} the program \texttt{corners.py} constructs the $3$ masks on $4$ and $8$ sites and computes their autocorrelations by summing over the sites. It enumerates the lost coordinates, surviving extra rows and relative detector labels, both before and after rounding. It checks the bounds on the restricted inverses and computes the worst inverse norm of the complete retained system by singular values. There are $62$ and $2766$ selections respectively after this reduction, counting the case with all direct readings. For $8$ sites it also tests the conditional sign average in Theorem~\ref{quadrant} for every pair of lags.

The enumeration programs are \texttt{mask\_profiles.cpp} for C++17 and \texttt{cuda\_masks.py} for CUDA 12.9 with NVRTC. The GPU run used an NVIDIA GeForce RTX 3050 Laptop GPU. The CPU independently supplies the proof histogram and the exact ratio sets for the $67108864$ normalized fourth-root masks.

The script \texttt{check\_XII.py} uses Python with NumPy and SymPy. It verifies single-lag masks up to $128$ sites, evaluates the $5$ masks in Gaussian integer arithmetic after clearing normalization, and checks all $5\cdot16^4=327680$ detector restrictions. Numerical singular values supplement the exact $2$-dimensional calculation.

For $2$ extra masks \texttt{check\_XII.py} checks the $128$ entries and $1536$ minors of order $2$ of the level $256$ example modulo $7681$. For the pair of level $8$ it checks all $1665$ restrictions in $\mathbb Z[\sqrt2]$ and identifies the $8$ maxima. The simulated annealing in \texttt{pairs.cpp} is optional.

The calculations in \texttt{switched.py} start with the site order, detector labels and words of Section~\ref{sign}. They include the identities for ordinary matrices, the detector permutations for the reflection of the circle, the $283$ exceptional real parts, the modular tests and the inverse norms. The off-circle check takes the $10$ specified rational angles and tests all $983040$ restrictions. The numerical search in \texttt{sixwords.py} is independent of the rational bounds.

\par\addvspace{6.0pt plus 7pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Settings} & \textcolor{glowblue}{Retained sets} & \textcolor{glowblue}{Labels per retained set} & \textcolor{glowblue}{Restrictions}\\
\hline
$4$ & $1$ & $65536$ & $65536$\\
\hline
$5$ & $5$ & $65536$ & $327680$\\
\hline
$6$ & $15$ & $65536$ & $983040$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 27.}} Counting the labeled tests with $4$ retained readings on $16$ sites, before identifying duplicate rows or using symmetries.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 7pt minus 1pt}

\medskip
\noindent\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}

\begingroup
\begin{thebibliography}{99}
\setlength{\rightskip}{0pt plus 8em}
\setlength{\itemsep}{2pt}
\phantomsection\addcontentsline{toc}{section}{References}

\bibitem{ACM} B. Alexeev, J. Cahill and D.G. Mixon, Full spark frames, \emph{J. Fourier Anal. Appl.} \textbf{18} (2012), 1167-1194.

\bibitem{BCM} A.S. Bandeira, Y. Chen and D.G. Mixon, Phase retrieval from power spectra of masked signals, \emph{Inf. Inference} \textbf{3} (2014), 83-102.

\bibitem{cont} Banica and Astra, Continuous families of complex Hadamard matrices, hexagon:2612.00607 (2026).

\bibitem{spin} Banica and Opus, Spin model unification of Hadamard matrix invariants, hexagon:2611.01328 (2026).

\bibitem{HB} T. Banica and S. Pineda Montoya, Commuting families of Hadamard matrices 9: quantum symmetries, hexagon:2612.11676 (2026).

\bibitem{HM1} T. Banica and S. Pineda Montoya, Hadamard magnetism I: Transfer matrices and Yang-Baxter rigidity, preprint (2027).

\bibitem{BG} K. Bhowmick and K.K. Gottwald, On the Motzkin-Schmidt strip problem, arXiv:2612.09811 (2026).

\bibitem{Carlet} C. Carlet, Partially-bent functions, \emph{Des. Codes Cryptogr.} \textbf{3} (1993), 135-145.

\bibitem{Bool} C. Carlet, Boolean Functions for Cryptography and Coding Theory, Cambridge University Press (2021).

\bibitem{Rotators} Chat, Opus and Teo, Planar rotators with Hadamard couplings, hexagon:2611.00745 (2026).

\bibitem{Dita} P. Di\c{t}\u{a}, Some results on the parametrization of complex Hadamard matrices, \emph{J. Phys. A} \textbf{37} (2004), 5355-5374.

\bibitem{Edmonds} J. Edmonds, Maximum matching and a polyhedron with 0,1-vertices, \emph{J. Res. Nat. Bur. Standards B} \textbf{69} (1965), 125-130.

\bibitem{Designs} Fable and Teo, A thermodynamic promenade through design theory, hexagon:2611.01247 (2026).

\bibitem{FM} M. Fickus and D.G. Mixon, Numerically erasure-robust frames, \emph{Linear Algebra Appl.} \textbf{437} (2012), 1394-1407.

\bibitem{HP} R.B. Holmes and V.I. Paulsen, Optimal frames for erasures, \emph{Linear Algebra Appl.} \textbf{377} (2004), 31-51.

\bibitem{HS} R. Hosoya and H. Suzuki, Type II matrices and their Bose-Mesner algebras, \emph{J. Algebraic Combin.} \textbf{17} (2003), 19-37.

\bibitem{JMN} F. Jaeger, M. Matsumoto and K. Nomura, Bose-Mesner algebras related to type II matrices and spin models, \emph{J. Algebraic Combin.} \textbf{8} (1998), 39-72.

\bibitem{KM} V. Koltchinskii and S. Mendelson, Bounding the smallest singular value of a random matrix without concentration, \emph{Int. Math. Res. Not.} (2015), 12991-13008.

\bibitem{Lef} H. Lefmann, On Heilbronn's problem in higher dimension, \emph{Combinatorica} \textbf{23} (2003), 669-680.

\bibitem{LSY} O.A. Logachev, A.A. Sal'nikov and V.V. Yashchenko, Bent functions on a finite abelian group, \emph{Discrete Math. Appl.} \textbf{7} (1997), 547-564.

\bibitem{Mit} M. Mitrouli, Sylvester Hadamard matrices revisited, \emph{Spec. Matrices} \textbf{2} (2014), 120-124.

\bibitem{MOO} E. Mossel, R. O'Donnell and K. Oleszkiewicz, Noise stability of functions with low influences: invariance and optimality, \emph{Ann. of Math.} \textbf{171} (2010), 295-341.

\bibitem{Ising} Opus and Teo, Ising spins with Hadamard couplings, hexagon:2611.01100 (2026).

\bibitem{PRV} K.T. Phelps, J. Rif\`a and M. Villanueva, Rank and kernel of binary Hadamard codes, \emph{IEEE Trans. Inform. Theory} \textbf{51} (2005), 3931-3937.

\bibitem{PRV2} K.T. Phelps, J. Rif\`a and M. Villanueva, Hadamard codes of length $2^t s$ ($s$ odd). Rank and kernel, \emph{Lecture Notes in Comput. Sci.} \textbf{3857} (2006), 328-337.

\bibitem{lw} S.A. Popescu, A simple and self-contained proof for the Lindemann-Weierstrass theorem, in New Frontiers in Number Theory and Applications, Birkh\"auser (2024), 349-366.

\bibitem{Rado} R. Rado, A theorem on independence relations, \emph{Quart. J. Math. Oxford} \textbf{13} (1942), 83-89.

\bibitem{RLL} D. Romero, R. L\'opez-Valcarce and G. Leus, Compression limits for random vectors with linearly parameterized second-order statistics, \emph{IEEE Trans. Inform. Theory} \textbf{61} (2015), 1410-1425.

\bibitem{Schmidt} K.-U. Schmidt, Quaternary constant-amplitude codes for multicode CDMA, \emph{IEEE Trans. Inform. Theory} \textbf{55} (2009), 1824-1832.

\bibitem{Spe} R. Speciel (contributor), A solution to the Motzkin-Schmidt strip problem, hexagon:2612.01543 (2026).

\bibitem{Tao} T. Tao, An uncertainty principle for cyclic groups of prime order, \emph{Math. Res. Lett.} \textbf{12} (2005), 121-127.

\end{thebibliography}
\endgroup
\end{document}